\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[final,tracking=smallcaps,protrusion=true,expansion=true]{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{needspace}
\makeatletter
\def\subsection{\@startsection{subsection}{2}\z@{.5\linespacing\@plus.7\linespacing}{-.5em}{\normalfont\bfseries\boldmath}}
\def\@captionheadfont{\scshape\microtypesetup{tracking=false}}
\def\tocsection#1#2#3{\indentlabel{\@ifnotempty{#2}{\ignorespaces#1 \hbox to 1.4em{#2.\hfil}\quad}}#3}
\makeatother
\usepackage[shortlabels]{enumitem}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt,partopsep=0pt}\setlist[enumerate]{beginpenalty=10000,font=\upshape}
\usepackage{xcolor}
\usepackage[letterpaper,textwidth=6in,textheight=8.6in,heightrounded,marginratio=1:1,vmarginratio=1:1]{geometry}
\definecolor{linkblue}{RGB}{28,72,140}
\usepackage[unicode,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage[capitalize,noabbrev,nosort]{cleveref}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Fbar}{\overline{\mathbb{F}}}
\newcommand{\Kbar}{{\overline{K}}}
\newcommand{\Ql}{\overline{\mathbb{Q}}_\ell}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\p}{{\mathfrak{p}}}
\newcommand{\q}{{\mathfrak{q}}}
\newcommand{\lp}{{\mathfrak{l}}}
\newcommand{\lpb}{{\bar{\mathfrak{l}}}}
\newcommand{\VV}{\mathbb{V}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\SSS}{\mathcal{S}}
\newcommand{\rhob}{\bar\rho}
\newcommand{\epsb}{\bar\varepsilon_p}
\newcommand{\ninf}{n_\infty}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\Art}{Art}
\DeclareMathOperator{\Frob}{Frob}

\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\WD}{WD}
\DeclareMathOperator{\rec}{rec}

\DeclareMathOperator{\Hom}{Hom}

\newcommand{\RR}{\mathrm{R}}
\newcommand{\isom}{\cong}
\newcommand{\cc}{\mathsf{c}}
\newcommand{\eqdef}{\coloneqq}
\DeclareMathOperator{\rd}{rd}
\DeclareMathOperator{\PGL}{PGL}

\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\gr}{gr}

\newcommand{\dK}{\delta_{K/\Q}}
\newcommand{\Rsys}{\mathcal{R}}
\newcommand{\Rb}{\overline{R}}
\newcommand{\FE}{\mathbb{F}_E}
\newcommand{\mE}{\mathfrak{m}_E}
\newcommand{\Qtf}{\Q_{25}}
\newcommand{\epsf}{\bar\varepsilon_5}
\newcommand{\TFL}{\mathbf{T}}
\newcommand{\DFL}{\mathcal{D}}
\newcommand{\Gthree}{\mathcal{G}_3}
\newcommand{\Cthree}{\mathcal{C}_3}
\newcommand{\Cp}{\mathcal{C}_p}
\newcommand{\Fss}{F\textup{-ss}}
\makeatletter\renewcommand{\pod}[1]{\nobreak\if@display\mkern18mu\else\mkern8mu\fi(#1)}\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\Crefname{maintheorem}{Theorem}{Theorems}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\begin{document}

\title[The equation $x^3+y^3=z^n$]{The generalized Fermat equation $\boldsymbol{x^3+y^3=z^n}$}
\author{Manvir Jaswal}
\thanks{How AI was used in this work is described under Declarations, p.~\pageref{sec:declarations}.}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\hypersetup{pdftitle={The generalized Fermat equation x\unichar{"00B3} + y\unichar{"00B3} = z\unichar{"207F}},pdfauthor={Manvir Jaswal}}

\begin{abstract}
We prove that the equations $x^3+y^3=z^n$ and $x^3+y^3=3z^n$ have no solution in coprime nonzero integers for any $n\ge3$.  For the first equation the open cases were prime exponents $p\equiv1\pmod 3$ above $10^9$ outside a set of congruence classes treated by Chen and Siksek; in these cases the solution $1^3+2^3=3^2$ blocks the modular method.  We replace Kraus's Frey curve by a hypergeometric motive of rank three over $K=\Q(\sqrt{-3})$, whose parameter at a solution is $3$-adically close enough to a point of maximally unipotent monodromy for inertia at $\sqrt{-3}$ to act unipotently; the parameter of $1^3+2^3=3^2$ is not.  By a theorem of Calegari, Emerton and Gee, the mod~$p$ representation of the fiber, twisted by a cubic character, is the reduction of a member of a compatible system of minimal ramification, and we show that the member at a prime above $3$ is irreducible and ordinary at $\sqrt{-3}$.  Ramification and unconditional discriminant bounds show that its reductions have trivial semisimplification, and as the Galois group of the maximal pro-$3$ extension of $K$ unramified outside $\sqrt{-3}$ is generated by one inertia group, the member stabilizes its ordinary line, a contradiction.  For $x^3+y^3=3z^n$ the same argument also works at the primes $p\equiv2\pmod3$, which are inert in $K$, and Frey curves and descents treat the remaining exponents.
\end{abstract}

\maketitle\newpage
\setcounter{tocdepth}{1}
{\hypersetup{linkcolor=black}\tableofcontents}

\section{Introduction}\label{sec:intro}

\subsection{The equation}
A solution of $x^3+y^3=z^n$ in \emph{coprime nonzero integers} is a triple $(a,b,c)$ of nonzero integers with $\gcd(a,b,c)=1$ and $a^3+b^3=c^n$.  For $n=2$ there are such solutions, for example $1^3+2^3=3^2$.  For $n\ge 3$ none is known, and none is expected.  The case $n=3$ is Euler's.  For prime exponents $p\ge 17$ the equation has been attacked by the modular method since Darmon and Granville \cite[Proposition~4.4]{DarmonGranville95}, who attached to a solution a Frey curve and, assuming the Shimura--Taniyama conjecture, excluded solutions with $c$ even.  Kraus~\cite{Kraus98} wrote this curve as
\[
E_{a,b}\colon\ Y^2=X^3+3abX+b^3-a^3
\]
and proved that there is no solution for $17\le p<10^4$, and Dahmen \cite[\S3.3.2]{Dahmen08} extended his argument to $p=5,7,11,13$.  Chen and Siksek proved that there is no solution for $3\le n\le 10^9$ \cite[Theorem~2]{ChenSiksek09}, and none for the prime exponents in a set of Dirichlet density $28219/44928$ \cite[Theorem~1 and \S10]{ChenSiksek09}.  Freitas~\cite[Theorem~3]{Freitas16} proved that there is no solution for any prime $p\equiv 2\pmod 3$ with $p\ge 17$.  Bennett and Das \cite{BennettDas25} proved that for every solution $(a,b,c)$ with $n\ge3$ the greatest prime divisor of $a-b$ exceeds $10^{12}$.  What these results leave open is the set of primes $p\equiv 1\pmod 3$ above $10^9$ outside the congruence classes of Chen and Siksek.

The obstruction is the Catalan solution $1^3+2^3=3^2$.  For every prime $p\ge 17$ and every solution of $x^3+y^3=z^p$, the mod~$p$ representation of Kraus's Frey curve is isomorphic to that of the elliptic curve $W=E_{2,1}\colon Y^2=X^3+6X-7$ of conductor $72$ (Cremona label 72a1), the Frey curve of $2^3+1^3=3^2$, or to that of its quadratic twist by $-1$; in Kraus's normalization of the solution, a choice of the order of $a,b$ and of the sign of $(a,b,c)$, it is that of $W$ \cite[Th\'eor\`eme~6.1 and Proposition~6.3]{Kraus98}.  We refer to this isomorphism as \emph{Kraus's congruence}.  So the modular method, with this Frey curve, cannot conclude by comparing Hecke eigenvalues: $W$ is a genuine elliptic curve whose mod~$p$ representation imitates that of a solution.  Freitas separated the two for $p\equiv 2\pmod 3$ by comparing symplectic types, for the twists by $-3$ of the two curves: a criterion he proved at~$2$ shows that the isomorphism is symplectic, and the criterion of Kraus and Oesterl\'e at the multiplicative prime~$3$ shows that it is symplectic only if $-3$ is a square modulo~$p$ \cite[\S2]{Freitas16}.  When $p\equiv1\pmod 3$ the two criteria agree.  As Billerey, Chen, Dieulefait and Freitas put it \cite[Remark~1.7]{BCDF-I}, the Catalan solution $2^3+1^3=3^2$ ``currently prevents the modular method from proving'' such results for $x^3+y^3=z^p$.

\subsection{The results}
\begin{maintheorem}\label{thm:main-uncond}
For every integer $n\ge3$, the equation $x^3+y^3=z^n$ has no solution in coprime nonzero integers.
\end{maintheorem}

For $3\le n\le10^9$ this is due to Chen and Siksek \cite[Theorem~2]{ChenSiksek09}, and for the prime exponents $p\equiv2\pmod3$ with $p\ge17$ to Freitas \cite[Theorem~3]{Freitas16}.  We prove the case of every prime exponent $p\equiv1\pmod 3$ with $p\ge17$ (\cref{thm:three-main}), which contains the cases left open, and \cref{thm:main-uncond} is \cref{cor:three-all}.  \Cref{sec:intro-inputs} lists the published results on which the proof rests.

The proof replaces Kraus's Frey curve by a Frey motive of rank three over $K=\Q(\sqrt{-3})$.  At a solution the parameter of the motive is $3$-adically so close to a point of maximally unipotent monodromy that inertia at $\sqrt{-3}$ acts unipotently on the fiber, whereas the parameter of $1^3+2^3=3^2$ is farther away.  By a theorem of Calegari, Emerton and Gee, the mod~$p$ representation of the fiber, twisted by a cubic character, is the reduction of a member of a compatible system of minimal ramification.  We show that the member of that system at a prime above $3$ is irreducible and ordinary at $\sqrt{-3}$.  This member is unramified outside $\sqrt{-3}$, and its ramification there is so small that, by Odlyzko's discriminant bounds and finite group theory, every reduction of it has trivial semisimplification.  As the Galois group of the maximal pro-$3$ extension of $K$ unramified outside $\sqrt{-3}$ is generated by one inertia group, the member then stabilizes its ordinary line, a contradiction (\cref{sec:intro-uncond}).

For the coefficient $3$ the obstruction is the same curve $W$: the Catalan solution can be read as $2^3+1^3=3\cdot3$, a point of $x^3+y^3=3z^n$ with $n=1$, and $2^3+1^3=9\cdot1^n$ is a solution of $x^3+y^3=9z^n$ for every $n$.
\begin{maintheorem}\label{thm:main-3zn}
For every integer $n\ge3$, the equation $x^3+y^3=3z^n$ has no solution in coprime nonzero integers.
\end{maintheorem}
This is \cref{thm:3zp-family}, whose case $n=3$ is classical.  The prime exponents $p\equiv3\pmod4$ with $p\ge7$ come from Freitas's symplectic argument applied to a twist of Kraus's Frey curve, the prime exponents $7\le p<10^8$ from a criterion of Kraus's type checked by computer (\cref{thm:3zp-unconditional}), and the exponents $4$ and $5$ from descents in the manner of Bruin \cite{Bruin00} (\cref{thm:3zp-45}).  The prime exponents $p\ge17$ also come from the method of \cref{thm:main-uncond}, which for $p\equiv2\pmod 3$ is carried out at a prime that is inert in $K=\Q(\sqrt{-3})$ (\cref{thm:3zp-large}).  At such a prime the compatible system comes from a lifting lemma (\cref{lem:3zp-lift}), whose proof is that of a lifting theorem of Bellovin and Gee \cite[Theorem~5.2.1]{BellovinGee19} written out for this case.  \Cref{thm:main-uncond} does not use this lemma, and \cref{thm:main-3zn} depends on it only for the exponents $n\ge3$ that are divisible neither by $3$ nor by $4$ and whose prime factors $p\ge5$ all satisfy $p\equiv5\pmod{12}$ and $p>10^8$ (see the proof of \cref{thm:3zp-family}).  For $n=2$ there are solutions, such as $11^3+(-2)^3=3\cdot21^2$.  The equation $x^3+y^3=9z^4$, which besides $2^3+1^3=9\cdot1^4$ has the solution $71^3+(-23)^3=9\cdot14^4$, remains open (\cref{rem:3zp-open}).

\subsection{The Frey motive}
Let $K=\Q(\omega)=\Q(\sqrt{-3})$, where $\omega$ is a primitive cube root of unity, let $\OO=\Z[\omega]$ be its ring of integers and $\p=(\sqrt{-3})$ its prime above $3$, and let $\zeta_9$ be a primitive ninth root of unity; then $K(\zeta_9)=\Q(\zeta_9)$.  For $s\ne 0,1$ consider the affine surface
\[
Z_s\colon\ (1-y_0^9)(1-y_1^9)(1-y_2^9)=s
\]
with the action of $\mu_9^3$ by multiplication on the coordinates.  It has a twisted form $X_s$ over $K$, which becomes $Z_s$ over $\Kbar$ but on which $G_K$ also permutes the three coordinates cyclically, through $\Gal(\Q(\zeta_9)/K)$ (\cref{sec:motive}); without this permutation no character of order $9$ on each factor of $\mu_9^3$ would be fixed by $G_K$.  A character $\chi$ of $\mu_9^3$ that has order $9$ on each factor and is fixed by $G_K$ cuts out of the cohomology $H^2_c$ of the surfaces $X_s$ a local system $\VV$ of rank three on $\PP^1\smallsetminus\{0,1,\infty\}$ over~$K$.  Geometrically $\VV$ is the hypergeometric local system with local exponents $\{1/9,4/9,7/9\}$ (up to a common sign) at $s=\infty$ and $\{0,0,0\}$ at $s=0$.  Its local monodromy is unipotent with one Jordan block at $0$ (so $s=0$ is a point of maximally unipotent monodromy), is a pseudo-reflection of order $3$ at~$1$, and is semisimple with eigenvalues $\zeta_9,\zeta_9^{4},\zeta_9^{7}$, or their inverses, at~$\infty$, so that its cube is a scalar.  The field $K$ is forced by the exponents: $\{1/9,4/9,7/9\}$ is stable under multiplication by $4$ and $7$ modulo $1$, but not by $-1$, so the local system is defined over the fixed field $\Q(\sqrt{-3})$ of $\{1,4,7\}\subset(\Z/9)^\times$ and not over $\Q$.

To a solution $(a,b,c)$ of $x^3+y^3=z^p$ we attach the parameter
\[
s_0=\frac{c^p}{u^3}=1+\Big(\frac{w}{u}\Big)^3,\qquad \{u,w\}=\{a,b\},\ p\nmid u,
\]
and the \emph{Frey representation} $\rho=\VV_{s_0}\otimes\kappa_u^{-\ninf}$ of $G_K$ (after Darmon's Frey representations \cite{Darmon00}), where $\kappa_u$ is the cubic Kummer character of $u$.  Here $\ninf\in\{1,2\}$ is given by the local monodromy at $\infty$, which factors through a quotient $\mu_9$ of the inertia group there: its cube is a scalar, so the subgroup $\mu_3\subset\mu_9$ acts on $\VV$ by scalars, $\zeta\mapsto\zeta^{\ninf}$ (\cref{prop:geometry}).  The reduction of $\rho$ modulo $p$ is the \emph{residual Frey representation} $\rhob$.  Let $\q\nmid 3p$ be a prime of $K$ dividing $abc$.  If $\q\mid c$, then $v_\q(s_0)=p\,v_\q(c)\equiv0\pmod p$, and inertia at $\q$ acts through a power of the unipotent monodromy at $0$ with exponent divisible by $p$, which is trivial modulo $p$.  If $\q\mid w$, then $v_\q(s_0-1)=3v_\q(w)\equiv0\pmod 3$, and inertia acts through a power of the pseudo-reflection of order $3$ at $1$ with exponent divisible by $3$, which is trivial.  If $\q\mid u$, then $v_\q(s_0)=-3v_\q(u)\equiv0\pmod 3$, and inertia acts through a power of the monodromy at $\infty$ with exponent divisible by $3$, a scalar that the twist removes.  So $\rhob$ is unramified outside $3p$; it is conjugate self-dual up to the twist by the inverse square of the mod~$p$ cyclotomic character, and at the primes above $p$ it is the reduction of a crystalline representation with Hodge--Tate weights $\{0,1,2\}$ (\cref{sec:frey}).  It is irreducible (\cref{sec:irreducibility}).

\subsection{Why the obstruction disappears}
For Kraus's curve the separation fails at~$3$: both $E_{a,b}$ and $W$ have potentially multiplicative reduction at $3$, with Tate parameters of valuations $2p\,v_3(c)-3$ and $1$, both prime to $p$, so their mod~$p$ representations have the same shape at~$3$.  The rank-three motive is more sensitive.  Its parameter at a solution is $3$-adically very close to the maximally unipotent point: $v_3(s_0)=p\,v_3(c)\ge p$, because $3\mid c$ by a theorem of Kraus.  We prove (\cref{thm:inertia3}) that inertia at the prime $\p$ acts unipotently on $\VV_s$ for every $s$ in the punctured disc $v_3(s)>15/2$.  The radius has a simple origin: $\VV$ is a triple multiplicative convolution of Kummer sheaves of $1-x$ of order $9$, the binomial series of $(1-x)^{1/9}$ converges exactly on $v_3(x)>5/2$, and $15/2=3\cdot 5/2$.  The Catalan solution $1^3+2^3=3^2$ sits at $s=9$, with $v_3(s)=2$: outside the disc.

Two further ingredients of Part~I are computations at the two primes of $K$ above~$7$.  The irreducibility of $\rhob$ comes from the Frobenius polynomials at these primes of the fiber $\VV_2$ of $\VV$ at $s=2$: Kraus's congruence forces $7\nmid abc$ and $s_0\equiv 2\pmod 7$ (\cref{prop:kraus}~(c), \cref{lem:s0}), and $7$ is the smallest prime $\ell$ at which it confines $s_0$ to a single point of $\PP^1(\F_\ell)$ other than $0$, $1$ and $\infty$.  And the unipotence at $\p$ needs, after the geometry, one arithmetic input: the character by which $G_K$ acts on the line of invariants of the local monodromy in the fiber of $\VV$ at the tangential base point $\partial/\partial s$ at $s=0$ must be trivial.  This character has order dividing $3$ and is unramified outside $\p$, and a cubic character of $K_\p^\times$ is trivial on $1+\p^4$, where the binomial series of $(1+x)^{1/3}$ converges.  So it is a character of the ray class group of $K$ modulo $\p^4$, and again its triviality is decided at the two primes above~$7$ (\cref{sec:limit}).

\Cref{thm:inertia3} is a statement about $\VV$ alone, not about the equation, and it also says how the decomposition group at $\p$ acts: up to semisimplification, through $1$, $\varepsilon_\ell^{-1}$ and $\varepsilon_\ell^{-2}$, for every prime $\ell\ne3$.  At a prime $\q\nmid3\ell$, inertia acts unipotently on $\VV_s$ for every $s\in K$ with $v_\q(s)>0$, by tame ramification (\cref{lem:tame}); but $\p$ divides the denominator $9$ of the exponents of $\VV$.  The description of inertia for hypergeometric motives of rank two by Golfieri Madriaga, Pacetti and Rodriguez-Villegas excludes such primes, and they write that ``it would be interesting to have an explicit description for wild primes'' \cite[\S1]{GPRV26}.  The theorem is proved in \cref{sec:inertia3} without a semistable model.  Part~IV uses it again, for the solutions of $x^3+y^3=3^kz^p$ with $3\mid z$ or $k\ge8$ (\cref{prop:3zp-frey}).  We do not know whether the radius $15/2$ is optimal; for the Legendre family at $2$ and the Hesse family at $3$, convolutions of two Kummer sheaves, the same argument gives exactly the part near~$0$ of the locus of potentially multiplicative reduction (\cref{rem:radius}).

\subsection{The proof of Theorem~A}\label{sec:intro-uncond}
Let $p\ge17$ be a prime with $p\equiv1\pmod3$, and suppose that a solution exists.  By a theorem of Calegari, Emerton and Gee \cite[Theorem~4.2.11]{CEG22}, $\rhob$ lifts to a representation that belongs to a \emph{compatible system} $\{R_\lambda\}$: a family of three-dimensional representations $R_\lambda$ of $G_K$, the \emph{members} of the system, one for each prime $\lambda$ of a number field, with the same characteristic polynomials of Frobenius at almost all primes.  The system can be chosen polarized, with Hodge--Tate weights $\{0,1,2\}$, and with minimal ramification: each member is unramified outside $\p$ and the primes above its residue characteristic (Part~II).  At $\p$ the members have, up to Frobenius semisimplification, a common Weil--Deligne representation, on which inertia acts through a character of order dividing $3$ and whose monodromy is a nilpotent matrix $N$ (\cref{prop:members,prop:three-wd}).  The member at a prime above $p$, the \emph{$p$-adic member}, lifts $\rhob$.  Step~(1) uses the members at the primes above $5$, and steps~(3)--(5) the member $R$ at a prime above $3$ (Part~III), which is unramified outside $\p$ because $\p$ is the only prime of $K$ above $3$.  The proof has five steps.
\begin{enumerate}[(1)]
\item \emph{$N\ne0$, and $\rhob(I_\p)$ is not scalar.}  If $N$ were zero, inertia at $\p$ would act through scalars on the reductions modulo $5$ of the members at the primes above $5$.  A reduction that is a sum of three characters is excluded by the class numbers of $K(\sqrt5)$ and $K(\zeta_5)$: the characters would be $1$, $\epsf^{-1}$, $\epsf^{-2}$, with $\epsf$ the cyclotomic character modulo~$5$, and a nonsplit extension of $1$ or $\epsf^{-1}$ by $\epsf^{-2}$, given by a suitable lattice, would define an unramified cyclic extension of degree~$5$ of $K(\sqrt5)$ or $K(\zeta_5)$, the field cut out by the quotient of the two characters.  Otherwise the projective image of a constituent of dimension at least two would cut out a Galois extension of $K$ unramified outside $5$ with root discriminant below $3^{1/2}\cdot5^{3/2}<19.37$: the factor $3^{1/2}$ comes from the tame ramification of $K$ at $3$, and the factor $5^{3/2}$ from the ramification bound of Fontaine and Abrashkin at $5$ for Hodge--Tate weights in $[0,2]$ (\cref{prop:ram}).  The prime $5$ is the smallest prime $\ell$ for which these weights lie in the Fontaine--Laffaille range $[0,\ell-2]$.  When $25$ or $5$ does not divide the degree of the extension over $K$, its wild inertia groups at $5$ have order at most $5$, respectively $1$, and the same bound improves to $3^{1/2}\cdot5^{7/5}$, respectively $3^{1/2}\cdot5$; this excludes the smaller projective images.  Odlyzko's unconditional lower bounds for discriminants, class field theory and finite group theory exclude such an extension (part~(2) of \cref{thm:cases}).

The theorem of Calegari, Emerton and Gee also lets one prescribe an irreducible component of the local lifting ring at the place $3$ (a \emph{polarized component at $3$}, \cref{sec:systems}) on which the $p$-adic member must lie, and the argument just given applies whichever component is prescribed.  If $\rhob(I_\p)$ consisted of scalars, $\rhob$ would have a lift at the place $3$ with finite image on inertia, built with Hensel's lemma and Edixhoven's theorem on fixed points; this lift lies on a polarized component at $3$ that consists of lifts with $N=0$, and the system built on it would contradict what was just shown (\cref{prop:notscalar}).  So $\rhob(I_\p)$ is not scalar.
\item \emph{$N$ is a single Jordan block.}  As $\p$ is ramified over $3$, a generator of tame inertia at $\p$ can be taken to be the square of an element of $G_\Q$ outside $G_K$, and the polarization of $\rhob$ writes its image as a scalar times a matrix $A\,{}^tA^{-1}$ (\cref{prop:regular}).  A matrix of this form that is a scalar times a unipotent matrix is $1$ or a single Jordan block, because $A-{}^tA$ is alternating and so has even rank (\cref{lem:cosquare}).  Since $\rhob(I_\p)$ is not scalar (step~(1)), the unipotent factor of $\rhob$ on $I_\p$ is not $1$, so it is a single Jordan block.  It is the reduction of the unipotent factor $\exp(t_pN)$ of the $p$-adic member, which lifts $\rhob$ ($t_p$ is the $p$-adic tame character), and $(\exp(t_pN)-1)^2$, whose reduction is not $0$, would vanish if $N^2$ did; so $N$ is a single Jordan block too (\cref{cor:regular}).
\item \emph{$R$ is irreducible and ordinary at $\p$.}  A semisimple representation of dimension three whose monodromy at $\p$ is a single Jordan block is irreducible (\cref{prop:three-irreducible}), and weak admissibility forces the decomposition group at $\p$ to stabilize a line (\cref{prop:three-ordinary}).
\item \emph{Every reduction of $R$ has trivial semisimplification} (\cref{cor:three-trivial}).  We bound the root discriminant of the field cut out by a reduction and compare it with Odlyzko's unconditional lower bounds.  On the decomposition group at $\p$ a reduction is, up to an unramified character, upper unitriangular.  Its entries next to the diagonal are two homomorphisms with values in the residue field, combinations of the cubic characters of $\Q_3(\sqrt{-3})$, and the cup product of the two vanishes.  These characters form a space of dimension $4$ over $\F_3$; they are trivial on $1+\p^4$, and their upper ramification breaks are at most $3$ (\cref{lem:three-kummer}).  The extension cut out by such a representation has largest upper ramification break at most $11/3$, the largest break that a Heisenberg extension of degree $27$ of $K_\p$ can have (\cref{prop:three-type,prop:three-allk}; this also follows from a theorem of Abrashkin, \cref{rem:three-type-lit}), but the bound on the root discriminant that this alone gives lies above all of Odlyzko's bounds.

What brings the bound down is the size of the ramification groups between the breaks $3$ and $11/3$.  On the ramification groups of upper index above $3$ the entries next to the diagonal vanish, and the corner entry depends linearly on the exterior product of the two homomorphisms.  As their cup product vanishes, this exterior product lies in the kernel of the linear form that the cup product induces on the exterior square of the space of cubic characters; the exterior square has dimension $6$, and the kernel dimension $5$.  So it suffices to compute, by Kummer theory, the Heisenberg extensions of degree $27$ for five suitably chosen planes of cubic characters on which the cup product vanishes and whose exterior products span this kernel (\cref{prop:three-type,prop:three-allk}).  This brings the bound below Odlyzko's bounds for fields of large degree, with more room when the inertia groups at $\p$ are small (\cref{prop:three-rd}).  So the degree of the field is bounded, and finite group theory shows that a reduction has no irreducible constituent of dimension $2$ or $3$.  Its constituents are therefore characters unramified outside $\p$, which are trivial (\cref{prop:three-characters}).
\item \emph{Local generation.}  The field $K$ has one prime above $3$ and class number one, so the Galois group of the maximal pro-$3$ extension of $K$ unramified outside $\p$ is generated by an inertia group at $\p$ (\cref{lem:local-generation}).  A representation unramified outside $\p$ whose reduction has trivial semisimplification factors through this pro-$3$ group.  So $R$ has the same image as its inertia group at $\p$, which stabilizes the ordinary line, and $R$ is~reducible: a~contradiction.
\end{enumerate}

\subsection{Earlier work}
The method of Part~II, a lift of minimal ramification in a compatible system followed by the study of a member at a small prime, is that of Khare and Wintenberger for two-dimensional representations of $G_\Q$ \cite{KhareWintenbergerAnnals09,KhareWintenberger09}; earlier instances of the switch to a small prime are due to Dieulefait \cite{Dieulefait04} and Wintenberger \cite{Wintenberger04}.  The situation at $5$ in step~(1) is that of the theorems of Fontaine and Abrashkin on schemes with good reduction everywhere (\cref{rem:precedents}).  The residual step~(4) has a two-dimensional analogue in \c{S}eng\"un's theorem that $G_K$ has no irreducible two-dimensional representation over $\Fbar_3$ unramified outside $3$ \cite[Theorem~C]{Sengun09}.  That the Galois group of the maximal pro-$3$ extension of $K$ unramified outside $\p$ is generated by an inertia group at $\p$ (step~(5)) is an elementary and well-known property of $\Q(\sqrt{-3})$ and the prime $3$, going back to Shafarevich and Koch \cite{Shafarevich63,Koch02} (see \cite[Remark~6.1.4]{Greenberg16}).  The same step appears in dimension two in the work of Freitas, Kraus and Siksek \cite[Theorem~9(b) and the proof of Theorem~1]{FreitasKrausSiksek20}, where the image of the Galois representation of a suitable quadratic twist of an elliptic curve with good reduction away from one prime is shown to equal the image of an inertia group (see also \cite{FreitasKrausSiksek21}).  Representations of $G_K$ unramified outside $\p$ with residual image a $3$-group also occur in work of Freitas and S\'anchez-Rodr\'iguez \cite{FreitasSanchez25}.

A new ingredient is the way the ramification of the reductions of the member $R$ at a prime above~$3$ is bounded: Fontaine--Laffaille theory is not available for $R$, and its place is taken by ordinarity at $\p$, which weak admissibility forces once the monodromy operator is regular, given the Hodge--Tate weights $\{0,1,2\}$ (steps~(3) and~(4)).  On its own, this argument shows that no semisimple representation $G_K\to\GL_3(\overline\Q_3)$ unramified outside $\p$ is de Rham at $\p$ with Hodge--Tate weights $\{0,1,2\}$ and regular monodromy there (\cref{prop:three-scope}).

The Frey representation is three-dimensional, of unitary type over an imaginary quadratic field, and comes from a motive of rank three that is not of $\GL_2$-type: the local monodromy of $\VV$ at $s=1$ is a pseudo-reflection of order~$3$ (\cref{prop:geometry}), which no twist of the symmetric square of a rank-two local system has.  Darmon suggested that Katz's hypergeometric motives might connect generalized Fermat equations to higher-dimensional Galois representations \cite[remark after Theorem~1.13]{Darmon00}.  Rank-two hypergeometric motives have been developed for generalized Fermat equations by Golfieri Madriaga and Pacetti \cite{GolfieriPacetti} and by Golfieri Madriaga, Pacetti and Rodriguez-Villegas \cite{GPRV26}, who list the extension of their results to hypergeometric motives of any rank among the questions they expect to address; see also the Frey abelian varieties of \cite{BCDF-I}.  Among the neighboring problems, the twisted equations $x^3+y^3=q^\alpha z^p$, $q\ge5$ prime, were treated by Bennett, Luca and Mulholland \cite{BennettLucaMulholland11} and by Bennett, Bruni and Freitas \cite{BennettBruniFreitas18}, and recently by Freitas and Mocanu for $q=5$ and certain primes $p$ \cite[Theorem~1.8]{FreitasMocanu25}.  The signatures $(r,r,p)$ with $r\in\{5,7,11\}$ were treated by Billerey, Chen, Dieulefait and Freitas \cite{BCDF-I,BCDF-II}, in part conditionally on Darmon's ``big image'' conjecture \cite[Conjecture~4.1]{Darmon00}, in the form of \cite[Conjecture~1.2]{BCDF-I}.  For certain totally real fields $F'$, among them every $\Q(\zeta_{3^m})^+$, Dieulefait and Golfieri Madriaga \cite[Theorems~1.4 and~1.5]{DieulefaitGolfieri25} prove that Fermat's equation $x^p+y^p+z^p=0$ has no nontrivial primitive solution in the ring of integers of $F'$ for every prime $p\equiv2\pmod3$ beyond a bound depending on $F'$, using, when $3\mid xyz$, a level-lowering argument at a prime above $3$.

The conclusion of \cref{thm:main-uncond} was also known to follow from hypotheses of a different kind.  Under Baker's explicit $abc$ conjecture in the form of Laishram and Shorey, the equation has no solution for any $n\ge3$ other than $n=4$ \cite[Theorem~4]{LaishramShorey12} (the exponent $4$, which that theorem leaves out, is settled unconditionally \cite[Theorem~1]{Bruin00}, \cite[Theorem~2]{ChenSiksek09}); the $abc$ conjecture implies that there are only finitely many solutions over all exponents together \cite[\S5.2]{DarmonGranville95}; and the Frey--Mazur conjecture (see \cite[Conjecture~2.1]{FreitasKraus22}) implies the conclusion for $p$ large, by Kraus's congruence.  Zhou claims to derive the conclusion from inter-universal Teichmüller theory in a preprint \cite{Zhou25}, whose arguments we have not checked.

\subsection{Published results used}\label{sec:intro-inputs}
Besides finite computations, the proof of \cref{thm:main-uncond} uses the following published results.  Part~IV cites those that the proof of \cref{thm:main-3zn} uses in addition.
\begin{itemize}
\item On the equation: Kraus \cite[Th\'eor\`eme~6.1, Proposition~6.3~(ii), Lemme~6.4]{Kraus98}, with the modularity of elliptic curves over $\Q$ \cite{BCDT01}; and, for the exponents they cover, Chen--Siksek \cite[Theorem~2]{ChenSiksek09} and Freitas \cite[Theorem~3]{Freitas16}.
\item On the motive (Part~I): Katz's theory of hypergeometric sheaves \cite{KatzESDE} and Beukers--Heckman \cite{BeukersHeckman89}; proper and smooth base change \cite{SGA4}; Deligne's theory of weights \cite{DeligneWeilI,DeligneWeilII} and integrality \cite{SGA7II}; Abhyankar's lemma and tame specialization \cite{SGA1}, with tangential base points \cite{Deligne89}; Berkovich's étale cohomology of analytic spaces \cite{Berkovich93}; the uniqueness of a polarizable variation of Hodge structure on an irreducible local system \cite{Deligne87} and the Hodge numbers of hypergeometric variations \cite{Fedorov18}; Fontaine--Laffaille theory \cite{FontaineLaffaille}, Tsuji's comparison theorems \cite{Tsuji99,Tsuji02} in Beilinson's form \cite{Beilinson13}, and Mokrane's weight spectral sequence \cite{Mokrane93} in Nakkajima's corrected form \cite{Nakkajima05}.
\item For the compatible system (Part~II): Calegari--Emerton--Gee \cite[Theorem~4.2.11; also Lemma~1.5.20, Definition~2.1.9 and Theorem~2.1.16]{CEG22}, which rests on the potential automorphy theorems of Barnet-Lamb--Gee--Geraghty--Taylor; these theorems \cite[Theorems~4.5.1 and~5.5.1]{BLGGT14}, which we also apply directly, and further results of the same paper \cite[Lemmas~1.4.2, 1.4.3 and~5.3.1]{BLGGT14}; Bellovin--Gee \cite[Theorem~3.3.7]{BellovinGee19}; Edixhoven's theorem on fixed points of tame group actions \cite[Proposition~3.4]{Edixhoven92}; local--global compatibility, including at the residue characteristic \cite[Theorem~2.1.1]{BLGGT14}, \cite[Theorem~1.1]{BLGGTlgc2} (which rests on \cite{BLGGTlgc1}; see also \cite[Theorem~1.1]{Caraiani14}); Fontaine's Weil--Deligne representation of a potentially semistable representation \cite{Fontaine94pst}; Patrikis--Taylor \cite[Theorem~1.7]{PatrikisTaylor15}; Clozel--Harris--Taylor \cite[Lemma~2.1.1]{CHT08}; and Serre's theorem that locally algebraic abelian representations come from algebraic Hecke characters \cite{SerreAbelian}.
\item At the prime $5$: Fontaine--Laffaille theory and the ramification bound of Fontaine and Abrashkin \cite{Abrashkin89,Fontaine93} (\cref{thm:FA}).
\item At the prime $3$ (Part~III): Berger's theorem that de Rham representations are potentially semistable \cite{Berger02}, Fontaine's theory of semistable representations \cite{Fontaine94,Fontaine94pst} and the theorem of Colmez and Fontaine \cite{ColmezFontaine00}.
\item For discriminants and finite groups: the explicit formula in Poitou's unconditional form \cite{Poitou77,Odlyzko90}; the list of the simple groups of small order and of their automorphism groups in the ATLAS \cite{ATLAS}, and Dickson's classification of the finite subgroups of $\PGL_2(\Fbar_3)$ \cite{Dickson01,Faber23}.
\end{itemize}
The computations, listed in \cref{app:computations} with the software used and the separately written programs that repeat them, are in exact arithmetic, apart from evaluations of integrals with certified error bounds that give lower bounds for discriminants.  The programs and their outputs are in \cite{Companion}.

\subsection{Organization}
\Cref{sec:conventions} fixes conventions.  Part~I (\cref{sec:motive,sec:inertia3,sec:frey,sec:irreducibility}) constructs $\VV$ and the Frey representation, with its local properties and its irreducibility.  Part~II (\cref{sec:lift,sec:bounds,sec:reductions}) constructs the compatible system and carries out step~(1).  Part~III (\cref{sec:three,sec:three-reductions}) carries out steps~(2)--(5) and proves \cref{thm:main-uncond}.  Part~IV (\cref{sec:3zp}) treats the equations $x^3+y^3=3^kz^n$ with $k\ge1$ and proves \cref{thm:main-3zn}.

\Cref{sec:remarks} discusses the obstructing point and the exponents $p\equiv2\pmod3$ and states three open questions, and \cref{app:computations} lists the computations.  The Supplement, a separate document distributed with this paper, whose items are numbered S1, S2, \dots, contains the computations for Part~IV and computations that check results proved in the text.

\section{Conventions}\label{sec:conventions}

\subsection{The field \texorpdfstring{$K$}{K}}
Throughout, $K=\Q(\omega)$ with $\omega^2+\omega+1=0$, $\OO=\Z[\omega]$, and $\cc$ is complex conjugation, with a lift $\tilde\cc\in G_\Q$, which we take to be a complex conjugation of $\Qbar$; so $\tilde\cc^2=1$.  The prime of $K$ above $3$ is $\p=(1-\omega)=(\sqrt{-3})$; $K_\p$ is the completion, and $v_3$ is the valuation on an algebraic closure of $\Q_3$ (or on its completion $\C_3$) with $v_3(3)=1$.  The ring $\OO$ is a principal ideal domain with unit group $\mu_6=\{\pm1,\pm\omega,\pm\omega^2\}$, and $\mu_6\to(\OO/\p^2)^\times$ is an isomorphism.  The prime $7$ splits in $K$ as $7=\lp\lpb$ with
\[
\lp=(2-\omega),\qquad \lpb=(3+\omega)=\cc(\lp);
\]
the residue fields are $\F_7$, with $\omega\equiv 2\pmod{\lp}$ and $\omega\equiv 4\pmod{\lpb}$.  For a prime $p\equiv1\pmod 3$ we write $v,\bar v$ for the two primes of $K$ above $p$; then $K_v=K_{\bar v}=\Q_p$.

\subsection{Galois groups}
For a field $F$ we write $G_F$ for its absolute Galois group.  For a prime $\q$ of $K$, $G_{K_\q}\subset G_K$ is a decomposition group, $I_\q$ its inertia subgroup, and $\Frob_\q$ a \emph{geometric} Frobenius element.  Local and global Artin maps send uniformizers to geometric Frobenius elements.  (With the other normalization some characters below are replaced by their inverses; the statements are unchanged.)  For a prime $\ell$, $\varepsilon_\ell$ is the $\ell$-adic cyclotomic character and $\bar\varepsilon_\ell$ its reduction.  Hodge--Tate weights are normalized so that $\varepsilon_p$ has weight $-1$.  Then the $p$-adic cohomology $H^2$ of a smooth projective surface over a $p$-adic field has Hodge--Tate weights in $\{0,1,2\}$, the weight $i$ occurring with multiplicity $h^{i,2-i}$.

For $u\in K^\times$ the \emph{cubic Kummer character} $\kappa_u\colon G_K\to\mu_3\subset\OO^\times$ is $\kappa_u(\sigma)=\sigma(u^{1/3})/u^{1/3}$.  If $u\in\Q^\times$, then $\kappa_u^\cc=\kappa_u^{-1}$, where $\kappa^\cc(\sigma)=\kappa(\tilde\cc\sigma\tilde\cc^{-1})$: for $u^{1/3}$ real, $\tilde\cc$ fixes $u^{1/3}$ and inverts $\mu_3$.

\subsection{Coefficients}
For each prime $\ell$ we fix an embedding $\iota_\ell\colon\Qbar\hookrightarrow\Ql$.  Through $\iota_\ell$ we regard elements of $K$ as elements of $\Ql$.  A representation of $G_K$ over $\Ql$ \emph{has coefficients in $K$} if the characteristic polynomials of the Frobenius elements at almost all primes lie in $K[T]$.  For a continuous representation $\rho$ of a profinite group on a finite-dimensional $\overline\Q_p$-vector space, $\rhob$ denotes the semisimplification of the reduction of a stable lattice, a representation over $\Fbar_p$.  By the Brauer--Nesbitt theorem it is independent of the lattice.  A continuous representation of $G_K$ with finitely many ramified primes is determined up to semisimplification by the characteristic polynomials of the $\Frob_\q$ at the unramified primes (Chebotarev).

\subsection{Local systems}
For a connected scheme $Y$, a lisse $\Ql$-sheaf on $Y$ is a continuous representation of its étale fundamental group (for the analytic spaces of \cref{sec:inertia3} see \cref{sec:analytic}).  A lisse sheaf is \emph{constant} if the geometric fundamental group acts trivially (over a base field $F$ the Galois group $G_F$ may still act on the fiber), and \emph{unipotent} if it has a finite filtration by lisse subsheaves whose graded pieces are constant.  Sub-objects, quotients and extensions of unipotent lisse sheaves are unipotent.  For a representation $\rho$ of $G_{K_\q}$ with $\q\nmid\ell$, Grothendieck's monodromy theorem attaches a Weil--Deligne representation $\WD(\rho)=(\phi,N)$, with $\phi$ of finite image on $I_\q$ and $N$ nilpotent, such that $\rho(\sigma)=\phi(\sigma)\exp(t_\ell(\sigma)N)$ for $\sigma\in I_\q$, where $t_\ell\colon I_\q\to\Z_\ell(1)$ is the $\ell$-adic tame character.

\part*{\texorpdfstring{\boldmath}{}Part I: a Frey motive of rank three over \texorpdfstring{$\Q(\sqrt{-3})$}{Q(\unichar{"221A}\unichar{"2212}3)}}
\section{The Frey motive}\label{sec:motive}

The local system $\VV$ of the introduction comes from a family of surfaces.  Its Frobenius data at the two primes above $7$ are used for the irreducibility of the Frey representation (\cref{sec:irreducibility}) and for the triviality of a limit character at $s=0$ (\cref{sec:limit}).

\subsection{The surfaces and the character}\label{sec:surfaces}
Let $K_9=K(\zeta_9)=\Q(\zeta_9)$, a cyclic cubic extension of $K$, and let $\sigma_0\in\Gal(K_9/K)$ be the generator with $\sigma_0(\zeta_9)=\zeta_9^4$.  Let $\RR_{K_9/K}\A^1$ be the Weil restriction of the affine line, an affine space of dimension $3$ over $K$, let $\Nm\colon\RR_{K_9/K}\A^1\to\A^1$ be the norm, and let $H=\RR_{K_9/K}\mu_9$, a finite étale group scheme of order $729$ over $K$ acting on $\RR_{K_9/K}\A^1$ by multiplication.  Let $\SSS=\PP^1_K\smallsetminus\{0,1,\infty\}$ with coordinate $s$, and let
\[
X=\{(y,s)\in\RR_{K_9/K}\A^1\times\SSS:\ \Nm(1-y^9)=s\},\qquad f\colon X\to\SSS,
\]
with fibers $X_s$.  The action of $H$ preserves $X$.

Fix a $K$-embedding $\tau_0\colon K_9\to\Kbar$ and put $\tau_j=\tau_0\circ\sigma_0^j$ for $j\in\Z/3$.  The isomorphism $K_9\otimes_K\Kbar\to\Kbar^3$, $x\otimes z\mapsto(\tau_j(x)z)_j$, identifies $\RR_{K_9/K}\A^1$ over $\Kbar$ with $\A^3$, $\Nm(1-y^9)$ with $\prod_j(1-y_j^9)$, $H_{\Kbar}$ with $\mu_9^3$, and $X_s\otimes\Kbar$ with the surface $Z_s\colon(1-y_0^9)(1-y_1^9)(1-y_2^9)=s$ of the introduction.  An element $\sigma\in G_K$ with $\sigma\circ\tau_0=\tau_0\circ\sigma_0^k$ acts on $\Kbar$-points by $(y_j)_j\mapsto(\sigma(y_{j-k}))_j$, and on $H(\Kbar)=\mu_9(\Kbar)^3$ by the same formula, where $\sigma(\zeta)=\zeta^{4^k}$ for $\zeta\in\mu_9$.  For $e=(e_0,e_1,e_2)\in(\Z/9)^3$ let $\chi_e(g)=\prod_j\iota_\ell(g_j)^{e_j}$, a character of $H(\Kbar)$ with values in $\Ql^\times$.

\begin{lemma}\label{lem:characters}
The characters $\chi_e$ fixed by $G_K$ are those with $e=m(1,7,4)$, $m\in\Z/9$.  Those of order $9$ on each factor of $\mu_9^3$ are the six characters $\chi^m$, $m\in(\Z/9)^\times$, where $\chi\eqdef\chi_{(1,7,4)}$.  Each of them is trivial on the diagonal $\mu_3$ and nontrivial on the diagonal $\mu_9$.
\end{lemma}

\begin{proof}
By the formulas above, $\chi_e(\sigma g)=\prod_j\iota_\ell(g_j)^{4^ke_{j+k}}$, so $\chi_e$ is fixed by $G_K$ if and only if $e_{j+1}\equiv 7e_j\pmod 9$ for all $j$, that is $e=e_0(1,7,4)$.  Such a character has order $9$ on each factor exactly when $e_0\in(\Z/9)^\times$.  On the diagonal, $\chi^m(\zeta,\zeta,\zeta)=\iota_\ell(\zeta)^{12m}$, which is $1$ for $\zeta\in\mu_3$ and not for a primitive $\zeta\in\mu_9$.
\end{proof}

For a $G_K$-fixed character $\chi'$ of $H(\Kbar)$ the idempotent $\mathbf{1}_{\chi'}=|H|^{-1}\sum_{g}\chi'(g)^{-1}g^*$ acting on the cohomology of $H$-stable varieties commutes with $G_K$; its image on a cohomology group is called the $\chi'$-part and is written with the exponent $\chi'$.  The automorphism $\sigma_0\otimes1$ of $\RR_{K_9/K}\A^1$ is defined over $K$, preserves $X$ and commutes with $f$; on $\Kbar$-points it permutes the coordinates cyclically, so it carries the $\chi^m$-part of the cohomology to the $\chi^{4m}$-part.

\begin{definition}\label{def:V}
Fix $m\in(\Z/9)^\times$.  For a prime $\ell$ let
\[
\VV=\VV_{\chi^m}\eqdef\big(\RR^2f_!\,\Ql\big)^{\chi^m},
\]
a sheaf on $\SSS$, with fibers $\VV_s=H^2_c(X_s\otimes\Kbar,\Ql)^{\chi^m}$.  By the preceding paragraph $\VV_{\chi^m}\isom\VV_{\chi^{4m}}\isom\VV_{\chi^{7m}}$, so up to isomorphism there are two such sheaves, $\VV_\chi$ and $\VV_{\chi^{-1}}$.  The statements below hold for both, and where the two differ (only in \cref{prop:frob7}) both cases are listed.  We write $\VV$ for either.
\end{definition}

\subsection{Geometry over \texorpdfstring{$\Kbar$}{the algebraic closure}}
For $j\in\Z/9$, $j\ne0$, let $\LL_j$ be the Kummer sheaf of order $9$ attached to the $\mu_9$-torsor $y^9=1-x$ on $\A^1\smallsetminus\{1\}$ and the character $\zeta\mapsto\iota_\ell(\zeta)^j$ of $\mu_9$, extended by zero to $\A^1$.  For sheaves $\mathcal K,\mathcal K'$ on $\mathbb{G}_m$ let $\mathcal K\star\mathcal K'$ be the multiplicative convolution with compact supports, $(\mathcal K\star\mathcal K')_s=H^*_c(\mathbb{G}_m,\mathcal K(x)\otimes\mathcal K'(s/x))$.

\begin{proposition}\label{prop:geometry}
Over $\Kbar$, and over $\Fbar_q$ for every prime $\q\nmid 3\ell$ of $K$ with residue field $\F_q$:
\begin{enumerate}[(a)]
\item $\VV$ is the convolution $\LL_{m}\star\LL_{7m}\star\LL_{4m}$ restricted to $\SSS$, and $H^i_c(X_s,\Ql)^{\chi^m}=0$ for $i\ne2$;
\item $\VV$ is lisse of rank $3$ on $\SSS$, irreducible, and tamely ramified at $0$, $1$, $\infty$;
\item its local monodromy is unipotent with a single Jordan block at $0$; a pseudo-reflection of order $3$ at $1$; and semisimple of order $9$ at $\infty$, with eigenvalues $\iota_\ell(\zeta)^{m},\iota_\ell(\zeta)^{4m},\iota_\ell(\zeta)^{7m}$, or their inverses (according to the orientation), on a generator $\zeta$ of the tame inertia modulo $9$.
\end{enumerate}
In particular the local monodromy at $\infty$ factors through the quotient $\mu_9$ of the tame inertia group $\hat\Z'(1)=\varprojlim\mu_n$ at $\infty$ (the Kummer character of $1/s$), and $\mu_3\subset\mu_9$ acts on $\VV$ by the scalars $\zeta\mapsto\iota_\ell(\zeta)^{\ninf}$, for an integer $\ninf\in\{1,2\}$ depending only on $\VV$.  The stalks of $j_*\VV$ (for $j\colon\SSS\to\PP^1$) at $0$, $1$, $\infty$ have dimensions $1$, $2$, $0$.
\end{proposition}

\begin{proof}
Put $x_j=1-y_j^9$.  The map $Z_s\to Y_s=\{x_0x_1x_2=s\}$ is a $\mu_9^3$-torsor over the locus where no $x_j$ equals $1$, and on the $\chi^m$-isotypic part the push-forward of $\Ql$ is $\boxtimes_j\LL_{e_j}(x_j)$ with $(e_j)=m(1,7,4)$, extended by zero where some $x_j=1$ (each $e_j$ is nonzero, so the isotypic part has no invariants there).  Hence $H^i_c(Z_s)^{\chi^m}=H^i_c(Y_s,\boxtimes_j\LL_{e_j}(x_j))$, which is the fiber at $s$ of the triple convolution.  Katz's theory of hypergeometric sheaves \cite[Chapter~8]{KatzESDE} shows that, the three characters being nontrivial and the exponents at $\infty$ being distinct from the (trivial) exponents at $0$, the convolution is concentrated in one degree, is lisse of rank $3$ on $\mathbb{G}_m\smallsetminus\{1\}$, irreducible, tame at $0,1,\infty$, with the local monodromies of (c).  At $0$ the monodromy is a single unipotent Jordan block (the three characters at $0$ coincide), at $\infty$ it is the direct sum of the three characters, and at $1$ it is a pseudo-reflection whose nontrivial eigenvalue is the product of the characters, of order dividing $9$ and here of order $3$ since $12m\equiv 3m\pmod 9$.  Over $\C$ this is the hypergeometric local system of Beukers and Heckman \cite{BeukersHeckman89} with parameters $\{m/9,4m/9,7m/9\}$ (or their negatives) and $\{0,0,0\}$.  The degree is $2$ because $Y_s$ is a torus of dimension $2$ and the convolution of two of the rank-one sheaves $\LL_j$ is placed in degree $1$ (so the triple one in degree $2$).  The cube of the monodromy at $\infty$ acts by $\iota_\ell(\zeta^3)^{\pm m}$ on all three eigenlines, because $4\equiv7\equiv1\pmod 3$; so $\ninf\equiv\pm m\pmod 3$.  The dimensions of the stalks of $j_*\VV$ are those of the invariants of the local monodromies: $1$ (one Jordan block), $2$ (a pseudo-reflection) and $0$ (no exponent at $\infty$ is $0$).
\end{proof}

\subsection{A smooth compactification}\label{sec:compactification}
Let $\bar\SSS=\PP^1\smallsetminus\{0,\infty\}$ with coordinate $s$, so that $\SSS=\bar\SSS\smallsetminus\{1\}$, and
let $\bar X=\{(y,s)\in\RR_{K_9/K}\A^1\times\bar\SSS:\ \Nm(1-y^9)=s\}$, so that $X=\bar X\times_{\bar\SSS}\SSS$.  In this
subsection all schemes are over $\OO[1/3]$.  The model constructed here extends $\VV$ to a lisse sheaf over $\OO[1/3\ell]$, which gives the behavior of $\VV_{s_0}$ at the primes not dividing $3\ell$ (\cref{sec:frey}), and it is the starting point for the crystallinity at $p$ (\cref{sec:crys}).

\begin{proposition}\label{prop:compactification}\leavevmode
\begin{enumerate}[(a)]
\item There are a projective morphism $\tilde f^\flat\colon\tilde X^\flat\to\bar\SSS$ with an action of $H$ over
$\bar\SSS$, and an $H$-equivariant open immersion $\bar X\hookrightarrow\tilde X^\flat$ over $\bar\SSS$ whose
complement $\tilde D^\flat$, with its reduced structure, is a divisor with strict normal crossings relative to
$\bar\SSS$; after base change to $\OO[1/3,\zeta_9]$ each component of $\tilde D^\flat$ is a disjoint union of copies of
$\PP^1_{\bar\SSS}$.  The morphism $\tilde f^\flat$ is smooth outside the section $\{y=0,\ s=1\}$.
\item Let $\tilde f\colon\tilde X\to\SSS$ and $\tilde D$ be the restrictions of $\tilde f^\flat$ and $\tilde D^\flat$ to
$\SSS$.  Then $\tilde f$ is smooth and projective, $X=\tilde X\smallsetminus\tilde D$, and
$H^*(\tilde D^\flat_s,\Ql)^{\chi^m}=0$ for every geometric point $s$ of $\bar\SSS$ of characteristic different
from~$\ell$.
\item Consequently $\VV\isom(\RR^2\tilde f_*\Ql)^{\chi^m}$ extends to a lisse sheaf on $\SSS$ over $\OO[1/3\ell]$, pure
of weight~$2$, and for every point $s$ of $\SSS$ its fiber is the $\chi^m$-part of $H^2$ of the smooth projective surface
$\tilde X_s$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Reduction to the split form.}  The ring $\OO'=\OO[1/3,\zeta_9]$ is finite étale and Galois over $\OO[1/3]$, with
group $\Gal(K_9/K)$, because $K_9/K$ is unramified outside~$3$.  Let $P=\RR_{\OO'/\OO[1/3]}\PP^1$, a smooth projective
$\OO[1/3]$-scheme containing $\RR_{\OO'/\OO[1/3]}\A^1$ and acted on by $H$.  The schemes below are obtained from
$\bar X\subset P\times\bar\SSS$ by taking a scheme-theoretic closure, then reduced loci where a morphism to $\bar\SSS$
is not smooth, and blow-ups along them.  These operations commute with the étale base change $\OO[1/3]\to\OO'$, and the
properties to be proved, other than projectivity (which holds by construction), are local for the étale topology; so we
may check them over $\OO'$.  Over $\OO'$, as in \cref{sec:surfaces}, $P\isom(\PP^1)^3$, $H\isom\mu_9^3$ acting
coordinatewise, and $\bar X\isom\{\prod_j(1-y_j^9)=s\}\subset\A^3\times\bar\SSS$.
In what follows $\{i,j,k\}=\{0,1,2\}$ and $x_j=1-y_j^9$.  For $\zeta,\zeta'\in\mu_9$ let
$L_{i,j,\zeta}=\{y_i=\infty,\ y_j=\zeta\}$, a line with coordinate $y_k$;
$P_{i;\zeta,\zeta'}=\{y_i=\infty,\ y_j=\zeta,\ y_k=\zeta'\}$ (with $j<k$); and
$Q_{j,\zeta}=\{y_j=\zeta,\ y_i=y_k=\infty\}$.

\emph{The closure.}  Write $y_j=Y_j/X_j$.  The hypersurface $\bar Z\subset(\PP^1)^3\times\bar\SSS$ defined by
$\prod_j(X_j^9-Y_j^9)=s\prod_jX_j^9$ is a relative effective Cartier divisor, flat over $\bar\SSS$, since its equation
is nonzero on every fiber.  It contains $\bar X$ as the open subscheme $X_0X_1X_2\ne0$, and it is the scheme-theoretic
closure of $\bar X$: it has no embedded points (a Cartier divisor in a regular scheme is Cohen--Macaulay), all its irreducible
components have the same dimension, and by (ii)--(iv) below its boundary part has dimension at most~$1$ in every fiber,
so it contains no component.  Let $s$ be a geometric point of
$\bar\SSS$; its characteristic is not~$3$, and $s\ne0$.
\begin{enumerate}[(i)]
\item \emph{No coordinate infinite.}  The partial derivatives of $\prod_j(1-y_j^9)$ are $-9y_j^8\prod_{i\ne j}x_i$.  At a
point with $\prod_jx_j=s\ne0$ they all vanish only if $y=0$, where the value is~$1$.  So $\bar Z_s\cap\A^3$ is smooth if
$s\ne1$, and for $s=1$ its only singular point is $y=0$.
\item \emph{Exactly one coordinate, $y_i$, infinite.}  With $w=1/y_i$ the equation is
$g:={(w^9-1)}x_jx_k-sw^9=0$.  On $w=0$ it reads $x_jx_k=0$, so $\bar Z_s\cap\{y_i=\infty\}$ is the union of the $18$ lines
$L_{i,j,\zeta}$ and $L_{i,k,\zeta}$, $\zeta\in\mu_9$.  At $w=0$ we have $\partial g/\partial w=0$,
$\partial g/\partial y_j=9y_j^8x_k$ and $\partial g/\partial y_k=9y_k^8x_j$.  If $x_j=0\ne x_k$, then $y_j\ne0$ and
$\partial g/\partial y_j\ne0$; similarly if $x_k=0\ne x_j$.  So the singular points with exactly one infinite
coordinate are the $3\cdot81=243$ points $P_{i;\zeta,\zeta'}$.
\item \emph{Exactly two coordinates, $y_i,y_k$, infinite.}  With $w_i=1/y_i$ and $w_k=1/y_k$ the equation is
$(w_i^9-1)(w_k^9-1)x_j=sw_i^9w_k^9$.  At $w_i=w_k=0$ it forces $y_j\in\mu_9$, and there
$\partial/\partial y_j=-9y_j^8(w_i^9-1)(w_k^9-1)\ne0$.  So $\bar Z_s$ is smooth at the $27$ points $Q_{j,\zeta}$, with local
coordinates $(w_i,w_k)$, in which $L_{i,j,\zeta}=\{w_i=0\}$ and $L_{k,j,\zeta}=\{w_k=0\}$ meet transversally.
\item \emph{All coordinates infinite.}  The equation $\prod_j(w_j^9-1)=s\prod_jw_j^9$ fails at $w=0$.
\end{enumerate}

\emph{The points $P_{i;\zeta,\zeta'}$.}  Near the section $P_{i;\zeta,\zeta'}\times\bar\SSS$ put
$x_j'=x_j(1-w^9)/(-s)$.  Then
\[
(w^9-1)\,x_jx_k-sw^9=s\,(x_j'x_k-w^9),
\]
and $(x_j',x_k,w)$, together with the projection to $\bar\SSS$, is an étale coordinate system on
$(\PP^1)^3\times\bar\SSS$ near this section: at the point, $dx_j'\equiv(9\zeta^8/s)\,dy_j$ modulo $dw$ and $ds$, and
$dx_k=-9\zeta'^8\,dy_k$.  So near the section $\bar Z$ is étale-locally isomorphic to $A_8\times\bar\SSS$, where
$A_8=\{uv=w^9\}\subset\A^3$, the section corresponding to the origin and the two lines $L_{i,j,\zeta}$,
$L_{i,k,\zeta'}$ through $P_{i;\zeta,\zeta'}$ to the axes $\{u=w=0\}$ and $\{v=w=0\}$ respectively.

\emph{The resolution.}  For $e\ge3$ the blow-up of the origin of $\{uv=w^e\}$ is covered by three charts:
$v=uv_1$, $w=uw_1$, with equation $v_1=u^{e-2}w_1^e$ (smooth); the symmetric chart $u=vu_1$, $w=vw_1$ (smooth); and
$u=wu_2$, $v=wv_2$, with equation $u_2v_2=w^{e-2}$.  The exceptional divisor consists of two copies of $\PP^1$
($\{u=v_1=0\}$ and $\{v=u_1=0\}$, completed in the third chart by $\{w=v_2=0\}$ and $\{w=u_2=0\}$ respectively), which meet only at the origin of the
third chart; this point is smooth if $e=3$ (and the two curves meet transversally there) and is a singular point of
the form $\{u_2v_2=w^{e-2}\}$ if $e\ge4$.  The strict transforms of the two axes meet the exceptional divisor
transversally, one in each copy, at the origin of the first chart and at the origin of the second chart, away from the third chart.  Let
$\tilde X^\flat$ be obtained from $\bar Z$ by blowing up four times the reduced locus of boundary points at which the
morphism to $\bar\SSS$ is not smooth (at the first step, the $243$ sections $P_{i;\zeta,\zeta'}\times\bar\SSS$; the
other non-smooth point, $y=0$ over $s=1$, is not on the boundary).  Since blowing up commutes with flat base change,
the computation with $e=9,7,5,3$ shows: $\tilde X^\flat$ is smooth over $\bar\SSS$ along the boundary; over each
section $P_{i;\zeta,\zeta'}\times\bar\SSS$ lies a chain $E_1\cup\dots\cup E_8$ of copies of $\PP^1_{\bar\SSS}$, with
$E_r\cap E_{r+1}$ a section and no other intersections between them; and the strict transforms of $L_{i,j,\zeta}$ and
$L_{i,k,\zeta'}$ are disjoint near the chain and meet $E_1$ and $E_8$ (in some order) transversally, in one section
each.  The morphism $\tilde f^\flat\colon\tilde X^\flat\to\bar\SSS$ is projective, as a composite of blow-ups and a
projective morphism, and by (i)--(iv) it is smooth outside the section $\{y=0,\ s=1\}$.  The group $H$ preserves $\bar Z$
and each blow-up center, so it acts on $\tilde X^\flat$ over $\bar\SSS$; the same holds for $\Gal(K_9/K)$, which is how
the construction descends to $\OO[1/3]$.

\emph{The boundary.}  $\tilde D^\flat$ is the union of the strict transforms of the $54$ lines $L_{i,j,\zeta}$ (each
isomorphic to $L_{i,j,\zeta}$, a smooth curve) and of the $243\cdot8$ curves $E_r$.  By (ii)--(iv), two distinct lines
$L_{i,j,\zeta}$ and $L_{i',j',\zeta'}$ meet only if $i'=i$ and $j'\ne j$ (at a point $P_{i;\cdot,\cdot}$, where the
resolution separates them) or $(i',j',\zeta')=(k,j,\zeta)$ (at $Q_{j,\zeta}$, transversally).  Hence the double points of each fiber
$\tilde D^\flat_s$ are the $27$ points $Q_{j,\zeta}$ and, on each of the $243$ chains, its $7$ inner double points and
its $2$ ends; there are no triple points.  The generator of $\Gal(K_9/K)$ maps $L_{i,j,\zeta}$ to a line
$L_{i+1,j+1,\zeta'}$ and the chain over $P_{i;\zeta,\zeta'}$ to the chain over a point whose infinite coordinate is
$y_{i+1}$; since two lines with the same difference $j-i$ never meet and chains over distinct points are disjoint, the
conjugates of a component are pairwise disjoint, so over $\OO[1/3]$ every component of $\tilde D^\flat$ is still smooth
over $\bar\SSS$.  This proves (a), and $X=\tilde X\smallsetminus\tilde D$.

\emph{The $\chi^m$-part of the cohomology of the boundary.}  Let $s$ be a geometric point of $\bar\SSS$ of
characteristic $\ne\ell$, and let $\mu_9^{(i)}$ be the factor of $\mu_9^3$ that multiplies $y_i$.  It fixes every point
of $L_{i,j,\zeta}$ and every point $P_{i;\zeta,\zeta'}$.  Near $P_{i;\zeta,\zeta'}$ it fixes $x_j'$ and $x_k$ and
multiplies $w$ by a ninth root of unity: an automorphism of $A_8$ that preserves both axes, hence each blow-up center,
each curve $E_r$ over $P_{i;\zeta,\zeta'}$ and each double point of that chain.  At $Q_{j,\zeta}$ it fixes the point and
maps both lines through it to themselves ($L_{i,j,\zeta}$ pointwise).  Hence every component $D_a$ of
$\tilde D^\flat_s$ is mapped to itself by a factor $\mu_9^{(i)}$ acting trivially on $H^*(D_a,\Ql)$ (pointwise on the
lines; on $E_r\isom\PP^1$ every automorphism acts trivially on cohomology), and every double point is fixed by a factor
$\mu_9^{(i)}$ that maps each of the two components through it to itself.  Order the components, and let
$j_a\colon D_a\to\tilde D^\flat_s$ and $j_{ab}\colon D_a\cap D_b\to\tilde D^\flat_s$ be the inclusions.  As there are no
triple points, the sequence of sheaves
\[
0\to\Ql\to\textstyle\bigoplus_aj_{a*}\Ql\to\bigoplus_{a<b}j_{ab*}\Ql\to0,\qquad (f_a)_a\mapsto(f_a-f_b)_{a<b},
\]
is exact; it is $H$-equivariant when $g\in H$ acts on the last term by pull-back followed by the sign $-1$ on the
summands where $g$ reverses the order of the two components.  Let $v=(v_a)_a$ lie in the $\chi^m$-part of
$\bigoplus_aH^q(D_a)$.  Given $a$, choose $g\in\mu_9^{(i)}$, with $\mu_9^{(i)}$ as above for $D_a$, such that
$\chi^m(g)\ne1$; this is possible because $\chi^m$ has order $9$ on each factor (\cref{lem:characters}).  The
$a$-component of $g^*v=\chi^m(g)\,v$ reads $v_a=\chi^m(g)\,v_a$, so $v_a=0$.  The same argument, with an element of a
factor that fixes the double point and preserves both components through it (so that no sign occurs), shows that the
$\chi^m$-part of $\bigoplus_{a<b}H^0(D_a\cap D_b)$ vanishes.  Taking $\chi^m$-parts is exact because $|H|$ is invertible
in $\Ql$, so the long exact cohomology sequence gives $H^*(\tilde D^\flat_s,\Ql)^{\chi^m}=0$.  This proves (b).

\emph{Consequences.}  For $s\in\SSS$ the $H$-equivariant exact sequence
$H^{q-1}(\tilde D_s)\to H^q_c(X_s)\to H^q(\tilde X_s)\to H^q(\tilde D_s)$ gives
$H^q_c(X_s)^{\chi^m}\isom H^q(\tilde X_s)^{\chi^m}$.  In families, over $\OO[1/3\ell]$, apply $\RR\tilde f_*$ to the
$H$-equivariant triangle $j_!\Ql\to\Ql\to i_*\Ql\to$ on $\tilde X$, where $j\colon X\to\tilde X$ and
$i\colon\tilde D\to\tilde X$ are the inclusions, and take $\chi^m$-parts.  By proper base change
\cite[Exposé~XII, Corollaire~5.2~(iii)]{SGA4} the stalks of $(\RR^q(\tilde fi)_*\Ql)^{\chi^m}$ are the groups
$H^q(\tilde D_s)^{\chi^m}=0$, so $(\RR^qf_!\Ql)^{\chi^m}\isom(\RR^q\tilde f_*\Ql)^{\chi^m}$.  Since $\tilde f$ is smooth
and proper, $\RR^q\tilde f_*\Ql$ is lisse with fibers $H^q(\tilde X_s)$ \cite[Exposé~XVI, Corollaire~2.2]{SGA4}, and so
is its direct summand, the $\chi^m$-part; at closed points its Frobenius eigenvalues have absolute value $|k(s)|^{q/2}$ in
every complex embedding \cite[Théorème~(1.6)]{DeligneWeilI}, $\tilde X_s$ being smooth and projective.
\end{proof}

\subsection{Hodge numbers and duality}

\begin{lemma}\label{lem:hodge}
For $s\in K\smallsetminus\{0,1\}$ and any embedding $K\hookrightarrow\C$, the Hodge numbers of $H^2(\tilde X_s(\C),\C)^{\chi^m}$ are $h^{2,0}=h^{1,1}=h^{0,2}=1$.
\end{lemma}

\begin{proof}
By \cref{prop:geometry} the local system $H^2(\tilde X_s)^{\chi^m}$, $s\in\SSS(\C)$, is the irreducible hypergeometric local system with parameters $\{m/9,4m/9,7m/9\}$ (or their negatives) and $\{0,0,0\}$, and the $\chi^m$-part of the variation of Hodge structure $\RR^2\tilde f_*\C$ is a polarizable variation of Hodge structure on it.  An irreducible local system underlies at most one such variation up to a shift of the Hodge filtration \cite[Proposition~1.13]{Deligne87}, and the Hodge numbers of the hypergeometric variations were computed by Fedorov \cite{Fedorov18} (see also Dettweiler--Sabbah \cite{DettweilerSabbah13}): when all the parameters at $0$ are equal, the Hodge numbers are all equal to $1$.  The weight is $2$, so they are $(1,1,1)$ in degrees $(2,0),(1,1),(0,2)$.
\end{proof}

\needspace{5\baselineskip}\begin{lemma}\label{lem:duality}
For $s\in\Q\smallsetminus\{0,1\}$ there is an isomorphism of $G_K$-representations $\VV_s^\cc\isom\VV_s^\vee\otimes\varepsilon_\ell^{-2}$.
\end{lemma}

\begin{proof}
Write $\VV_{\chi',s}$ for the $\chi'$-part.  Poincaré duality on the geometrically irreducible surface $\tilde X_s$ is a perfect $G_K$-equivariant pairing $H^2\times H^2\to H^4=\Ql(-2)$, invariant under $H$, which acts trivially on $H^4$.  Hence it pairs the $\chi'$-part with the $\chi''$-part trivially unless $\chi'\chi''=1$, and $\VV_{\chi^{-m},s}\isom\VV_{\chi^m,s}^\vee(-2)$.  On the other hand, because $s\in\Q$ and $K_9/\Q$ is Galois, $\tilde\cc$ induces an isomorphism of $K$-varieties between the conjugate $X_s\times_{K,\cc}K$ and $X_s$, compatible with the actions of $H$ through an automorphism $g\mapsto g^{\tilde\cc}$ of $H(\Kbar)=\mu_9(\Kbar)^3$ which permutes the three factors and acts on each by $\zeta\mapsto\tilde\cc(\zeta)$.  Transport of structure therefore identifies $\VV_{\chi^m,s}^\cc$ with the $\chi'$-part of $H^2_c(X_s)$, where $\chi'(g)=\chi^m(g^{\tilde\cc^{-1}})$.  The character $\chi'$ is fixed by $G_K$ (as $\tilde\cc$ normalizes $G_K$) and of order $9$ on each factor, as $\chi^m$ is, so $\chi'=\chi^n$ for some $n\in(\Z/9)^\times$ by \cref{lem:characters}.  On the diagonal, $\tilde\cc^{-1}(\zeta)=\zeta^{j}$ with $j\equiv-1\pmod 3$, so $\iota_\ell(\zeta)^{12n}=\chi'(\zeta,\zeta,\zeta)=\iota_\ell(\zeta)^{12mj}$ and $n\equiv -m\pmod 3$.  Hence $\chi'\in\{\chi^{-m},\chi^{-4m},\chi^{-7m}\}$ and $\VV_{\chi^m,s}^\cc\isom\VV_{\chi^{-m},s}$.  Combining the two isomorphisms gives the claim.
\end{proof}

\subsection{Integrality and traces}

\begin{lemma}\label{lem:traces-in-K}
Let $\q\nmid3\ell$ be a prime of $K$ with residue field $\F_q$, and let $s\in\F_{q^k}\smallsetminus\{0,1\}$.  Then $\tr(\Frob_\q^k\mid\VV_s)\in\OO$, and
\[
\tr(\Frob_\q^k\mid\VV_s)=\frac1{729}\sum_{g\in H(\Fbar_q)}\chi^m(g)^{-1}\,\#\{y\in X_s(\Fbar_q):\ (F^k\circ g)(y)=y\},
\]
where $F$ is the $q$-power Frobenius of $X\otimes\F_q$, which maps $X_s$ to $X_{s^q}$.
\end{lemma}

\begin{proof}
The formula is the Lefschetz trace formula for the twisted Frobenius $F^k\circ g$ (the Frobenius of a twisted form of $X_s$) combined with $H^i_c(X_s)^{\chi^m}=0$ for $i\ne2$.  The right side lies in $\Q(\zeta_9)$ (through $\iota_\ell$); the automorphism $\zeta_9\mapsto\zeta_9^n$ with $n\equiv1\pmod3$ carries it to the trace on the $\chi^{nm}$-part, which is the same trace, since $\sigma_0\otimes1$ commutes with Frobenius and carries the $\chi^m$-part to the $\chi^{4m}$-part.  So the trace lies in the fixed field $K$.  It is a sum of eigenvalues of Frobenius on $H^2_c(X_s)$, which are algebraic integers \cite[Exposé~XXI, 5.5.3]{SGA7II}.
\end{proof}

\subsection{The data at the primes above 7}\label{sec:data7}
The primes $\lp,\lpb$ above $7$ are inert in $K_9/K$ (since $7$ has order $3$ modulo $9$).  For $\q\in\{\lp,\lpb\}$ let $\mathfrak Q$ be the prime of $K_9$ above $\q$, which is unique; we identify its residue field $\OO_{K_9}/\mathfrak Q$, of order $7^3$, with $\F_{343}$.  Every prime of $\Kbar$ above $\q$ lies above $\mathfrak Q$; so $\F_{343}$ is the subfield of order $343$ of the residue field $\Fbar_7$ of the prime used to define $\Frob_\q$, and on $\mu_9\subset K_9$ the reduction at that prime is the reduction modulo $\mathfrak Q$.  As $7\nmid9$, reduction modulo $\mathfrak Q$ maps $\mu_9(K_9)$ isomorphically onto $\mu_9(\F_{343})$.  Let $\vartheta\colon\F_{343}^\times\to\mu_9(K_9)$ be the character with
\[
\vartheta(z)\equiv z^{(343-1)/9}=z^{38}\pmod{\mathfrak Q}
\]
(the ninth-power residue symbol modulo $\mathfrak Q$), extended by $\vartheta(0)=0$, and $\vartheta_6=\vartheta\circ\Nm_{\F_{7^6}/\F_{343}}$.

\begin{lemma}\label{lem:trace7}
Let $\q\in\{\lp,\lpb\}$.  There is $m'\in(\Z/9)^\times$, with $m'$ replaced by $-m'$ when $m$ is replaced by $-m$, such that for $s\in\F_{7^k}\smallsetminus\{0,1\}$:
\begin{align*}
\tr(\Frob_\q\mid\VV_s)&=\textstyle\sum_{x\in\F_{343},\ \Nm_{\F_{343}/\F_7}(x)=s}\vartheta(1-x)^{m'} &(k=1),\\
\tr(\Frob_\q^2\mid\VV_s)&=\textstyle\sum_{x\in\F_{7^6},\ \Nm_{\F_{7^6}/\F_{49}}(x)=s}\vartheta_6(1-x)^{m'} &(k=2),\\
\tr(\Frob_\q^3\mid\VV_s)&=\textstyle\sum_{x_0x_1x_2=s,\ x_j\in\F_{343}}\vartheta(1-x_0)^{m'}\vartheta(1-x_1)^{4m'}\vartheta(1-x_2)^{7m'} &(k=3).
\end{align*}
\end{lemma}

\begin{proof}
Over $\F_7$ the geometric Frobenius $F$ permutes the three coordinates cyclically, $F(y)_j=y_{j-1}^7$ (for a suitable numbering, since $\q$ is inert in $K_9$).  For $g\in\mu_9^3$ a fixed point of $F\circ g$ is determined by $y_0$, which satisfies $y_0=\delta(g)\,y_0^{343}$ with $\delta(g)=g_0^{343}g_1^{49}g_2^{7}$ (exponents modulo $9$: $g_0g_1^4g_2^7$), and the equation of $X_s$ becomes $\Nm_{\F_{343}/\F_7}(1-y_0^9)=s$ with $y_0^9\in\F_{343}$.  For $y_0^9=z\ne0$ the condition $y_0^{342}=\delta(g)^{-1}$ reads $z^{38}=\delta(g)^{-1}$ (as $342=9\cdot38$), and there are then $9$ choices of $y_0$; $y_0=0$ only occurs for $s=1$.  The $G_K$-fixed characters are the powers of $\delta$ (\cref{lem:characters}, in the numbering in which Frobenius shifts the coordinates), so averaging $\chi^m(g)^{-1}$ over the $81$ elements $g$ with given $\delta(g)$ in \cref{lem:traces-in-K} leaves $\sum_{z}\vartheta(z)^{m'}$ over $z=1-x$ with $\Nm(x)=s$.  The same computation with $F^2$ (which still permutes the coordinates cyclically) gives the second formula, and $F^3$ fixes the coordinates, which gives the triple sum.  Replacing $\chi^m$ by $\chi^{-m}$ replaces every exponent by its negative.
\end{proof}

We write $\omega$ also for the image of $\omega\in K$ in the coefficients, and let
\begin{align*}
P^{+}(T)&=T^3-(6-3\omega)T^2+(63+21\omega)T-343,\\
P^{-}(T)&=T^3-(9+3\omega)T^2+(42-21\omega)T-343=\overline{P^{+}}(T).
\end{align*}

\begin{proposition}\label{prop:frob7}
Let $P_\q(T)=\det(T-\Frob_\q\mid\VV_2)$ for $\q\in\{\lp,\lpb\}$, and for $\q\nmid 3\ell$ let $\Omega_\q(T)=\det(T-\Frob_\q\mid H^1_c(\SSS\otimes\Fbar_q,\VV))$.  Then:
\begin{enumerate}[(a)]
\item $(P_\lp,P_\lpb)=(P^+,P^-)$ for one of the two sheaves $\VV_\chi,\VV_{\chi^{-1}}$ and $(P^-,P^+)$ for the other;
\item $\Omega_\lp(T)$ and $\Omega_\lpb(T)$ are $(T-1)(T^2-2\omega T+49\omega^2)$ and $(T-1)(T^2-2\omega^2T+49\omega)$ in some order; in particular $T=1$ is a root of both, and the other roots have absolute value $7$.
\end{enumerate}
\end{proposition}

\begin{proof}
By the Grothendieck--Lefschetz formula and $H^0_c=H^2_c=0$ (\cref{prop:geometry}: $\VV$ is irreducible and nontrivial), $\tr(\Frob_\q^k\mid H^1_c)=-\sum_{s\in\F_{7^k}\smallsetminus\{0,1\}}\tr(\Frob^k_\q\mid\VV_s)$.  We evaluated the sums of \cref{lem:trace7} at both primes and for all six values of $m'$ (\cref{app:computations}, item~C1); every value lies in $\Z[\omega]$.  At $\lp$, the traces at $s=2$ over $\F_7,\F_{49},\F_{343}$ are $6-3\omega$, $-99-87\omega$, $-267-486\omega$ for the three values of $m'$ in one class modulo $3$ (the class $m'\equiv2\pmod3$, called class~I in item~C1), and their complex conjugates $9+3\omega$, $-12+87\omega$, $219+486\omega$ for the other class; Newton's identities turn them into $P^+$ and $P^-$ respectively.  Since $m'$ changes class with $m$, one sheaf has $P_\lp=P^+$ and the other $P_\lp=P^-$.  For $s\in\Q$, \cref{lem:duality} and purity give $\tr(\Frob_\lpb\mid\VV_s)=\tr(\Frob_\lp\mid\VV_s^\cc)=49\,\tr(\Frob_\lp^{-1}\mid\VV_s)=\overline{\tr(\Frob_\lp\mid\VV_s)}$, so $P_\lpb=\overline{P_\lp}$.  This proves (a).  The power sums of $\Frob_\q$ on $H^1_c$ are $(1+2\omega,\,95+94\omega,\,-285)$ or $(-1-2\omega,\,1-94\omega,\,-285)$, at both primes and for both classes, and Newton's identities give the two cubics in (b).  The roots of $T^2-2\omega T+49\omega^2$ are $\omega(1\pm4\sqrt{-3})$, of absolute value $7$, and those of the other quadratic are their conjugates.
\end{proof}

\section{Inertia at the prime above 3}\label{sec:inertia3}

\begin{theorem}\label{thm:inertia3}
Let $\ell\ne3$ be a prime and $s_0\in K_\p^\times$ with $v_3(s_0)>15/2$.  Then the semisimplification of $\VV_{s_0}$ as a representation of $G_{K_\p}$ is $1\oplus\varepsilon_\ell^{-1}\oplus\varepsilon_\ell^{-2}$.  In particular the inertia group $I_\p$ acts unipotently on $\VV_{s_0}$.
\end{theorem}

\emph{Overview.}  For a prime $\q\nmid3\ell$ of $K$ and $s_0$ with $v_\q(s_0)>0$, the analogue of \cref{thm:inertia3} is \cref{lem:tame}~(b): $I_\q$ acts on $\VV_{s_0}$ through powers of the local monodromy $\gamma_0$ at $s=0$, a single unipotent Jordan block. Its proof uses that $\VV$ is lisse on $\SSS$ over $\OO[1/3\ell]$ and tamely ramified along $0,1,\infty$, so that by Abhyankar's lemma the covers trivializing it near $s=0$ are Kummer covers of order prime to the residue characteristic. At $\p$ neither input is available: \cref{prop:compactification} gives a lisse sheaf only over $\OO[1/3\ell]$, and the Kummer covers $y^9=1-x$ from which $\VV$ is built have degree divisible by $3$. For the same reason we cannot use the log-smooth (toroidal) models that describe tame degenerations, and we know of no semistable model of the surfaces over the $3$-adic disc. We use instead one analytic fact, \cref{lem:radius}: over $\C_3$ the torsor $y^9=1-x$ is trivial on the disc $v_3(x)>5/2$, the disc of convergence of $(1-x)^{1/9}$. By \cref{lem:integral} and its proof, $\VV_s$ is $H^2_c$ of the torus $x_0x_1x_2=s$ with coefficients in $\LL_{e_0}(x_0)\otimes\LL_{e_1}(x_1)\otimes\LL_{e_2}(x_2)$. The three valuations $v_3(x_j)$ add up to $v_3(s)$, so if $v_3(s)>15/2$ then at every point of the torus some $v_3(x_j)$ exceeds $5/2$ and the $j$th Kummer factor is constant near it: $15/2=3\cdot5/2$ is exactly the condition for the three regions $\{v_3(x_j)>5/2\}$ to cover the torus. \Cref{lem:rank2,prop:unipotent} carry out this covering one convolution at a time, first for $\LL_{e_1}\star\LL_{e_2}$ on the discs $v_3(z)>d'$ with $d'>5=5/2+5/2$, then for $\VV$ on the discs $v_3(s)>d$ with $d>15/2=5+5/2$, with a Mayer--Vietoris sequence for each cover.  They show that every torsion sheaf $\VV_n$ of \cref{lem:integral} is unipotent of length at most $4$ on the punctured disc $D_{\C_3}$, where $D=\{v_3(s)>d\}\subset\SSS^{\mathrm{an}}$ for a fixed $d>15/2$.

The length bound does not depend on $n$, and this is what passes to $\Ql$-coefficients: for $x\in D(K_\p)$ and $\gamma_1,\dots,\gamma_4$ in the group $\Pi_D$ described below, $(\gamma_1-1)\cdots(\gamma_4-1)$ kills the stalk at $\bar x$ of every $\VV_n$, hence the lattice $\varprojlim_n\VV_{n,\bar x}$ (\cref{cor:unipotent-group}).  The value $4$ comes from the second Mayer--Vietoris sequence, which makes $\VV_n|_{D_{\C_3}}$ an extension of two sheaves, each unipotent of length at most $2$.  This value is not sharp on $\VV_{\bar x}$, since the product of any three factors $\gamma_i-1$ already kills $\VV_{\bar x}$ (\cref{prop:descent}~(a)). Unipotence at each level with lengths growing with $n$ would not suffice: a character with values in $1+\ell\Z_\ell$ and of infinite order is unipotent of length $\le n$ modulo $\ell^n$ for every $n$, but it is not unipotent. We use no description of the étale fundamental group of the punctured disc over $\C_3$ (which has covers of degree divisible by $3$ that are not Kummer covers), only the subgroup $\Pi_D$ of the geometric fundamental group of $\SSS$ that preserves the components over $D_{\C_3}$ of all finite étale covers (\cref{def:PiD}); by the above, it acts unipotently on $\VV_{\bar x}$. \Cref{sec:descent} shows that the decomposition group of a $K_\p$-point of the disc normalizes $\Pi_D$ and agrees, modulo $\Pi_D$, with the decomposition group of the tangential base point at $s=0$ (\cref{lem:paths}), which acts by conjugation on the inertia group $I_0\subset\Pi_D$ at $s=0$ through the cyclotomic character $\chi_{\mathrm{cyc}}\colon G_{K_\p}\to\hat\Z^\times$ (whose $\ell$-adic component is $\varepsilon_\ell$); $I_0$ acts on $\VV$ through the local monodromy $\gamma_0$. As $\gamma_0$ is a single Jordan block, the filtration of $\VV_{s_0}$ defined by $\Pi_D$ is a Galois-stable flag whose graded pieces carry characters $\beta_1,\beta_1\varepsilon_\ell^{-1},\beta_1\varepsilon_\ell^{-2}$ (\cref{prop:descent}). Geometry does not determine $\beta_1$ (\cref{rem:legendre-limit}): \cref{sec:limit} identifies it with the restriction of a global character of $K$ unramified outside $\p$, and the Frobenius data at the primes above $7$ show that this character is trivial.

\subsection{Analytic setting}\label{sec:analytic}
Let $\C_3$ be the completion of an algebraic closure $\overline K_\p$ of $K_\p$.  Analytic spaces are Berkovich spaces, and we use the étale cohomology of \cite{Berkovich93}; theorem numbers in brackets refer to that paper.  For a $K_\p$-analytic space $X$ and a complete field $k\supset K_\p$ we write $X_k=X\widehat\otimes_{K_\p}k$, and for a scheme $\mathcal X$ of finite type over $k$ we write $\mathcal X^{\mathrm{an}}$ for its analytification.  For a point $x$ of an analytic space and an analytic function $f$ we put $v_3(f(x))=-\log_3|f(x)|\in\R\cup\{\infty\}$.  On $\mathbb G_m^{\mathrm{an}}$ with coordinate $x$, and for $-\infty\le d_1<d_3\le\infty$, the open subset $\{d_1<v_3(x)<d_3\}$ is an \emph{open annulus} (a \emph{punctured open disc} if $d_3=\infty$), and the subsets $\{d_2\le v_3(x)<d_3\}$, $\{d_1<v_3(x)\le d_2\}$ with $d_1<d_2<d_3$ are \emph{half-open annuli}.  These sets do not contain the point $0$.  All of them are connected.

\emph{Coefficients.}  Let $E=\Q_\ell(\iota_\ell(\zeta_9))\subset\Ql$, let $\OO_E$ be its ring of integers, $\lambda$ a uniformizer and $\Lambda_n=\OO_E/\lambda^n$.  As $\ell\ne3$, the elements $9$ and $1-\zeta$ ($\zeta\in\mu_9(\OO_E)\smallsetminus\{1\}$) are units of $\OO_E$.  Sheaves are étale sheaves of $\Lambda_n$-modules.  We write $\LL_{j,n}$ for the Kummer sheaf $\LL_j$ defined before \cref{prop:geometry}, with coefficients $\Lambda_n$ and extended by zero at $x=1$.  Statements about $\Ql$-coefficients are deduced at the end from statements at every level $n$ (\cref{cor:unipotent-group}).

\emph{Facts from \cite{Berkovich93}.}  The torsion orders below are powers of $\ell$, prime to the residue \mbox{characteristic}~$3$.
\begin{enumerate}[(B1)]
\item \emph{Base change.} For a Hausdorff morphism $\varphi\colon Y\to X$ of $k$-analytic spaces, a sheaf $\mathcal F$ on $Y$ and a point $x\in X$, the stalk of $\RR^q\varphi_!\mathcal F$ at a geometric point over $x$ is $H^q_c(Y_{\bar x},\mathcal F)$, where $Y_{\bar x}$ is the fiber of $\varphi$ over $x$ base-changed to the completion of an algebraic closure of the completed residue field $\mathcal H(x)$ [Thm.~5.3.1]; and $\RR^q\varphi_!$ commutes with every base change $X'\to X$ [Thm.~7.7.1].  In particular, if $k$ is algebraically closed, $P$ and $B$ are Hausdorff $k$-analytic spaces, $\mathrm{pr}\colon P\times B\to B$ is the projection and $\mathcal G$ is a sheaf on $P$, then $\RR^q\mathrm{pr}_!(\mathrm{pr}_P^*\mathcal G)$ is the constant sheaf on $B$ with value $H^q_c(P,\mathcal G)$ (base change along $B\to\mathcal M(k)$).
\item \emph{Comparison.} For a compactifiable morphism $\varphi$ of $k$-schemes of finite type and a torsion sheaf $\mathcal F$, $(\RR^q\varphi_!\mathcal F)^{\mathrm{an}}\isom\RR^q\varphi^{\mathrm{an}}_!\mathcal F^{\mathrm{an}}$ [Thm.~7.1.1, Cor.~7.1.4].
\item \emph{Excision and Mayer--Vietoris.} If $T\subset X$ is open with closed complement $R$, there is a long exact sequence $\cdots\to H^q_c(T,\mathcal F)\to H^q_c(X,\mathcal F)\to H^q_c(R,\mathcal F)\to H^{q+1}_c(T,\mathcal F)\to\cdots$ [Prop.~5.2.6(ii)].  Relative to a Hausdorff morphism $\varphi$, the exact sequences $0\to j_!j^*\mathcal F\to\mathcal F\to i_*i^*\mathcal F\to0$ and, for an open cover $X=U_1\cup U_2$, $0\to j_{12!}j_{12}^*\mathcal F\to j_{1!}j_1^*\mathcal F\oplus j_{2!}j_2^*\mathcal F\to\mathcal F\to0$ give long exact sequences of the sheaves $\RR^q\varphi_!$ of the restrictions, since $\RR(\varphi j)_!=\RR\varphi_!\circ j_!$ for an open immersion $j$ and $i_*=i_!$ for a closed immersion $i$ [Cor.~5.2.4, Cor.~5.2.5].
\item \emph{Poincaré duality.} If $k$ is algebraically closed, $X$ is a separated smooth $k$-analytic curve and $\mathcal F$ is finite locally constant, then $H^q(X,\mathcal F^\vee(1))\isom H^{2-q}_c(X,\mathcal F)^\vee$ [Thm.~7.4.3].  The trace maps are compatible with composition [Thm.~7.2.1(b),(c)], so the duality is compatible with restriction from $X$ to an open subset on one side and extension by zero on the other.
\item \emph{Affinoid curves.} If $k$ is algebraically closed and $X$ is an affinoid domain in the analytification of a projective curve $\mathcal X$ whose complement is a disjoint union of open discs $D_1,\dots,D_r$, and $x_i\in D_i(k)$, then restriction gives $H^1(\mathcal X\smallsetminus\{x_1,\dots,x_r\},\Z/\ell^n)\isom H^1(X,\Z/\ell^n)$ [Thm.~6.3.9 and the proof of Thm.~6.4.1]; and $H^q(X,\Z/\ell^n)=0$ for $q\ge2$ for every one-dimensional $k$-affinoid space $X$ [Thm.~6.4.1(i)].  If a paracompact space $X$ is an increasing union of closed analytic domains $X_i$ and the images of $H^{q-1}(X_{i+1})$ and $H^{q-1}(X_{i+2})$ in $H^{q-1}(X_i)$ coincide for all $i$, then $H^q(X)=\varprojlim H^q(X_i)$ [Lemma~6.3.12].
\item \emph{Local structure.} Étale morphisms are quasifinite and flat by definition [Def.~3.3.4], hence open maps [Prop.~3.2.7]; finite morphisms are closed maps (they induce compact maps of the underlying spaces [p.~28, after Lemma~1.3.7], and compact maps are closed [p.~14]).  The analytification of an étale, resp.\ finite, resp.\ proper, morphism of schemes of finite type over $k$ is étale [Prop.~3.3.11], resp.\ finite, resp.\ proper [Prop.~2.6.9]; so the analytification of a proper $k$-scheme is compact [Example~1.5.3(iii)].  If $\varphi\colon Y\to X$ is étale, $y\in Y$, and $\mathcal H(\varphi(y))\to\mathcal H(y)$ is an isomorphism, then $\varphi$ maps an open neighborhood of $y$ isomorphically onto an open neighborhood of $\varphi(y)$ [Thm.~3.4.1, and the beginning of its proof: a morphism of $\mathrm{F\acute et}(X,x)$ that becomes an isomorphism in $\mathrm{F\acute et}(\mathcal H(x))$ is an isomorphism of germs].
\end{enumerate}

Besides (B1)--(B6), \cref{lem:locconst}~(b) uses that a morphism of sheaves is an isomorphism if it is one on all stalks [Cor.~4.2.3]; otherwise we use from \cite{Berkovich93} only definitions and elementary properties from its \S\S1--5.

\emph{Locally constant and unipotent sheaves.}  Let $X$ be a connected analytic space over an algebraically closed field.  A sheaf $\mathcal F$ on $X$ is \emph{locally constant} if every point has an étale neighborhood $U$ such that $\mathcal F|_U$ is isomorphic to the constant sheaf $M_U$ of a finitely generated $\Lambda_n$-module $M$, and \emph{constant} if $\mathcal F\isom M_X$.  It is \emph{unipotent of length $\le k$} if it is locally constant and has a filtration $0=\mathcal F_0\subset\mathcal F_1\subset\dots\subset\mathcal F_k=\mathcal F$ by locally constant subsheaves with constant quotients $\mathcal F_i/\mathcal F_{i-1}$.

\begin{lemma}\label{lem:locconst}
Let $X$ be a connected analytic space over an algebraically closed field.
\begin{enumerate}[(a)]
\item Kernels, images and cokernels of morphisms between locally constant sheaves are locally constant, and an extension of locally constant sheaves is locally constant.
\item A morphism between constant sheaves $M_X\to N_X$ is induced by a homomorphism $M\to N$.  A locally constant subsheaf of a constant sheaf is constant, and so is the quotient of a constant sheaf by a locally constant subsheaf.
\item Let $\mathcal F$ be unipotent of length $\le k$.  Every locally constant subsheaf of $\mathcal F$, and the quotient of $\mathcal F$ by every locally constant subsheaf, is unipotent of length $\le k$.  An extension of a sheaf unipotent of length $\le k'$ by $\mathcal F$ is unipotent of length $\le k+k'$.  The kernel and the cokernel of a morphism $\varphi\colon\mathcal F\to\mathcal G$, with $\mathcal G$ unipotent of length $\le k'$, are unipotent of lengths $\le k$ and $\le k'$.
\end{enumerate}
\end{lemma}

\begin{proof}
A section of a constant sheaf $S_U$ of finite sets is, étale-locally on $U$, a constant; since étale morphisms are open maps (B6), a section over $U$ defines a locally constant function on the topological space $|U|$, hence a constant one if $U$ is connected.  As $\mathrm{Hom}(M_U,N_U)$ is the set of sections of the constant sheaf with value $\mathrm{Hom}_{\Lambda_n}(M,N)$, a morphism $M_U\to N_U$ is étale-locally, and on connected $U$ globally, induced by a homomorphism $M\to N$; this proves the first assertion of (b), and the assertions of (a) about kernels, images and cokernels, which may be checked étale-locally.  For an extension $0\to\mathcal A\to\mathcal B\to\mathcal C\to0$ with $\mathcal A=A_U$ and $\mathcal C=C_U$ constant, choose a surjection $\Lambda_n^r\to C$ with kernel $C_0$; étale-locally the $r$ generators lift to sections of $\mathcal B$, giving $\psi\colon\Lambda^r_{n,U}\to\mathcal B$ over $\Lambda_{n,U}^r\to C_U$; then $\mathcal B$ is the quotient of $A_U\oplus\Lambda^r_{n,U}$ by the graph of the morphism $-\psi|_{C_{0,U}}\colon C_{0,U}\to A_U$, which is étale-locally induced by a homomorphism $C_0\to A$; so $\mathcal B$ is étale-locally constant.  For the second assertion of (b), let $\mathcal G\subset M_X$ be locally constant.  By the first assertion, every point has an étale neighborhood $U$ on which $\mathcal G|_U=(G_U)_U$ for a submodule $G_U\subset M$, so the stalk $\mathcal G_{\bar x}\subset M$ is a locally constant function of $x\in|X|$ (images of étale maps are open), hence constant, equal to $G$ say; and $\mathcal G=G_X$ because a subsheaf is determined by its stalks.  The quotient is $(M/G)_X$.  For (c), if $\mathcal F'\subset\mathcal F$ is locally constant, the subsheaves $\mathcal F'\cap\mathcal F_i=\ker(\mathcal F'\to\mathcal F/\mathcal F_i)$ are locally constant by (a), and $(\mathcal F'\cap\mathcal F_i)/(\mathcal F'\cap\mathcal F_{i-1})$ is a locally constant subsheaf of the constant sheaf $\mathcal F_i/\mathcal F_{i-1}$, hence constant by (b).  The quotient case is the same with the filtration $(\mathcal F_i+\mathcal F')/\mathcal F'$, whose graded pieces are quotients of $\mathcal F_i/\mathcal F_{i-1}$ by locally constant subsheaves.  Extensions: concatenate the filtrations.  Kernels and cokernels: $\ker\varphi\subset\mathcal F$ and $\mathrm{im}\,\varphi\subset\mathcal G$ are locally constant by (a), so by the first assertion of (c) $\ker\varphi$ is unipotent of length $\le k$, and $\mathcal G/\mathrm{im}\,\varphi$ of length $\le k'$.
\end{proof}

\begin{lemma}[radius]\label{lem:radius}
Let $k$ be a complete field containing $K_\p$ and $j\in\Z/9\smallsetminus\{0\}$.  Over the open disc $\{v_3(x)>5/2\}$ of $\mathbb A^{1,\mathrm{an}}_k$ the $\mu_9$-torsor $y^9=1-x$ has a section.  Hence, if $k$ is algebraically closed, $\LL_{j,n}$ is constant on $\{v_3(x)>5/2\}$, and for every analytic space $Y$ over $k$ and every analytic function $g$ on $Y$ with $v_3(g)>5/2$ everywhere on $Y$, the pull-back $\LL_{j,n}(g)$ is constant.
\end{lemma}

\begin{proof}
The coefficient of $x^i$ in the binomial series $f(x)=\sum_i\binom{1/9}{i}(-x)^i$ has valuation $v_3\big(\prod_{0\le t<i}(1-9t)/(9^i\,i!)\big)=-2i-v_3(i!)=-(5i-s_3(i))/2$, where $s_3(i)$ is the sum of the ternary digits of $i$ (Legendre).  On a closed disc $\{v_3(x)\ge r\}$ the $i$th term has valuation at least $(r-5/2)i$, so for $r>5/2$ the series converges there; it defines an analytic function on $\{v_3(x)>5/2\}$, with coefficients in $\Q$, and $f^9=1-x$ there (an identity of formal power series).  So $y=f(x)$ is a section of the torsor, and over an algebraically closed $k$ (where $\mu_9$ is constant) the torsor is trivial and its push-out $\LL_{j,n}$ is constant.  The last assertion follows by pull-back.
\end{proof}

\begin{lemma}[annuli]\label{lem:annuli}
Let $k$ be an algebraically closed complete field containing $K_\p$, ${-\infty\le d_1<d_3\le\infty}$, and $A=\{d_1<v_3(x)<d_3\}\subset\mathbb G_m^{\mathrm{an}}$.
\begin{enumerate}[(a)]
\item $H^0(A,\Lambda_n)=\Lambda_n$; $H^1(A,\Lambda_n(1))$ is free of rank one over $\Lambda_n$, generated by the Kummer class of the coordinate $x$; and $H^q(A,\Lambda_n)=0$ for $q\ge2$.  Restriction to an open sub-annulus $A'=\{d'_1<v_3(x)<d'_3\}$, $d_1\le d_1'<d_3'\le d_3$, is an isomorphism on $H^q$ for every $q$.
\item $H^1_c(A,\Lambda_n)\isom\Lambda_n$, $H^2_c(A,\Lambda_n)\isom\Lambda_n(-1)$, and $H^q_c(A,\Lambda_n)=0$ for $q\ne1,2$.  Extension by zero from $A'$ to $A$ is an isomorphism on $H^q_c$ for every $q$.
\item For $d_1<d_2<d_3$ the half-open annuli $Z=\{d_2\le v_3(x)<d_3\}$ and $Z'={\{d_1<v_3(x)\le d_2\}}$ satisfy $H^q_c(Z,\mathcal F)=H^q_c(Z',\mathcal F)=0$ for all $q$ and every sheaf $\mathcal F$ on $A$ that is unipotent of some length.
\end{enumerate}
\end{lemma}

\begin{proof}
It suffices to take coefficients $\Z/\ell^n$: as $\ell\ne3$, $E$ is unramified over $\Q_\ell$, so $\lambda^n\OO_E=\ell^n\OO_E$ and $\Lambda_n$ is free of finite rank over $\Z/\ell^n$.
(a) Write $A$ as the union of the increasing sequence of closed annuli $B_i=\{a_i\le v_3(x)\le b_i\}$ with $a_i,b_i\in\Q$, $a_i\downarrow d_1$, $b_i\uparrow d_3$.  The complement of $B_i$ in $\PP^{1,\mathrm{an}}$ is the disjoint union of the open discs $\{v_3(x)>b_i\}\cup\{0\}$ and $\{v_3(x)<a_i\}\cup\{\infty\}$, so by (B5), with $x_1=0$ and $x_2=\infty$, restriction gives $H^1(\mathbb G_m,\mu_{\ell^n})\isom H^1(B_i,\mu_{\ell^n})$, and $H^q(B_i,\mu_{\ell^n})=0$ for $q\ge2$.  By Kummer theory on $\mathbb G_m$ over $k$, $H^1(\mathbb G_m,\mu_{\ell^n})=k[x^{\pm1}]^\times/(k[x^{\pm1}]^\times)^{\ell^n}=\Z/\ell^n$, generated by the class of $x$.  The $B_i$ are connected, so $H^0(B_i)=\Z/\ell^n$, and the restriction maps $H^q(B_{i+1})\to H^q(B_i)$ are isomorphisms for $q=0,1$ (the Kummer class of $x$ restricts to the Kummer class of $x$).  The space $A$ is paracompact (locally compact, Hausdorff and a countable union of compact sets), and the hypothesis of the last statement of (B5) holds in every degree $q\ge1$, so $H^q(A)=\varprojlim_iH^q(B_i)$; with $H^0(A)=\Z/\ell^n$ ($A$ is connected) this gives the first three assertions.  The last one follows, as $A'$ has the same description and restriction carries constants to constants and the Kummer class of $x$ to that of $x$.
(b) By Poincaré duality (B4), $H^q_c(A,\Z/\ell^n)$ is dual to $H^{2-q}(A,\mu_{\ell^n})$, and extension by zero is dual to restriction; so (b) follows from (a).
(c) $Z$ is closed in $A$ with complement $\{d_1<v_3(x)<d_2\}$, and extension by zero from the complement is an isomorphism by (b); by excision (B3), $H^*_c(Z,\Z/\ell^n)=0$.  The same holds for $Z'$, with complement $\{d_2<v_3(x)<d_3\}$.  Every finitely generated $\Lambda_n$-module has a composition series with quotients $\Lambda_1$, a finite-dimensional $\F_\ell$-vector space, so $H^*_c(Z,M_Z)=0$ for every constant sheaf, and by induction on the length $H^*_c(Z,\mathcal F|_Z)=0$ for every unipotent $\mathcal F$.  Likewise for $Z'$.
\end{proof}

\begin{lemma}\label{lem:exterior}
Let $k$ be as in \cref{lem:annuli}, $j\in\Z/9\smallsetminus\{0\}$, $r>5/2$ and $U_r=\{v_3(x)<r\}\subset\mathbb G_m^{\mathrm{an}}$.  Then $H^1_c(U_r,\LL_{j,n})$ is free of rank one over $\Lambda_n$, and $H^q_c(U_r,\LL_{j,n})=0$ for $q\ne1$.
\end{lemma}

\begin{proof}
The complement of $U_r$ in $\mathbb G_m^{\mathrm{an}}$ is the closed half-open annulus $Z=\{r\le v_3(x)<\infty\}$, contained in $\{v_3(x)>5/2\}$, where $\LL_{j,n}$ is constant (\cref{lem:radius}).  So $H^*_c(Z,\LL_{j,n})=0$ by \cref{lem:annuli}~(c), and excision (B3) and comparison (B2) give $H^q_c(U_r,\LL_{j,n})\isom H^q_c(\mathbb G_m^{\mathrm{an}},\LL_{j,n})\isom H^q_c(\mathbb G_m,\LL_{j,n})=H^q_c(\mathbb G_m\smallsetminus\{1\},\LL_{j,n})$.  On the curve $\mathbb G_m\smallsetminus\{1\}=\PP^1\smallsetminus\{0,1,\infty\}$ the sheaf $\LL_{j,n}$ is lisse of rank one, and its local monodromy at $x=1$ is multiplication by $\zeta^j$ for a primitive $9$th root of unity $\zeta$; since $\zeta^j-1\in\Lambda_n^\times$, the coinvariants $H^2_c$ vanish, and $H^0_c=0$ as the curve is affine.  The same holds with coefficients $\Lambda_1$.  The complex $P=\RR\Gamma_c(\mathbb G_m\smallsetminus\{1\},\LL_{j,n})$ is perfect and $P\otimes^{\mathbb L}_{\Lambda_n}\Lambda_1$ computes the cohomology with coefficients $\Lambda_1$, which is therefore concentrated in degree $1$; so $P$ is a free $\Lambda_n$-module placed in degree $1$, of rank $-\chi_c=1$ (the curve has Euler characteristic $-1$ and the sheaf is tame of rank one).
\end{proof}

\begin{lemma}[integral convolution]\label{lem:integral}
Let $(e_0,e_1,e_2)=m(1,7,4)$.  Over an algebraically closed field of characteristic $0$:
\begin{enumerate}[(a)]
\item for every $z\in\mathbb G_m$, $H^q_c(\mathbb G_m,\LL_{e_1,n}(x)\otimes\LL_{e_2,n}(z/x))$ vanishes for $q\ne1$ and is free of rank $2$ for $z\ne1$, of rank $1$ for $z=1$; so, with $\mathrm{pr}(x,z)=z$, the sheaf $\MM_n=\RR^1\mathrm{pr}_!\big(\LL_{e_1,n}(x)\otimes\LL_{e_2,n}(z/x)\big)$ on $\mathbb G_m$ is the only nonzero direct image;
\item the sheaf $\VV_n=(\RR^2f_!\Lambda_n)^{\chi^m}$ on $\SSS$ is defined and lisse over $K$, $\big(\varprojlim_n\VV_n\big)\otimes_{\OO_E}\Ql=\VV$, and $\VV_n\isom\RR^1\mathrm{pr}_!\big(\LL_{e_0,n}(x)\otimes\MM_n(s/x)\big)|_{\SSS}$, with $\mathrm{pr}(x,s)=s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $z\ne1$ the sheaf $\LL_{e_1,n}(x)\otimes\LL_{e_2,n}(z/x)$ is the extension by zero of a lisse sheaf of rank one on $\mathbb G_m\smallsetminus\{1,z\}$; at $x=1$ only the first factor is ramified, with monodromy $\zeta^{e_1}$; for $z=1$ it is the extension by zero of a lisse sheaf on $\mathbb G_m\smallsetminus\{1\}$ with monodromy $\zeta^{e_1+e_2}=\zeta^{2m}$ at $x=1$.  In both cases the monodromy at $1$ is a nontrivial root of unity $\zeta'$ with $\zeta'-1\in\Lambda_n^\times$, and the argument of \cref{lem:exterior} applies (Euler characteristics $-2$ and $-1$).  The second assertion follows by proper base change.
(b) The boundary argument in the proof of \cref{prop:compactification} works with coefficients $\Lambda_n$ ($9$ is invertible in $\Lambda_n$, so the $\chi^m$-projector is defined and exact), and gives $(\RR^2f_!\Lambda_n)^{\chi^m}\isom(\RR^2\tilde f_*\Lambda_n)^{\chi^m}$, which is lisse by smooth and proper base change.  The second assertion is the definition of $\VV$ (\cref{def:V}).  For the third, the computation in the proof of \cref{prop:geometry}~(a) also works with coefficients $\Lambda_n$: on the $\chi^m$-isotypic part, the direct image of $\Lambda_n$ along the finite map $y\mapsto x=(1-y_j^9)_j$ is $\boxtimes_j\LL_{e_j,n}(x_j)$, extended by zero where some $x_j=1$ (there the stabilizer contains a factor $\mu_9$ on which $\chi^m$ is nontrivial).  Hence $(\RR f_!\Lambda_n)^{\chi^m}$ is the direct image of $\boxtimes_j\LL_{e_j,n}(x_j)$ along $(x_0,x_1,x_2)\mapsto x_0x_1x_2$, which by proper base change and (a) is $\RR\mathrm{pr}_!\big(\LL_{e_0,n}(x)\otimes\MM_n(s/x)\big)[-1]$.  Taking $\RR^2$ gives the claim.
\end{proof}

\subsection{Unipotence on the disc}\label{sec:unipotent}
Let $k$ be an algebraically closed complete field containing $K_\p$ (below, $k=\C_3$, or the completion of an algebraic closure of the residue field of a point of a disc over $\C_3$).  Let $(e_0,e_1,e_2)=m(1,7,4)$ and let $\MM_n$, $\VV_n$ be as in \cref{lem:integral}; we use the same letters for their analytifications, which by (B2) are given by the same formulas with the analytic $\mathbb G_m$.

\begin{lemma}\label{lem:rank2}
Let $d'>5$ and $D'=\{v_3(z)>d'\}\subset\mathbb G_m^{\mathrm{an}}$ over $k$.  For every $n$, $\MM_n|_{D'}$ has a subsheaf $\mathcal C_1$ such that $\mathcal C_1$ and $\MM_n|_{D'}/\mathcal C_1$ are constant, free of rank one over $\Lambda_n$.  In particular $\MM_n|_{D'}$ is unipotent of length $\le2$.
\end{lemma}

\begin{proof}
Let $\mathcal U=\mathbb G_m^{\mathrm{an}}\times D'$ with coordinates $(x,z)$, $\mathrm{pr}(x,z)=z$, and $\mathcal F=\LL_{e_1,n}(x)\otimes\LL_{e_2,n}(z/x)$.  By \cref{lem:integral}~(a), (B1) and (B2), $\MM_n|_{D'}=\RR^1\mathrm{pr}_!\mathcal F$ and $\RR^q\mathrm{pr}_!\mathcal F=0$ for $q\ne1$.  As $5/2<d'-5/2$, the open sets $\mathcal U_1=\{v_3(x)>5/2\}$ and $\mathcal U_2=\{v_3(x)<d'-5/2\}$ cover $\mathcal U$, and $\mathcal U_{12}=\mathcal U_1\cap\mathcal U_2=A\times D'$ with $A=\{5/2<v_3(x)<d'-5/2\}$.  Write $\mathcal F_\ast$ for the restriction of $\mathcal F$ to $\mathcal U_\ast$.
\begin{itemize}
\item On $\mathcal U_2=U\times D'$, $U=\{v_3(x)<d'-5/2\}$, we have $v_3(z/x)>d'-(d'-5/2)=5/2$, so $\LL_{e_2,n}(z/x)$ is constant there (\cref{lem:radius}) and $\mathcal F_2\isom\mathrm{pr}_x^*(\LL_{e_1,n}|_U)$.  By (B1), $\RR^q\mathrm{pr}_!\mathcal F_2$ is constant with value $H^q_c(U,\LL_{e_1,n})$, free of rank one for $q=1$ and zero otherwise (\cref{lem:exterior}, $r=d'-5/2$).
\item On $\mathcal U_{12}$ both factors are constant, and $\RR^q\mathrm{pr}_!\mathcal F_{12}$ is constant with value $H^q_c(A,\Lambda_n)$: $\Lambda_n$ for $q=1$, $\Lambda_n(-1)$ for $q=2$, zero otherwise (\cref{lem:annuli}~(b)).
\item On $\mathcal U_1$, $\LL_{e_1,n}(x)$ is constant (\cref{lem:radius}), so $\mathcal F_1\isom\LL_{e_2,n}(z/x)$.  The automorphism $(x,z)\mapsto(x',z)=(z/x,z)$ of $\mathcal U$ over $D'$ carries $\mathcal U_1$ onto $\mathcal W=\{v_3(x')<v_3(z)-5/2\}$ and $\mathcal F_1$ onto $\mathrm{pr}_{x'}^*\LL_{e_2,n}$.  The open subset $\mathcal W'=\{v_3(x')<d'-5/2\}\times D'$ lies in $\mathcal W$, because $v_3(z)>d'$.  The fiber of the closed complement $\mathcal Z=\mathcal W\smallsetminus\mathcal W'$ over a point $z$ of $D'$ is, over the completion $k_z$ of an algebraic closure of $\mathcal H(z)$, the half-open annulus $\{d'-5/2\le v_3(x')<v_3(z)-5/2\}$, which lies in $\{v_3(x')>5/2\}$ since $d'>5$; there $\LL_{e_2,n}$ is constant.  By \cref{lem:annuli}~(c) over $k_z$ and (B1), $\RR\mathrm{pr}_!$ of the restriction to $\mathcal Z$ vanishes, so by excision (B3) and (B1) $\RR^q\mathrm{pr}_!\mathcal F_1\isom\RR^q\mathrm{pr}_!(\mathrm{pr}_{x'}^*\LL_{e_2,n}|_{\mathcal W'})$ is constant with value $H^q_c(\{v_3(x')<d'-5/2\},\LL_{e_2,n})$, free of rank one for $q=1$ and zero otherwise (\cref{lem:exterior}).
\end{itemize}
The Mayer--Vietoris sequence (B3) for $\mathcal U=\mathcal U_1\cup\mathcal U_2$ reads
\[
0=\RR^0\mathrm{pr}_!\mathcal F\to\RR^1\mathrm{pr}_!\mathcal F_{12}\xrightarrow{\ \alpha\ }\RR^1\mathrm{pr}_!\mathcal F_1\oplus\RR^1\mathrm{pr}_!\mathcal F_2\to\MM_n|_{D'}\to\RR^2\mathrm{pr}_!\mathcal F_{12}\to0 .
\]
All terms other than $\MM_n|_{D'}$ are constant, so $\MM_n|_{D'}$ is an extension of constant sheaves and is locally constant (\cref{lem:locconst}~(a)).  So $\mathcal C_1=\mathrm{coker}\,\alpha$ is constant (\cref{lem:locconst}~(b)), and $\MM_n|_{D'}/\mathcal C_1\isom\RR^2\mathrm{pr}_!\mathcal F_{12}$ is constant, free of rank one.  On stalks $\alpha$ is an injective map $\Lambda_n\to\Lambda_n^2$; the image of $1$ has a unit coordinate (otherwise it would be killed by $\lambda^{n-1}$), so $\mathrm{coker}\,\alpha$ is free of rank one.
\end{proof}

\begin{proposition}\label{prop:unipotent}
Let $d>15/2$ and $D=\{v_3(s)>d\}\subset\SSS^{\mathrm{an}}$ over $K_\p$, so that $D_k={\{v_3(s)>d\}}\subset\mathbb G_m^{\mathrm{an}}$ over $k$.  For every $n$, $\VV_n|_{D_k}$ is unipotent of length $\le4$.
\end{proposition}

\begin{proof}
Choose $d'$ with $5<d'<d-5/2$.  Let $\mathcal U=\mathbb G_m^{\mathrm{an}}\times D_k$ with coordinates $(x,s)$, $\mathrm{pr}(x,s)=s$, and $\mathcal F=\LL_{e_0,n}(x)\otimes\MM_n(s/x)$, so that $\VV_n|_{D_k}=\RR^1\mathrm{pr}_!\mathcal F$ (\cref{lem:integral}~(b), (B1), (B2)).  As $d-d'>5/2$, the open sets $\mathcal U_1=\{v_3(x)>5/2\}$ and $\mathcal U_2=\{v_3(x)<d-d'\}$ cover $\mathcal U$, and $\mathcal U_{12}=A'\times D_k$ with $A'=\{5/2<v_3(x)<d-d'\}$.
\begin{itemize}
\item On $\mathcal U_2=U\times D_k$, $U=\{v_3(x)<d-d'\}$, we have $v_3(s/x)>d'$, so $\phi(x,s)=s/x$ maps $\mathcal U_2$ into $D'=\{v_3(z)>d'\}$, and by \cref{lem:rank2} $\MM_n(s/x)|_{\mathcal U_2}=\phi^*(\MM_n|_{D'})$ is an extension of a constant sheaf with value $C_2$ by a constant sheaf with value $C_1$, where $C_1$ and $C_2$, free of rank one over $\Lambda_n$, are the values of the constant sheaves $\mathcal C_1$ and $\MM_n|_{D'}/\mathcal C_1$.  So $\mathcal F_2$ is an extension of $\mathrm{pr}_x^*(\LL_{e_0,n}|_U)\otimes C_2$ by $\mathrm{pr}_x^*(\LL_{e_0,n}|_U)\otimes C_1$.  By (B1) the $\RR^q\mathrm{pr}_!$ of these two sheaves are constant, so by the long exact sequence $\RR^q\mathrm{pr}_!\mathcal F_2$ is an extension of the kernel of a morphism between constant sheaves by the cokernel of another, hence unipotent of length $\le2$ (\cref{lem:locconst}).
\item On $\mathcal U_{12}$, $\LL_{e_0,n}(x)$ is constant and $\MM_n(s/x)$ is an extension of constant sheaves as above, so $\RR^q\mathrm{pr}_!\mathcal F_{12}$ is unipotent of length $\le2$ in the same way.
\item On $\mathcal U_1$, $\LL_{e_0,n}(x)$ is constant and $\mathcal F_1\isom\MM_n(s/x)$.  The automorphism $(x,s)\mapsto(z,s)=(s/x,s)$ carries $\mathcal U_1$ onto $\mathcal W=\{v_3(z)<v_3(s)-5/2\}$ and $\mathcal F_1$ onto $\mathrm{pr}_z^*\MM_n$.  The open subset $\mathcal W'=\{v_3(z)<d-5/2\}\times D_k$ lies in $\mathcal W$.  The fiber of $\mathcal Z=\mathcal W\smallsetminus\mathcal W'$ over a point $s$ of $D_k$ is the half-open annulus $\{d-5/2\le v_3(z)<v_3(s)-5/2\}$ over $k_s$, contained in the open annulus $\{d'<v_3(z)<v_3(s)-5/2\}\subset D'_{k_s}$ (as $d-5/2>d'$), on which $\MM_n$ is unipotent by \cref{lem:rank2} over $k_s$.  By \cref{lem:annuli}~(c) and (B1), $\RR\mathrm{pr}_!$ of the restriction to $\mathcal Z$ vanishes, so by excision $\RR^q\mathrm{pr}_!\mathcal F_1\isom\RR^q\mathrm{pr}_!(\mathrm{pr}_z^*\MM_n|_{\mathcal W'})$, which is constant by (B1).
\end{itemize}
In the Mayer--Vietoris sequence (B3), $\RR^1\mathrm{pr}_!\mathcal F$ is an extension of $\ker\big(\RR^2\mathrm{pr}_!\mathcal F_{12}\to\RR^2\mathrm{pr}_!\mathcal F_1\oplus\RR^2\mathrm{pr}_!\mathcal F_2\big)$ by $\mathrm{coker}\big(\RR^1\mathrm{pr}_!\mathcal F_{12}\to\RR^1\mathrm{pr}_!\mathcal F_1\oplus\RR^1\mathrm{pr}_!\mathcal F_2\big)$.  The sheaves $\RR^q\mathrm{pr}_!\mathcal F_1\oplus\RR^q\mathrm{pr}_!\mathcal F_2$ and $\RR^q\mathrm{pr}_!\mathcal F_{12}$ are unipotent of length $\le2$, so by \cref{lem:locconst}~(c) the kernel and the cokernel are unipotent of length $\le2$, and $\VV_n|_{D_k}$ is unipotent of length $\le4$.
\end{proof}

\subsection{A substitute for the fundamental group of the disc}\label{sec:descent}
\Cref{prop:unipotent} is a statement about sheaves on the punctured disc $D_{\C_3}$, on which $G_{K_\p}$ acts only through the homeomorphisms $\tilde\sigma=\mathrm{id}\otimes\sigma$ defined below.  This subsection turns it into a statement about the representations $\VV_{s_0}$ of $G_{K_\p}$.  For this we need a group that acts on the fibers of $\VV$, is normalized by the decomposition groups of the $K_\p$-points of the disc, and contains, up to conjugation, the inertia group at $s=0$.  Rather than a fundamental group of the punctured disc, we use the étale fundamental group of $\SSS_{K_\p}$, which contains these decomposition groups and admits the tangential base point at $s=0$, and in it a closed subgroup $\Pi_D$ of the geometric fundamental group: the elements that, on every finite étale cover, preserve the connected component over the disc attached to each point of the fiber (\cref{def:PiD}); it is the image of the profinite fundamental group of $D_{\C_3}$, but we do not need that group (see the paragraph after \cref{cor:unipotent-group}).  It acts on the fibers of the $\VV_n$ unipotently, with length at most $4$ for every $n$, because the $\VV_n$ are unipotent of length at most $4$ on the disc (\cref{prop:unipotent,lem:dictionary,cor:unipotent-group}).  As $D$ is defined over $K_\p$, Galois permutes these components, so the image of the section of $G_{K_\p}$ at a $K_\p$-point of the disc normalizes $\Pi_D$.  As every component over the disc reaches $s=0$, a suitable path from that point (\cref{lem:paths}~(a)) to the tangential base point at $s=0$ conjugates $\Pi_D$ to the corresponding group there, which contains the local inertia group $I_0$, and carries one section of $G_{K_\p}$ to the other modulo $\Pi_D$ (\cref{lem:components,lem:paths}).  This carries the action of $G_{K_\p}$ on $I_0$, through the cyclotomic character, to $\VV_{s_0}$ (\cref{prop:descent}).

Fix $d>15/2$ and $D=\{v_3(s)>d\}\subset\SSS^{\mathrm{an}}$ over $K_\p$.  For a geometric point $\bar x$ of $\SSS_{K_\p}$ let $F_{\bar x}$ be the fiber functor on finite étale covers of $\SSS_{K_\p}$, $\pi_1(\bar x)=\pi_1(F_{\bar x})=\mathrm{Aut}(F_{\bar x})$ the étale fundamental group, and $\pi_1^{\mathrm{geo}}(\bar x)=\pi_1^{\mathrm{geo}}(F_{\bar x})$ the kernel of $\pi_1(\bar x)\to G_{K_\p}$, that is $\pi_1(\SSS_{\overline K_\p},\bar x)$ \cite[Exposé~V, \S\S4--7, and Exposé~IX, Théorème~6.1]{SGA1}.  The two kinds of base points give the following fiber functors.
\begin{itemize}
\item For $x\in D(K_\p)$, $F_{\bar x}(Y)$ is the set of $\overline K_\p$-points of $Y$ above $x$; $G_{K_\p}$ acts on it by conjugating coordinates, and this defines a section $s_x\colon G_{K_\p}\to\pi_1(\bar x)$.
\item The tangential base point $\vec t=\partial/\partial s$ at $s=0$ \cite[\S15]{Deligne89}.  Let $\Omega=\bigcup_{e\ge1}\overline K_\p((s^{1/e}))$, with roots chosen so that $(s^{1/ee'})^{e'}=s^{1/e}$; it is algebraically closed (Puiseux).  Then $F_{\vec t}(Y)=\mathrm{Hom}_{\SSS}(\mathrm{Spec}\,\Omega,Y)$.  The group $G_{K_\p}$ acts on $\Omega$ through the coefficients, fixing every $s^{1/e}$, which defines a section $s_{\vec t}$; the inertia group $I_0=\mathrm{Gal}(\Omega/\overline K_\p((s)))\isom\hat\Z(1)$ lies in $\pi_1^{\mathrm{geo}}(\vec t)$, and $s_{\vec t}(\sigma)\,\theta\,s_{\vec t}(\sigma)^{-1}=\theta^{\chi_{\mathrm{cyc}}(\sigma)}$ for $\theta\in I_0$, where $\chi_{\mathrm{cyc}}$ is the cyclotomic character, because $\sigma$ fixes $s^{1/e}$ and acts on the $e$th roots of unity.  (Points act on rings of functions on the left: $(\gamma y)^\#=\gamma\circ y^\#$.)  If $Y$ is defined over $K$, every point of $F_{\vec t}(Y)$ is defined over $\Omega_K=\bigcup_e\Kbar((s^{1/e}))\subset\Omega$: the points of $Y$ over $\Omega_K$ form a subset of $F_{\vec t}(Y)$, and both sets have $\deg Y$ elements, since $\Omega_K$ is algebraically closed as well (Puiseux).  So the fiber $\VV_{\vec t}$ of \cref{sec:limit}, restricted to $G_{K_\p}$, is the fiber of $\VV$ at $F_{\vec t}$ with $G_{K_\p}$ acting through $s_{\vec t}$, and $I_0$ acts on it through the local monodromy $\gamma_0$ at $s=0$.  This is the fiber functor at the tangent vector $\partial/\partial s$ of \cite[\S15]{Deligne89}: there a cover $R$ gives the cover $R_{(s)}=\coprod_yT_y^*$ of the punctured tangent line at $0$, mapping to it by the principal parts $z\mapsto a_yz^{e_y}$ of $R\to\PP^1$ at the points $y$ above $0$ \cite[15.14--15.15, 15.18, 15.20--15.21]{Deligne89}; here $z$ is a local coordinate at $y$, defined over the field of definition of $y$, with $s=a_yz^{e_y}+\cdots$.  A point of $R$ over $\Omega$ specializing to $y$ has a Puiseux expansion $z=c\,s^{1/e_y}+\cdots$ with $a_yc^{e_y}=1$, and sending it to the point $c$ of $T_y^*$ is a bijection from $F_{\vec t}(R)$ onto the fiber of $R_{(s)}$ over $\partial/\partial s$, compatible with $G_{K_\p}$ (which acts on the coefficients) and with $I_0$ (which multiplies $s^{1/e_y}$, hence $c$, by roots of unity).
\end{itemize}
Fix $b\in D(K_\p)$.  For an open normal subgroup $N$ of $\pi_1(\bar b)$ let $Y_N\to\SSS_{K_\p}$ be the corresponding connected Galois cover, $G_N$ its automorphism group, $\bar Y_N$ the normalization of $\PP^1_{K_\p}$ in $Y_N$, and $Y_{N,D}\subset(Y_N\otimes_{K_\p}\C_3)^{\mathrm{an}}$ the preimage of $D_{\C_3}$, a finite étale cover of $D_{\C_3}$.  The group $G_N$ acts on $(\bar Y_N\otimes\C_3)^{\mathrm{an}}$ through the first factor, and $\sigma\in G_{K_\p}$ through $\tilde\sigma=\mathrm{id}\otimes\sigma$, a homeomorphism which commutes with $G_N$, preserves $Y_{N,D}$, and on $\C_3$-points is the conjugation of coordinates.

\begin{lemma}\label{lem:components}\leavevmode
\begin{enumerate}[(a)]
\item $Y_{N,D}$ has finitely many connected components; each is open and closed and maps onto $D_{\C_3}$.  The groups $G_N$ and $G_{K_\p}$ (through $\tilde\sigma$) permute them.
\item Every point $z\in\bar Y_N(\overline K_\p)$ above $s=0$ has a basis of open neighborhoods $U$ in $(\bar Y_N\otimes\C_3)^{\mathrm{an}}$ with $U\smallsetminus\{z\}$ connected and contained in $Y_{N,D}$.  Let $c_N(z)$ be the component of $Y_{N,D}$ containing these sets.  Then $c_N(gz)=g\,c_N(z)$ for $g\in G_N$, $c_N(\sigma z)=\tilde\sigma\,c_N(z)$ for $\sigma\in G_{K_\p}$, and every component of $Y_{N,D}$ is $c_N(z)$ for some $z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The cover $Y_{N,D}\to D_{\C_3}$ is finite étale of some degree $r$, as $D_{\C_3}$ is connected.  If $Y_{N,D}$ is a disjoint union of nonempty open subsets, each of them is finite étale over $D_{\C_3}$, so its image is open and closed (B6), hence equal to $D_{\C_3}$, and the degrees add up to $r$.  So there is a decomposition into at most $r$ nonempty open and closed subsets that cannot be refined, and these are the connected components.  The last assertion holds because $g$ and $\tilde\sigma$ are homeomorphisms preserving $Y_{N,D}$.
(b) The curve $\bar Y_N\otimes\C_3$ is smooth.  Let $t$ be a uniformizer at $z$; on an affine open neighborhood $\mathcal Z$ of $z$, $t$ is regular, étale as a map $\mathcal Z\to\mathbb A^1$, and vanishes only at $z$.  By (B6), $t$ maps an open neighborhood of $z$ in $\mathcal Z^{\mathrm{an}}$ isomorphically onto an open neighborhood of $0$, so $z$ has a basis of open neighborhoods $U$ isomorphic to discs $\{|t|<\rho\}$, with $U\smallsetminus\{z\}\isom\{0<|t|<\rho\}$ connected.  For small $\rho$, $U$ meets the fiber above $0$ only in $z$ and maps into $D_{\C_3}\cup\{0\}$, so $U\smallsetminus\{z\}\subset Y_{N,D}$.  Two such neighborhoods contain a third, so $c_N(z)$ is well defined, and the equivariance holds because $g$ and $\tilde\sigma$ are homeomorphisms carrying $z$ to $gz$, $\sigma z$ and preserving $Y_{N,D}$.  Let $T$ be a component.  If no point $z$ above $0$ lay in the closure of $T$ in the compact space $(\bar Y_N\otimes\C_3)^{\mathrm{an}}$, each such $z$ would have an open neighborhood disjoint from $T$, the complement of their union would be a compact set containing $T$ whose image in $\PP^{1,\mathrm{an}}$ misses $0$, and $T$ would not meet the preimage of some punctured disc $\{0<|s|<\rho\}$, contradicting (a).  So some $z$ lies in the closure of $T$; then $U\smallsetminus\{z\}$ meets $T$ for every $U$ as above, and being connected it lies in $T$.
\end{proof}

For $x\in D(K_\p)$ and $y\in F_{\bar x}(Y_N)$, let $c(y)$ be the component of $Y_{N,D}$ containing $y$.  For $y\in F_{\vec t}(Y_N)$, the morphism $\mathrm{Spec}\,\Omega\to Y_N\to\bar Y_N$ extends, by the valuative criterion, to the valuation ring $\bigcup_e\overline K_\p[[s^{1/e}]]$ of $\Omega$; let $\mathrm{sp}(y)\in\bar Y_N(\overline K_\p)$ be the image of its closed point, a point above $0$, and put $c(y)=c_N(\mathrm{sp}(y))$.  In both cases $c(gy)=g\,c(y)$ for $g\in G_N$ and
\begin{equation}\label{eq:c-sigma}
c\big(s_F(\sigma)y\big)=\tilde\sigma\,c(y)\qquad(\sigma\in G_{K_\p}),
\end{equation}
where $F$ is the fiber functor and $s_F$ its section: for $F_{\bar x}$, $s_x(\sigma)y$ is the conjugate point $\tilde\sigma(y)$; for $F_{\vec t}$, $\mathrm{sp}(s_{\vec t}(\sigma)y)=\sigma(\mathrm{sp}(y))$ and \cref{lem:components}~(b) applies.  For $\theta\in I_0$, $\mathrm{sp}(\theta y)=\mathrm{sp}(y)$, since $\theta$ acts trivially on the residue field $\overline K_\p$.

\needspace{5\baselineskip}\begin{definition}\label{def:PiD}
For $F=F_{\bar x}$ ($x\in D(K_\p)$) or $F=F_{\vec t}$, let $\Pi_D(F)$ be the closed subgroup of $\pi_1^{\mathrm{geo}}(F)$ of the elements $\gamma$ with $c(\gamma y)=c(y)$ for every $N$ and every $y\in F(Y_N)$.
\end{definition}

So $I_0\subset\Pi_D(F_{\vec t})$.  For $x\in D(K_\p)$, if $\gamma\in\pi_1^{\mathrm{geo}}(\bar x)$ satisfies $c(\gamma y_N)=c(y_N)$ for one point $y_N\in F_{\bar x}(Y_N)$, then it does for all, because $\gamma$ commutes with $G_N$ and $G_N$ acts transitively on $F_{\bar x}(Y_N)$.

\begin{lemma}\label{lem:dictionary}
Let $x\in D(K_\p)$, let $\mathcal F$ be a lisse sheaf of $\Lambda_n$-modules on $\SSS_{K_\p}$, $T=\mathcal F_{\bar x}$, and $\mathcal G'\subset\mathcal G$ locally constant subsheaves of the analytification of $\mathcal F$ restricted to $D_{\C_3}$.  Then $\mathcal G_{\bar x}$ and $\mathcal G'_{\bar x}$ are $\Pi_D(F_{\bar x})$-stable submodules of $T$, and if $\mathcal G/\mathcal G'$ is constant then $\Pi_D(F_{\bar x})$ acts trivially on $\mathcal G_{\bar x}/\mathcal G'_{\bar x}$.  Hence, if $\mathcal F|_{D_{\C_3}}$ is unipotent of length $\le k$, then $(\gamma_1-1)\cdots(\gamma_k-1)T=0$ for all $\gamma_1,\dots,\gamma_k\in\Pi_D(F_{\bar x})$.
\end{lemma}

\begin{proof}
Choose $N$ such that $\mathcal F$ becomes constant on the connected scheme $Y_N$ (the $Y_N$ are cofinal among finite étale covers), a point $y\in F_{\bar x}(Y_N)$, and let $C=c(y)$.  For $y'\in F_{\bar x}(Y_N)$ the stalk of the pull-back of $\mathcal F$ at $y'$ is $T$; for a section $f$ we write $f(y')\in T$ for its value there.  A section $f$ of $\mathcal F$ over the connected space $C$ is the restriction of a section over $Y_N$ (the pull-back of $\mathcal F$ to $Y_N$ is the constant sheaf $T$, and $Y_N$ and $C$ are connected, so restriction from $Y_N$ to $C$ is the identity of $T$), that is, of a morphism $\varphi\colon Y_N\to\mathcal E$ to the finite étale cover $\mathcal E$ of $\SSS_{K_\p}$ that represents $\mathcal F$; so $f(y')=F_{\bar x}(\varphi)(y')$, and naturality of $\gamma\in\pi_1(\bar x)$ gives $f(\gamma y)=\gamma f(y)$ whenever $\gamma y\in C$, in particular for $\gamma\in\Pi_D(F_{\bar x})$.  Now let $\mathcal G$ be a locally constant subsheaf.  On the connected space $C$ it is a locally constant subsheaf of the constant sheaf $\mathcal F|_C$, hence constant (\cref{lem:locconst}~(b)); so every element of $\mathcal G_{\bar x}=\mathcal G_y$ is $f(y)$ for a section $f$ of $\mathcal G$ over $C$, and then $\gamma f(y)=f(\gamma y)\in\mathcal G_{\gamma y}=\mathcal G_{\bar x}$.  So $\mathcal G_{\bar x}$ is $\Pi_D(F_{\bar x})$-stable, and likewise $\mathcal G'_{\bar x}$.  If $\mathcal G/\mathcal G'$ is constant, every element $q$ of its stalk at $\bar x$ is the value of a section over $D_{\C_3}$.  On $C$ this section lifts to a section $f$ of $\mathcal G$ (both $\mathcal G|_C$ and $(\mathcal G/\mathcal G')|_C$ are constant on the connected space $C$), and the images of $f(y)$ and of $f(\gamma y)=\gamma f(y)$ in $(\mathcal G/\mathcal G')_{\bar x}$ are both $q$.  So $\gamma$ acts trivially on $\mathcal G_{\bar x}/\mathcal G'_{\bar x}$.  The last assertion follows by applying this to the filtration.
\end{proof}

\begin{corollary}\label{cor:unipotent-group}
For $x\in D(K_\p)$ and $\gamma_1,\dots,\gamma_4\in\Pi_D(F_{\bar x})$, $(\gamma_1-1)\cdots(\gamma_4-1)$ is zero~on~$\VV_{\bar x}$.
\end{corollary}

\begin{proof}
By \cref{prop:unipotent} with $k=\C_3$ and \cref{lem:dictionary}, the product kills $\VV_{n,\bar x}$ for every $n$, hence $\varprojlim_n\VV_{n,\bar x}$ and $\VV_{\bar x}=(\varprojlim_n\VV_{n,\bar x})\otimes_{\OO_E}\Ql$ (\cref{lem:integral}~(b)).
\end{proof}

\emph{$\Pi_D$ and fundamental groups of the disc.}  Let $x\in D(K_\p)$.  The finite étale covers of the connected analytic space $D_{\C_3}$ have a profinite fundamental group $\pi_1^{\mathrm{alg}}(D_{\C_3},\bar x)$.  De Jong's étale fundamental group $\pi_1(D_{\C_3},\bar x)$ classifies a larger class of covers and maps to it with dense image \cite[\S2, Theorem~2.10]{deJong95}.  Pulling finite étale covers of $\SSS_{K_\p}$ back to $D_{\C_3}$ gives a homomorphism from $\pi_1^{\mathrm{alg}}(D_{\C_3},\bar x)$ to $\pi_1(\bar x)$, and its image is $\Pi_D(F_{\bar x})$.  Indeed, an automorphism of a fiber functor preserves the fiber of each connected component of a cover.  So the image preserves $c$, and hence lies in $\Pi_D(F_{\bar x})$ by ($\ast$) and ($\ast\ast$) in the proof of \cref{lem:paths}.  Conversely, $\pi_1^{\mathrm{alg}}(D_{\C_3},\bar x)$ acts transitively on the fiber of each connected cover \cite[Theorem~2.10~(i)]{deJong95}, so for every $N$ and $y\in F_{\bar x}(Y_N)$ the orbit of $y$ under the image is $\{y'\in F_{\bar x}(Y_N):c(y')=c(y)\}$, which contains $\gamma y$ for every $\gamma\in\Pi_D(F_{\bar x})$.  An element of $\pi_1(\bar x)$ commutes with $G_N$, so it is determined on $F_{\bar x}(Y_N)$ by the image of $y$; hence, for each $N$, $\gamma$ agrees on $F_{\bar x}(Y_N)$ with some element of the image; as the image is compact, hence closed, $\gamma$ lies in it.  So $\Pi_D(F_{\bar x})$ is also the closure of the image of $\pi_1(D_{\C_3},\bar x)$.  \Cref{lem:dictionary} is then the case we need of the correspondence between locally constant sheaves of finite sets on $D_{\C_3}$ and finite sets with a continuous action of $\pi_1^{\mathrm{alg}}(D_{\C_3},\bar x)$, a correspondence that follows from \cite[Lemma~2.3, Theorem~2.10]{deJong95}.  By contrast, we know of no published form of \cref{lem:paths}.  Finally, $\Pi_D$ is not generated by conjugates of the inertia group at $s=0$, which act trivially on the fibers of the covers that are étale over $s=0$.  For an integer $j>d-1/2$, the cover $w^{3^j}=1-s$ of $\SSS_{K_\p}$ is étale over $s=0$, but it has no section over $D_{\C_3}$: a section would extend over $s=0$ and be a root of unity times the binomial series of $(1-s)^{1/3^j}$, which converges only on $v_3(s)>j+1/2$ (as in the proof of \cref{lem:radius}).  So $\Pi_D(F_{\bar x})$ fixes no point of the fiber of this cover at $\bar x$.

\begin{lemma}[paths inside $D$]\label{lem:paths}
Let $F,F'$ be fiber functors of the two kinds above.
\begin{enumerate}[(a)]
\item There is an isomorphism of fiber functors $\delta\colon F\Rightarrow F'$ with $c\circ\delta=c$ on every $F(Y_N)$.  For every such $\delta$, $\delta^{-1}\Pi_D(F')\delta=\Pi_D(F)$.
\item For every $\sigma\in G_{K_\p}$, $s_F(\sigma)$ normalizes $\Pi_D(F)$, and $\delta^{-1}s_{F'}(\sigma)\delta\in\Pi_D(F)\,s_F(\sigma)$.
\item If $F'=F_{\vec t}$, then $\delta^{-1}I_0\,\delta\subset\Pi_D(F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first describe $\pi_1^{\mathrm{geo}}$ through the covers $\SSS_L=\SSS\otimes_{K_\p}L$, $L/K_\p$ finite Galois.  Such a cover is connected and Galois over $\SSS_{K_\p}$ with group $\mathrm{Gal}(L/K_\p)$, so it is one of the $Y_N$.  For both kinds of $F$, $F(\SSS_L)=\mathrm{Hom}_{K_\p}(L,\overline K_\p)$ (for $F_{\vec t}$, $\mathrm{Hom}_{K_\p}(L,\Omega)=\mathrm{Hom}_{K_\p}(L,\overline K_\p)$, because $\overline K_\p$ is algebraically closed in each field $\overline K_\p((s^{1/e}))$), and $s_F(\sigma)$ acts on it by $\tau\mapsto\sigma\circ\tau$.  The projection $\pi_1(F)\to G_{K_\p}$ of \cite[Exposé~IX, Théorème~6.1]{SGA1} is induced by $\SSS_{K_\p}\to\mathrm{Spec}\,K_\p$, that is, by the action of $\pi_1(F)$ on the sets $F(\SSS_L)$; so
\begin{equation*}
\text{($\ast$)}\qquad \gamma\in\pi_1(F)\ \text{lies in}\ \pi_1^{\mathrm{geo}}(F)\iff\gamma\ \text{acts trivially on every}\ F(\SSS_L).
\end{equation*}
Moreover $L\otimes_{K_\p}\C_3=\prod_\tau\C_3$, the product over $\tau\in\mathrm{Hom}_{K_\p}(L,\overline K_\p)$, so the preimage of $D_{\C_3}$ in $(\SSS_L\otimes_{K_\p}\C_3)^{\mathrm{an}}$ is the disjoint union of copies $D_\tau$ of $D_{\C_3}$, and $c(\tau)=D_\tau$ for $\tau\in F(\SSS_L)$: for $F=F_{\bar x}$ the point $(x,\tau)$ lies in $D_\tau$; for $F=F_{\vec t}$, the normalization of $\PP^1_{K_\p}$ in $\SSS_L$ is $\PP^1_L$, and $\mathrm{sp}(\tau)$ is the point $0$ of the copy of $\PP^1_{\C_3}$ indexed by $\tau$, whose punctured neighborhoods lie in $D_\tau$.  In particular
\begin{equation*}
\text{($\ast\ast$)}\qquad c\ \text{is injective on}\ F(\SSS_L).
\end{equation*}
Together, ($\ast$) and ($\ast\ast$) show that an element $\gamma\in\pi_1(F)$ with $c(\gamma y)=c(y)$ for every $N$ and every $y\in F(Y_N)$ fixes every $F(\SSS_L)$ pointwise, so it is geometric and lies in $\Pi_D(F)$; this is how the two sections are compared in (b).
(a) Fix compatible points $y_N\in F(Y_N)$.  An isomorphism $\delta$ is the same as a compatible family of points $y'_N\in F'(Y_N)$, with $\delta(gy_N)=gy'_N$ \cite[Exposé~V, \S\S4--7]{SGA1}; since $c$ is $G_N$-equivariant, $c\circ\delta=c$ means $c(y'_N)=c(y_N)$ for all $N$.  The set $P_N$ of $y'\in F'(Y_N)$ with $c(y')=c(y_N)$ is finite and nonempty: for $F'=F_{\bar x'}$ because the component $c(y_N)$ maps onto $D_{\C_3}\ni x'$ (\cref{lem:components}~(a)); for $F'=F_{\vec t}$ because $c(y_N)=c_N(z)$ for some $z$ above $0$ (\cref{lem:components}~(b)), and some $y'\in F_{\vec t}(Y_N)$ has $\mathrm{sp}(y')=z$ (embed the completion of the function field of $\bar Y_N\otimes\overline K_\p$ at $z$, a field $\overline K_\p((u))$ with $u^e\in s\cdot\overline K_\p[[u]]^\times$, into $\Omega$ over $\overline K_\p((s))$).  For $N'\subset N$ the map $Y_{N'}\to Y_N$ carries $P_{N'}$ into $P_N$, as it carries components into components and commutes with $\mathrm{sp}$.  So $\varprojlim P_N\ne\emptyset$, which gives $\delta$.  For the second assertion: by $c\circ\delta=c$ and the bijectivity of $\delta$ on each $F(Y_N)$, $\gamma'\in\pi_1(F')$ preserves $c$ if and only if $\delta^{-1}\gamma'\delta$ does, and by ($\ast$) $\gamma'\in\pi_1^{\mathrm{geo}}(F')$ if and only if $\delta^{-1}\gamma'\delta\in\pi_1^{\mathrm{geo}}(F)$.
(b) For $\gamma\in\Pi_D(F)$ and $y\in F(Y_N)$, by \eqref{eq:c-sigma}, $c(s_F(\sigma)\gamma s_F(\sigma)^{-1}y)=\tilde\sigma\,c(\gamma s_F(\sigma)^{-1}y)=\tilde\sigma\,c(s_F(\sigma)^{-1}y)=c(y)$; and $s_F(\sigma)\gamma s_F(\sigma)^{-1}$ lies in the normal subgroup $\pi_1^{\mathrm{geo}}(F)$.  So $s_F(\sigma)$ normalizes $\Pi_D(F)$.  Next let $h=\delta^{-1}s_{F'}(\sigma)\delta\,s_F(\sigma)^{-1}\in\pi_1(F)$.  For every $N$ and $y\in F(Y_N)$, using $c\circ\delta^{-1}=c$ on $F'(Y_N)$, then \eqref{eq:c-sigma} for $F'$, then $c\circ\delta=c$, then \eqref{eq:c-sigma} for $F$,
\[
c(hy)=c\big(s_{F'}(\sigma)\,\delta s_F(\sigma)^{-1}y\big)=\tilde\sigma\,c\big(\delta s_F(\sigma)^{-1}y\big)=\tilde\sigma\,c\big(s_F(\sigma)^{-1}y\big)=c(y).
\]
For $y\in F(\SSS_L)$ this gives $hy=y$ by ($\ast\ast$).  So $h$ acts trivially on every $F(\SSS_L)$, hence $h\in\pi_1^{\mathrm{geo}}(F)$ by ($\ast$), and $h\in\Pi_D(F)$.
(c) This follows from $I_0\subset\Pi_D(F_{\vec t})$ and (a).
\end{proof}

\needspace{5\baselineskip}\begin{proposition}\label{prop:descent}
Let $x\in D(K_\p)$, write $V=\VV_{\bar x}$ and $\Pi_D=\Pi_D(F_{\bar x})$, and for a subspace $W\subset V$ let $IW$ be the span of the $(\gamma-1)w$ with $\gamma\in\Pi_D$ and $w\in W$; put $I^0V=V$ and $I^{j+1}V=I(I^jV)$.
\begin{enumerate}[(a)]
\item $V\supsetneq IV\supsetneq I^2V\supsetneq I^3V=0$, the quotients are lines, and $I^2V=V^{\Pi_D}$.
\item The $I^jV$ are stable under $s_x(G_{K_\p})$, which acts on $I^2V$, $IV/I^2V$ and $V/IV$ by characters $\beta_1$, $\beta_1\varepsilon_\ell^{-1}$ and $\beta_1\varepsilon_\ell^{-2}$.  So the semisimplification of $\VV_x$ as a $G_{K_\p}$-representation is $\beta_1\oplus\beta_1\varepsilon_\ell^{-1}\oplus\beta_1\varepsilon_\ell^{-2}$.
\item The character $\beta_1$ of $G_{K_\p}$ does not depend on $x\in D(K_\p)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{cor:unipotent-group}, $I^4V=0$; hence $IW\ne W$ for every nonzero $\Pi_D$-stable subspace $W$, and the chain $I^jV$ decreases strictly until it reaches $0$.  Let $\delta\colon F_{\bar x}\Rightarrow F_{\vec t}$ be as in \cref{lem:paths} and $\gamma'=\delta^{-1}\theta_0\delta$ for a topological generator $\theta_0$ of $I_0$.  Then $\gamma'\in\Pi_D$, and through $\delta$ it acts on $V$ as $\gamma_0$ acts on $\VV_{\vec t}$: a single unipotent Jordan block of length $3$ (\cref{prop:geometry}~(c)).  So $0\ne(\gamma'-1)^2V\subset I^2V$, and as $\dim V=3$ the dimensions are $3,2,1,0$.  Finally $I^2V\subset V^{\Pi_D}\subset\ker(\gamma'-1)$, and the last space is a line.
(b) By \cref{lem:paths}~(b), $s_x(\sigma)$ normalizes $\Pi_D$, so $s_x(\sigma)I^jV=I^jV$ by induction on $j$, as $g(\gamma-1)w=(g\gamma g^{-1}-1)gw$ for $g=s_x(\sigma)$.  Let $b_j(\sigma)$ be the scalar by which $s_x(\sigma)$ acts on the line $\mathrm{gr}^j=I^jV/I^{j+1}V$; on $\mathrm{gr}^j$ the group $\Pi_D$ acts trivially.  By \cref{lem:paths}~(b),~(c), $\delta^{-1}s_{\vec t}(\sigma)\delta=h\,s_x(\sigma)$ with $h\in\Pi_D$, and applying the isomorphism $g\mapsto\delta^{-1}g\delta$ from $\pi_1(F_{\vec t})$ onto $\pi_1(F_{\bar x})$ to the relation $s_{\vec t}(\sigma)\,\theta_0\,s_{\vec t}(\sigma)^{-1}=\theta_0^{\chi_{\mathrm{cyc}}(\sigma)}$ (from the description of $F_{\vec t}$), with $\delta^{-1}\theta_0\delta=\gamma'$, gives $(hs_x(\sigma))\gamma'(hs_x(\sigma))^{-1}=\gamma'^{\chi_{\mathrm{cyc}}(\sigma)}$.  The image of $I_0$ in $\mathrm{GL}(V)$ is topologically generated by the unipotent element $\gamma'$, so it is the group $\{\exp(aN):a\in\Z_\ell\}$, $N=\log\gamma'$, through which $I_0\isom\hat\Z(1)$ acts via its quotient $\Z_\ell(1)$; hence $\gamma'^{\chi_{\mathrm{cyc}}(\sigma)}=\exp(\varepsilon_\ell(\sigma)N)=1+\varepsilon_\ell(\sigma){(\gamma'-1)}+{(\gamma'-1)^2}(\cdots)$.  The map $\mathrm{gr}^j\to\mathrm{gr}^{j+1}$ induced by $\gamma'-1$ is nonzero for $j=0,1$, since the composite of the two is induced by $(\gamma'-1)^2$, which is nonzero on $V$ and kills $IV$.  Comparing the maps $\mathrm{gr}^j\to\mathrm{gr}^{j+1}$ induced by both sides of $(hs_x(\sigma))(\gamma'-1)(hs_x(\sigma))^{-1}=\gamma'^{\chi_{\mathrm{cyc}}(\sigma)}-1$, on which $h$ acts trivially, gives $b_{j+1}(\sigma)b_j(\sigma)^{-1}=\varepsilon_\ell(\sigma)$.  With $\beta_1=b_2$ this is (b).
(c) Let $x'\in D(K_\p)$ and $\delta\colon F_{\bar x}\Rightarrow F_{\bar x'}$ as in \cref{lem:paths}.  Then $\delta^{-1}$ carries $\VV_{\bar x'}^{\Pi_D(F_{\bar x'})}$ onto $V^{\Pi_D}$ and $s_{x'}(\sigma)$ to $h\,s_x(\sigma)$ with $h\in\Pi_D$, which acts on $V^{\Pi_D}$ as $s_x(\sigma)$ does.
\end{proof}

Since $\varepsilon_\ell$ is unramified at $\p$, $I_\p$ acts on the semisimplification of $\VV_{s_0}$ through the single character $\beta_1|_{I_\p}$, for every $s_0\in K_\p^\times$ with $v_3(s_0)>15/2$.  \Cref{thm:inertia3} is therefore equivalent to $\beta_1=1$.

\subsection{The limit at \texorpdfstring{$s=0$}{s=0}}\label{sec:limit}
Let $\VV_{\vec t}$ be the fiber of $\VV$ at the tangential base point $\vec t=\partial/\partial s$ at $s=0$, defined over $K$ \cite[\S15]{Deligne89}, with its actions of $G_K$ and of the local inertia group $I_0\isom\hat\Z(1)$ at $0$, through the local monodromy $\gamma_0$.  Let $\beta^{\lim}\colon G_K\to\Ql^\times$ be the character by which $G_K$ acts on the line $\VV_{\vec t}^{I_0}=\ker(\gamma_0-1)$.

\needspace{4\baselineskip}\begin{lemma}\label{lem:beta-lim}
The character $\beta^{\lim}$ has the following properties.
\begin{enumerate}[(a)]
\item $\beta_1=\beta^{\lim}|_{G_{K_\p}}$.
\item For every prime $\q\nmid3\ell$ of $K$, $\beta^{\lim}$ is unramified at $\q$ and $\beta^{\lim}(\Frob_\q)=\alpha_0(\q)$, the eigenvalue of $\Frob_\q$ on the stalk at $0$ of $j_*\VV$ over $\Fbar_q$.
\item $\alpha_0(\q)$ is the unique root of weight $0$ of the polynomial $\Omega_\q(T)$ of \cref{prop:frob7}, and $\alpha_0(\q)\in\mu_6$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x\in D(K_\p)$, $\Pi_D=\Pi_D(F_{\bar x})$, and $\delta\colon F_{\bar x}\Rightarrow F_{\vec t}$ as in \cref{lem:paths}.  By \cref{lem:paths}~(c), $\delta^{-1}I_0\delta\subset\Pi_D$, so $\delta^{-1}(\VV_{\vec t}^{I_0})=\VV_{\bar x}^{\delta^{-1}I_0\delta}$ contains $\VV_{\bar x}^{\Pi_D}$.  Both are lines (a single Jordan block, and \cref{prop:descent}~(a)), so they are equal.  For $\sigma\in G_{K_\p}$, $\beta^{\lim}(\sigma)$ is the scalar by which $s_{\vec t}(\sigma)$ acts on $\VV_{\vec t}^{I_0}$, that is, by which $\delta^{-1}s_{\vec t}(\sigma)\delta=h\,s_x(\sigma)$, with $h\in\Pi_D$ (\cref{lem:paths}~(b)), acts on $\VV_{\bar x}^{\Pi_D}$.  As $h$ acts trivially on $\VV_{\bar x}^{\Pi_D}$, this scalar is $\beta_1(\sigma)$.

(b) The geometric point $\mathrm{Spec}\,\Omega_K$ at which $\VV_{\vec t}$ is the fiber (\cref{sec:descent}) lies over $\mathrm{Spec}\,\Kbar\{s\}[1/s]$, where $\Kbar\{s\}\subset\Kbar[[s]]$ is the strict henselization of $\PP^1_K$ at $0$.  The fundamental group of $\mathrm{Spec}\,\Kbar\{s\}[1/s]$ is $I_0$, and $G_K$ acts on $\Kbar\{s\}$ and on $\Omega_K$ through the coefficients; so $\VV_{\vec t}^{I_0}=\Gamma(\mathrm{Spec}\,\Kbar\{s\}[1/s],\VV)$ is the stalk at $0$ of $j_*\VV$ over $\Kbar$, with its natural action of $G_K$.  Let $R\subset\Kbar$ be the valuation ring, for the place of $\Kbar$ that defines $G_{K_\q}$, of the field fixed by $I_\q$, a strict henselization of $\OO$ at $\q$; let $A$ be the henselization of $R[s]$ at $(\mathfrak m_R,s)$, a strict henselization of $\PP^1_{\OO[1/3\ell]}$ at the point $s=0$ of the fiber at $\q$; and let $U_A=\mathrm{Spec}\,A[1/s]$.  The group $G_{K_\q}$ acts on $A$ through its action on $R$, and $I_\q$ acts trivially.  By Abhyankar's lemma \cite[Exposé~XIII, Proposition~5.2 and Corollary~5.3]{SGA1}, applied to the regular strictly local scheme $\mathrm{Spec}\,A$ and the divisor $s=0$ (the tameness it assumes at the generic point of this divisor holds because the residue field there has characteristic $0$), every finite étale cover of $U_A$ becomes trivial over $A[s^{1/n}]$ for some $n$ prime to $q$.  So $\pi_1(U_A)\isom\varprojlim_{(n,q)=1}\mu_n$, and both $I_0$, through the strict localization of $\mathrm{Spec}\,A$ at the generic point of $s=0$, and the inertia group at $0$ of $\PP^1_{\Fbar_q}$, through the special fiber, map onto it.  As $\VV$ is lisse on $\SSS$ over $\OO[1/3\ell]$ (\cref{prop:compactification}), restriction gives $G_{K_\q}$-equivariant isomorphisms from $\Gamma(U_A,\VV)$ onto the stalks at $0$ of $j_*\VV$ over $\Kbar$ and over $\Fbar_q$, where $G_{K_\q}$ acts on the latter through $\Gal(\Fbar_q/\F_q)$.  Hence $I_\q$ acts trivially on $\VV_{\vec t}^{I_0}$, and $\Frob_\q$ acts on it as on the stalk at $0$ of $j_*\VV$ over $\Fbar_q$.

(c) Over $\Fbar_q$, $j_*\VV$ is irreducible on $\PP^1$ with stalks of dimensions $1,2,0$ at $0,1,\infty$ (\cref{prop:geometry}).  Its Euler characteristic is $3\cdot(-1)+1+2+0=0$, and $H^0$ and $H^2$ vanish, so $H^*(\PP^1,j_*\VV)=0$ and the sequence $0\to j_!\VV\to j_*\VV\to\bigoplus_x(j_*\VV)_x\to0$ gives $H^1_c(\SSS,\VV)\isom(j_*\VV)_0\oplus(j_*\VV)_1$.  By Deligne's theory of weights \cite[1.8.4]{DeligneWeilII}, since $\VV$ is pure of weight $2$ and $\gamma_0$ has a single Jordan block of length three, $(j_*\VV)_0$ is pure of weight $0$; and $(j_*\VV)_1$, the invariants of a monodromy of finite order, is pure of weight $2$.  So $\alpha_0(\q)$ is the unique root of $\Omega_\q$ of weight $0$, that is, of absolute value $1$ in every complex embedding.  The coefficients of $\Omega_\q$ lie in $K$ (\cref{lem:traces-in-K} and Newton's identities), and the roots of weight $0$ are permuted by $G_K$, so $\alpha_0(\q)\in K$.  It is an algebraic integer, being an eigenvalue of Frobenius on $H^1_c(\SSS,\VV)$, which is the $\chi^m$-part of $H^3_c$ of the variety $X$ over $\F_q$ \cite[Exposé~XXI, 5.5.3]{SGA7II}.  An algebraic integer of $K$ all of whose conjugates have absolute value $1$ is a root of unity, so $\alpha_0(\q)\in\mu_6$.
\end{proof}

\begin{proposition}\label{prop:limit-trivial}
The character $\beta^{\lim}$ is trivial.  Hence $\beta_1=1$, and \cref{thm:inertia3} holds.
\end{proposition}

\begin{proof}
By \cref{lem:beta-lim}~(b)--(c), $\beta^{\lim}(\Frob_\q)\in\mu_6$ for a set of primes $\q$ of density one, so $(\beta^{\lim})^6=1$ by the Chebotarev density theorem.  The values $\alpha_0(\q)$ do not depend on $\ell$ (they are determined by the traces of \cref{lem:traces-in-K}), so for two primes $\ell,\ell'$ the characters $\beta^{\lim}_\ell$ and $\beta^{\lim}_{\ell'}$, both of finite order, agree on almost all Frobenius elements and are equal.  Hence $\beta^{\lim}$ is unramified outside $\p$.  The Galois group of the maximal abelian extension of $K$ unramified outside $\p$ is the inverse limit of the ray class groups $\Cl_{\p^k}(K)$, which have order $3^{k-2}$ for $k\ge2$ (the class number is one, $|(\OO/\p^k)^\times|=2\cdot3^{k-1}$, and $\mu_6$ injects); so it is a pro-$3$ group, and $\beta^{\lim}$ has order dividing $3$.  A cubic character of $K_\p^\times$ is trivial on $1+\p^4$, because the binomial series of $(1+x)^{1/3}$ converges for $v_3(x)>3/2$, that is for $x\in\p^4$.  So $\beta^{\lim}$ factors through $\Cl_{\p^4}(K)\isom(\Z/3)^2$.  This group is generated by the classes of $\lp$ and $\lpb$ (\cref{app:computations}, item~C3).  If $\ell\ne7$, then $\lp,\lpb\nmid3\ell$, and \cref{lem:beta-lim}~(b),~(c) and \cref{prop:frob7}~(b) give $\beta^{\lim}(\Frob_\lp)=\alpha_0(\lp)=1$ and $\beta^{\lim}(\Frob_\lpb)=\alpha_0(\lpb)=1$, so $\beta^{\lim}=1$.  If $\ell=7$, then $\beta^{\lim}_7=\beta^{\lim}_5$, as shown above, and $\beta^{\lim}_5=1$ by the case $\ell=5$.  Then $\beta_1=1$ by \cref{lem:beta-lim}~(a).  Finally, given $s_0\in K_\p^\times$ with $v_3(s_0)>15/2$, choose $d$ with $15/2<d<v_3(s_0)$; then $s_0\in D(K_\p)$, and \cref{prop:descent}~(b) with $\beta_1=1$ is \cref{thm:inertia3}.
\end{proof}

\begin{remark}[the radius]\label{rem:radius}
We do not know whether $15/2$ is optimal, but it is the natural constant for this argument. The holomorphic solution at $s=0$ of the hypergeometric differential equation underlying $\VV$ is ${}_3F_2(a_0,a_1,a_2;1,1;s)$ with $\{a_0,a_1,a_2\}=\{1/9,4/9,7/9\}$ or $\{2/9,5/9,8/9\}$ (see the proof of \cref{prop:geometry}). Its $n$th coefficient $\prod_j\big((a_j)_n/n!\big)$ is, up to sign, the product of the three binomial coefficients $\binom{-a_j}{n}$, each of the kind in \cref{lem:radius}; so its $3$-adic valuation is $-(15n-3s_3(n))/2$, and the series converges exactly on $v_3(s)>15/2$. The same argument applied to a convolution of two Kummer sheaves gives, for the Legendre family $y^2=x(x-1)(x-\lambda)$ (two quadratic characters, at the prime $2$, each trivial on $v_2(x)>2$), the disc $v_2(\lambda)>4$, and for the Hesse family $x^3+y^3+z^3=3\mu xyz$ with $s=\mu^{-3}$ (two cubic characters, at the prime $3$, each trivial on $v_3(x)>3/2$), the disc $v_3(s)>3$. Since $v_2(j)=8-2v_2(\lambda)$ and $v_3(j)=3-v_3(s)$ when these valuations are positive, these discs are exactly the parts in $v_2(\lambda)>0$, resp.\ $v_3(s)>0$, of the loci $v(j)<0$ of potentially multiplicative reduction.
\end{remark}

\begin{remark}[a numerical check]\label{rem:inertia3-check}
For $s_0\in\Z\smallsetminus\{0,1\}$ let $L(s)$ be the $L$-function of $\mathrm{Ind}_K^{\Q}\VV_{s_0}$, of degree $6$, with gamma factor $\Gamma_\C(s)^2\Gamma_\C(s-1)$ (\cref{lem:hodge}) and conductor $27\cdot3^{f}N'$, where $f$ is the conductor exponent of $\VV_{s_0}$ at $\p$ and $N'$, prime to $3$, is the product of $\Nm\q^2$ over the primes $\q\nmid3$ of $K$ dividing $s_0$ and of $\Nm\q$ over those dividing $s_0-1$ to a power prime to $3$ (\cref{prop:geometry}~(c) and the proof of \cref{lem:tame}). Assume that $\Lambda(s)=\pm\Lambda(3-s)$ for the completed $L$-function.  We computed the Euler factors at the primes $q\le X$ other than $3$, taking at the primes dividing $s_0(s_0-1)$ the factors given by specialization, and tested the functional equation numerically, with both signs: for $f\le2$, with a list of candidate Euler factors at $3$ that contains every factor allowed by \cref{thm:inertia3}, and, at the points outside the disc, also for larger $f$.  The Supplement, item~S25, gives the details.  For the choice of $f$, Euler factor at $3$ and sign in the table, the functional equation holds to within about $2^{-66}\approx10^{-20}$; every other choice tested misses it by at least $2^{-17}\approx10^{-5}$.
\begin{center}\small
\begin{tabular}{@{}lccl@{}}
\toprule
$s_0$ & $v_3(s_0)$ & $X$ & local data at $\p$ singled out \\
\midrule
$3^8$, $3^{10}$ & $8$, $10$ & $5\cdot10^5$, $5.2\cdot10^5$ & $f=2$, Euler factor $1-3^{-s}$, sign $+1$\\
$9$ & $2$ & $5\cdot10^5$ & $f=14$, Euler factor $1$, sign $+1$\\
$-27$ & $3$ & $10^5$ & $f=6$, Euler factor $1$, sign $+1$\\
$-2\cdot3^7$ & $7$ & $3\cdot10^5$ & $f=4$, Euler factor $1$, sign $+1$\\
$-9,\ 27,\ 81,\ 243,\ 729$ & $2$--$6$ & $10^5$ & none with $f\le2$ (nor with the larger $f$ tested)\\
\bottomrule
\end{tabular}
\end{center}
\medskip
Unipotent inertia forces $f\le2$ (the Swan conductor vanishes and there are nonzero invariants). So at $s_0=3^8$ and $3^{10}$ the data agree with \cref{thm:inertia3}, and the factor $1-3^{-s}$ suggests moreover that the monodromy operator is a single Jordan block.  At the point $s_0=9$ of the Catalan solution, at $s_0=-27$, and at $s_0=-2\cdot3^7$ (where $v_3(s_0)=7$, just outside the disc), the data indicate that inertia does not act unipotently. These computations are numerical and conditional on the functional equation and on the Euler factors at the primes dividing $s_0(s_0-1)$.
\end{remark}

\needspace{5\baselineskip}\begin{remark}\label{rem:legendre-limit}
The arithmetic input at the primes above $7$ in the proof of \cref{prop:limit-trivial} cannot be replaced by geometry.  For the Legendre family $y^2=x(x-1)(x-\lambda)$ the character on the invariant line of the limit at $\lambda=0$ is the quadratic character of $-1$, which is nontrivial.  The analogous character for a twist of a family is changed by the twist, and only an arithmetic computation, here the one at the primes above $7$, decides it.
\end{remark}

\section{The Frey representation of a solution}\label{sec:frey}

Parts~II and~III use the local properties of the Frey representation of a solution and its Frobenius data at the primes above $7$ (\cref{prop:local}), together with its irreducibility (\cref{sec:irreducibility}).

\subsection{Inputs from Kraus}
Kraus \cite[\S6]{Kraus98} writes a solution with the even variable first and normalizes its sign.  His results for $p\ge17$ assume that $E_{a,b}$ is modular, which is now known \cite{BCDT01}; his note added in proof observes that it follows from the work of Conrad, Diamond and Taylor.  We only need the following consequences, which do not depend on the normalization.

\begin{proposition}\label{prop:kraus}
Let $p\ge17$ be prime and let $(a,b,c)$ be a solution of $x^3+y^3=z^p$ in coprime nonzero integers.  Then
\begin{enumerate}[(a)]
\item $3\mid c$;
\item $p\nmid c$;
\item $7\nmid abc$;
\item exactly one of $a,b$ is even.
\end{enumerate}
\end{proposition}

\begin{proof}
Replacing $(a,b,c)$ by $(b,a,c)$ or by $(-a,-b,-c)$ we may assume that we are in Kraus's normalization.  Then (a) and (d) are part of \cite[Théorème~6.1]{Kraus98} and (b) is \cite[Lemme~6.4]{Kraus98}.  For (c), \cite[Proposition~6.3~(ii)]{Kraus98} gives $\rhob_{E_{a,b},p}\isom\rhob_{W,p}$, where $W\colon Y^2=X^3+6X-7$ has good reduction at $7$ with $a_7(W)=0$ (it reduces to $Y^2=X^3-X$, and $7\equiv3\pmod 4$).  The discriminant of $E_{a,b}$ is $-432c^{2p}$ and $c_4(E_{a,b})=-144ab$, where $ab$ is prime to $c$.  If $7\mid c$, then $E_{a,b}$ has multiplicative reduction at $7$ and the congruence forces $a_7(W)\equiv\pm(7+1)\pmod p$, that is $p\mid 8$.  If $7\mid ab$, then $7\nmid c$, $E_{a,b}$ has good reduction at $7$, and modulo $7$ it is $Y^2=X^3\pm(\text{a unit})^3$, a quadratic twist of $y^2=x^3+1$, which has $a_7=-4$; the congruence then gives $0\equiv\pm4\pmod p$.  Both are impossible for $p\ge17$.
\end{proof}

\subsection{The parameter}
Let $p\ge 17$ and let $(a,b,c)$ be a solution in coprime nonzero integers.  As $a,b$ are coprime, $p\nmid a$ or $p\nmid b$.  Choose $(u,w)\in\{(a,b),(b,a)\}$ with $p\nmid u$ (when both choices are possible, nothing depends on which is made; see \cref{rem:normalisation}), and put
\[
s_0=\frac{c^p}{u^3}=1+\Big(\frac wu\Big)^3\in\Q\smallsetminus\{0,1\}.
\]

\needspace{4\baselineskip}\begin{lemma}\label{lem:s0}
We have $v_3(s_0)=p\,v_3(c)\ge p$, and $s_0\equiv2\pmod 7$ (in $\Z_{(7)}$).
\end{lemma}

\begin{proof}
By \cref{prop:kraus}~(a), $3\mid c$, and $3\nmid u$ by coprimality.  By \cref{prop:kraus}~(c), $u,w,c$ are prime to $7$; the cube of a unit modulo $7$ is $\pm1$, and $(w/u)^3\equiv-1$ would give $7\mid c$; so $(w/u)^3\equiv1$ and $s_0\equiv2\pmod 7$.
\end{proof}

\subsection{Tame specialization}

\begin{lemma}\label{lem:tame}
Let $\q\nmid3\ell$ be a prime of $K$ and $s_0\in K\smallsetminus\{0,1\}$.
\begin{enumerate}[(a)]
\item If $v_\q(s_0)=0$ and $v_\q(s_0-1)=0$, then $\VV_{s_0}$ is unramified at $\q$.
\item If $v_\q(s_0)>0$, then there is a $G_K$-stable lattice in $\VV_{s_0}$ on which $I_\q$ acts through $\sigma\mapsto\gamma_0^{v_\q(s_0)t_\ell(\sigma)}$, where $t_\ell\colon I_\q\to\Z_\ell(1)$ is the $\ell$-adic tame character (\cref{sec:conventions}) and $\gamma_0$ is a unipotent automorphism of the lattice with $(\gamma_0-1)^3=0$.
\item If $v_\q(s_0-1)>0$ and $3\mid v_\q(s_0-1)$, then $I_\q$ acts trivially on $\VV_{s_0}$.
\item If $s_0=z_0/u^3$ with $z_0,u\in\OO$, $\q\mid u$ and $\q\nmid z_0$, then $I_\q$ acts on $\VV_{s_0}$ by the scalar character $\kappa_u^{\ninf}|_{I_\q}$.
\end{enumerate}
\end{lemma}

\begin{proof}
$\VV$ is lisse on $\SSS$ over $\OO[1/3\ell]$ and tamely ramified along $0,1,\infty$ (\cref{prop:geometry,prop:compactification}); fix a lattice $\VV^\circ$.  In (a) the point $s_0$ extends to a point of $\SSS$ over the local ring at $\q$, so $\VV_{s_0}$ is unramified.  Otherwise $s_0$ reduces modulo $\q$ to one of the points $0,1,\infty$; let $z$ be the local coordinate $s$, $s-1$ or $1/s$ there.  By Abhyankar's lemma \cite[Exposé~XIII, 5.3]{SGA1}, étale locally near that point a finite étale cover of $\SSS$ trivializing $\VV^\circ/\ell^n$ is a disjoint union of Kummer covers, each obtained by extracting an $i$th root of $z$ times a unit, with $i$ prime to the residue characteristic.  Pulling back along $s_0$ shows that $I_\q$ acts on $\VV^\circ_{s_0}$ through the composite of the tame Kummer map $\sigma\mapsto(\sigma(z(s_0)^{1/i})/z(s_0)^{1/i})_i\in\hat\Z'(1)$ with the local monodromy of $\VV^\circ$ at that point, since the value of the unit at $s_0$ contributes nothing on inertia.  Now use \cref{prop:geometry}~(c).  In (b) the point is $0$ and the monodromy is the unipotent $\gamma_0$ on $\VV^\circ$, with $(\gamma_0-1)^3=0$ (one Jordan block of length three).  In (c) the point is $1$ and the monodromy factors through $\mu_3$; the image of $\sigma\in I_\q$ in $\mu_3$ is $\sigma((s_0-1)^{1/3})/(s_0-1)^{1/3}$, which is $1$ because $s_0-1$ is a unit times a cube in $K_\q$ and $\q\nmid3$.  In (d) the point is $\infty$ and the monodromy factors through $\mu_9$; the image of $\sigma\in I_\q$ is $\sigma((1/s_0)^{1/9})/(1/s_0)^{1/9}=\sigma(u^{1/3})/u^{1/3}\cdot\sigma(z_0^{-1/9})/z_0^{-1/9}$, and the second factor is $1$ on $I_\q$ since $\q\nmid9z_0$.  So the image is $\kappa_u(\sigma)\in\mu_3$, which acts by the scalar $\iota_\ell(\kappa_u(\sigma))^{\ninf}$ (\cref{prop:geometry}).
\end{proof}

\subsection{The Frey representation}
Fix a prime $p\ge17$ with $p\equiv1\pmod3$ and a solution, with $u,w,s_0$ as above.  Take $\ell=p$.

\begin{definition}\label{def:frey}
The \emph{Frey representation} of the solution is
\[
\rho=\VV_{s_0}\otimes\kappa_u^{-\ninf}\colon G_K\to\GL_3(\overline\Q_p),
\]
where $\ninf\in\{1,2\}$ is as in \cref{prop:geometry}, and $\rhob\colon G_K\to\GL_3(\Fbar_p)$ is its reduction (\cref{sec:conventions}).
\end{definition}

\begin{proposition}\label{prop:local}
The representation $\rho$ has the following properties.
\begin{enumerate}[(a)]
\item $\rho$ is unramified at every prime $\q\nmid3pc$.  For every prime $\q\nmid3pcuw$ the characteristic polynomial of $\rho(\Frob_\q)$ has coefficients in $\OO$, so $\rho$ has coefficients in $K$.
\item $\rhob$ is unramified at every prime $\q\nmid3p$.
\item $\rho^\cc\isom\rho^\vee\otimes\varepsilon_p^{-2}$, and hence $\rhob^\cc\isom\rhob^\vee\otimes\epsb^{-2}$.
\item $I_\p$ acts on $\rho$ through $\kappa_u^{-\ninf}|_{I_\p}$ times a unipotent representation, so every constituent of $\rhob|_{I_\p}$ is $\bar\kappa_u^{-\ninf}|_{I_\p}$.
\item $\rho$ is unramified at $\lp$ and $\lpb$, and the characteristic polynomial of $\rho(\Frob_\q)$, $\q\in\{\lp,\lpb\}$, is $P_\q(\xi_\q^{-1}T)$ with $\xi_\q=\kappa_u(\Frob_\q)^{-\ninf}\in\mu_3$ and $P_\q$ as in \cref{prop:frob7}.
\item For each prime $v\mid p$ of $K$, $\rho|_{G_{K_v}}$ is crystalline with Hodge--Tate weights $\{0,1,2\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $\q\nmid 3pcuw$, then $s_0$ and $s_0-1=(w/u)^3$ are $\q$-units, so $\VV_{s_0}$ is unramified at $\q$ by \cref{lem:tame}~(a); if $\q\mid w$, it is unramified at $\q$ by \cref{lem:tame}~(c) ($v_\q(s_0-1)=3v_\q(w)$); if $\q\mid u$, then $I_\q$ acts on $\VV_{s_0}$ by $\kappa_u^{\ninf}$ by \cref{lem:tame}~(d) (with $z_0=c^p$), which the twist cancels.  The character $\kappa_u$ is unramified outside $3u$.  For $\q\nmid3pcuw$ the coefficients lie in $\OO$ by \cref{lem:traces-in-K}, which applies because $s_0$ reduces to a point of $\SSS$ modulo $\q$, and because $\kappa_u$ takes values in $\mu_3\subset\OO^\times$.

(b) By (a) it remains to treat $\q\mid c$, $\q\nmid 3$ (note $p\nmid c$).  By \cref{lem:tame}~(b), on a $G_K$-stable lattice $I_\q$ acts through powers of $\gamma_0^{p\,v_\q(c)}$, since $v_\q(s_0)=p\,v_\q(c)$ and $\kappa_u$ is unramified at $\q$.  As $(\gamma_0-1)^3=0$ and $p\ge3$, $\gamma_0^p=1+p(\gamma_0-1)+\binom p2(\gamma_0-1)^2\equiv1\pmod p$; so $I_\q$ acts trivially on the reduction of this lattice, hence on $\rhob$.

(c) By \cref{lem:duality} (as $s_0\in\Q$), $\VV_{s_0}^\cc\isom\VV_{s_0}^\vee\otimes\varepsilon_p^{-2}$, and $(\kappa_u^{-\ninf})^\cc=\kappa_u^{\ninf}$ because $u\in\Z$.

(d) By \cref{lem:s0}, $v_3(s_0)\ge17>15/2$, so $I_\p$ acts unipotently on $\VV_{s_0}$ by \cref{thm:inertia3}.

(e) By \cref{lem:s0}, $s_0$ reduces modulo $\lp$ and $\lpb$ to $2\in\SSS(\F_7)$, so $\VV_{s_0}$ is unramified there and $\Frob_\q$ has characteristic polynomial $P_\q$ on it; $\kappa_u$ is unramified at $\q$ since $7\nmid 3u$.

(f) This is \cref{prop:crys} below.
\end{proof}

\needspace{5\baselineskip}\subsection{Crystallinity at \texorpdfstring{$p$}{p}}\label{sec:crys}

\begin{proposition}\label{prop:crys}
Let $p\ge5$, $p\equiv1\pmod 3$, let $v\mid p$ be a prime of $K$ (so $K_v=\Q_p$), and let $s_0\in\Q\smallsetminus\{0,1\}$ with $v_p(s_0)=0$.  Suppose that either $s_0\not\equiv1\pmod p$, or $s_0-1=t_1^3$ with $t_1\in p\Z_{(p)}$.  Then $\VV_{s_0}|_{G_{K_v}}$ (with $\ell=p$) is crystalline with Hodge--Tate weights $\{0,1,2\}$.
\end{proposition}

For the Frey representation, $v_p(s_0)=0$ by \cref{prop:kraus}~(b) and $p\nmid u$; if $p\nmid w$ then $s_0\not\equiv1\pmod p$, and if $p\mid w$ then $s_0-1=(w/u)^3$ with $w/u\in p\Z_{(p)}$.  Since $\kappa_u$ is unramified at $v$ and of finite order, \cref{prop:local}~(f) follows.

For a finite extension $L$ of $\Q_p$ let $L_0=W(k_L)[1/p]$ be its maximal subfield unramified over $\Q_p$, and for a
$p$-adic representation $V'$ of $G_L$, with coefficients in a finite extension $E$ of $\Q_p$, let $D_{\mathrm{st},L}(V')=(B_{\mathrm{st}}\otimes_{\Q_p}V')^{G_L}$, a module over
$L_0\otimes_{\Q_p}E$ with a Frobenius $\varphi$ and a monodromy operator $N$.  Since $B_{\mathrm{st}}^{G_L}=L_0$ and
$B_{\mathrm{st}}^{N=0}=B_{\mathrm{cris}}$ \cite[\S2.1, (4)$_{\mathrm{st}}$ and (6)$_{\mathrm{st}}$]{Tsuji02}, $V'$ is
semistable when $\dim_{L_0}D_{\mathrm{st},L}(V')=\dim_{\Q_p}V'$, and crystalline when moreover $N=0$ on
$D_{\mathrm{st},L}(V')$ \cite[Definition~2.2.7]{Tsuji02}.

\begin{lemma}\label{lem:dst-descent}
Let $L/F$ be a finite Galois extension of finite extensions of $\Q_p$, with inertia subgroup $I(L/F)$, and let $V'$ be a
$p$-adic representation of $G_F$ whose restriction to $G_L$ is semistable.  Then $\Gal(L/F)$ acts on
$D_{\mathrm{st},L}(V')$, through $g\otimes g$ for $g\in G_F$, semilinearly with respect to its action on $L_0$ and
commuting with $N$.  If $N=0$ on $D_{\mathrm{st},L}(V')$ and $I(L/F)$ acts trivially on it, then $V'$ is crystalline.
\end{lemma}

\begin{proof}
Since $G_L$ is normal in $G_F$, the action $g\otimes g$ preserves $D=D_{\mathrm{st},L}(V')$ and factors through
$\Gal(L/F)$; it commutes with $N$ because $N$ commutes with $G_F$ on $B_{\mathrm{st}}$.  The group $\Gal(L/F)$ acts
on $L_0$ through $\Gal(L/F)/I(L/F)\isom\Gal(L_0F/F)\isom\Gal(L_0/F_0)$.  If $I(L/F)$ acts trivially on $D$, then $D$ is
an $L_0$-vector space with a semilinear action of $\Gal(L_0/F_0)$, so $D=L_0\otimes_{F_0}D^{\Gal(L/F)}$ by Galois
descent for vector spaces (Hilbert's Theorem~90).  As $(B_{\mathrm{st}}\otimes V')^{G_F}=D^{\Gal(L/F)}$, this gives
$\dim_{F_0}D_{\mathrm{st},F}(V')=\dim_{L_0}D=\dim_{\Q_p}V'$, so $V'$ is semistable; and $N=0$ on
$D_{\mathrm{st},F}(V')\subset D$, so $V'$ is crystalline.
\end{proof}

For the rest of this subsection let $p\ge5$, let $v$ be a prime of $K$ above $p$ (so $K_v$ is unramified over $\Q_p$
and contains $\mu_3$; $K_v=\Q_p$ if $p\equiv1\pmod 3$), let $\bar F=\Kbar_v$, and let $F=K_v(\zeta_9)\subset\bar F$, where $\zeta_9$ is the image of $\tau_0(\zeta_9)$
under an embedding $\Kbar\hookrightarrow\Kbar_v$ over $K$ that defines the decomposition group $G_{K_v}\subset G_K$ (\cref{sec:conventions}); $F$ is an unramified extension of $K_v$.  Over $F$ the twisted forms of \cref{sec:surfaces} split: $X_s\otimes_KF=\{\prod_j(1-y_j^9)=s\}$,
$H=\mu_9^3$ acting coordinatewise, and $G_F$ acts trivially on $H(\Kbar)$; we use the model $\tilde X^\flat\otimes\OO_F$
of \cref{prop:compactification}~(a) in this split form.  Let $t_1\in\mathfrak m_F\smallsetminus\{0\}$, $s_0=1+t_1^3$, let $t_0\in\bar F$
with $t_0^3=t_1$, and $K'=F(t_0)$; as $\mu_3\subset F$, the extension $K'/F$ is Galois of degree $1$ or $3$ and tamely
ramified.  Let $k'$ be the residue field of $K'$, $\pi$ a uniformizer, and $e=v_{K'}(t_0)\ge1$.  For
$\lambda\in\mu_9$ let $\delta(\lambda)=(\lambda,\lambda,\lambda)\in\mu_9^3$.

The case $s_0\equiv1\pmod p$ of \cref{prop:crys}, where $s_0$ reduces to the point $1$, over which the model of \cref{prop:compactification} is not smooth, needs the following semistable model.  It is used through parts~(c) and~(d): the diagonal $\mu_9$ fixes the double curves pointwise and $\chi^m$ is nontrivial on it, so the $\chi^m$-part of the cohomology of the special fiber comes only from the components, which forces $N=0$; and inertia acts on each component through the diagonal $\mu_3$, on which $\chi^m$ is trivial, so it acts trivially on that part (proof of \cref{prop:crys}).

\begin{lemma}\label{lem:ss-model}
There is a regular scheme $\mathcal X$, projective and flat over $\OO_{K'}$, with the following properties.
\begin{enumerate}[(a)]
\item Its generic fiber is $\tilde X_{s_0}\otimes_FK'$.
\item Its special fiber $Y$ is a reduced divisor with strict normal crossings and without triple points.  Its
components are $Z'$, $\Xi$ and, if $e\ge2$, $E_1,\dots,E_{e-1}$, where $\Xi$ is the Fermat surface
$y_0^9+y_1^9+y_2^9+t^9=0$ in $\PP^3_{k'}$, $Z'$ is the blow-up of $\tilde X^\flat_1\otimes k'$ at its singular point
$y=0$, and each $E_r$ is a $\PP^1$-bundle over the Fermat curve $C\colon y_0^9+y_1^9+y_2^9=0$ in $\PP^2_{k'}$.  The
components form a chain $Z',E_1,\dots,E_{e-1},\Xi$, and each double curve maps isomorphically to $C$.
\item $H=\mu_9^3$ acts on $\mathcal X$ by $\OO_{K'}$-automorphisms, extending its action on the generic fiber and
mapping every component of $Y$ to itself.  The diagonal $\mu_9\subset H$ fixes every point of every double curve.
\item For each $\gamma\in\Gal(K'/F)$ there is an automorphism $\gamma_{\mathcal X}$ of the scheme $\mathcal X$ over
$\mathrm{Spec}(\gamma)$ which extends $1\times\mathrm{Spec}(\gamma)$ on $\tilde X_{s_0}\times_FK'$ and commutes with $H$.
If $\gamma$ lies in the inertia subgroup, then $\gamma_{\mathcal X}$ maps every component $Y_a$ of $Y$ to itself, and
its restriction to $Y_a$ is the restriction of an element $\delta_a$ of the diagonal $\mu_3\subset H$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The family over the $t$-line.}  Let $B=\mathrm{Spec}\,\OO_F[t,(1+t^9)^{-1}]$, mapped to $\bar\SSS$ by
$s=1+t^9$, and $\mathcal Y=\tilde X^\flat\times_{\bar\SSS}B$, projective over $B$, with $H$ acting over $B$.  By
\cref{prop:compactification}~(a), $\mathcal Y\to B$ is smooth outside the closed subset
$\Sigma=\{y=0,\ t=0\}$, a section of $\mathcal Y$ over $\OO_F$; so $\mathcal Y$ is smooth over $\OO_F$ outside
$\Sigma$.  Near $\Sigma$, $\mathcal Y$ is the hypersurface $\Phi=0$ in $\A^4_{\OO_F}$, with coordinates $y_0,y_1,y_2,t$
and
\[
\Phi=\textstyle\prod_j(1-y_j^9)-1-t^9=-(y_0^9+y_1^9+y_2^9+t^9)+\sum_{i<j}y_i^9y_j^9-y_0^9y_1^9y_2^9 .
\]
For $\zeta\in\mu_3$, $\phi_\zeta(x,t)=(x,\zeta t)$ is an automorphism of $\mathcal Y$ over the automorphism $t\mapsto\zeta t$ of $B$ (which preserves
$s=1+t^9$); it commutes with $H$ and fixes the fiber $t=0$ pointwise.

\emph{One blow-up.}  Let $\mathcal Y'$ be the blow-up of $\mathcal Y$ along $\Sigma$.  Near $\Sigma$ it is the strict
transform of $\mathcal Y$ in the blow-up of $\A^4_{\OO_F}$ along the zero section, and $H$ and $\phi_\zeta$ act on
it.  In the chart $y_1=y_0\eta_1$, $y_2=y_0\eta_2$, $t=y_0\tau$ we have $\Phi=y_0^9G$ with
\[
G=-(1+\eta_1^9+\eta_2^9+\tau^9)+y_0^9(\eta_1^9+\eta_2^9+\eta_1^9\eta_2^9)-y_0^{18}\eta_1^9\eta_2^9 ,
\]
so $\mathcal Y'=\{G=0\}$ there, and $\partial G/\partial\tau=-9\tau^8$,
$\partial G/\partial\eta_1=-9\eta_1^8(1-y_0^9)(1-y_0^9\eta_2^9)$,
$\partial G/\partial\eta_2=-9\eta_2^8(1-y_0^9)(1-y_0^9\eta_1^9)$.  On the exceptional divisor $y_0=0$ these do not
vanish simultaneously on $G=0$ (otherwise $G=-1$), and off it $\mathcal Y'=\mathcal Y\smallsetminus\Sigma$.  The
charts of $y_1$ and $y_2$ are symmetric, and in the chart $y_j=t\eta_j$ ($j=0,1,2$) we have $\Phi=t^9G_t$ with
$G_t\equiv-(1+\eta_0^9+\eta_1^9+\eta_2^9)\pmod t$, whose partial derivatives $-9\eta_j^8$ at $t=0$ do not all vanish
on $G_t=0$.  Hence $\mathcal Y'$ is smooth over $\OO_F$; its exceptional
divisor $\Xi$ is the Fermat surface $y_0^9+y_1^9+y_2^9+t^9=0$ in $\PP^3_{\OO_F}$, smooth over $\OO_F$ as $p\ne3$; and
the divisor of the function $t=y_0\tau$ near $t=0$ is $Z'+\Xi$, where $Z'$, the strict transform of the fiber
$\tilde X^\flat_1\otimes\OO_F$ of $\mathcal Y$ over $t=0$, is $\{\tau=0\}$ in the chart above.  Its fibers are
irreducible: over an algebraically closed field of characteristic $\ne3$ the surface $\prod_j(1-y_j^9)=1$ is a
hypersurface whose open part $y_0y_1y_2\ne0$ is an étale $\mu_9^3$-cover, $y_j^9=1-x_j$, of an open part of the torus
$x_0x_1x_2=1$, connected because the functions $1-x_j$ have the distinct prime divisors $\{x_j=1\}$ on the torus, so that they are
independent modulo ninth powers; and the open part is dense, the complement having dimension~$1$.  The intersection
$C=Z'\cap\Xi=\{y_0=\tau=0,\ 1+\eta_1^9+\eta_2^9=0\}$ is the Fermat curve $y_0^9+y_1^9+y_2^9=0$ in the plane $t=0$
of $\PP^3$, and along $C$ one of $\partial G/\partial\eta_1$, $\partial G/\partial\eta_2$ is a unit.  So near each
point of $C$ there are étale coordinates $(\xi,\tau,\eta)$ of $\mathcal Y'$ over $\OO_F$ (in the chart of a
coordinate $y_j$ that does not vanish at the point; we write it for $j=0$), with $\xi=y_0$ and
$\eta\in\{\eta_1,\eta_2\}$, in which $Z'=\{\tau=0\}$, $\Xi=\{\xi=0\}$ and $t=\xi\tau$; and $Z'$, $\Xi$ and $C$ are
smooth over $\OO_F$.  Off $C$, near $t=0$, the morphism $\mathcal Y'\to B$ is smooth (on $Z'\smallsetminus C$ because $\mathcal Y\to B$ is
smooth off $\Sigma$; on $\Xi\smallsetminus C$ because $\tau$ is a unit there, so that $t$ is a coordinate).  In these coordinates $\delta(\lambda)$ acts by
$(\xi,\tau,\eta)\mapsto(\lambda\xi,\lambda^{-1}\tau,\eta)$ and $\phi_\zeta$ by
$(\xi,\tau,\eta)\mapsto(\xi,\zeta\tau,\eta)$.  Globally, $\phi_\zeta$ is the identity on $Z'$ and acts on
$\Xi\subset\PP^3$ by $[y:t]\mapsto[y:\zeta t]=[\zeta^{-1}y:t]$, as $\delta(\zeta^{-1})$ does; and $\delta(\lambda)$
fixes $C$ pointwise, since it acts on the plane $t=0$ by $[y:0]\mapsto[\lambda y:0]$.

\emph{Base change and resolution.}  Since $t_0\in\mathfrak m_{K'}$ and $1+t_0^9=s_0$ is a unit, $t\mapsto t_0$ is an
$\OO_{K'}$-point of $B$.  Let $\mathcal X_0=\mathcal Y'\times_B\mathrm{Spec}\,\OO_{K'}$, projective over $\OO_{K'}$,
with generic fiber $\tilde X^\flat_{s_0}\otimes_FK'$ (the center $\Sigma$ lies over $t=0$).  Its special fiber is
$(Z'+\Xi)\otimes k'$.  Off $C$, $\mathcal X_0$ is smooth over $\OO_{K'}$; near a point of $C$ it is étale over
$\mathrm{Spec}\,\OO_{K'}[\xi,\tau,\eta]/(\xi\tau-\pi^eu)$ with $u\in\OO_{K'}^\times$, which is flat over $\OO_{K'}$.  So
$\mathcal X_0$ is flat.  If $e=1$ it is regular with reduced normal-crossings special fiber, and we put
$\mathcal X=\mathcal X_0$.  If $e\ge2$, blow up $e-1$ times the ideal of the strict transform of $\Xi\otimes k'$
(locally $(\xi,\pi)$ at the first step).  For the ring $\OO_{K'}[\xi,\tau]/(\xi\tau-\pi^eu)$ the blow-up of $(\xi,\pi)$
has two charts: $\xi=\pi\xi_1$, with equation $\xi_1\tau=\pi^{e-1}u$; and $\pi=\xi\pi_1$, with $\tau=\xi^{e-1}\pi_1^eu$,
which is regular with special fiber $\xi\pi_1=0$, reduced with normal crossings.  In the first chart the special fiber
$\xi_1\tau=0$ consists of the strict transform $\{\xi_1=0\}$ of $\Xi\otimes k'$ and of a new component $E_1=\{\tau=0\}$,
mapping to $C$ with fiber coordinate $\xi_1$; the strict transform of $Z'\otimes k'$ lies in the second chart.  By
induction the result $\mathcal X$ is regular, and its special fiber is $Y=Z'\cup E_1\cup\dots\cup E_{e-1}\cup\Xi$, where
$E_r$ is the $\PP^1$-bundle over $C$ that in the chart after $r$ blow-ups is $\{\tau=\pi=0\}$, with fiber coordinate
$\xi_r=\xi/\pi^r$; consecutive components meet transversally along sections isomorphic to $C$, and there are no triple
points.  Off $C$ the ideal blown up is invertible, so nothing changes there.  This proves (a) and (b).

\emph{The actions.}  $H$ acts on $\mathcal Y'$ over $B$, hence on $\mathcal X_0$ over $\OO_{K'}$; it preserves
$\Xi\otimes k'$, so it acts on $\mathcal X$, and it maps every component to itself.  Since $\delta(\lambda)$ fixes $C$
pointwise and commutes with the projections of the double curves to $C$, which are isomorphisms, the diagonal $\mu_9$
fixes every double curve pointwise.  This proves (c).  Let $\gamma\in\Gal(K'/F)$ and $\zeta=\gamma(t_0)/t_0\in\mu_3$.
The morphisms $\phi_\zeta\circ\mathrm{pr}_1\colon\mathcal X_0\to\mathcal Y'$ and
$\mathrm{Spec}(\gamma)\circ\mathrm{pr}_2\colon\mathcal X_0\to\mathrm{Spec}\,\OO_{K'}$ induce the same morphism to $B$
(both pull $t$ back to $\zeta t_0=\gamma(t_0)$), so they define an automorphism $\gamma_{\mathcal X_0}$ of
$\mathcal X_0$ over $\mathrm{Spec}(\gamma)$.  On the generic fiber it is $1\times\mathrm{Spec}(\gamma)$ on
$\tilde X^\flat_{s_0}\times_FK'$, because $\phi_\zeta$ does not move the point of $\tilde X^\flat$; it commutes with
$H$; and it preserves $\Xi\otimes k'$, so it lifts to an automorphism $\gamma_{\mathcal X}$ of $\mathcal X$.  Now let $\gamma$ be in the inertia subgroup.  Then $\gamma$ acts trivially on $k'$, and
$\gamma(\pi)/\pi\equiv\lambda\pmod\pi$ for some $\lambda\in\mu_3$ (the value of the tame character).  On the components
$Z'$ and $\Xi$ the claim is global: there $\gamma_{\mathcal X}$ restricts to the base change of $\phi_\zeta$ (as
$\gamma$ is trivial on $k'$), which is the identity on $Z'$ and equals $\delta(\zeta^{-1})$ on $\Xi$.  Let
$1\le r\le e-1$.  In the model obtained after $r$ blow-ups, let $U_r$ be the affine chart lying over the chart of
$y_0$ in which, at each of the $r$ steps, the ideal blown up is generated by $\pi$; so $y_0=\pi^r\xi_r$ on $U_r$, the
coordinate ring of $U_r$ is generated over $\OO_{K'}$ by $\xi_r$, $\tau$, $\eta_1$, $\eta_2$, and
$\xi_r\tau=\pi^{e-r}u$ there.  Let $U=U_r\smallsetminus\{\xi_r=0\}$.  The centers of the later blow-ups lie in
$\{\xi_r=0\}$, so $U$ is an open subscheme of $\mathcal X$; its coordinate ring is generated over $\OO_{K'}$ by
$\xi_r^{\pm1}$, $\tau$, $\eta_1$ and $\eta_2$; and $E_r\cap U=\{\tau=\pi=0\}$ is a nonempty, hence dense, open
subscheme of the irreducible scheme $E_r$, with coordinate ring generated over $k'$ by $\xi_r^{\pm1}$, $\eta_1$ and
$\eta_2$.  Both $\gamma_{\mathcal X}$ and every $\delta(\lambda')$ map $U$ to itself, since they multiply
$y_0,y_1,y_2,t,\pi$ and each $\xi_i=y_0/\pi^i$ by units.
Both pull-backs fix $\eta_1$ and $\eta_2$; pull-back by $\gamma_{\mathcal X}$ is $\xi_r\mapsto(\pi/\gamma(\pi))^r\xi_r$,
$\tau\mapsto\zeta\tau$, together with $\gamma$ on $\OO_{K'}$, and pull-back by $\delta(\lambda')$ is
$\xi_r\mapsto\lambda'\xi_r$, $\tau\mapsto\lambda'^{-1}\tau$, and the identity on $\OO_{K'}$.  On the coordinate ring of $E_r\cap U$ both are $k'$-algebra maps, and they agree when
$\lambda'=\lambda^{-r}$.  So $\gamma_{\mathcal X}$ and $\delta(\lambda^{-r})$ agree on the dense open subscheme
$E_r\cap U$ of the reduced scheme $E_r$, hence on $E_r$, as $\mathcal X$ is separated.  This proves (d).
\end{proof}

\begin{lemma}\label{lem:hk-model}
Let $\mathcal X$ and $Y$ be as in \cref{lem:ss-model}, and let
$D=H^2_{\mathrm{log\text{-}crys}}(Y/W(k'))\otimes\Q$ be the log-crystalline (Hyodo--Kato) cohomology of $Y$
(with the log structure induced by $\mathcal X$) over $W(k')$ (with the log structure $\mathbb N\to W(k')$, $1\mapsto0$).  It is a
$K'_0$-vector space with $\varphi$ and $N$.
\begin{enumerate}[(a)]
\item The restriction of $H^2(\tilde X_{s_0}\otimes\bar F,\Q_p)$ to $G_{K'}$ is semistable, and there is an
isomorphism $D_{\mathrm{st},K'}(H^2(\tilde X_{s_0}\otimes\bar F,\Q_p))\isom D$ compatible with $\varphi$, with $N$ up to a nonzero rational factor depending on the normalizations, with
the actions of $H$, and with the action of the inertia subgroup $I(K'/F)$, in which each $\gamma\in I(K'/F)$ acts on $D$ through the automorphism of the log
scheme $Y$ induced by $\gamma_{\mathcal X}$ (\cref{lem:ss-model}~(d)), lying over the Teichmüller lift to $W(k')$ of the automorphism that $\gamma$ induces on the log point $\mathrm{Spec}\,k'$ (with the log structure induced by $\OO_{K'}$).
\item There is a finite increasing filtration $P_\bullet$ of $D$, stable under $H$ and under $\gamma_{\mathcal X}$ for
$\gamma$ in the inertia subgroup $I(K'/F)$, such that $N(P_r)\subset P_{r-2}$ and $\mathrm{gr}^P_rD$ is, compatibly with
these actions, a subquotient of
\[
E_1^{-r,2+r}=\bigoplus_{j\ge\max(0,-r)}H^{2-r-2j}_{\mathrm{crys}}\big(Y^{(2j+r+1)}/W(k')\big)(-j-r)\otimes\Q ,
\]
where $Y^{(q)}$ is the disjoint union of the $q$-fold intersections of components of $Y$, and $H$ and
$\gamma_{\mathcal X}$, $\gamma\in I(K'/F)$, act on $E_1^{-r,2+r}$ by pull-back along their restrictions to the strata
$Y^{(q)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a)  Let $\tilde X_{\bar F}=\tilde X_{s_0}\otimes_F\bar F$, on which $G_F$ acts through the second
factor, and let $F^{\mathrm{nr}}$ be the maximal unramified extension of $F$ in $\bar F$ (Beilinson's $K_0^{\mathrm{nr}}$; his $K_0$ is our $F$).  We use, with base field $F$, the semistable comparison isomorphism constructed by Beilinson \cite{Beilinson13} (the comparison theorem is due to Tsuji \cite{Tsuji99}), which involves no choice of a
uniformizer: the base log structures are the canonical ones, generated by all nonzero elements of $\OO_{K'}$ and of $W(k')$
\cite[1.16]{Beilinson13}.  Beilinson attaches to $\tilde X_{\bar F}$ its Hyodo--Kato cohomology $H^2_{\mathrm{HK}}(\tilde X_{\bar F})$, an
$F^{\mathrm{nr}}$-vector space with $\varphi$ and $N$ on which $G_F$ acts by transport of structure
\cite[2.4, 2.5]{Beilinson13}, and constructs a canonical isomorphism
\[
\rho_{\mathrm{HK}}\colon H^2_{\mathrm{HK}}(\tilde X_{\bar F})\otimes_{F^{\mathrm{nr}}}B_{\mathrm{st}}
\xrightarrow{\ \sim\ }H^2(\tilde X_{\bar F},\Q_p)\otimes_{\Q_p}B_{\mathrm{st}},
\]
compatible with $\varphi$, $N$ and the action of $G_F$ \cite[(3.3.1)]{Beilinson13}; here $B_{\mathrm{st}}$ is Fontaine's
ring, with its $\varphi$ and $N$ \cite[1.17, last paragraph]{Beilinson13}.

The scheme $\mathcal X$, with the
log structure defined by its special fiber, is log smooth over $\OO_{K'}$, its special fiber is of Cartier type over the log point \cite[\S4.3]{Tsuji02}, its reduction modulo $p$ is of Cartier type by the same computation in the charts of \cref{lem:ss-model}, and
its log structure is trivial on the generic fiber.  So \cite[Proposition in 2.6]{Beilinson13} gives a canonical
isomorphism
\[
\iota\colon H^2_{\mathrm{HK}}(Y)\otimes_{K'_0}F^{\mathrm{nr}}\xrightarrow{\ \sim\ }H^2_{\mathrm{HK}}(\tilde X_{\bar F}),
\]
where $H^2_{\mathrm{HK}}(Y)$ is the Hyodo--Kato cohomology \cite[(1.16.1)]{Beilinson13} of the special fiber with its
log structure, and $G_{K'}$ acts on the source through the second factor \cite[3.3~(ii)]{Beilinson13}.  By
\cite[Remark~(i) in 1.16 and Remark~(iv) in 1.15]{Beilinson13}, $H^2_{\mathrm{HK}}(Y)$ is the log-crystalline
cohomology of $Y$ over $W(k')$ with the log structure obtained from that of the log point $\mathrm{Spec}\,k'$ through
Teichmüller representatives; choosing the class of a uniformizer as a generator identifies it with $D$, with its
$\varphi$, and with its $N$ up to the factor $e(K'/\Q_p)$ by which the two normalizations differ \cite[Remark~(ii) in 1.16 and Theorem-construction~(ii) in 1.15]{Beilinson13}.  We use only the vanishing of $N$ and the property $N(P_r)\subset P_{r-2}$ of~(b), which do not depend on this factor.  Taking $G_{K'}$-invariants of
$\rho_{\mathrm{HK}}\circ(\iota\otimes1)$ and using $B_{\mathrm{st}}^{G_{K'}}=K'_0$ gives
$D_{\mathrm{st},K'}(H^2)\isom D$, compatible with $\varphi$, and with $N$ up to a nonzero rational factor; as $\dim_{K'_0}D=\dim_{\Q_p}H^2$
\cite[Proposition in 2.5~(ii)]{Beilinson13}, $H^2$ is semistable over $K'$.

The Hyodo--Kato complex of the model is functorial for automorphisms of the log scheme $\mathcal X$ lying over automorphisms of $\mathrm{Spec}\,\OO_{K'}$ with its canonical log structure, by the compatibility with base change of the functor from $(\varphi,N)$-modules to $F$-crystals through which that complex is defined \cite[Theorem-construction~(ii) in 1.15, and (1.16.1)]{Beilinson13}; \cite[3.3~(ii)]{Beilinson13} is the case $\gamma=1$ of the naturality used below.  All these constructions are canonical, so
they are compatible with every automorphism of their input (transport of structure, which is also how the action of
$G_F$ is defined \cite[2.4]{Beilinson13}): with $H$, which acts on $\mathcal X$ over $\OO_{K'}$ and on $\tilde X_{\bar F}$; and,
for $g\in G_F$ with image $\gamma\in I(K'/F)$, with the automorphism $\gamma_{\mathcal X}\otimes g$ of
$\mathcal X\otimes_{\OO_{K'}}\OO_{\bar F}$, which is $g$ on $\tilde X_{\bar F}$ and lies over the automorphism $\gamma$ of
$\mathrm{Spec}\,\OO_{K'}$ with its canonical log structure.  Since $\gamma$ fixes $K'_0$, the element $g$ acts on
$H^2_{\mathrm{HK}}(Y)$ through the automorphism of the log scheme $Y$ induced by $\gamma_{\mathcal X}$, which lies over
the automorphism of the log point induced by $\gamma$ (and its Teichmüller lift to $W(k')$); under the identification with
$D$ this is the action of $\gamma_{\mathcal X}$ used in~(b).

(b)  This is the $p$-adic weight spectral sequence of Mokrane \cite[3.23]{Mokrane93}, in the corrected form of
Nakkajima \cite[(9.9.4), (9.10.2) and Definition~9.11~(2)]{Nakkajima05}.  It is the spectral sequence of the
$p$-adic Steenbrink complex $W\!A_Y$, the total complex of $W\!A_Y^{ij}=W\Lambda_Y^{i+j+1}/P_jW\Lambda_Y^{i+j+1}$
\cite[3.8]{Mokrane93}, \cite[proof of Theorem~4.1]{Nakkajima05}, filtered by the weight filtration $P$
\cite[(4.1.4)]{Nakkajima05}, whose graded pieces are identified with the de Rham--Witt complexes of the strata by
Poincaré residues \cite[(9.9.3)]{Nakkajima05}.  Its $E_1$-terms are as displayed and its abutment is $D$, so $\mathrm{gr}^P_rD=E_\infty^{-r,2+r}$ is a subquotient of $E_1^{-r,2+r}$.  Under this identification,
the monodromy operator $N$ of Hyodo and Kato is induced by the operator $\nu$
\cite[Proposition~11.10 and Corollary~11.5~(2)]{Nakkajima05}, which is defined by the projections
$W\!A_Y^{ij}\to W\!A_Y^{i-1,j+1}$ \cite[Definition~11.6~(2)]{Nakkajima05}; by the definition of the filtration
\cite[(4.1.4)]{Nakkajima05} it maps $P_r$ into $P_{r-2}$.

Every step of the construction is functorial for the automorphisms used here.  The complex $W\Lambda_Y$ above is
the complex $W\widetilde\Lambda_Y$ of \cite[proof of Theorem~4.1]{Nakkajima05}, which is presented, level by level, in terms of $W_n(\mathcal O_Y)$ and of
$M_Y^{\mathrm{gp}}$ modulo the units coming from $k'$, where $M_Y$ is the log structure of $Y$ \cite[(11.0.2) and
Theorem~11.1~(1)]{Nakkajima05}; so every automorphism $g$ of the log scheme $Y$ lying over an automorphism of the log
point acts on it and preserves its filtration $P$ \cite[3.5]{Mokrane93}, which counts logarithmic factors.  The section
$\theta$ is the $d\log$ of the image in $M_Y$ of a generator of the log structure of the log point, and it does not
depend on the choice of the generator \cite[the paragraph before Theorem~11.1, and Theorem~11.1~(1)]{Nakkajima05};
so $g^*\theta=\theta$, and $g$ acts on the filtered complex $(W\!A_Y,P)$ \cite[(2.2.1;~$\star$), (4.1.3), (4.1.4)]{Nakkajima05}, on the
spectral sequence and on $\nu$.  On the abutment this is the action of $g$ on the log-crystalline cohomology of $Y$
over the canonical lift of the log point \cite[beginning of \S7, (7.12.3) and Proposition~7.13]{Nakkajima05}, whose log structure comes
from the Teichmüller section, that is, the action on $D$ of~(a): the quasi-isomorphism $\theta\wedge$
\cite[(4.1.2)]{Nakkajima05} commutes with $g$, and so does the comparison isomorphism \cite[Theorem~7.19]{Nakkajima05},
by transport of structure: it does not depend on the embedding system used to construct it (loc.\ cit., proof), $g$
carries an embedding system to another one, and the maps into the log-crystalline cohomology sheaves of $Y$ from
which it is built are compatible with $g$ \cite[Lemma~9.1~(1)]{Nakkajima05}.  If $g$ maps every component of $Y$ to itself, it acts on the
$E_1$-terms by pull-back along its restrictions to the strata, since multiplying a local equation of a component by a
unit changes a logarithmic form only by a form of lower weight, which does not affect the Poincaré residue.  The
elements of $H$ (over the identity of the log point) and the automorphisms $\gamma_{\mathcal X}$, $\gamma\in I(K'/F)$
(over the automorphism of the log point that multiplies its generator by the unit $\gamma(\pi)/\pi$) are of this kind,
by \cref{lem:ss-model}~(c),~(d); this is the compatibility used in \cite[\S8, after (8.6)]{Saito09}.
\end{proof}

\begin{proof}[Proof of \cref{prop:crys}]
In both cases the Hodge--Tate weights are $\{0,1,2\}$, by \cref{lem:hodge} and the de Rham comparison theorem
\cite[Theorem~A1]{Tsuji02}.  The comparison theorem is functorial \cite[(A1.1)]{Tsuji02}, hence compatible with the
action of $H$, and \cref{lem:hodge} holds with $\chi^m$ replaced by any of the six characters $\chi^{m'}$,
$m'\in(\Z/9)^\times$, so the choice of embeddings of $E$ does not matter.  By
\cref{lem:dst-descent} for the unramified extension $F/K_v$, it suffices to show that $V=\VV_{s_0}$ is crystalline as
a representation of $G_F$.  By \cref{prop:compactification},
$V=(H^2(\tilde X_{s_0}\otimes\bar F,\Q_p)\otimes_{\Q_p}E)^{\chi^m}$, where $E\subset\overline\Q_p$ is a finite
extension of $\Q_p$ containing $\iota_p(\zeta_9)$.

\emph{The case $s_0\not\equiv0,1\pmod p$.}  The pull-back of $\tilde f$ along $s_0\in\SSS(\OO_{K_v})$ is a smooth
projective model of $\tilde X_{s_0}$ over $\OO_{K_v}$, so $H^2(\tilde X_{s_0}\otimes\bar F,\Q_p)$ is crystalline
\cite[Theorem~1.1 and the remarks before it]{Tsuji02} (in the good reduction case the monodromy operator vanishes), and
so is its direct summand $V$, cut out by the idempotent attached to $\chi^m$, which commutes with $G_{K_v}$.

\emph{The case $s_0-1=t_1^3$ with $v_p(t_1)>0$.}  Let $\mathcal X$, $Y$, $D$ and $P_\bullet$ be as in
\cref{lem:ss-model,lem:hk-model}, and $D_E=D\otimes_{\Q_p}E$.  Taking $\chi^m$-parts is exact and commutes with taking
$G_{K'}$-invariants, so by \cref{lem:hk-model}~(a) the restriction of $V$ to $G_{K'}$ is semistable and
$D_{\mathrm{st},K'}(V)\isom D_E^{\chi^m}$, compatibly with $N$ up to a nonzero factor and with the inertia subgroup $I(K'/F)$.  By \cref{lem:dst-descent} it
remains to show that $N$ and the inertia subgroup $I(K'/F)$ act trivially on $D_E^{\chi^m}$.

\emph{The $\chi^m$-part has a single weight.}  Since $Y$ has no triple points, the term $E_1^{-r,2+r}$ of
\cref{lem:hk-model}~(b) vanishes for $|r|\ge2$, and for $r=1$ and $r=-1$ it is $H^1_{\mathrm{crys}}(Y^{(2)}/W(k'))(-1)\otimes\Q$
and $H^1_{\mathrm{crys}}(Y^{(2)}/W(k'))\otimes\Q$.  The diagonal $\mu_9$ fixes every point of $Y^{(2)}$
(\cref{lem:ss-model}~(c)), so it acts trivially on these terms, while $\chi^m$ is nontrivial on it
(\cref{lem:characters}).  Hence $(\mathrm{gr}^P_rD_E)^{\chi^m}=0$ for $r\ne0$, that is, $(P_{-1}D_E)^{\chi^m}=0$ and
$(P_0D_E)^{\chi^m}=D_E^{\chi^m}$.

\emph{$N=0$.}  $N(D_E^{\chi^m})=N\big((P_0D_E)^{\chi^m}\big)\subset(P_{-2}D_E)^{\chi^m}=0$.

\emph{The inertial type is trivial.}  By the previous step $D_E^{\chi^m}=(\mathrm{gr}^P_0D_E)^{\chi^m}$, which by
\cref{lem:hk-model}~(b) is, compatibly with $I(K'/F)$, a subquotient of the $\chi^m$-part of
$E_1^{0,2}\otimes E=\bigoplus_aH^2_{\mathrm{crys}}(Y_a/W(k'))\otimes_{\Q_p}E$, the sum over the components $Y_a$ of $Y$
(the other summand, from $Y^{(3)}$, is zero).  Let $\gamma\in I(K'/F)$.  By \cref{lem:ss-model}~(d) the restriction of
$\gamma_{\mathcal X}$ to $Y_a$ equals that of an element $\delta_a$ of the diagonal $\mu_3$, so $\gamma$ acts on
$(H^2_{\mathrm{crys}}(Y_a/W(k'))\otimes E)^{\chi^m}$ as $\delta_a^*$ does, that is, by $\chi^m(\delta_a)=1$
(\cref{lem:characters}).  So $\gamma$ acts trivially on the $\chi^m$-part of $E_1^{0,2}\otimes E$, hence on its
subquotient $D_E^{\chi^m}$.  Thus $V$ is crystalline over $F$, and therefore over $K_v$.
\end{proof}

\begin{remark}\label{rem:normalisation}
When $p\mid a$ the choice $(u,w)=(b,a)$ puts the variable divisible by $p$ at the point $s=1$, where \cref{prop:crys} applies.  With $(u,w)=(a,b)$ the parameter would be close to $\infty$ at $p$.  The two choices of $(u,w)$ give the same local data at $\p$: since $3\mid c$, $a\equiv-b\pmod 9$, and $-1$ and $1+9\Z_3$ are cubes in $\Q_3$, so $\kappa_a=\kappa_b$ on $G_{K_\p}$.  Apart from the requirement $p\nmid u$, nothing below depends on which of $a,b$ is called $u$, and the parity of $u$ plays no role.
\end{remark}

\section{Irreducibility}\label{sec:irreducibility}

Suppose that the residual Frey representation had a one-dimensional constituent.  Such a constituent would be the reduction of one of five algebraic Hecke characters of conductor dividing $\p^2$, and the Frobenius data at the primes above $7$ exclude all five (\cref{thm:irreducible}).

\needspace{5\baselineskip}\subsection{Cubic characters at \texorpdfstring{$\p$}{p}}

\begin{lemma}\label{lem:cubic-local}
Let $u\in\Z$ with $3\nmid u$, and let $\Art_\p\colon K_\p^\times\to G_{K_\p}^{\mathrm{ab}}$ be the local Artin map.
\begin{enumerate}[(a)]
\item $\kappa_u\circ\Art_\p$ is trivial on $\Q_3^\times$.
\item If $u\equiv\pm1\pmod 9$, then $\kappa_u$ is trivial on $G_{K_\p}$.
\item If $u\not\equiv\pm1\pmod 9$, then $\kappa_u|_{G_{K_\p}}$ has conductor $\p^2$ and $\kappa_u(\Art_\p(\omega))\ne1$.
\end{enumerate}
In all cases $\kappa_u\circ\Art_\p$ is trivial on $1+\p^2$.
\end{lemma}

\begin{proof}
(a) $\kappa_u(\Art_\p(x))$ is the cubic Hilbert symbol $(u,x)_\p$ (up to inversion, depending on normalizations).  Let $u,x\in\Q_3^\times$, and let $g$ be the nontrivial automorphism of $K_\p/\Q_3$.  By Galois equivariance $g\big((u,x)_\p\big)=(gu,gx)_\p=(u,x)_\p$, and $g$ inverts $\mu_3$; so the symbol is $1$.

(b), (c) The group $\Z_3^\times/(\Z_3^\times)^3$ has order $3$: $-1$ is a cube and $1+9\Z_3=(1+3\Z_3)^3$, while $2$ is not a cube in $\Q_3$.  So $u$ is a cube in $\Q_3$ if and only if $u\equiv\pm1\pmod 9$, and otherwise $\kappa_u=\kappa_2^{\pm1}$ on $G_{K_\p}$ (a cube in $K_\p$ that lies in $\Q_3$ is a cube in $\Q_3$, as $[K_\p:\Q_3]=2$).  It remains to treat $u=2$.  The discriminant of $\Q(\sqrt[3]2)$ is $-108$, so $\Q_3(\sqrt[3]2)/\Q_3$ is totally ramified of degree $3$ with discriminant exponent $3$; the quadratic extension $K_\p(\sqrt[3]2)/\Q_3(\sqrt[3]2)$ is tamely ramified, so $K_\p(\sqrt[3]2)/\Q_3$ has discriminant exponent $2\cdot3+1=7$.  Computed through the tower $K_\p(\sqrt[3]2)\supset K_\p\supset\Q_3$, the same exponent is $3\cdot1+2f$, where $f$ is the conductor exponent of $\kappa_2$ at $\p$ (both nontrivial characters of $\Gal(K_\p(\sqrt[3]2)/K_\p)$ have conductor $\p^f$).  So $f=2$.  A character of conductor $\p^2$ factors through $(\OO/\p^2)^\times\isom\mu_6$ nontrivially, and, being cubic, is nontrivial on $\omega$.  The final assertion of the lemma follows from (b) and $f=2$.
\end{proof}

\subsection{The theorem}

\begin{theorem}\label{thm:irreducible}
Let $p\ge17$ be a prime with $p\equiv1\pmod3$, and let $\rhob$ be the residual Frey representation of a solution of $x^3+y^3=z^p$ in coprime nonzero integers (\cref{def:frey}).  Then $\rhob$ is absolutely irreducible.
\end{theorem}

\begin{proof}
Suppose not.  Since $\dim\rhob=3$, $\rhob$ has a one-dimensional constituent $\theta\colon G_K\to\Fbar_p^\times$.

\emph{Step 1: ramification.}  By \cref{prop:local}~(b), $\theta$ is unramified outside $\{\p,v,\bar v\}$.  By \cref{prop:local}~(d), $\theta|_{I_\p}=\bar\kappa_u^{-\ninf}|_{I_\p}$, which by \cref{lem:cubic-local} has order dividing $3$ and conductor dividing $\p^2$.  By \cref{prop:local}~(f) and Fontaine--Laffaille theory \cite{FontaineLaffaille} ($p\ge5$, weights in $[0,2]$), $\rhob|_{G_{K_v}}$ is the reduction of a crystalline representation with Hodge--Tate weights $\{0,1,2\}$, and every one-dimensional subquotient restricts to inertia as $\epsb^{-k}$ with $k\in\{0,1,2\}$.  So $\theta|_{I_v}=\epsb^{-k_v}|_{I_v}$ and $\theta|_{I_{\bar v}}=\epsb^{-k_{\bar v}}|_{I_{\bar v}}$ with $k_v,k_{\bar v}\in\{0,1,2\}$.

\emph{Step 2: the type.}  By class field theory $\theta$ is a character of the idele group of $K$, trivial on $K^\times$ and on the connected component at infinity, and unramified outside $\p,v,\bar v$.  Evaluate it at the global unit $-1$: through the local Artin maps its components at $v$ and $\bar v$ contribute $(-1)^{k_v}$ and $(-1)^{k_{\bar v}}$, its component at $\p$ contributes the value at $-1$ of the cubic character $\bar\kappa_u^{-\ninf}$, which is $1$, and the other components contribute $1$; so $(-1)^{k_v+k_{\bar v}}=1$.  So the \emph{type} $(k_v,k_{\bar v})$ lies in $\mathcal T=\{(0,0),(1,1),(2,2),(0,2),(2,0)\}$.

\emph{Step 3: $\theta$ is the reduction of an algebraic Hecke character.}  For $x\in K^\times$ prime to $\p$ let $\zeta_x\in\mu_6$ be the unit with $x\equiv\zeta_x\pmod{\p^2}$.  The algebraic Hecke characters
\[
\psi_{(k,k)}((x))=(x\bar x)^k\ (k=0,1,2),\qquad \psi'((x))=(\zeta_x\bar x)^2,\qquad \psi''((x))=(\bar\zeta_x x)^2
\]
are well defined on ideals prime to $\p$ and have conductor dividing $\p^2$.  Their $p$-adic realizations (through $\iota_p$, with values $\psi(\q)$ on $\Frob_\q$) restrict to $I_v\times I_{\bar v}$ as $(\varepsilon_p^{-k},\varepsilon_p^{-k})$, and, for $\psi'$ and $\psi''$, as $(\varepsilon_p^{-2},1)$ and $(1,\varepsilon_p^{-2})$ in some order.  So there is $\psi\in\{\psi_{(0,0)},\psi_{(1,1)},\psi_{(2,2)},\psi',\psi''\}$ whose reduction $\bar\psi$ has the same restrictions to $I_v$ and $I_{\bar v}$ as $\theta$.  Then $\theta\bar\psi^{-1}$ is unramified outside $\p$ and its restriction to $I_\p$ has conductor dividing $\p^2$: it is a character of the ray class group $\Cl_{\p^2}(K)$, which is trivial because $\OO$ is principal and $\mu_6\to(\OO/\p^2)^\times$ is onto.  Hence $\theta=\bar\psi$.

\emph{Step 4: the primes above $7$.}  By \cref{prop:local}~(e), $\theta(\Frob_\q)$ is a root of the reduction of $P_\q(\xi_\q^{-1}T)$ for $\q\in\{\lp,\lpb\}$, with $\xi_\q=\kappa_u(\Frob_\q)^{-\ninf}\in\mu_3$.  Let $\mathfrak P$ be the prime of $\OO$ above $p$ defined by $\iota_p$, so that $\mathfrak P$ is $v$ or $\bar v$ (the coefficients of the characteristic polynomials lie in $\OO$).  Write $\varpi=2-\omega$, so $\lp=(\varpi)$ and $\lpb=(\bar\varpi)$.  The value $\psi(\lp)$ is $\varpi^k\bar\varpi^{k'}$ times an element of $\mu_3$, and $\psi(\lpb)$ is $\bar\varpi^k\varpi^{k'}$ times an element of $\mu_3$, where $(k,k')\in\mathcal T$ is the infinity type of $\psi$ (for $\psi'$ and $\psi''$ the units $\zeta_\varpi^2,\bar\zeta_\varpi^2$ lie in $\mu_3$).  Absorbing these roots of unity and $\xi_\q$ into $\zeta_1,\zeta_2\in\mu_3$, we find $(k,k')\in\mathcal T$ and $\zeta_1,\zeta_2\in\mu_3$ with
\begin{equation}\label{eq:test7}
P_\lp(\zeta_1\varpi^k\bar\varpi^{k'})\in\mathfrak P\quad\text{and}\quad P_\lpb(\zeta_2\bar\varpi^k\varpi^{k'})\in\mathfrak P .
\end{equation}
This test does not depend on the normalization of \cref{sec:conventions}: with arithmetic Frobenius elements, the roots of $P_\q$ and the values $\psi(\q)$ are both replaced by their inverses.

\emph{Step 5: computation.}  By \cref{prop:frob7}~(a), $(P_\lp,P_\lpb)$ is $(P^+,P^-)$ or $(P^-,P^+)$.  For both assignments, each $(k,k')\in\mathcal T$ and each $(\zeta_1,\zeta_2)\in\mu_3^2$, the two elements above are nonzero, and the ideal of $\OO$ they generate has all its prime factors above $2$, $3$, $7$ or $13$ (\cref{app:computations}, item~C2).  Since $\mathfrak P$ lies above $p\ge19$, this is a contradiction.
\end{proof}

\begin{remark}
Requiring the \emph{same} prime $\mathfrak P$ at $\lp$ and $\lpb$ matters: without that requirement, the rational primes dividing the norms of both elements include $67$, $103$ and $523$ for the types $(0,0)$ and $(2,2)$, and these primes divide the two norms through different primes of $K$.  The computation of Step~5 also allows the values of $\kappa_u$ at $\lp$ and $\lpb$ to vary independently in $\mu_3$, although they are complex conjugate.  So it covers every solution, both sheaves $\VV_{\chi^{\pm1}}$ and both choices of $u$.
\end{remark}

\part*{\texorpdfstring{\boldmath}{}Part II: a compatible system and its members above $5$}
\section{A compatible system of minimal ramification}\label{sec:lift}

Throughout Part~II, $p\ge17$ is a prime with $p\equiv1\pmod3$, $(a,b,c)$ is a solution of $x^3+y^3=z^p$ in coprime nonzero integers, $u$, $w$, $s_0$ are as in \cref{sec:frey}, and $\rho$, $\rhob$ are the Frey representation and its reduction (\cref{def:frey}).  We replace $\rho$, which is ramified at the primes of $c$, by a lift of $\rhob$ that is unramified outside $3p$ and belongs to a compatible system \cite{CEG22}.  In Part~II, representations over finite fields and over $\ell$-adic fields are considered over an algebraic closure where convenient, and \emph{irreducible} means absolutely irreducible.

\subsection{Properties of the Frey representation}\label{sec:F}
Put
\[
\kappa\eqdef\kappa_u^{-\ninf},
\]
\looseness=-1 a character of $G_K$ with values in $\mu_3\subset\OO^\times$.  We shall use the following six properties of~$\rho$.
\begin{enumerate}[(F1)]
\item $\rhob$ is unramified outside $\{\p,v,\bar v\}$ (\cref{prop:local}~(b)).
\item $\rho|_{G_{K_v}}$ and $\rho|_{G_{K_{\bar v}}}$ are crystalline with Hodge--Tate weights $\{0,1,2\}$ (\cref{prop:local}~(f)).
\item $\rho|_{I_\p}$ is $\kappa|_{I_\p}$ times a unipotent representation (\cref{prop:local}~(d)).  Moreover $\kappa^\cc=\kappa^{-1}$ (\cref{sec:conventions}), and $\kappa|_{G_{K_\p}}$ is trivial if $u\equiv\pm1\pmod 9$ and has conductor $\p^2$ otherwise (\cref{lem:cubic-local}).
\item $\rho^\cc\isom\rho^\vee\otimes\varepsilon_p^{-2}$ (\cref{prop:local}~(c)).
\item $\rho$ is unramified at $\lp$ and $\lpb$, and for $\q\in\{\lp,\lpb\}$ the eigenvalues of $\rho(\Frob_\q)$ are the products of $\xi_\q=\kappa(\Frob_\q)\in\mu_3$ with the roots of $P_\q$, where $(P_\lp,P_\lpb)$ is $(P^+,P^-)$ or $(P^-,P^+)$ (\cref{prop:local}~(e), \cref{prop:frob7}).
\item $\rhob$ is absolutely irreducible (\cref{thm:irreducible}).
\end{enumerate}
We say that we are in the \emph{unramified case} if $\kappa$ is unramified at $\p$ (that is, $u\equiv\pm1\pmod 9$), and in the \emph{ramified case} otherwise.  By \cref{rem:normalisation} this is independent of the choice of $u$.

The image of $\rho$ is compact, so $\rho$ is defined over a finite extension of $\Q_p$ and stabilizes a lattice.  By (F6) the lattice is unique up to homothety and its reduction is $\rhob$.  We therefore regard $\rho$ as a homomorphism $G_K\to\GL_3(\overline\Z_p)$, where $\overline\Z_p$ is the ring of integers of $\overline\Q_p$, with reduction $\rhob\colon G_K\to\GL_3(\Fbar_p)$.  Since $\rho|_{I_\p}\otimes\kappa^{-1}$ is unipotent, every constituent of $(\rhob\otimes\bar\kappa^{-1})|_{I_\p}$ is trivial, and therefore
\begin{equation}\label{eq:F3bar}
\rhob|_{I_\p}\ \text{is}\ \bar\kappa|_{I_\p}\ \text{times a unipotent representation.}
\end{equation}

\subsection{Polarizations}\label{sec:polar}
Let $\dK\colon G_\Q\to\{\pm1\}$ be the quadratic character of $K/\Q$.  Let $\ell$ be a prime and let $A$ be $\overline\Q_\ell$, $\Fbar_\ell$, or the ring of integers of a finite extension of $\Q_\ell$.  A continuous action of $G_K$ on $A^3$ is called \emph{polarized} (with multiplier $\varepsilon_\ell^{-2}\dK$) if there is a perfect symmetric $A$-bilinear pairing $\Psi$ on $A^3$ such that
\begin{equation}\label{eq:pairing}
\Psi\big(\sigma x,(\tilde\cc\sigma\tilde\cc)y\big)=\varepsilon_\ell(\sigma)^{-2}\,\Psi(x,y)\qquad(\sigma\in G_K,\ x,y\in A^3).
\end{equation}
This is the notion of a polarized and odd pair of \cite[\S1.5.1]{CEG22} and \cite[\S2.1]{BLGGT14}, for the field $K$, the representation of $G_K$ on $A^3$ and the character $\varepsilon_\ell^{-2}\dK$ of $G_\Q$: taking $\tilde\cc$ as the element of $G_\Q\smallsetminus G_K$ fixed in \cite[\S1.5.1]{CEG22} (denoted $\gamma_0$ there), the two conditions there are \eqref{eq:pairing} and $\Psi(y,x)=-(\varepsilon_\ell^{-2}\dK)(\tilde\cc)\Psi(x,y)=\Psi(x,y)$, and oddness is $(\varepsilon_\ell^{-2}\dK)(\tilde\cc)=-1$.

Let $\Gthree$ be the group scheme of Clozel, Harris and Taylor \cite[\S2.1]{CHT08}: the semidirect product of $\Gthree^0=\GL_3\times\GL_1$ by a group $\{1,\jmath\}$ of order two, with $\jmath(g,t)\jmath^{-1}=(t\cdot{}^tg^{-1},t)$, and let $\mult\colon\Gthree\to\GL_1$ be the character with $\mult(g,t)=t$ and $\mult(\jmath)=-1$.  By \cite[Lemma~2.1.1]{CHT08}, a polarized action of $G_K$ on $A^3$ together with a pairing $\Psi$ is the same as a continuous homomorphism $G_\Q\to\Gthree(A)$ that maps $G_K$ to $\Gthree^0(A)$ by $\sigma\mapsto(\sigma|_{A^3},\varepsilon_\ell(\sigma)^{-2})$, induces an isomorphism of $G_\Q/G_K$ with $\Gthree/\Gthree^0$, and has \emph{multiplier} $\varepsilon_\ell^{-2}\dK$, where the multiplier of a homomorphism to $\Gthree$ is its composite with $\mult$.  It is called a \emph{prolongation}.  Changing $\Psi$ by a scalar conjugates it by an element of $\{1\}\times\GL_1(A)$ \cite[\S1.5.1]{CEG22}.

\needspace{4\baselineskip}\begin{lemma}\label{lem:polarized}
There is a perfect symmetric $\overline\Z_p$-bilinear pairing $\Psi_\rho$ on $\overline\Z_p^3$ satisfying \eqref{eq:pairing} for $\rho$ (with $\ell=p$); it is unique up to a unit.  In particular $\rho$ and $\rhob$ are polarized, and the prolongation of $\rho$ defined by $\Psi_\rho$ lifts the prolongation of $\rhob$ defined by the reduction of $\Psi_\rho$.
\end{lemma}

\begin{proof}
By (F4) there is a nondegenerate $\overline\Q_p$-bilinear pairing $\Psi_\rho$ with \eqref{eq:pairing}: an isomorphism $\rho^\cc\to\rho^\vee\otimes\varepsilon_p^{-2}$ sends $y$ to the linear form $\Psi_\rho(\,\cdot\,,y)$.  This isomorphism maps the lattice $\overline\Z_p^3$ onto a stable lattice of the dual, which by (F6) is a multiple of the dual lattice, and after scaling $\Psi_\rho$ is perfect on $\overline\Z_p^3$.  By Schur's lemma it is unique up to a scalar.  The pairing $(x,y)\mapsto\Psi_\rho(y,x)$ also satisfies \eqref{eq:pairing}: replacing $\sigma$ by $\tilde\cc\sigma\tilde\cc$ in \eqref{eq:pairing} and using $\tilde\cc^2=1$ and $\varepsilon_p(\tilde\cc\sigma\tilde\cc)=\varepsilon_p(\sigma)$ gives $\Psi_\rho((\tilde\cc\sigma\tilde\cc)y,\sigma x)=\varepsilon_p(\sigma)^{-2}\Psi_\rho(y,x)$.  So $\Psi_\rho(y,x)=\pm\Psi_\rho(x,y)$, and the sign is $+$ because a nondegenerate alternating form does not exist in odd dimension.  (This is the argument of the proof of \cite[Lemma~1.5.3]{CEG22}.)
\end{proof}

\subsection{The residual representation is reasonable}
Calegari, Emerton and Gee call a representation $G_K\to\GL_3(\Fbar_p)$ \emph{reasonable} if it is polarizable and odd, its restriction to $G_{K(\zeta_p)}$ is irreducible, $\zeta_p\notin K$, and $p>2(3+1)=8$ \cite[Definition~2.1.6]{CEG22}.

\begin{proposition}\label{prop:reasonable}
The representation $\rhob$ is reasonable.
\end{proposition}

\begin{proof}
It is polarized by \cref{lem:polarized}; $p\ge17$; and $\zeta_p\notin K$.  It remains to prove that $\rhob|_{G_{K(\zeta_p)}}$ is irreducible.  The extension $K(\zeta_p)/K$ is cyclic of degree $p-1$, since $K\cap\Q(\zeta_p)=\Q$.  Suppose that $\rhob|_{G_{K(\zeta_p)}}$ is reducible.  By Clifford's theorem it is a direct sum of irreducible representations that are conjugate under $G_K$; each occurs with multiplicity one, because the quotient $G_K/G_{K(\zeta_p)}$ is cyclic (a constituent extends to its stabilizer).  As the dimension is $3$, there are three distinct conjugate characters, and $\rhob$ is induced from a character of the subgroup of index $3$ containing $G_{K(\zeta_p)}$, that is, of $G_{K'}$ with $K'$ the cubic subfield of $K(\zeta_p)/K$.  Hence $\rhob\isom\rhob\otimes\eta$ for a character $\eta$ of order $3$ of $\Gal(K'/K)$.  The extension $K'/K$ is totally ramified at $v$, so $\eta|_{I_v}=\epsb^{\pm(p-1)/3}|_{I_v}$.

For $d\ge1$ let $\bar\varepsilon_{p,d}\colon I_v\to\Fbar_p^\times$ be a fundamental character of level $d$; so $\bar\varepsilon_{p,1}=\epsb|_{I_v}$, and $\bar\varepsilon_{p,d}^{(p^d-1)/(p-1)}=\bar\varepsilon_{p,1}$.  By (F2) and Fontaine--Laffaille theory \cite[Th\'eor\`eme~5.3]{FontaineLaffaille} ($K_v=\Q_p$, weights $\{0,1,2\}$, $p>3$), the semisimplification of $\rhob|_{I_v}$ is, up to replacing every character by its inverse, one of
\begin{enumerate}[(i)]
\item $1\oplus\bar\varepsilon_{p,1}\oplus\bar\varepsilon_{p,1}^2$;
\item $\bar\varepsilon_{p,1}^{k_1}\oplus\bar\varepsilon_{p,2}^{k_2+pk_3}\oplus\bar\varepsilon_{p,2}^{k_3+pk_2}$ with $\{k_1,k_2,k_3\}=\{0,1,2\}$;
\item $\bar\varepsilon_{p,3}^{x}\oplus\bar\varepsilon_{p,3}^{px}\oplus\bar\varepsilon_{p,3}^{p^2x}$ with $x=k_1+k_2p+k_3p^2$ and $\{k_1,k_2,k_3\}=\{0,1,2\}$.
\end{enumerate}
This multiset of characters is stable under multiplication by $\eta|_{I_v}$, which has order $3$.

In case (i), $\eta\cdot1\in\{1,\bar\varepsilon_{p,1},\bar\varepsilon_{p,1}^2\}$ forces $(p-1)/3\equiv0,\pm1$ or $\pm2\pmod{p-1}$, which is false for $p\ge13$.  In case (ii), $\bar\varepsilon_{p,2}^{k_2+pk_3}$ is not a power of $\bar\varepsilon_{p,1}$, because $k_2+pk_3\equiv k_2-k_3\not\equiv0\pmod{p+1}$; so $\bar\varepsilon_{p,1}^{k_1}$ is the only character of level $1$ in the multiset, and $\eta\bar\varepsilon_{p,1}^{k_1}=\bar\varepsilon_{p,1}^{k_1}$, which is false.  In case (iii), $\eta=\bar\varepsilon_{p,3}^{\pm(p^3-1)/3}$ on $I_v$ permutes the three characters cyclically, so $(p-1)x$ or $(p^2-1)x$ is congruent to $\pm(p^3-1)/3$ modulo $p^3-1$.  Put $D=p^2+p+1$.  The first congruence says $x\equiv\pm D/3\pmod D$.  The second says $(p+1)x\equiv\pm D/3\pmod D$; since $(p+1)(-p)\equiv1\pmod D$ and $p\cdot D/3\equiv D/3\pmod D$ (as $3\mid p-1$), it also gives $x\equiv\pm D/3\pmod D$.  But $x\equiv(k_1-k_3)+(k_2-k_3)p\pmod D$, a nonzero integer of absolute value at most $2p+2<D/3$.  This is a contradiction.
\end{proof}

\subsection{Compatible systems}\label{sec:systems}
We recall the terminology of \cite[\S1.5.4]{CEG22} and \cite[\S5.1]{BLGGT14} for the field $K$ and rank $3$.  A \emph{compatible system} $\Rsys$ of three-dimensional representations of $G_K$ with coefficients in a number field $M$ consists of a finite set of primes of $K$ (the \emph{bad} primes), a monic cubic polynomial $Q_\q(X)\in M[X]$ for each prime $\q$ of $K$ that is not bad, a continuous semisimple representation
\[
R_\lambda\colon G_K\to\GL_3(\overline M_\lambda)
\]
for each prime $\lambda$ of $M$, and a multiset $H_\tau$ of three integers for each embedding $\tau\colon K\to\overline M$, such that, if $\ell$ is the residue characteristic of $\lambda$: for every $\q\nmid\ell$ that is not bad, $R_\lambda$ is unramified at $\q$ and $R_\lambda(\Frob_\q)$ has characteristic polynomial $Q_\q$; for $\q\mid\ell$, $R_\lambda|_{G_{K_\q}}$ is de Rham, and crystalline if $\q$ is not bad, and the Hodge--Tate weights of $R_\lambda$ with respect to $\tau$ are $H_\tau$.  The system is \emph{regular} if each $H_\tau$ consists of three distinct integers, and \emph{polarized} (and odd, with multiplier $\varepsilon_\ell^{-2}\dK$) if every $R_\lambda$ is polarized in the sense of \cref{sec:polar}.  It is \emph{weakly irreducible} if there is a set of rational primes $\ell$ of positive Dirichlet density such that $R_\lambda$ is irreducible for all $\lambda\mid\ell$ \cite[Definition~1.5.10]{CEG22}.  We regard $M$ as a subfield of $\Qbar$, with $\overline M=\Qbar$, in such a way that the \emph{$p$-adic member} $R_p$ of the system is the member at the prime of $M$ induced by $\iota_p$, viewed over $\overline\Q_p$ through $\iota_p$.

Let $\rhob_{\mathcal G}\colon G_\Q\to\Gthree(\Fbar_p)$ be the prolongation of $\rhob$ given by the reduction of $\Psi_\rho$.  A \emph{polarized component at $3$} is an irreducible component of the generic fiber of the universal ring of framed liftings of $\rhob_{\mathcal G}|_{G_{\Q_3}}$ to $\Gthree$ with multiplier $\varepsilon_p^{-2}\dK$ and a fixed inertial type.  The prime $3$ is ramified in $K$, and this is the case for which \cite[\S1.5.19]{CEG22} works with $\Gthree$-valued liftings.  A \emph{polarized component at $p$} is an irreducible component of the generic fiber of the universal ring of framed potentially semistable liftings of $\rhob|_{G_{K_v}}$ of a fixed inertial type and fixed Hodge--Tate weights.  As $p$ splits in $K$, this is the same as a component for the $\Gthree$-valued liftings at $p$ \cite[Lemma~1.5.20]{CEG22}.  A polarized component $\mathcal C$ at $p$ with distinct Hodge--Tate weights is \emph{globally realizable} \cite[Definition~2.1.9]{CEG22} if there are a CM field $F$, a regular, polarized and odd, weakly irreducible compatible system of representations of $G_F$ whose residual representation at $p$ is reasonable, and a place of the maximal totally real subfield of $F$ with completion $\Q_p$ at which the prolongation of the $p$-adic member of the system has residual representation isomorphic to $\rhob_{\mathcal G}|_{G_{\Q_p}}$ and defines a point of $\mathcal C$.

\begin{theorem}[Calegari--Emerton--Gee]\label{thm:CEG}
Let $\Cthree$ be a polarized component at $3$, and let $\Cp$ be a polarized component at $p$ with Hodge--Tate weights $\{0,1,2\}$ which is globally realizable.  Then there is a regular, polarized and odd, weakly irreducible compatible system $\Rsys=\{R_\lambda\}$ of three-dimensional representations of $G_K$ such that:
\begin{enumerate}[(1)]
\item the $p$-adic member $R_p$ is a lift of $\rhob$, and it is unramified outside $\{\p,v,\bar v\}$;
\item the prolongation of $R_p$, restricted to $G_{\Q_3}$, defines a point of $\Cthree$, and $R_p|_{G_{K_v}}$ defines a point of $\Cp$.
\end{enumerate}
\end{theorem}

\begin{proof}
This is \cite[Theorem~4.2.11]{CEG22} (for components at places of the maximal totally real subfield that are ramified in the CM field, see \cite[\S1.5.19 and Convention~1.5.22]{CEG22}) for the CM field $K$, with maximal totally real subfield $\Q$, in dimension $n=3$ (the theorem requires $n$ odd or $n=2$), for the residual representation $\rhob$ with the character $\epsb^{-2}\bar\delta_{K/\Q}$, the set of places $\{3,p\}$ of $\Q$, and the lift $\varepsilon_p^{-2}\dK$ of that character.  Its hypotheses hold: $\rhob$ is polarized and reasonable (\cref{lem:polarized}, \cref{prop:reasonable}); the set $\{3,p\}$ contains $p$ and the primes at which $\rhob$ or $\epsb^{-2}\bar\delta_{K/\Q}$ is ramified, by (F1); the character $\varepsilon_p^{-2}\dK$ is de Rham and unramified outside $\{3,p\}$; a polarized component is given at each of the two places; and the component at the place $p$ is globally realizable, by hypothesis (in all uses below this is \cref{lem:realizable}, with the field of \cite[Definition~2.1.9]{CEG22} equal to $K$).

\emph{The place $3$.}  At a place not above $p$ of the set $S$ of \cite[Theorem~4.2.11]{CEG22}, here $\{3,p\}$, that theorem asks only for a polarized component in the sense of \cite[\S1.5.19]{CEG22}, where such components are defined, following Bellovin and Gee, at every finite place of the maximal totally real subfield, including the places that are inert or ramified in the CM field; global realizability is asked only at the places above $p$.  So $\Cthree$ may be any polarized component at $3$ (\cref{sec:systems}).

In the proof of \cite[Theorem~4.2.11]{CEG22}, a component at a place of $S$ not above $p$ is imposed on auxiliary compatible systems by \cite[Lemmas~4.2.3 and~4.2.4]{CEG22}, and kept through the component swapping and descent of \cite[Lemmas~4.1.8, 4.2.1 and~4.2.9]{CEG22}.  For such a component these steps use two results of Bellovin and Gee, which allow at a place prime to $p$ any component of a $\Gthree$-valued lifting ring of fixed inertial type, also when the place is inert or ramified in the CM field \cite[\S5.1]{BellovinGee19}: global deformation rings with given components at all places of $S$ have Krull dimension at least one \cite[Corollary~5.1.1]{BellovinGee19}, which is \cite[Proposition~1.5.24]{CEG22}; and, given a suitable potentially diagonalizably automorphic lift over a CM extension, there is a lift on the given components \cite[Theorem~5.2.1]{BellovinGee19}, which gives the lift in \cite[Lemma~4.2.3]{CEG22}.  The latter result asks for potential diagonalizability, a notion defined for $\GL_n$-valued liftings \cite[\S1.4]{BLGGT14}, only at the places above $p$, which split in the CM field in \cite[Lemma~4.2.3]{CEG22}; and the finiteness of the deformation rings rests on \cite[Lemma~1.5.27]{CEG22}, which passes to a base change in which every place of $S$ splits \cite[Lemma~1.2.3]{BLGGT14}.

The theorem gives a regular, polarized and odd, weakly irreducible compatible system together with a compatible system of characters of $G_\Q$ whose $p$-adic member is $\varepsilon_p^{-2}\dK$.  A compatible system of characters is determined by one member, so its member at $\lambda\mid\ell$ is $\varepsilon_\ell^{-2}\dK$, and every $R_\lambda$ is polarized in the sense of \cref{sec:polar}.  Conclusions (1) and (2) are those of \cite[Theorem~4.2.11]{CEG22}, read with \cite[Convention~1.5.22 and Lemma~1.5.20]{CEG22}: the $p$-adic member lifts $\rhob$, is unramified outside the places above $3$ and $p$, that is, outside $\{\p,v,\bar v\}$, and lies on the given components.

\emph{A second proof.}  For the component $\Cp$ of \cref{sec:components}, the only one used below, the theorem also holds without the component swapping of \cite[\S4.2]{CEG22}.  As $p$ splits in $K$ and the points of $\Cp$ are potentially diagonalizable \cite[Lemma~1.4.3~(2)]{BLGGT14}, it follows from the lifting argument of Bellovin and Gee \cite[Theorem~5.2.1]{BellovinGee19}, written out in \cref{lem:3zp-lift} for $p\equiv2\pmod 3$, together with the proof of \cref{lem:members-polarized}, as \cref{rem:3zp-CEG} shows.
\end{proof}

\subsection{The two components}\label{sec:components}
\emph{At $p$.}  By (F2), $\rho|_{G_{K_v}}$ is a point of the generic fiber of the universal ring of framed crystalline liftings of $\rhob|_{G_{K_v}}$ with Hodge--Tate weights $\{0,1,2\}$.  This generic fiber is regular, and it is a union of irreducible components of the generic fiber of the ring of semistable liftings with the same weights, namely those on which the monodromy operator vanishes identically \cite[Theorem~3.3.7 and the paragraph before it]{BellovinGee19} (see also \cite{Kisin08}).  Let $\Cp$ be its irreducible component through $\rho|_{G_{K_v}}$.  It is a polarized component at $p$, with trivial inertial type, and every point of $\Cp$ is crystalline.  To show that $\Cp$ is globally realizable (\cref{lem:realizable}), we first put $\rho$ itself in a compatible system.

\begin{lemma}\label{lem:members-polarized}
The representation $\rho$ is the $p$-adic member of a compatible system $\{\rho_\lambda\}$ of three-dimensional representations of $G_K$, with coefficient field $M_\rho\subset\Qbar$, which is regular, weakly irreducible, and polarized and odd with the multipliers $\varepsilon_\ell^{-2}\dK$: every $\rho_\lambda$ is polarized in the sense of \cref{sec:polar}.
\end{lemma}

\begin{proof}
(1) \emph{The system.}  We apply \cite[Theorem~5.5.1]{BLGGT14} to $(\rho,\varepsilon_p^{-2}\dK)$.  Its hypotheses hold.  The field $K$ is an imaginary CM field, $\zeta_p\notin K$, and $p\ge17\ge2(3+1)$.  The pair $(\rho,\varepsilon_p^{-2}\dK)$ is a totally odd, regular algebraic, polarized $p$-adic representation in the sense of \cite[\S2.1]{BLGGT14}: the pairing $\Psi_\rho$ of \cref{lem:polarized} is symmetric and satisfies \eqref{eq:pairing}, and $(\varepsilon_p^{-2}\dK)(\tilde\cc)=-1$; $\rho$ is unramified outside the primes dividing $3pc$, and de Rham with distinct Hodge--Tate weights at $v$ and $\bar v$ by (F2).  It is potentially diagonalizable at $v$ and $\bar v$ by \cite[Lemma~1.4.3~(2)]{BLGGT14}, because $K_v=K_{\bar v}=\Q_p$, $\rho$ is crystalline there and its weights lie in $[0,p-2]$.  And $\rhob|_{G_{K(\zeta_p)}}$ is irreducible (\cref{prop:reasonable}).  The theorem puts $\rho$ in a compatible system $\{\rho_\lambda\}$ of representations of $G_K$, with coefficient field $M_\rho\subset\Qbar$, which we embed so that $\rho$ is the member at the prime of $M_\rho$ induced by $\iota_p$: each $\rho_\lambda\colon G_K\to\GL_3(\overline M_\lambda)$ is semisimple, and there are a finite set $S$ of primes of $K$, which we take stable under $\cc$ and containing the primes above $3p$, and polynomials $Q_\q\in M_\rho[X]$ for $\q\notin S$, such that $\rho_\lambda$ is unramified at every $\q\notin S$ prime to $\lambda$ and $\rho_\lambda(\Frob_\q)$ has characteristic polynomial $Q_\q$.  Its Hodge--Tate weights are those of $\rho$, $\{0,1,2\}$ at both embeddings, so it is regular.

(2) \emph{Duality.}  For $\q\notin S$ let $Q_\q^*(X)\in M_\rho[X]$ be the monic polynomial whose roots are the $\Nm\q^2/\alpha$, $\alpha$ running over the roots of $Q_\q$.  Since $\tilde\cc\Frob_\q\tilde\cc$ is a Frobenius element at $\bar\q$ and $\varepsilon_\ell(\Frob_\q)=\Nm\q^{-1}$, the characteristic polynomials of $\rho_\lambda^\cc(\Frob_\q)$ and of $(\rho_\lambda^\vee\otimes\varepsilon_\ell^{-2})(\Frob_\q)$ are $Q_{\bar\q}$ and $Q_\q^*$.  For $\lambda$ the prime of $\rho$ they are equal, because $\rho^\cc\isom\rho^\vee\otimes\varepsilon_p^{-2}$ (F4); so $Q_{\bar\q}=Q_\q^*$ in $M_\rho[X]$, and by the Chebotarev density theorem and the Brauer--Nesbitt theorem $\rho_\lambda^\cc\isom\rho_\lambda^\vee\otimes\varepsilon_\ell^{-2}$ for every $\lambda$, $\ell$ being the residue characteristic of $\lambda$.

(3) \emph{Constituents.}  Fix $\lambda$ and write $\rho_\lambda=\bigoplus_{\alpha\in\mathcal A}V_\alpha$ with $V_\alpha$ irreducible.  The $V_\alpha$ are pairwise non-isomorphic, since the Hodge--Tate weights of $\rho_\lambda$ at each embedding are distinct.  By (2) there is an involution $\alpha\mapsto\alpha^*$ of $\mathcal A$ with $V_\alpha^\cc\isom V_{\alpha^*}^\vee\otimes\varepsilon_\ell^{-2}$.

(4) \emph{An automorphic restriction.}  By \cite[Lemma~5.3.1~(1)]{BLGGT14} there is a finite Galois extension $K^1/K$ such that, for every $\lambda$, $\sigma\mapsto\rho_\lambda(\sigma)$ induces an isomorphism of $\Gal(K^1/K)$ with $G_\lambda/G_\lambda^0$, where $G_\lambda$ is the Zariski closure of $\rho_\lambda(G_K)$ and $G_\lambda^0$ its identity component.  Apply \cite[Theorem~4.5.1]{BLGGT14} with $F=F_0=K$, the single representation $(\rho,\varepsilon_p^{-2}\dK)$ (its hypotheses were checked in (1)), an isomorphism $\imath\colon\overline\Q_p\to\C$, and $F^{(\mathrm{avoid})}=K^1$: there are a finite CM extension $F'/K$, Galois and linearly disjoint from $K^1$ over $K$, and a regular algebraic, cuspidal, polarized automorphic representation $(\pi,\chi)$ of $\GL_3(\A_{F'})$ in the sense of \cite[\S2.1]{BLGGT14} with $(r_{p,\imath}(\pi),r_{p,\imath}(\chi)\varepsilon_p^{-2})\isom(\rho|_{G_{F'}},\varepsilon_p^{-2}\dK|_{G_{(F')^+}})$.  For each $\lambda$ fix an isomorphism $j_\lambda\colon\overline M_\lambda\to\C$ inducing $\imath\circ\iota_p$ on $M_\rho$.  Both $\rho_\lambda|_{G_{F'}}$ (as $F'/K$ is Galois) and $r_{\ell,j_\lambda}(\pi)$ are semisimple.  At a prime $w$ of $F'$ at which $\pi$ is unramified, above a prime $\q\notin S$ of $K$ prime to $\ell p$, both $\rho_\lambda(\Frob_w)$ and $r_{\ell,j_\lambda}(\pi)(\Frob_w)$ have as characteristic polynomial the image under $j_\lambda^{-1}$ of that of $\rec(\pi_w\otimes|\det|^{-1})(\Frob_w)$: for $r_{\ell,j_\lambda}(\pi)$ by \cite[Theorem~2.1.1~(2)]{BLGGT14}, and for $\rho_\lambda$ because its characteristic polynomial is given by the same polynomial over $M_\rho$ as that of $\rho(\Frob_w)=r_{p,\imath}(\pi)(\Frob_w)$.  So $\rho_\lambda|_{G_{F'}}\isom r_{\ell,j_\lambda}(\pi)$ by the Chebotarev density and Brauer--Nesbitt theorems.  Likewise $r_{\ell,j_\lambda}(\chi)=\dK|_{G_{(F')^+}}$: this holds for $\ell=p$, so $\chi$ has finite order, and the $r_{\ell,j}(\chi)$ form a compatible system of characters.

The Zariski closure $H_\lambda$ of $\rho_\lambda(G_{F'})$ has finite index in $G_\lambda$, so it contains $G_\lambda^0$; and $G_{F'}$ maps onto $\Gal(K^1/K)=G_\lambda/G_\lambda^0$.  So $H_\lambda=G_\lambda$.  Hence each $V_\alpha$ is irreducible as a representation of $G_{F'}$, and $V_\alpha\not\isom V_\beta$ as representations of $G_{F'}$ for $\alpha\ne\beta$ (a map commuting with $\rho_\lambda(G_{F'})$ commutes with $H_\lambda=G_\lambda$).  As $F'$ is a CM field, $\tilde\cc$ normalizes $G_{F'}$, so the same holds for the $V_\alpha^\cc$ and the $V_\beta^\vee\otimes\varepsilon_\ell^{-2}$.

(5) \emph{The pairing.}  For a closed subgroup $H\subset G_K$ normalized by $\tilde\cc$, let $\mathcal B_H$ be the space of bilinear forms $\Psi$ on the space of $\rho_\lambda$ with $\Psi(\sigma x,(\tilde\cc\sigma\tilde\cc)y)=\varepsilon_\ell(\sigma)^{-2}\Psi(x,y)$ for $\sigma\in H$; sending $\Psi$ to $y\mapsto\Psi(\cdot\,,y)$ identifies $\mathcal B_H$ with $\Hom_H(\rho_\lambda^\cc,\rho_\lambda^\vee\otimes\varepsilon_\ell^{-2})$.  By (3), (4) and Schur's lemma, $\Hom_H(V_\alpha^\cc,V_\beta^\vee\otimes\varepsilon_\ell^{-2})$ has dimension $1$ if $\beta=\alpha^*$ and $0$ otherwise, both for $H=G_K$ and for $H=G_{F'}$.  So $\mathcal B_{G_K}\subset\mathcal B_{G_{F'}}$ have the same dimension $|\mathcal A|$, and they are equal.  By \cite[Theorem~2.1.1~(1)]{BLGGT14} and the definitions of \cite[\S2.1]{BLGGT14}, $(\rho_\lambda|_{G_{F'}},\varepsilon_\ell^{-2}\dK|_{G_{(F')^+}})$ is a totally odd polarized representation: taking for the complex conjugation at an infinite place of $(F')^+$ the element $\tilde\cc$, which lies in $G_{(F')^+}$, there is a nondegenerate symmetric $\Phi\in\mathcal B_{G_{F'}}$.  As $\mathcal B_{G_{F'}}=\mathcal B_{G_K}$, $\Phi$ satisfies \eqref{eq:pairing} for all $\sigma\in G_K$, and $\rho_\lambda$ is polarized.

(6) \emph{Weak irreducibility.}  By \cite[Theorem~1.7]{PatrikisTaylor15} there is a set $L'$ of rational primes of positive Dirichlet density such that $r_{\ell,j}(\pi)$ is irreducible for every $\ell\in L'$ and every $j$.  For $\lambda$ above $\ell\in L'$, $\rho_\lambda|_{G_{F'}}$ is irreducible, hence so is $\rho_\lambda$.
\end{proof}

\needspace{5\baselineskip}\begin{lemma}\label{lem:realizable}
The component $\Cp$ is globally realizable.
\end{lemma}

\begin{proof}
By \cref{lem:members-polarized}, $(\{\rho_\lambda\},\{\varepsilon_\ell^{-2}\dK\})$ is a regular, polarized and odd, weakly irreducible compatible system of representations of $G_K$.  Its residual representation at $p$ is $\rhob$, which is reasonable (\cref{prop:reasonable}); the prolongation of $\rho$ defined by $\Psi_\rho$ (\cref{lem:polarized}) has multiplier $\varepsilon_p^{-2}\dK$, whose restriction to $G_{\Q_p}$ is the multiplier of $\Cp$; and the restriction of this prolongation to $G_{\Q_p}$, at the place $p$ of $\Q$, lies on $\Cp$ by the definition of $\Cp$ (\cite[Lemma~1.5.20]{CEG22}, as $p$ splits in $K$).  These are the conditions of \cite[Definition~2.1.9]{CEG22} with $F=K$.
\end{proof}

\emph{At $3$.}  The prolongation of $\rho$ defined by $\Psi_\rho$ (\cref{lem:polarized}), restricted to $G_{\Q_3}$, is a lifting of $\rhob_{\mathcal G}|_{G_{\Q_3}}$ with multiplier $\varepsilon_p^{-2}\dK$.  Let $\Cthree$ be any irreducible component through it of the generic fiber of the lifting ring of its inertial type.

\begin{lemma}\label{lem:lifts-at-3}
Let $\rho'\colon G_{K_\p}\to\GL_3(\overline\Z_p)$ be a continuous representation whose reduction, restricted to $I_\p$, is $\bar\kappa|_{I_\p}$ times a unipotent representation.  Then there is a nilpotent matrix $N$ such that $\rho'(\sigma)=\kappa(\sigma)\exp(t_p(\sigma)N)$ for all $\sigma\in I_\p$.  In other words, $\WD(\rho')=(\phi,N)$ with $\phi|_{I_\p}=\kappa|_{I_\p}$, a scalar.  (The proof uses only that $p\notin\{2,3,13\}$.)
\end{lemma}

\begin{proof}
Let $I_\p^{\mathrm w}\subset I_\p$ be the wild inertia subgroup, a pro-$3$ group.  The kernel of reduction is a pro-$p$ group and $p\ne3$, so $\rho'(I_\p^{\mathrm w})$ maps isomorphically onto its reduction $\bar\kappa(I_\p^{\mathrm w})$, of order $1$ or $3$ (a unipotent representation over $\Fbar_p$ is trivial on a pro-$3$ group).  An element of order dividing $3$ of $\GL_3(\overline\Z_p)$ whose reduction is a scalar is a scalar, since its eigenvalues lie in $\mu_3$, which injects into the residue field.  So $\rho'\otimes\kappa^{-1}$ is trivial on $I_\p^{\mathrm w}$.  Let $g$ be the image under $\rho'\otimes\kappa^{-1}$ of a topological generator of the tame inertia group.  Its reduction is unipotent, so its eigenvalues are congruent to $1$.  The residue field of $K_\p$ has three elements, so a Frobenius element conjugates the tame inertia group by $\sigma\mapsto\sigma^{3^{\pm1}}$; hence $g$ is conjugate to $g^3$, the multiset of eigenvalues of $g$ is stable under $t\mapsto t^3$, and each eigenvalue satisfies $t^{3^j-1}=1$ for some $j\in\{1,2,3\}$: its order divides $2$, $8$ or $26$.  A root of unity congruent to $1$ has $p$-power order, and $p\nmid2\cdot8\cdot26=2^5\cdot13$ (this is where $p\ne2,13$ is used).  So $g$ is unipotent, the closure of the group generated by $g$ is $\{\exp(xN):x\in\Z_p\}$ with $N=\log g$, and the tame inertia group acts through its quotient $\Z_p(1)$.
\end{proof}

\subsection{The system and its \texorpdfstring{$p$}{p}-adic member}\label{sec:S}
From now on, $\Rsys=\{R_\lambda\}$ denotes a compatible system given by \cref{thm:CEG} for the component $\Cp$ of \cref{sec:components} (\cref{lem:realizable}) and some polarized component at $3$.  Unless said otherwise the component at $3$ is $\Cthree$.  Let $M\subset\Qbar$ be its field of coefficients.  Its $p$-adic member $R_p$ has the following properties.
\begin{enumerate}[(P1)]
\item $R_p$ is a lift of $\rhob$ and is unramified outside $\{\p,v,\bar v\}$.
\item $R_p$ is crystalline at $v$ and $\bar v$ with Hodge--Tate weights $\{0,1,2\}$.  Hence $H_\tau=\{0,1,2\}$ for both embeddings $\tau$ of $K$.
\item $R_p|_{I_\p}\isom\kappa\otimes\exp(t_pN)$ for a nilpotent matrix $N$.
\end{enumerate}
Indeed (P1) is \cref{thm:CEG}~(1).  For (P2): $R_p|_{G_{K_v}}$ defines a point of $\Cp$, all of whose points are crystalline with weights $\{0,1,2\}$; and $R_p^\cc\isom R_p^\vee\otimes\varepsilon_p^{-2}$, which turns the weights $h$ at $v$ into the weights $2-h$ at $\bar v$.  For (P3): apply \cref{lem:lifts-at-3} to $R_p|_{G_{K_\p}}$, using \eqref{eq:F3bar}.  (P3) holds for \emph{every} lift of $\rhob|_{G_{K_\p}}$; the choice of the component at $3$ only decides whether $N$ can be zero (\cref{prop:notscalar}).

\subsection{What the other members inherit}\label{sec:members}

\begin{lemma}\label{lem:lgc-members}
Let $\Rsys=\{R_\lambda\}$ be a regular, polarized and odd, weakly irreducible compatible system of three-dimensional representations of $G_K$, with coefficient field $M$ (for instance a system given by \cref{thm:CEG}), and let $\q$ be a prime of $K$.  There are an embedding $\imath_\q\colon M\to\C$ and a Weil--Deligne representation $W_\q$ of $W_{K_\q}$ over $\C$ such that
\[
j\,\WD\big(R_\lambda|_{G_{K_\q}}\big)^{\Fss}\isom W_\q
\]
for every prime $\lambda$ of $M$, including those above the residue characteristic of $\q$, and every isomorphism $j\colon\overline M_\lambda\to\C$ that restricts to $\imath_\q$ on $M$.  (For $\lambda$ above the residue characteristic of $\q$, $\WD$ is Fontaine's Weil--Deligne representation of the de Rham representation $R_\lambda|_{G_{K_\q}}$.)  In particular:
\begin{enumerate}[(a)]
\item if $R_{\lambda_0}$ is unramified at $\q$ for some prime $\lambda_0$ of $M$ not above the residue characteristic of $\q$, or crystalline at $\q$ for some $\lambda_0$ above it, then $R_\lambda$ is unramified at $\q$ for every $\lambda$ not above the residue characteristic of $\q$, and crystalline at $\q$ for every $\lambda$ above it;
\item the restrictions to $I_\q$ of the Weil--Deligne representations of the $R_\lambda|_{G_{K_\q}}$ correspond to one another under isomorphisms of their coefficient fields that are the identity on $M$, and their monodromy operators have the same Jordan type.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $r$ be the residue characteristic of $\q$.  By \cite[Theorem~2.1.16]{CEG22}, applied to $\Rsys$, its compatible system of multipliers $\{\varepsilon_\ell^{-2}\dK\}$ and the set $\{r\}$ of places of $\Q$, there is a finite Galois extension $F'/K$ of CM fields such that $r$ splits completely in its maximal totally real subfield $(F')^+$ and the restriction of $\Rsys$ to $G_{F'}$ is automorphic \cite[\S1.5.4]{CEG22}: there are a regular algebraic, cuspidal, polarized automorphic representation $(\Pi',\chi')$ of $\GL_3(\A_{F'})$ in the sense of \cite[\S2.1]{BLGGT14} and an embedding $\imath_\q\colon M\to\C$ such that, at almost all primes $w$ of $F'$, $\Pi'_w$ is unramified and $\rec(\Pi'_w\otimes|\det|^{-1})(\Frob_w)$ has as characteristic polynomial the image under $\imath_\q$ of that of the $R_\lambda(\Frob_w)$ \cite[\S5.1]{BLGGT14}.  Let $\lambda$ be a prime of $M$, $\ell$ its residue characteristic, and $j\colon\overline M_\lambda\to\C$ an isomorphism restricting to $\imath_\q$ on $M$.  Both $R_\lambda|_{G_{F'}}$ (as $F'/K$ is Galois) and the representation $r_{\ell,j}(\Pi')$ of \cite[Theorem~2.1.1]{BLGGT14} are semisimple, with the same characteristic polynomials of Frobenius at almost all primes, by \cite[Theorem~2.1.1~(2)]{BLGGT14}; so $R_\lambda|_{G_{F'}}\isom r_{\ell,j}(\Pi')$ by the Chebotarev density and Brauer--Nesbitt theorems.  Let $y$ be a place of $F'$ above $\q$, and $y^+$ the place of $(F')^+$ below $y$.  As $r$ splits completely in $(F')^+$, the completion of $(F')^+$ at $y^+$ is $\Q_r$; as $F'=(F')^+K$, the completion $F'_y$ is generated over it by $K_\q$, so $F'_y=K_\q$, for every choice of $y$.  Hence $y^+$ is split, inert or ramified in $F'$ as $\q$ is over $r$; for $\q=\p$ it is ramified.  Put $W_\q=\rec(\Pi'_y\otimes|\det|^{-1})$.

If $\ell\ne r$, then $j\WD(R_\lambda|_{G_{F'_y}})^{\Fss}\isom W_\q$ by \cite[Theorem~2.1.1~(2)]{BLGGT14}, which is stated for a regular algebraic, cuspidal, polarized pair in the sense of \cite[\S2.1]{BLGGT14} over a CM field, and for every place of that field not above $\ell$.  If $\ell=r$, the same isomorphism, monodromy operators included, is the second assertion of \cite[Theorem~1.1]{BLGGTlgc2}, applied to $F'$, $(\Pi',\chi')$, $j$ and the place~$y$.

That theorem concerns an imaginary CM field $F$, a RAECSDC (regular algebraic, essentially conjugate self-dual, cuspidal) pair $(\Pi,\chi)$ of $\GL_m(\A_F)$, an isomorphism $j\colon\Ql\to\C$, and every place $x\mid\ell$ of $F$, with no condition on the behavior of $x$ in $F/F^+$.  For every weight it gives $j\WD(r_{\ell,j}(\Pi)|_{G_{F_x}})^{\Fss}\prec\rec(\Pi_x\otimes|\det|^{(1-m)/2})$: the two sides have isomorphic semisimplifications, but the Jordan type of the monodromy operator of the left side may be smaller, in the dominance order, than that of the right side.  For Shin-regular weight it gives $j\WD(r_{\ell,j}(\Pi)|_{G_{F_x}})^{\Fss}\isom\rec(\Pi_x\otimes|\det|^{(1-m)/2})$, monodromy operators included.  By the definition in \cite[\S1]{BLGGTlgc2}, every weight is Shin-regular when $m$ is odd (when $m$ is even, a condition on the weight is required), so for $m=3$ the isomorphism holds.  For every $m\ge2$, every CM field and every place above $\ell$, the isomorphism with no condition on the weight is \cite[Theorem~1.1]{Caraiani14}, stated for cohomological conjugate self-dual $\Pi$ (one reduces to these by a twist, as in the proof of \cite[Theorem~2.1]{BLGGTlgc2}); that paper proves the case of even $m$ and refers to \cite{BLGGTlgc1,BLGGTlgc2} for odd $m$ \cite[\S1]{Caraiani14}, so for $m=3$ it is not an independent source.  The monodromy operator is needed when (a) is applied at the primes above $p$ (\cref{prop:members,prop:three-unram}), where that of $W_\q$ must vanish, and when (b) is applied at $\p$ to the members above $3$ (\cref{prop:three-wd}), where it must be regular.

A regular algebraic, cuspidal, polarized pair in the sense of \cite[\S2.1]{BLGGT14}, such as $(\Pi',\chi')$, is RAECSDC (the definition of a polarized pair asks in addition that $\chi_x(-1)=(-1)^m$ for $x\mid\infty$), and the two papers attach to it the same representation $r_{\ell,j}(\Pi')$, both being semisimple with the characteristic polynomials of Frobenius given by $\Pi'$ at almost all places.  The proof of \cite[Theorem~1.1]{BLGGTlgc2} treats a place that does not split over the maximal totally real subfield by passing to a solvable CM extension in which the place splits completely, so that its completion does not change, and in which the places above $\ell$ of the maximal totally real subfield split \cite[proof of Theorem~3.1 and Corollary~3.2]{BLGGTlgc2}, \cite[\S7]{BLGGTlgc1}.  As $F'_y=K_\q$, this gives the isomorphism when $\ell=r$, whether $\q$ is split, inert or ramified in $K$; all three cases occur ($\q\in\{v,\bar v\}$, $\q=5\OO$, $\q=\p$).

For (a): a representation of $G_{K_\q}$ over $\overline M_\lambda$, with $\ell\ne r$, is unramified if and only if its Weil--Deligne representation is unramified with zero monodromy, and a de Rham representation of $G_{K_\q}$, with $\ell=r$, is crystalline if and only if its Weil--Deligne representation is unramified with zero monodromy \cite{Fontaine94pst}.  For (b): Frobenius semisimplification changes neither the restriction to inertia nor the monodromy operator.
\end{proof}

\begin{proposition}\label{prop:members}
Let $\lambda$ be a prime of $M$ of residue characteristic $\ell\notin\{3,p\}$.
\begin{enumerate}[(M1)]
\item $R_\lambda$ is unramified outside $\p$ and the primes of $K$ above $\ell$.
\item $R_\lambda$ is crystalline at the primes of $K$ above $\ell$, with Hodge--Tate weights $\{0,1,2\}$ for each embedding of $K$.
\item $R_\lambda|_{I_\p}\isom\kappa_\lambda\otimes\exp(t_\ell N_\lambda)$, where $\kappa_\lambda\colon I_\p\to\mu_3\subset\overline M_\lambda^\times$ is $\kappa|_{I_\p}$ or its inverse (after an identification of the groups $\mu_3$ of the two coefficient fields), and $N_\lambda$ is a nilpotent matrix of the same rank as the matrix $N$ of \textup{(P3)}.
\end{enumerate}
Moreover, for every prime $\q\nmid3p\ell$ of $K$, the characteristic polynomials of $R_\lambda(\Frob_\q)$ and of $R_p(\Frob_\q)$ are the images of the same polynomial $Q_\q\in M[X]$.
\end{proposition}

\begin{proof}
Apply \cref{lem:lgc-members}, comparing $R_\lambda$ with $R_p$.

(M1) and the last assertion: at a prime $\q\nmid3p\ell$, $R_p$ is unramified by (P1), so $R_\lambda$ is unramified at $\q$.  For every isomorphism $j\colon\overline M_\lambda\to\C$ restricting to $\imath_\q$ on $M$, $j$ maps the characteristic polynomial of $R_\lambda(\Frob_\q)$ to that of $W_\q(\Frob_\q)$.  Composing $j$ with the automorphisms of $\C$ that fix $\imath_\q(M)$ shows that the coefficients of the latter lie in $\imath_\q(M)$ (the fixed field in $\C$ of the automorphisms fixing a subfield $k$ is $k$); so the characteristic polynomial of $R_\lambda(\Frob_\q)$ is the image of $Q_\q=\imath_\q^{-1}\big(\mathrm{char}\,W_\q(\Frob_\q)\big)\in M[X]$, the same polynomial for every $\lambda$.  So $\q$ may be removed from the bad primes, which gives the last assertion; the same argument applies to $R_p$.  At $\q\in\{v,\bar v\}$, $R_p$ is crystalline by (P2), so $R_\lambda$ is unramified at $\q$.

(M2): at $\q\mid\ell$, $R_p$ is unramified by (P1), so $R_\lambda$ is crystalline at $\q$, with the weights $H_\tau$ of (P2).

(M3): take $\q=\p$.  By (P3), the Weil--Deligne representation of $R_p|_{G_{K_\p}}$ restricted to $I_\p$ is the scalar character $\kappa$, with values in $\mu_3$, and its monodromy operator is conjugate to $N$; so by \cref{lem:lgc-members}~(b) the same holds for $R_\lambda$, with $\kappa$ replaced by its image $\kappa_\lambda$ and $N$ by a nilpotent matrix $N_\lambda$ of the same Jordan type.  For an $\ell$-adic representation the restriction to inertia is recovered from the Weil--Deligne representation $(\phi,N_\lambda)$ as $\sigma\mapsto\phi(\sigma)\exp(t_\ell(\sigma)N_\lambda)$ (\cref{sec:conventions}).
\end{proof}

\subsection{Irreducibility of the members}

Weak irreducibility says nothing about a given member.  The test at the primes above $7$ that gave the irreducibility of $\rhob$ does.

\begin{proposition}\label{prop:member-irreducible}
Let $\lambda$ be a prime of $M$ of residue characteristic $\ell\notin\{3,7,p\}$.  Then $R_\lambda$ is irreducible.
\end{proposition}

\begin{proof}
$R_\lambda$ is semisimple.  If it is reducible, it has a one-dimensional summand $\theta\colon G_K\to\overline M_\lambda^\times$.  By \cref{prop:members}, $\theta$ is unramified outside $\p$ and the primes above $\ell$; $\theta|_{I_\p}=\kappa_\lambda$ (a unipotent element acts trivially on a stable line), which has order dividing $3$ and is trivial on $1+\p^2$ by (F3); and $\theta$ is crystalline at the primes above $\ell$, with Hodge--Tate weights $k,k'\in\{0,1,2\}$ at the two embeddings of $K$.  A crystalline character of $G_K$ is the $\lambda$-adic realization of an algebraic Hecke character \cite[Chapter~III, Appendix and \S2.3, Theorem~2; Chapter~II, \S2]{SerreAbelian}, here of conductor dividing $\p^2$ and of infinity type $(k,k')$: there are an embedding $\tau\colon K\to\overline M_\lambda$ and a character $\eta_0$ of $(\OO/\p^2)^\times$, of order dividing $3$, with
\[
\theta(\Frob_{(x)})=\tau\big(\eta_0(x)\,x^{k}\,\bar x^{k'}\big)\qquad\text{for all }x\in\OO\text{ prime to }3\ell .
\]
(Here $\Frob_{(x)}$ denotes the product of the $\Frob_\q^{v_\q(x)}$ over the primes $\q$ dividing $x$, in the abelianized Galois group, and we regard $\eta_0$ as a character with values in $\mu_3\subset K$.)  The right side must be $1$ for $x\in\mu_6$.  As $\mu_6\to(\OO/\p^2)^\times$ is an isomorphism, this gives $\eta_0(\zeta)=\zeta^{k'-k}$ for $\zeta\in\mu_6$; since $\eta_0(-1)=1$, $k\equiv k'\pmod 2$, so $(k,k')$ lies in the set $\mathcal T$ of the proof of \cref{thm:irreducible}, and $x\mapsto\eta_0(x)x^k\bar x^{k'}$ is one of the five Hecke characters $\psi_{(0,0)},\psi_{(1,1)},\psi_{(2,2)},\psi',\psi''$ of that proof.  Complex conjugation of the values permutes these five characters, and replacing $\tau$ by $\tau\circ\cc$ in the display replaces the character by its complex conjugate.  So we may take for $\tau$ the restriction to $K$ of an embedding $\overline M\to\overline M_\lambda$ that is the identity on $M$, and there is $\psi$ among the five such that, for every prime $\q\nmid3\ell$ of $K$, the element $\psi(\q)\in K\subset\Qbar=\overline M$ is a root of the polynomial $Q_\q$ of $\Rsys$.

Take $\q\in\{\lp,\lpb\}$; this is allowed because $\ell\ne7$.  By \cref{prop:members}, $\iota_p(\psi(\q))$ is an eigenvalue of $R_p(\Frob_\q)$, so its reduction is an eigenvalue of $\rhob(\Frob_\q)$, because $R_p$ lifts $\rhob$ (P1).  By (F5), $P_\q(\xi_\q^{-1}\psi(\q))$ lies in the prime $\mathfrak P$ of $\OO$ induced by $\iota_p$, for both $\q=\lp$ and $\q=\lpb$.  As in Step~4 of the proof of \cref{thm:irreducible}, this gives $(k,k')\in\mathcal T$ and $\zeta_1,\zeta_2\in\mu_3$ with \eqref{eq:test7}, which Step~5 of that proof excludes for $p\ge17$.
\end{proof}

\begin{remark}\label{rem:eisenstein}
Properties \textup{(M1)--(M3)} alone do not exclude a reducible system: in the unramified case with $N=0$ they are satisfied by the system with members $1\oplus\varepsilon_\ell^{-1}\oplus\varepsilon_\ell^{-2}$.  The proof excludes such systems using only that $\psi(\q)$ is an eigenvalue of Frobenius at the two primes above $7$, that is, the congruence with $\rhob$ there.
\end{remark}

\section{The member at 5: ramification, discriminants, groups and fields}\label{sec:bounds}

The members above $5$ of a compatible system as in \cref{sec:S} are crystalline at $5$ with Hodge--Tate weights in the Fontaine--Laffaille range, which bounds the ramification of their reductions modulo $5$ (\cref{prop:ram}).  With this bound, the lower bounds for discriminants, the facts on finite groups and the class numbers given below, \cref{sec:reductions} shows that their monodromy at $\p$ is not zero (step~(1) of \cref{sec:intro-uncond}).  The \emph{root discriminant} of a number field $L$ of degree $n$ and discriminant $d_L$ is $\rd(L)=|d_L|^{1/n}$.  Upper ramification groups $G^y$ ($y\ge-1$ real) are numbered as in \cite[Chapitre~IV]{SerreCL}; so $G^y=1$ for $y>0$ in a tamely ramified extension.

\subsection{Notation}\label{sec:notation5}
From now on in this part, $\lambda$ is a prime of $M$ above $5$ and $R=R_\lambda$.  The prime $5$ is inert in $K$.  The completion of $K$ at $5$ is $\Qtf$, the unramified quadratic extension of $\Q_5$, and $G_{\Qtf}\subset G_K$ is a decomposition group at $5$.  Let $E\subset\overline M_\lambda$ be a finite extension of $\Q_5$ over which $R$ is defined, with ring of integers $\OO_E$, maximal ideal $\mE$ and residue field $\FE$.  A \emph{stable lattice} is a $G_K$-stable $\OO_E$-lattice $\Lambda$ in the space of $R$, and its reduction is $\Rb_\Lambda=\Lambda/\mE\Lambda$, a representation of $G_K$ over $\FE$.  The semisimplification $\Rb^{\mathrm{ss}}$ of $\Rb_\Lambda$ is independent of $\Lambda$.  We enlarge $E$ when needed, so that every constituent of $\Rb^{\mathrm{ss}}$ is absolutely irreducible and $E$ contains $\Qtf$.

As $5\notin\{3,7,p\}$, \cref{prop:members,prop:member-irreducible} apply: $R$ is irreducible, and it has the properties (M1)--(M3).  By (M3) there is a unipotent automorphism $U$ of the space of $R$, the image under $R\otimes\kappa_\lambda^{-1}$ of a topological generator of the tame inertia group at $\p$, such that every $\sigma\in I_\p$ acts by $\kappa_\lambda(\sigma)U^{t_5(\sigma)}$, where $t_5(\sigma)\in\Z_5$ is defined by that generator.  The representation $R$ is polarized (\cref{sec:polar}): there is a nondegenerate symmetric pairing $\Psi$ on its space with $\Psi(\sigma x,(\tilde\cc\sigma\tilde\cc)y)=\varepsilon_5(\sigma)^{-2}\Psi(x,y)$; in particular $R^\cc\isom R^\vee\otimes\varepsilon_5^{-2}$.

\subsection{Ramification}

\begin{theorem}[Fontaine; Abrashkin]\label{thm:FA}
Let $\ell$ be a prime, $F$ a finite unramified extension of $\Q_\ell$, and $h$ an integer with $0\le h\le\ell-2$.  Let $V$ be a crystalline representation of $G_F$ on a finite-dimensional $\Q_\ell$-vector space with Hodge--Tate weights in $[0,h]$, and let $T'\subset T$ be $G_F$-stable $\Z_\ell$-lattices in $V$ with $\ell T\subset T'$.  Then the ramification groups $G_F^y$, $y>h/(\ell-1)$, act trivially on $T/T'$.
\end{theorem}

This is \cite[\S2, 8.1]{Abrashkin89} (generalized in \cite[Theorem~2.3]{Abrashkin15}); for $h=1$ it is Fontaine's theorem on finite flat group schemes \cite{Fontaine85}.  It is also established in the course of the proof of \cite[Th\'eor\`eme~2]{Fontaine93}, and \cite[Theorem~2.19, Corollary~2.13 and \S4.4]{Hattori19} gives a proof (there $G^{(j)}=G^{j-1}$).  The convention for the sign of the weights does not matter, and the interval $[0,h]$ may be replaced by any interval of length $h$: twisting $V$ by a power of $\varepsilon_\ell$ twists $T/T'$ by a power of $\bar\varepsilon_\ell$, which is tamely ramified and so trivial on $G_F^y$ for $y>0$.

\begin{proposition}\label{prop:ram}
Let $\Lambda$ be a stable lattice and $\Theta$ a subquotient of the $\FE[G_K]$-module $\Rb_\Lambda$.
\begin{enumerate}[(a)]
\item The ramification groups $G_{\Qtf}^y$, $y>1/2$, act trivially on $\Theta$.
\item $U$ stabilizes $\Lambda$; let $\bar U_\Theta$ be the automorphism of $\Theta$ that it induces.  It is unipotent, of order $1$ or $5$, and $\sigma\in I_\p$ acts on $\Theta$ by $\bar\kappa_\lambda(\sigma)\bar U_\Theta^{t_5(\sigma)}$.  So the image of $I_\p$ in the projective linear group of $\Theta$ is generated by the image of $\bar U_\Theta$; it is tame, of order $1$ or $5$.
\item $\Theta$ is unramified outside $\{\p,5\}$.
\item Let $L/K$ be a finite Galois extension contained in the field cut out by the projective representation attached to $\Theta$, let $e_\p\in\{1,5\}$ be the order of its inertia groups at $\p$, and let $5^m$ be the order of its wild inertia groups at $5$.  Then
\[
\rd(L)<3^{\,1-1/(2e_\p)}\cdot5^{\,1+(1-5^{-m})/2}.
\]
In particular $\rd(L)<3^{1/2}\cdot5^{3/2}$ if $e_\p=1$; $\rd(L)<3^{1/2}\cdot5^{7/5}$ if $e_\p=1$ and $25\nmid[L:K]$; and $\rd(L)<3^{1/2}\cdot5$ if $e_\p=1$ and $5\nmid[L:K]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By (M2), $R|_{G_{\Qtf}}$, viewed as a representation over $\Q_5$, is crystalline with Hodge--Tate weights in $[0,2]$, and $\Lambda\supset\mE\Lambda\supset5\Lambda$ are $G_{\Qtf}$-stable $\Z_5$-lattices in it.  Apply \cref{thm:FA} with $\ell=5$, $F=\Qtf$ and $h=2\le\ell-2$: the groups $G_{\Qtf}^y$ with $y>2/4$ act trivially on $\Lambda/\mE\Lambda$, hence on $\Theta$.

(b) $U=R(\sigma_0)\kappa_\lambda(\sigma_0)^{-1}$ for some $\sigma_0\in I_\p$, so $U$ stabilizes $\Lambda$; as $(U-1)^3=0$, its reduction satisfies $(\bar U-1)^5=\bar U^5-1=0$.  The character $\bar\kappa_\lambda$ is a scalar, and the wild inertia group at $\p$, a pro-$3$ group, acts through it.

(c) is (M1).

(d) By (c), $L$ is unramified outside $\{3,5\}$.  The primes of $L$ above $3$ are conjugate, and so are those above $5$.  At $3$, $L/\Q$ is tamely ramified with ramification index $2e_\p$, which contributes $3^{1-1/(2e_\p)}$ to $\rd(L)$.  At $5$, let $\Delta_5\subset\Gal(L/K)$ be a decomposition group, with ramification groups $\Delta_5^y$ in the upper numbering.  Since $\Qtf/\Q_5$ is unramified, the exponent of $5$ in $\rd(L)$ is the valuation, normalized by $v(5)=1$, of the different of the corresponding extension of $\Qtf$, which is
\[
\int_{-1}^\infty\Big(1-\frac1{|\Delta_5^y|}\Big)\,dy
\]
(\cite[Chapitre~IV, \S1, Proposition~4]{SerreCL} and the definition of the upper numbering).  By (a), $\Delta_5^y=1$ for $y>1/2$; for $y>0$, $\Delta_5^y$ is contained in the wild inertia subgroup, of order $5^m$; and for $-1<y\le0$ it is the inertia subgroup $\Delta_5^0$.  So the exponent is at most $(1-1/|\Delta_5^0|)+\frac12(1-5^{-m})<1+\frac12(1-5^{-m})$.  If $25\nmid[L:K]$ then $m\le1$, and if $5\nmid[L:K]$ then $m=0$.
\end{proof}

\subsection{Lower bounds for root discriminants}\label{sec:odlyzko}
Let $L$ be a number field of degree $n$ with $r_1$ real places, and let $\Phi\colon\R\to\R$ be an even, twice continuously differentiable function with compact support and $\Phi(0)=1$.  Put
\begin{gather*}
I_1(\Phi)=\int_0^\infty\frac{1-\Phi(x)}{2\sinh(x/2)}\,dx,\qquad I_1'(\Phi)=\int_0^\infty\frac{1-\Phi(x)}{2\cosh(x/2)}\,dx,\\
I_2(\Phi)=\int_0^\infty\Phi(x)\cosh(x/2)\,dx,
\end{gather*}
and $\widehat\Phi(s)=\int_{-\infty}^\infty\Phi(x)e^{(s-1/2)x}\,dx$.  Weil's explicit formula, in the form given by Poitou \cite[pp.~6-06 and 6-07, formula~(6)]{Poitou77} (see also \cite[\S2]{Odlyzko90}), reads
\begin{multline}\label{eq:explicit}
\log|d_L|=n(\gamma+\log8\pi)+r_1\frac\pi2-nI_1(\Phi)-r_1I_1'(\Phi)-4I_2(\Phi)\\
+\sum_\varrho\widehat\Phi(\varrho)+2\sum_{\mathfrak r}\sum_{m\ge1}\frac{\log\Nm\mathfrak r}{\Nm\mathfrak r^{m/2}}\,\Phi(m\log\Nm\mathfrak r),
\end{multline}
where $\gamma$ is Euler's constant, $\varrho$ runs over the zeros of the Dedekind zeta function $\zeta_L$ with $0<\operatorname{Re}\varrho<1$ (the sum being the limit of the sums over $|\operatorname{Im}\varrho|<x$ as $x\to\infty$), and $\mathfrak r$ runs over the prime ideals of $L$.  If $\Phi\ge0$ the last sum is nonnegative, and if moreover $\sum_\varrho\operatorname{Re}\widehat\Phi(\varrho)\ge0$ we get
\begin{equation}\label{eq:rdbound}
\log\rd(L)\ \ge\ \gamma+\log8\pi+\frac{r_1}n\Big(\frac\pi2-I_1'(\Phi)\Big)-I_1(\Phi)-\frac4n\,I_2(\Phi).
\end{equation}
Let $\Phi_0(x)=(1-|x|)\cos(\pi x)+\frac1\pi\sin(\pi|x|)$ for $|x|\le1$ and $\Phi_0(x)=0$ for $|x|>1$ \cite[(9)]{Poitou77}.  It is twice continuously differentiable and nonnegative, and it is twice the convolution square of the function equal to $\cos(\pi x)$ on $[-\frac12,\frac12]$ and to $0$ elsewhere, so its Fourier transform is nonnegative.  For $b>0$ we use the test function $\Phi(x)=\Phi_0(x/b)/{\cosh(x/2)}$.  For a zero $\varrho=\beta+it$, $\operatorname{Re}\widehat\Phi(\varrho)$ is the Fourier transform at $t$ of $\Phi_0(x/b)\cosh((\beta-\frac12)x)/{\cosh(x/2)}$, a product of two functions with nonnegative Fourier transforms (that of $\cosh(\alpha x)/{\cosh(x/2)}$, for $|\alpha|<\frac12$, is $4\pi\cosh(\pi t)\cos(\pi\alpha)/(\cosh2\pi t+\cos2\pi\alpha)$); so it is nonnegative, and \eqref{eq:rdbound} holds unconditionally \cite[Proposition~5]{Poitou77}.  Here $I_2(\Phi)=4b/\pi^2$.
For fixed $b$, and for $r_1=0$ or $r_1=n$, the right side of \eqref{eq:rdbound} increases with $n$.  This is the method of Odlyzko.  For totally complex fields the supremum over $b$ and $n$ of these bounds is $4\pi e^\gamma<22.39$.

\begin{proposition}\label{prop:odlyzko}
Let $L$ be a totally complex number field of degree $n$.  If $n\ge18$ then $\rd(L)>9.2709$; if $n\ge120$ then $\rd(L)>16.9886$; if $n\ge2002$ then $\rd(L)>21.4136$.  On the other hand
\[
3^{1/2}\cdot5<8.6603,\qquad 3^{1/2}\cdot5^{7/5}<16.4862,\qquad 3^{1/2}\cdot5^{3/2}<19.3650.
\]
\end{proposition}

\begin{proof}
The right side of \eqref{eq:rdbound}, with $r_1=0$, was evaluated with certified error bounds (\cref{app:computations}, item~C4) at $(n,b)=(18,\frac{23}4)$, $(120,13)$ and $(2002,36)$; any $b>0$ is admissible, and these values of $b$ are close to optimal.  The exponential of each value exceeds the number stated, and the bounds increase with $n$.
\end{proof}

The proof of \cref{thm:cases} needs these bounds for $[L:\Q]\ge18$, $[L:\Q]\ge120$ and $[L:\Q]\ge7200$; in the last case any degree up to $7200$ at which the bound exceeds $19.3650$ would serve, and $2002$ is one.

The exponent $3/2$ at $5$ in \cref{prop:ram}~(d) is what makes the method work: $3^{1/2}\cdot5^{3/2}<19.37$ lies below the supremum $4\pi e^\gamma$ of these bounds.  A crystalline representation with Hodge--Tate weights in an interval of length $3$ is still covered by \cref{thm:FA} at $\ell=5$, since $3\le\ell-2$, but only for $y>3/4$.  The argument of \cref{prop:ram}~(d) then gives the exponent $1+\frac34=\frac74$ at $5$ in place of $\frac32$, and $3^{1/2}\cdot5^{7/4}>28.9$, far above that supremum.

\subsection{Finite groups}
For a finite group $\Delta$, $O_5(\Delta)$ is its largest normal $5$-subgroup.

\begin{lemma}\label{lem:no-abelian}
Let $d\in\{2,3\}$ and let $\Delta\subset\PGL_d(\Fbar_5)$ be a finite subgroup whose preimage in $\GL_d(\Fbar_5)$ acts irreducibly on $\Fbar_5^d$.  If $5$ divides $|\Delta|$, then $\Delta$ has no nontrivial abelian normal subgroup.  In particular $\Delta$ is not solvable, $|\Delta|\ge60$, and $O_5(\Delta)=1$.
\end{lemma}

\begin{proof}
Let $\tilde\Delta\subset\SL_d(\Fbar_5)$ be the preimage of $\Delta$; it is finite and irreducible.  Let $A\ne1$ be an abelian normal subgroup of $\Delta$ and $\tilde A$ its preimage, a normal subgroup of $\tilde\Delta$ whose commutator subgroup lies in the center $\mu_d$; so $\tilde A$ is nilpotent.  By Clifford's theorem the restriction of $\Fbar_5^d$ to $\tilde A$ is semisimple and $\tilde\Delta$ permutes its isotypic components transitively.  As $d$ is prime there are three cases.

(i) There are $d$ components.  They are lines, $\tilde\Delta$ permutes them, and the kernel of $\tilde\Delta\to S_d$ consists of diagonal matrices, so its order is prime to $5$; as $|S_d|$ divides $6$, $5\nmid|\Delta|$.

(ii) There is one component, a multiple of a character.  Then $\tilde A$ consists of scalars and $A=1$.

(iii) $\tilde A$ acts irreducibly.  The Sylow $5$-subgroup of the nilpotent group $\tilde A$ is normal in $\tilde\Delta$; its fixed vectors form a nonzero $\tilde\Delta$-stable subspace, which is therefore the whole space, so this Sylow subgroup is trivial.  An irreducible representation of a nilpotent group of order prime to $5$ is a tensor product of irreducible representations of its Sylow subgroups, whose degrees are powers of the corresponding primes.  As $d$ is prime, the Sylow $d$-subgroup acts irreducibly and the other Sylow subgroups act by scalars.  Scalars of order prime to $d$ in $\SL_d$ are trivial, so $\tilde A$ is a $d$-group.  Its center consists of scalars, so it is $\mu_d$, and $\tilde A/\mu_d=A$ is abelian.  The character of a faithful irreducible representation of such a group vanishes outside the center, so $d^2=[\tilde A:\mu_d]=|A|$; and $A$ is not cyclic, since otherwise $\tilde A$ would be abelian.  So $A\isom(\Z/d)^2$.  An element $x$ of $\GL_d(\Fbar_5)$ whose image commutes with $A$ satisfies $xqx^{-1}=\eta(q)q$ for $q\in\tilde A$, with $\eta$ a character of $A$ with values in $\mu_d$; the commutator pairing identifies $A$ with the group of such characters, so $x$ differs from an element of $\tilde A$ by an element commuting with $\tilde A$, a scalar.  Hence $A$ is its own centralizer in $\PGL_d(\Fbar_5)$, and $\Delta/A$ embeds in $\Aut(A)=\GL_2(\Z/d)$, of order $6$ or $48$.  So $|\Delta|$ divides $24$ or $432$, and $5\nmid|\Delta|$.

Each case contradicts $5\mid|\Delta|$ or $A\ne1$.  A nontrivial solvable group has a nontrivial abelian normal subgroup (the last nontrivial term of its derived series), and the smallest non-solvable group has order $60$.  Finally, if $O_5(\Delta)\ne1$ its center would be a nontrivial abelian normal subgroup.
\end{proof}

\pagebreak[3]\begin{lemma}\label{lem:groups}
The following statements on finite groups hold.
\begin{enumerate}[(a)]
\item A finite group with no nontrivial abelian normal subgroup and of order divisible by $25$ has order at least $3600$.
\item A finite subgroup of $\PGL_3(\Fbar_5)$ whose preimage in $\GL_3(\Fbar_5)$ is irreducible has order at least $9$.
\item A finite subgroup of $\PGL_2(\Fbar_5)$ of order prime to $5$ whose preimage in $\GL_2(\Fbar_5)$ is irreducible is dihedral of order $2m\ge4$, or isomorphic to $A_4$ or $S_4$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use two standard facts.  First, if a finite group $\Delta$ has no nontrivial abelian normal subgroup, then its socle is a direct product of non-abelian simple groups and has trivial centralizer, so $\Delta$ embeds in the automorphism group of its socle.  Second, the non-abelian simple groups of order less than $3600$ are $A_5$, $\mathrm{PSL}_2(\F_7)$, $A_6$, $\mathrm{PSL}_2(\F_8)$, $\mathrm{PSL}_2(\F_{11})$, $\mathrm{PSL}_2(\F_{13})$, $\mathrm{PSL}_2(\F_{17})$, $A_7$, $\mathrm{PSL}_2(\F_{19})$, of orders $60$, $168$, $360$, $504$, $660$, $1092$, $2448$, $2520$, $3420$, and their automorphism groups have orders $120$, $336$, $1440$, $1512$, $1320$, $2184$, $4896$, $5040$, $6840$ \cite{ATLAS}; none of these is divisible by $25$.

(a) If the socle has at least two simple factors, its order is at least $60^2$; if it is a simple group $S$ of order less than $3600$, then $|\Delta|$ divides $\lvert\Aut(S)\rvert$, which is not divisible by $25$.

(b) If the order of the group is prime to $5$, the representation of its preimage $\tilde\Delta$ in $\SL_3(\Fbar_5)$ lifts to an irreducible representation in characteristic $0$, of degree $3$, and $9\le[\tilde\Delta:\mu_3]$.  Otherwise \cref{lem:no-abelian} gives order at least $60$.

(c) The preimage in $\SL_2(\Fbar_5)$ has order prime to $5$, so it lifts to characteristic $0$, and the group is isomorphic to a finite subgroup of $\PGL_2(\C)$: cyclic, dihedral, $A_4$, $S_4$ or $A_5$.  A cyclic group has an abelian, hence reducible, preimage, and $|A_5|$ is divisible by $5$.
\end{proof}

\subsection{Class numbers and abelian extensions}

\begin{lemma}\label{lem:classfields}
The following statements hold.
\begin{enumerate}[(a)]
\item The fields $K$, $K(\sqrt5)$ and $K(\zeta_5)=\Q(\zeta_{15})$ have class number one.
\item The abelian extensions of $K$ of degree prime to $5$ that are unramified outside $5$ are $K$, $K(\sqrt5)$ and $K(\zeta_5)$; and $\Gal(K(\zeta_5)/K)\isom\Z/4$.
\item An abelian extension of $K(\sqrt5)$ of degree prime to $5$ that is unramified outside $5$ has degree at most $2$ over $K(\sqrt5)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The three fields are totally complex, of degrees $2$, $4$, $8$ and discriminants $-3$, $3^2\cdot5^2$, $3^4\cdot5^6$, so their Minkowski bounds are smaller than $1.11$, $2.28$ and $7.11$.  No prime ideal has norm below the bound: in $K(\sqrt5)$ the primes above $2$ have norm $4$ ($2$ is inert in $K$ and in $\Q(\sqrt5)$); in $\Q(\zeta_{15})$ the primes above $2$, $3$, $5$, $7$ have norms $16$, $81$, $25$, $2401$.  So every ideal class contains the unit ideal.

(b) Such an extension is tamely ramified at the prime $5\OO$, so its conductor divides $5\OO$.  As $K$ has class number one, no real place and unit group $\mu_6$, the ray class group of conductor $5\OO$ is $\F_{25}^\times/\mu_6\isom\Z/4$.  The extension $K(\zeta_5)/K$ is abelian of degree $4$, unramified outside $5$ and tamely ramified, so it is the ray class field, and its subextensions are the three fields~named.

(c) The field $K(\sqrt5)$ has one prime $\mathfrak Q$ above $5$, with residue field $\F_{25}$, and the conductor of the extension divides $\mathfrak Q$.  By (a) the ray class group of conductor $\mathfrak Q$ is the quotient of $\F_{25}^\times$ by the image of the units.  The image of $-\omega$ has order $6$, and the image of $(1+\sqrt5)/2$ is $1/2=3$, of order $4$; together they generate a subgroup of order $12$ of the cyclic group $\F_{25}^\times$.  The image of the full unit group contains this subgroup, so the quotient has order at most~$2$.
\end{proof}

\section{The reductions modulo 5}\label{sec:reductions}

In the notation of \cref{sec:notation5}, this section carries out step~(1) of \cref{sec:intro-uncond}: the monodromy at $\p$ of every member above $5$ of a compatible system as in \cref{sec:S} is not zero (\cref{thm:cases}), and so $\rhob(I_\p)$ is not contained in the scalar matrices (\cref{prop:notscalar}).

\subsection{Constituents}
We use Fontaine--Laffaille theory \cite{FontaineLaffaille} in the normalization of \cite[\S1.4]{BLGGT14}, for the unramified extension $\Qtf/\Q_5$ with ring of integers $\Z_{25}$.  Let $\mathcal{MF}$ be the category of finite $\Z_{25}\otimes_{\Z_5}\OO_E$-modules $\DFL$ with a decreasing filtration by submodules $\Fil^i\DFL$ that are direct summands over $\Z_{25}$, with $\Fil^0\DFL=\DFL$ and $\Fil^4\DFL=0$, and with Frobenius-semilinear maps $\varphi_i\colon\Fil^i\DFL\to\DFL$ such that $\varphi_i|_{\Fil^{i+1}\DFL}=5\varphi_{i+1}$ and $\sum_i\varphi_i(\Fil^i\DFL)=\DFL$.  There is an exact, fully faithful, covariant, $\OO_E$-linear functor $\TFL$ from $\mathcal{MF}$ to the category of finite $\OO_E$-modules with a continuous action of $G_{\Qtf}$, whose essential image is closed under subobjects and quotients.  For an object $\DFL$ killed by $\mE$ and an embedding $\tau\colon\Qtf\to E$, the \emph{jumps} of $\DFL$ at $\tau$ are the integers $i$ such that the $\tau$-component of $\Fil^i\DFL/\Fil^{i+1}\DFL$ is nonzero, counted with its dimension over $\FE$.  If $\DFL$ is torsion-free, then $\TFL(\DFL)\otimes\Q_5$ is crystalline and its Hodge--Tate weights at $\tau$ are the jumps of $\DFL/\mE\DFL$ at $\tau$; and every $G_{\Qtf}$-stable lattice in a crystalline representation with Hodge--Tate weights in $[0,3]$ is in the image of $\TFL$.  An object killed by $\mE$ that has a filtration by subobjects with graded pieces of rank one over $\F_{25}\otimes\FE$ is the reduction of a torsion-free object with a filtration lifting the given one \cite[Lemma~1.4.2]{BLGGT14}.  Let $\tau,\tau'$ be the two embeddings of $\Qtf$ in $E$.

Recall the set of types $\mathcal T=\{(0,0),(1,1),(2,2),(0,2),(2,0)\}$ of \cref{sec:irreducibility}.

\begin{lemma}\label{lem:constituents}
Let $\Lambda$ be a stable lattice.
\begin{enumerate}[(i)]
\item $\Rb_\Lambda|_{G_{\Qtf}}=\TFL(\bar\DFL)$ for an object $\bar\DFL$ whose jumps are $\{0,1,2\}$ at $\tau$ and at $\tau'$.  Every subquotient of $\Rb_\Lambda|_{G_{\Qtf}}$ is the image under $\TFL$ of a subquotient of $\bar\DFL$, and jumps are additive in exact sequences.
\item Let $\theta\colon G_K\to\FE^\times$ be a one-dimensional constituent of $\Rb^{\mathrm{ss}}$, and let $(k,k')$ be its jumps at $(\tau,\tau')$.  Then $(k,k')\in\mathcal T$.  In the unramified case, $k=k'$ and $\theta=\epsf^{-k}$.  In the ramified case, either $(k,k')=(0,2)$ for all such $\theta$, or $(k,k')=(2,0)$ for all such $\theta$.
\item $\Rb^{\mathrm{ss}}$ is a sum of three characters only in the unramified case, and then $\Rb^{\mathrm{ss}}=1\oplus\epsf^{-1}\oplus\epsf^{-2}$, three distinct characters.
\item Let $\Theta$ be a subquotient of $\Rb_\Lambda$ that is an extension of $\epsf^{-j}$, $j\in\{0,1\}$, by a subrepresentation isomorphic to $\epsf^{-2}$.  Then $\Theta$ is split as a representation of $G_{\Qtf}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By (M2), $\Lambda$ is a lattice in a crystalline representation with Hodge--Tate weights $\{0,1,2\}$ at both embeddings, so $\Lambda=\TFL(\DFL)$; by exactness and full faithfulness $\DFL$ is torsion-free, $\Rb_\Lambda=\TFL(\DFL/\mE\DFL)$, and the jumps of $\bar\DFL=\DFL/\mE\DFL$ are the Hodge--Tate weights.  The rest follows from the properties of $\TFL$ and the strictness of morphisms in $\mathcal{MF}$ with respect to the filtrations.

(ii) By (i), $\theta|_{G_{\Qtf}}$ is the image of an object of rank one with jumps $k,k'\in\{0,1,2\}$, which lifts to a torsion-free object, so $\theta|_{G_{\Qtf}}$ is the reduction of a crystalline character with Hodge--Tate weights $(k,k')$.  On the inertia group, identified with $\Z_{25}^\times$ by local class field theory, such a character is $x\mapsto\tau(x)^{\pm k}\tau'(x)^{\pm k'}$, so $\theta$ is $x\mapsto\bar\tau(x)^{\pm(k+5k')}$ there, where $\bar\tau(x)\in\FE^\times$ is the residue class of $\tau(x)$, and the sign is fixed by the normalizations.  By \cref{prop:ram}, $\theta$ is unramified outside $\{\p,5\}$, and $\theta|_{I_\p}=\bar\kappa_\lambda$.  Let $\theta_\p$ be the character of $\OO_\p^\times$ attached to $\theta|_{I_\p}$ by class field theory.  Its order divides $3$.  The idele class character of $\theta$ is trivial on $\mu_6\subset K^\times$, so $\theta_\p(\zeta)\,\bar\tau(\zeta)^{\pm(k+5k')}=1$ for $\zeta\in\mu_6$.  For $\zeta=-1$ this gives $(-1)^{k+k'}=1$, so $(k,k')\in\mathcal T$.  For $\zeta=\omega$ it gives $\theta_\p(\omega)=\bar\tau(\omega)^{\mp(k-k')}$, because $\omega^5=\omega^{-1}$.  In the unramified case $\theta_\p$ is trivial, so $k\equiv k'$ modulo $3$ and modulo $2$, hence $k=k'$; then $\theta\epsf^{k}$ is unramified at $5$ (all crystalline characters with the same Hodge--Tate weights agree on inertia), at $\p$ and everywhere else, so it is trivial, because $K$ has class number one.  In the ramified case $\theta_\p$ is a character of order $3$ of $\OO_\p^\times/(1+\p^2)\isom\mu_6$ (by (F3) and (M3)), so $\theta_\p(\omega)\ne1$ and $k\not\equiv k'\pmod 3$: $(k,k')$ is $(0,2)$ or $(2,0)$, and which of the two is determined by $\theta_\p(\omega)=\bar\kappa_\lambda(\Art_\p(\omega))$.

(iii) By (i) the jumps of the three characters at $\tau$ are $0,1,2$ in some order.  By (ii) this is impossible in the ramified case, and in the unramified case the characters are $\epsf^{-k}$ with $k=0,1,2$.  They are distinct because $\epsf$ has order $4$ on $G_K$.

(iv) $\Theta|_{G_{\Qtf}}=\TFL(\DFL_\Theta)$ with $\DFL_\Theta$ an extension of an object $\DFL_2$ of rank one with jumps $(j,j)$ by a subobject $\DFL_1$ of rank one with jumps $(2,2)$.  By strictness, $\Fil^i\DFL_\Theta=\DFL_\Theta$ for $i\le j$ and $\Fil^i\DFL_\Theta=\DFL_1$ for $j<i\le2$.  Let $e_\tau,e_{\tau'}$ generate the two components of $\DFL_1$ and let $f_\tau,f_{\tau'}\in\DFL_\Theta$ lift generators of the two components of $\DFL_2$.  Since $e_\tau\in\Fil^{j+1}\DFL_\Theta$, $\varphi_j(e_\tau)=5\varphi_{j+1}(e_\tau)=0$.  Write $\varphi_j(f_\tau)=\beta_\tau f_{\tau''}+y_\tau e_{\tau''}$, where $\tau''$ is the other embedding and $\beta_\tau\in\FE^\times$.  Replacing $f_{\tau''}$ by $f_{\tau''}+(y_\tau/\beta_\tau)e_{\tau''}$, for both $\tau$, does not change $\varphi_j(f_\tau)$ and makes $y_\tau=0$.  Then $f_\tau,f_{\tau'}$ span a subobject mapping isomorphically to $\DFL_2$: the extension of filtered modules splits, and so does $\Theta|_{G_{\Qtf}}$.
\end{proof}

With Hodge--Tate weights normalized as in \cref{sec:conventions}, (iv) says that an extension, in the image of $\TFL$, of a character by a character of larger Hodge--Tate weight splits.  For weights $0$ and $1$ this is the splitting of an extension of a multiplicative group scheme by an \'etale one, whereas extensions in the other direction (the Kummer ones) can be nonsplit.

\subsection{A lattice with a prescribed socle}

\begin{lemma}\label{lem:lattice}
Let $\Theta$ be a constituent of $\Rb^{\mathrm{ss}}$ of multiplicity one.  Then there is a stable lattice $\Lambda'$ such that $\Theta$ is the unique irreducible subrepresentation of $\Rb_{\Lambda'}$.
\end{lemma}

\begin{proof}
Passing to the dual of $R$ and to dual lattices, it suffices to find a stable lattice whose reduction has $\Theta$ as its unique irreducible quotient.  Fix a stable lattice $\Lambda_0$, and let $\mathfrak L$ be the set of stable lattices $\Lambda\subset\Lambda_0$ such that $\Theta$ is not a constituent of $\Lambda_0/\Lambda$.  It is closed under finite intersections.  Let $X_0$ be the smallest subrepresentation of $\Lambda_0/\mE\Lambda_0$ whose quotient does not have $\Theta$ as a constituent.  It is nonzero, and the image of every $\Lambda\in\mathfrak L$ in $\Lambda_0/\mE\Lambda_0$ contains it.  So the sets $\Lambda\smallsetminus\mE\Lambda_0$, $\Lambda\in\mathfrak L$, are nonempty and compact, and any finite number of them have a common point.  Hence $\Lambda_\infty=\bigcap_{\Lambda\in\mathfrak L}\Lambda$ is nonzero.  It is a $G_K$-stable $\OO_E$-submodule of $\Lambda_0$, so it is a lattice, because $R$ is irreducible (\cref{prop:member-irreducible}).  Then $\mE^m\Lambda_0\subset\Lambda_\infty$ for some $m$, and as $\Lambda_0/\mE^m\Lambda_0$ is finite, $\Lambda_\infty$ is a finite intersection of members of $\mathfrak L$; so $\Lambda_\infty$ is the smallest element of $\mathfrak L$.  If $\Rb_{\Lambda_\infty}$ had an irreducible quotient not isomorphic to $\Theta$, the kernel of the map from $\Lambda_\infty$ to it would be a smaller element of $\mathfrak L$.  So every irreducible quotient of $\Rb_{\Lambda_\infty}$ is isomorphic to $\Theta$, and there is only one, because $\Theta$ has multiplicity one.
\end{proof}

\needspace{5\baselineskip}\subsection{The main case analysis}

\begin{theorem}\label{thm:cases}
Let $\Rsys$ be a compatible system as in \cref{sec:S}, $\lambda$ a prime of its coefficient field above $5$, and $\Lambda$ a stable lattice of $R=R_\lambda$.  Then one of the following holds.
\begin{enumerate}[(A)]
\item $\Rb_\Lambda$ is irreducible; put $\Theta=\Rb_\Lambda$.
\item $\Rb^{\mathrm{ss}}=\theta\oplus\Theta$ with $\theta$ a character and $\Theta$ irreducible of dimension $2$.
\end{enumerate}
In both cases let $\Delta$ be the projective image of $\Theta$ and $L$ the field it cuts out.  Then:
\begin{enumerate}[(1)]
\item $L$ is a Galois extension of $\Q$ of degree $2|\Delta|$, it contains $K$, and it is unramified outside $\{3,5\}$;
\item the inertia groups of $L/K$ at $\p$ have order $5$; in particular $\bar U_\Theta\ne1$, and the matrix $N$ of \textup{(P3)} is not zero.
\end{enumerate}
\end{theorem}

\begin{proof}
After enlarging $E$, $\Rb^{\mathrm{ss}}$ is irreducible, or the sum of a character and an irreducible representation of dimension $2$, or a sum of three characters.  The polarization of $R$ gives $(\Rb^{\mathrm{ss}})^\cc\isom(\Rb^{\mathrm{ss}})^\vee\otimes\epsf^{-2}$.  In the first two cases this gives $\Theta^\cc\isom\Theta^\vee\otimes\epsf^{-2}$, so the kernel of the projective representation of $\Theta$ is stable under $\tilde\cc$ and $L/\Q$ is Galois; $L$ contains $K$, it is totally complex of degree $2|\Delta|$, and it is unramified outside $\{3,5\}$ by \cref{prop:ram}~(c).  Let $e_\p\in\{1,5\}$ be the order of the inertia groups of $L/K$ at $\p$ (\cref{prop:ram}~(b)).

\emph{Three characters.}  By \cref{lem:constituents}~(iii) we are in the unramified case and $\Rb^{\mathrm{ss}}=1\oplus\epsf^{-1}\oplus\epsf^{-2}$.  By \cref{lem:lattice} there is a stable lattice $\Lambda'$ such that $\epsf^{-2}$ is the unique irreducible subrepresentation of $\Rb_{\Lambda'}$.  An irreducible subrepresentation of $\Rb_{\Lambda'}/\epsf^{-2}$ is $\epsf^{-j}$ with $j\in\{0,1\}$, and its preimage in $\Rb_{\Lambda'}$ is a nonsplit extension of $\epsf^{-j}$ by $\epsf^{-2}$.  Its class is a nonzero element of $H^1(G_K,\FE(\eta))$ with $\eta=\epsf^{\,j-2}\in\{\epsf^{-1},\epsf^{-2}\}$.  This class is unramified outside $\{\p,5\}$ (\cref{prop:ram}~(c)) and trivial on $G_{\Qtf}$ (\cref{lem:constituents}~(iv)).  It is also trivial on $G_{K_\p}$: by the local Euler characteristic formula and local duality, $H^1(G_{K_\p},\FE(\eta))=0$, because $\eta$ and $\eta^{-1}\epsf$ are nontrivial on $G_{K_\p}$ (they are unramified at $\p$, and $\epsf(\Frob_\p)=3^{\pm1}$ has order $4$).  Let $K_\eta$ be the field cut out by $\eta$: it is $K(\zeta_5)$ or $K(\sqrt5)$, of degree $4$ or $2$ over $K$.  This degree is prime to $5$, so the restriction of the class to $G_{K_\eta}$ is a nonzero homomorphism $G_{K_\eta}\to\FE$, and it is unramified at every place.  It defines a cyclic unramified extension of $K_\eta$ of degree $5$, which contradicts \cref{lem:classfields}~(a).  So $\Rb^{\mathrm{ss}}$ is not a sum of three characters.

\emph{Cases (A) and (B) with $e_\p=1$.}  Then $L/K$ is unramified outside $5$, and \cref{prop:ram}~(d) gives $\rd(L)<3^{1/2}\cdot5^{3/2}$, $\rd(L)<3^{1/2}\cdot5^{7/5}$ if $25\nmid|\Delta|$, and $\rd(L)<3^{1/2}\cdot5$ if $5\nmid|\Delta|$.  We compare with \cref{prop:odlyzko}.
\begin{itemize}
\item If $5\nmid|\Delta|$ in case (A): $|\Delta|\ge9$ (\cref{lem:groups}~(b)), so $[L:\Q]\ge18$ and ${\rd(L)>9.2709>8.6603}$.
\item If $5\nmid|\Delta|$ in case (B): $\Delta$ is dihedral of order $2m\ge4$, or $A_4$, or $S_4$ (\cref{lem:groups}~(c)).  Each of these groups has a quotient that \cref{lem:classfields} forbids for the Galois group of an extension of $K$ unramified outside $5$ of degree prime to $5$: $(\Z/2)^2$ if $\Delta$ is dihedral with $m$ even, and $\Z/3$ if $\Delta\isom A_4$, by \cref{lem:classfields}~(b); and a dihedral group of order $2m'$ with $m'\ge3$ odd if $\Delta$ is dihedral with $m$ odd ($m'=m$) or $\Delta\isom S_4$ ($m'=3$, through its quotient $S_3$).  For a dihedral quotient of order $2m'$ the quadratic subextension is $K(\sqrt5)$ by \cref{lem:classfields}~(b), and it has a cyclic extension of degree $m'$ unramified outside $5$, which \cref{lem:classfields}~(c) forbids.
\item If $5\mid|\Delta|$ and $25\nmid|\Delta|$: $|\Delta|\ge60$ (\cref{lem:no-abelian}), so $[L:\Q]\ge120$ and ${\rd(L)>16.9886>16.4862}$.
\item If $25\mid|\Delta|$: $|\Delta|\ge3600$ (\cref{lem:no-abelian} and \cref{lem:groups}~(a)), so $[L:\Q]\ge7200\ge2002$ and $\rd(L)>21.4136>19.3650$.
\end{itemize}
Each case is contradictory, so $e_\p=5$.

As $e_\p=5$, the image of $\bar U_\Theta$ in the projective linear group of $\Theta$ is not trivial (\cref{prop:ram}~(b)), so $\bar U_\Theta\ne1$.  Then $U\ne1$, so the monodromy operator of $R$ at $\p$ is not zero, and neither is $N$ (\cref{prop:members}).
\end{proof}

\begin{remark}\label{rem:precedents}
The case $e_\p=1$ of this proof concerns a representation of $G_K$ modulo $5$ of Fontaine--Laffaille type with weights in $[0,2]$ whose projective image cuts out an extension of $K$ unramified outside $5$ (in the unramified case the representation itself is unramified outside $5$): the situation of the theorems of Abrashkin \cite{Abrashkin89} and Fontaine \cite{Fontaine93} on smooth proper schemes over rings of integers, which combine the ramification bound of \cref{thm:FA} with unconditional lower bounds for discriminants (see \cite[\S2.4]{Hattori19}).  Abrashkin asserts that $K$ satisfies his condition SH$(5,2)$ \cite[\S7, 5.2~a)]{Abrashkin89} (p.~516 of the English translation) and writes that the proof is analogous to his proof for $\Q$; no proof is printed.  That condition, with the upper ramification number $2/(5-1)=1/2$ itself allowed, as in his proof of 5.1 there, implies the case $e_\p=1$.  The proof above does not rely on this assertion.
\end{remark}

\subsection{Inertia at \texorpdfstring{$\p$}{p} for the Frey representation}

\begin{proposition}\label{prop:notscalar}
For every solution, the group $\rhob(I_\p)$ is not contained in the group of scalar matrices.
\end{proposition}

\begin{proof}
Suppose that it is.  We construct a compatible system as in \cref{sec:S} for which the matrix $N$ of (P3) is zero, which contradicts \cref{thm:cases}~(2).

By \eqref{eq:F3bar}, $\rhob|_{I_\p}=\bar\kappa$.  Let $I_1$ be the kernel of $\kappa$ on $I_\p$.  It is normal in $G_{\Q_3}$, because $\kappa^\cc=\kappa^{-1}$, and the prolongation $\rhob_{\mathcal G}$ (\cref{sec:systems}) is trivial on it, because $\epsb^{-2}\bar\delta_{K/\Q}$ is trivial on $I_\p$.  The group $G_{\Q_3}/I_1$ is the semidirect product of the finite group $\bar I=I_{\Q_3}/I_1$, of order $2$ or $6$, and the closure of the group generated by a Frobenius lift $\sigma_3$, which is isomorphic to $\hat\Z$.  Let $\OO'$ be the ring of integers of a finite extension of $\Q_p$ with residue field $\F'$ such that $\rhob_{\mathcal G}$ has values in $\Gthree(\F')$.

(1) As $|\bar I|$ is prime to $p$ and $\Gthree$ is smooth, $\rhob_{\mathcal G}|_{\bar I}$ lifts to a homomorphism $h\colon\bar I\to\Gthree(\OO')$.  The characters $\mult\circ h$ and $\varepsilon_p^{-2}\dK|_{\bar I}$ have order prime to $p$ and the same reduction, so they are equal.

(2) The scheme of elements $g$ of $\Gthree$ with $g\,h(x)\,g^{-1}=h(\sigma_3x\sigma_3^{-1})$ for all $x\in\bar I$ is the scheme of fixed points of an action of $\bar I$ on $\Gthree$, so it is smooth over $\OO'$ \cite[Proposition~3.4]{Edixhoven92}; it has the point $\rhob_{\mathcal G}(\sigma_3)$ over $\F'$, which by Hensel's lemma lifts to a point $g_0$ over $\OO'$.  The torus $\{(t\cdot1_3,t^2)\}$ is central in $\Gthree$, and $\mult(t\cdot1_3,t^2)=t^2$.  Multiplying $g_0$ by the element of this torus with $t^2=(\varepsilon_p^{-2}\dK)(\sigma_3)/\mult(g_0)$ and $t\equiv1$, we get a lift $g_1$ of $\rhob_{\mathcal G}(\sigma_3)$ with the same property and with $\mult(g_1)=(\varepsilon_p^{-2}\dK)(\sigma_3)$.

(3) The map $x\mapsto h(x)$, $\sigma_3\mapsto g_1$ extends to a continuous homomorphism $\rho'_{\mathcal G}\colon G_{\Q_3}\to\Gthree(\OO')$, trivial on $I_1$, which lifts $\rhob_{\mathcal G}|_{G_{\Q_3}}$ and has multiplier $\varepsilon_p^{-2}\dK$.  On $I_\p$ its $\GL_3$-component has order dividing $3$ and scalar reduction, so it is the scalar $\kappa$, as in the proof of \cref{lem:lifts-at-3}.  So $\rho'_{\mathcal G}$ has finite image on inertia, and its monodromy operator is zero.

(4) Let $\tau_3$ be the inertial type of $\rho'_{\mathcal G}$, and let $X$ be the generic fiber of the ring of framed liftings of $\rhob_{\mathcal G}|_{G_{\Q_3}}$ to $\Gthree$ of type $\tau_3$ with multiplier $\varepsilon_p^{-2}\dK$.  The locus of $X$ where the monodromy operator vanishes is a union of irreducible components of $X$, and it is regular.  This is the case $l\ne p$ of \cite[Theorem~3.3.7 and the paragraph before it]{BellovinGee19}; there $p$ is the residue characteristic of the local field and $l$ that of the coefficients, so here the local field is $\Q_3$ and $l$ is our $p$.  It applies to $\Gthree$: \cite[\S\S1.3.2, 3]{BellovinGee19} allow any finite extension of their $\Q_p$ (here $\Q_3$) and any smooth affine group scheme whose geometric fibers are reductive, not necessarily connected, and whose center is smooth (the center of $\Gthree$ is $\{(t\cdot1_3,t^2)\}\isom\GL_1$), and the condition on the multiplier is the condition $\mathrm{ab}\circ\rho=\psi$ of \cite[\S3]{BellovinGee19} for $\Gthree$ \cite[\S5.1]{BellovinGee19}, where $\Gthree$-valued representations at places of $F^+$ that are inert or ramified in $F$ are treated explicitly.

That every point of $X$ with vanishing monodromy lies on a component on which it vanishes identically is the statement of the paragraph before \cite[Theorem~3.3.7]{BellovinGee19}.  We recall the argument.  Let $x$ be a closed point of this locus (it suffices to treat these), with residue field $E_x$, and let $L_3/\Q_3$ be a finite Galois extension with $\tau_3|_{I_{L_3}}$ trivial.  The completed local ring at $x$ of the locus $N=0$ pro-represents the framed liftings of $\rho_x$ with multiplier $\varepsilon_p^{-2}\dK$ to artinian local $E_x$-algebras $B$ with residue field $E_x$ that factor through $G_{\Q_3}/I_{L_3}$: for a lifting $\rho_B$ of type $\tau_3$ with Weil--Deligne representation $(\phi_B,N_B)$ we have $\rho_B(\sigma)=\phi_B(\sigma)\exp(t_p(\sigma)N_B)$ for $\sigma\in I_{\Q_3}$ (\cref{sec:conventions}), and $\phi_B$ is trivial on $I_{L_3}$, since $\phi_B(I_{L_3})$ is a finite subgroup of the kernel of $\Gthree(B)\to\Gthree(E_x)$, which is torsion-free; so $N_B=0$ if and only if $\rho_B$ is trivial on $I_{L_3}$, and a lifting trivial on $I_{L_3}$ has type $\tau_3$, as representations of the finite group $I_{\Q_3}/I_{L_3}$ in characteristic $0$ do not deform.  As $I_{\Q_3}/I_{L_3}$ is finite and the quotient of $G_{\Q_3}/I_{L_3}$ by it is $\hat\Z$, these liftings are unobstructed, and their tangent space has dimension $\dim\Gthree^{\mathrm{der}}=9$, where $\Gthree^{\mathrm{der}}=\GL_3\times1$.  So the locus $N=0$ is regular of dimension $9$ at $x$; as $x$ is a closed point of the generic fiber of a complete local noetherian ring, the irreducible component of the locus through $x$ has dimension $9$, so it is an irreducible component of $X$, which is equidimensional of dimension $9$ \cite[Theorem~3.3.2]{BellovinGee19}.

Let $\Cthree'$ be the irreducible component of this locus through $\rho'_{\mathcal G}$ (it is unique, as the locus is regular): it is a polarized component at $3$ (these are defined through \cite[\S3]{BellovinGee19}, \cite[\S1.5.19]{CEG22}), and the monodromy operator vanishes at all its points.

(5) \Cref{thm:CEG} with the components $\Cthree'$ and $\Cp$ gives a compatible system as in \cref{sec:S} whose $p$-adic member has $N=0$ in (P3).
\end{proof}

If the unipotent part of $\rhob|_{I_\p}$ is not trivial, then every lift of $\rhob|_{G_{K_\p}}$ has $N\ne0$ (\cref{lem:lifts-at-3}), and no choice of component can force $N=0$.  At this point the argument leaves the prime $5$.

\part*{\texorpdfstring{\boldmath}{}Part III: the member at $3$, and the proof of Theorem~A}
\section{The member at 3}\label{sec:three}

Part~III works with the members of $\Rsys$ at the primes above $3$, which were of no use in Part~II: their Hodge--Tate weights $\{0,1,2\}$ do not lie in the Fontaine--Laffaille range $[0,\ell-2]$ for $\ell=3$.  For them, ordinarity at $\p$ takes the place of Fontaine--Laffaille theory in bounding the ramification of the reductions, and weak admissibility forces it once the monodromy at $\p$ is a single Jordan block.  We prove \cref{thm:three-main} by steps~(2)--(5) of \cref{sec:intro-uncond}: steps~(2) and~(3) in this section, steps~(4) and~(5) in \cref{sec:three-reductions}.

Throughout this part, $p\ge17$ is a prime with $p\equiv1\pmod 3$, $\rho$ and $\rhob$ are the Frey representation of a solution of $x^3+y^3=z^p$ in coprime nonzero integers and its reduction (\cref{def:frey}), with the properties (F1)--(F6) of \cref{sec:F}, and $\Rsys=\{R_\lambda\}$ is a compatible system as in \cref{sec:S}, with coefficient field $M$; the polarized component at $3$ used to construct $\Rsys$ may be any, not necessarily $\Cthree$.  As in Part~II, representations over finite fields and over $\ell$-adic fields are considered over an algebraic closure where convenient, and \emph{irreducible} means absolutely irreducible.  The completion $K_\p=\Q_3(\sqrt{-3})$ has uniformizer $1-\omega$, residue field $\F_3$ and maximal unramified subfield $\Q_3$, and it contains the cube roots of unity.  Let $G_{K_\p}\subset G_K$ be a decomposition group at $\p$ and $I_\p$ its inertia subgroup.  Upper ramification groups $G^y$ ($y\ge-1$ real) are numbered as in \cref{sec:bounds} \cite[Chapitre~IV]{SerreCL}.  For a finite Galois extension of $K_\p$, $G^0$ is its inertia group, and $G^y$ for $y>0$ is contained in its wild inertia group.

\subsection{Regular monodromy at \texorpdfstring{$\p$}{p}}\label{sec:three-regular}
For a square matrix $A$ we write ${}^tA$ for its transpose and ${}^tA^{-1}$ for the inverse of the transpose.  A unipotent matrix $U\in\GL_3$ is \emph{regular} if $(U-1)^2\ne0$, that is, if it has a single Jordan block.  A nilpotent $3\times3$ matrix $N$ is regular if $N^2\ne0$.

\begin{lemma}\label{lem:cosquare}
Let $k$ be a field, $A\in\GL_3(k)$, and $B=A\,{}^tA^{-1}$.  If $B=\beta U$ with $\beta\in\bar k^\times$ and $U$ unipotent, then $B=1$ or $B$ is a regular unipotent matrix.
\end{lemma}

\begin{proof}
As $\det B=1$, $\beta^3=1$.  We have ${}^tB^{-1}={}^tA^{-1}A=A^{-1}BA$, so $B$ is conjugate to ${}^tB^{-1}$, whose eigenvalues are the inverses of those of $B$.  All eigenvalues of $B$ equal $\beta$, so $\beta=\beta^{-1}$, and with $\beta^3=1$ this gives $\beta=1$: $B$ is unipotent.  From $B\,{}^tA=A$ we get $A-{}^tA=(B-1)\,{}^tA$, so $B-1$ and $A-{}^tA$ have the same rank.  The matrix $A-{}^tA$ is alternating (antisymmetric with zero diagonal), so its rank is even, in every characteristic.  A unipotent $B\ne1$ with $(B-1)^2=0$ has $\rk(B-1)=1$; so this case does not occur.
\end{proof}

\begin{proposition}\label{prop:regular}
Let $\ell\notin\{2,3\}$ be a prime and $r\colon G_K\to\GL_3(\Fbar_\ell)$ a continuous irreducible representation.  Suppose that $r^\cc\isom r^\vee\otimes\nu|_{G_K}$ for a character $\nu$ of $G_\Q$, and that $r(\sigma)=\theta(\sigma)u(\sigma)$ for $\sigma\in I_\p$, with $\theta$ a character of $I_\p$ and $u(\sigma)$ unipotent.  Then $u(I_\p)$ is trivial or generated by a regular unipotent matrix.
\end{proposition}

\begin{proof}
The map $u=\theta^{-1}r|_{I_\p}$ is a homomorphism with finite image, consisting of unipotent matrices in characteristic $\ell$; so its image is an $\ell$-group.

The isomorphism $r^\cc\isom r^\vee\otimes\nu|_{G_K}$ gives $P\in\GL_3(\Fbar_\ell)$ with $r(\tilde\cc h\tilde\cc^{-1})=\nu(h)\,P\,{}^tr(h)^{-1}P^{-1}$ for $h\in G_K$.  Let $\sigma\in G_\Q\smallsetminus G_K$, and write $\sigma=\tilde\cc g$ with $g\in G_K$.  Since $\nu$ takes values in an abelian group, $\nu(ghg^{-1})=\nu(h)$, and $r(\sigma h\sigma^{-1})=\nu(h)\,P_\sigma\,{}^tr(h)^{-1}P_\sigma^{-1}$ with $P_\sigma=P\,{}^tr(g)^{-1}$.  Applying this to $\sigma h\sigma^{-1}\in G_K$ in place of $h$, and using $\nu(\sigma h\sigma^{-1})=\nu(h)$ again, we find
\[
r(\sigma^2h\sigma^{-2})=(P_\sigma{}^tP_\sigma^{-1})\,r(h)\,(P_\sigma{}^tP_\sigma^{-1})^{-1}\qquad(h\in G_K).
\]
Since also $r(\sigma^2h\sigma^{-2})=r(\sigma^2)r(h)r(\sigma^2)^{-1}$ and $r$ is irreducible, Schur's lemma gives $r(\sigma^2)=\kappa_0\,P_\sigma{}^tP_\sigma^{-1}$ with $\kappa_0\in\Fbar_\ell^\times$.

Now choose $\sigma$ as follows.  Let $I_3\subset G_{\Q_3}$ be the inertia group containing $I_\p$, so that $I_\p=I_3\cap G_K$, and $P_3\subset I_3$ its wild inertia group, the unique pro-$3$ Sylow subgroup of $I_3$; it lies in $I_\p$, which has index $2$ in $I_3$.  The quotient $I_3/P_3$ is procyclic, and the surjection $I_3\to\Gal(K_\p/\Q_3)$ factors through it, because $K_\p/\Q_3$ is tamely ramified.  So every lift $\sigma\in I_3$ of a topological generator of $I_3/P_3$ lies outside $G_K$, and $\sigma^2\in I_\p$ maps to a topological generator of the tame quotient $I_\p/P_3$.  As $\ell\ne3$, $u$ is trivial on $P_3$, and $u(I_\p)$ is generated by $u(\sigma^2)$.  Now
\[
P_\sigma{}^tP_\sigma^{-1}=\kappa_0^{-1}r(\sigma^2)=\kappa_0^{-1}\theta(\sigma^2)\,u(\sigma^2)
\]
is a scalar times a unipotent matrix.  By \cref{lem:cosquare} (with $A=P_\sigma$) it is $1$ or a regular unipotent matrix.  A scalar times a unipotent matrix determines the scalar, its only eigenvalue; so $\kappa_0^{-1}\theta(\sigma^2)=1$, and $u(\sigma^2)$ is $1$ or regular.
\end{proof}

\begin{corollary}\label{cor:regular}
By \eqref{eq:F3bar}, $\rhob(\sigma)=\bar\kappa(\sigma)\bar u(\sigma)$ for $\sigma\in I_\p$, with $\bar u(\sigma)$ unipotent.  The group $\bar u(I_\p)$ is generated by a regular unipotent matrix.  For every compatible system as in \cref{sec:S}, the matrix $N$ of \textup{(P3)} is regular.
\end{corollary}

\begin{proof}
Apply \cref{prop:regular} with $\ell=p\ge17$, $r=\rhob$ (irreducible by (F6)), $\nu=\epsb^{-2}$ (by (F4), $\rhob^\cc\isom\rhob^\vee\otimes\epsb^{-2}$; see \cref{lem:polarized}) and $\theta=\bar\kappa|_{I_\p}$.  By \cref{prop:notscalar}, $\rhob(I_\p)$ is not contained in the scalar matrices, so $\bar u(I_\p)\ne1$, and it is generated by a regular unipotent matrix.

Let $\Rsys$ be as in \cref{sec:S}.  By (P1) and (F6), the reduction of every $G_K$-stable lattice in $R_p$ is $\rhob$, and the lattice is unique up to homothety.  In a basis of such a lattice whose reduction is $\rhob$, the matrix $U(\sigma)=\kappa(\sigma)^{-1}R_p(\sigma)$ is integral for $\sigma\in I_\p$ (as $\kappa(\sigma)\in\mu_3$ is a unit), it equals $\exp(t_p(\sigma)N')$ by (P3), with $N'$ conjugate to $N$, and its reduction is $\bar\kappa(\sigma)^{-1}\rhob(\sigma)=\bar u(\sigma)$.  If $N^2=0$, then $U(\sigma)-1=t_p(\sigma)N'$ and $(U(\sigma)-1)^2=0$, hence $(\bar u(\sigma)-1)^2=0$ for all $\sigma\in I_\p$, which the first part excludes.  So $N^2\ne0$.
\end{proof}

\subsection{The member at a prime above 3}\label{sec:three-member}
From now on in this part, $\lambda$ is a prime of $M$ above $3$ and $R=R_\lambda\colon G_K\to\GL_3(\overline M_\lambda)$.  We use the notation of \cref{sec:notation5} with $3$ in place of $5$: $E\subset\overline M_\lambda$ is a finite extension of $\Q_3$ over which $R$ is defined, with ring of integers $\OO_E$, maximal ideal $\mE$ and residue field $\FE$; a \emph{stable lattice} is a $G_K$-stable $\OO_E$-lattice $\Lambda$ in the space of $R$; its reduction is $\Rb_\Lambda=\Lambda/\mE\Lambda$; and the semisimplification $\Rb^{\mathrm{ss}}$ of $\Rb_\Lambda$ does not depend on $\Lambda$.  We enlarge $E$ when needed, and in particular assume that $E$ contains the images of the two embeddings of $K_\p$ in $\overline M_\lambda$.

\begin{proposition}\label{prop:three-unram}
The representation $R$ is unramified at every prime of $K$ other than $\p$.
\end{proposition}

\begin{proof}
Let $\q\ne\p$ be a prime of $K$.  Then $\q\nmid3$.  By (P1) and (P2), $R_p$ is unramified at $\q$ if $\q\nmid p$ and crystalline at $\q$ if $\q\mid p$.  By \cref{lem:lgc-members}~(a), $R$ is unramified at $\q$.
\end{proof}

\begin{proposition}\label{prop:three-wd}
The restriction $R|_{G_{K_\p}}$ is de Rham, with Hodge--Tate weights $\{0,1,2\}$ for both embeddings of $K_\p$ in $\overline M_\lambda$, and $\WD(R|_{G_{K_\p}})^{\Fss}$ corresponds to $\WD(R_p|_{G_{K_\p}})^{\Fss}$ under an isomorphism of their coefficient fields that is the identity on $M$.  So $I_\p$ acts on $\WD(R|_{G_{K_\p}})$ through a character with values in $\mu_3(\overline M_\lambda)$, which is $\kappa|_{I_\p}$ after an identification of the groups $\mu_3$ of the two coefficient fields (as in \textup{(M3)}), and the monodromy operator of $\WD(R|_{G_{K_\p}})$ is regular.
\end{proposition}

\begin{proof}
The first assertion is part of the definition of a compatible system (\cref{sec:systems}), with (P2).  By \cref{lem:lgc-members} with $\q=\p$, $\WD(R|_{G_{K_\p}})^{\Fss}$ corresponds to $\WD(R_p|_{G_{K_\p}})^{\Fss}$ (compose with the inverse of an isomorphism $j'\colon\overline\Q_p\to\C$ restricting to $\imath_\p$ on $M$).  Here $\lambda$ lies above $3$, the residue characteristic of $\p$, and in this case \cref{lem:lgc-members} gives the monodromy operator of $\WD(R|_{G_{K_\p}})$ as well as its semisimplification (the Shin-regular case of \cite[Theorem~1.1]{BLGGTlgc2}; see the proof of \cref{lem:lgc-members}), and the regularity of the monodromy operator, shown next, depends on this.  By (P3), $I_\p$ acts on $\WD(R_p|_{G_{K_\p}})$ through the scalar character $\kappa$, and its monodromy operator is conjugate to $N$, which is regular by \cref{cor:regular}; by \cref{lem:lgc-members}~(b), the same holds for $\WD(R|_{G_{K_\p}})$, after identifying the two groups $\mu_3$ as in the statement.
\end{proof}

Let $\kappa_\lambda\colon G_K\to\mu_3(\overline M_\lambda)$ be the character obtained from $\kappa$ through an identification as in \cref{prop:three-wd}, so that $I_\p$ acts on $\WD(R|_{G_{K_\p}})$ through $\kappa_\lambda|_{I_\p}$, the analogue for $\lambda\mid3$ of the character $\kappa_\lambda$ of \textup{(M3)}; in the unramified case $\kappa|_{I_\p}=1$ and either identification may be used.  Twisting by $\kappa_\lambda$ does not change the subspaces stable under a subgroup of $G_K$, and $\kappa_\lambda\equiv1\pmod{\mE}$, because $\mu_3\subset1+\mE$.

\begin{proposition}\label{prop:three-ordinary}
Let $V=(R\otimes\kappa_\lambda^{-1})|_{G_{K_\p}}$.  Then $V$ is semistable, and it has $G_{K_\p}$-stable subspaces $0\subset V_1\subset V_2\subset V$ of dimensions $1$ and $2$ whose graded pieces $V_1$, $V_2/V_1$, $V/V_2$ are the characters $\psi$, $\psi\varepsilon_3^{-1}$, $\psi\varepsilon_3^{-2}$, for one unramified character $\psi\colon G_{K_\p}\to E^\times$.  In particular $R|_{G_{K_\p}}$ stabilizes the line $V_1$.  For every stable lattice $\Lambda$ there is a basis of $\Lambda$ in which
\[
\Rb_\Lambda(g)=\bar\psi(g)\begin{pmatrix}1&a(g)&c(g)\\0&1&b(g)\\0&0&1\end{pmatrix}\qquad(g\in G_{K_\p}),
\]
where $\bar\psi$ is the reduction of $\psi$, $a,b\in\Hom(G_{K_\p},\FE)$, and $c\colon G_{K_\p}\to\FE$ is continuous with $c(gh)=c(g)+c(h)+a(g)b(h)$.
\end{proposition}

\begin{proof}
By \cref{prop:three-wd}, $R|_{G_{K_\p}}$ is de Rham, hence potentially semistable \cite{Berger02}, and so is $V$; and $I_\p$ acts trivially on $\WD(V)=\WD(R|_{G_{K_\p}})\otimes\WD(\kappa_\lambda^{-1}|_{G_{K_\p}})$ ($\WD$ is compatible with tensor products), by the choice of $\kappa_\lambda$.  So $V$ is semistable \cite{Fontaine94,Fontaine94pst}.  Let $D=D_{\mathrm{st}}(V)$ be its filtered $(\varphi,N)$-module (covariant), with coefficients in $E$.  The maximal unramified subfield of $K_\p$ is $\Q_3$, so $D$ is a free $E$-module of rank $3$ with $E$-linear $\varphi$ and $N$, and $N\varphi=3\varphi N$; by \cref{prop:three-wd}, $N$ is regular.  The $N$-stable subspaces of $D$ are $0\subset\ker N\subset\ker N^2\subset D$, and they are $\varphi$-stable.  If $\varphi$ acts on $D/\ker N^2$ by $\alpha\in E^\times$, then, as $N$ induces isomorphisms $D/\ker N^2\to\ker N^2/\ker N\to\ker N$ and $\varphi N=3^{-1}N\varphi$, it acts on $\ker N^2/\ker N$ and on $\ker N$ by $\alpha/3$ and $\alpha/9$.  The Hodge filtration lives on $D\otimes_{\Q_3}K_\p=\bigoplus_\tau D_\tau$, the sum over the two embeddings $\tau$ of $K_\p$ in $E$, and its jumps on each $D_\tau$ are $0,1,2$.  For a $(\varphi,N)$-stable subspace $D'$ put $t_N(D')=v_3(\det(\varphi|D'))$ and $t_H(D')=\frac12\sum_\tau\sum_ii\dim\gr^i(D'_\tau)$, for the induced filtrations; these are the usual invariants of $D'$ divided by $[E:\Q_3]$ (for $\varepsilon_3$ both are $-1$).  Weak admissibility says $t_H(D')\le t_N(D')$, with equality for $D'=D$.  For $D$: $t_H(D)=\frac12(3+3)=3=t_N(D)=3v_3(\alpha)-3$, so $v_3(\alpha)=2$, and $\ker N$, $\ker N^2/\ker N$, $D/\ker N^2$ have slopes $0,1,2$.  For $\ker N$: $t_N=0$ and $t_H\ge0$, so $t_H=0$ by weak admissibility, that is, the jump of the line $(\ker N)_\tau$ is $0$ for both $\tau$.  For $\ker N^2$: $t_N=0+1=1$, while the two jumps of each plane $(\ker N^2)_\tau$ are distinct elements of $\{0,1,2\}$, so $t_H\ge\frac12(1+1)=1$; so $t_H=1$, and the jumps are $\{0,1\}$ for both $\tau$.  Hence $\ker N$ and $\ker N^2$, with the induced structures, have $t_H=t_N$; they are weakly admissible, hence admissible \cite{ColmezFontaine00}, and they are $D_{\mathrm{st}}$ of $G_{K_\p}$-stable subspaces $V_1\subset V_2$ of $V$ of dimensions $1$ and $2$.  The graded pieces $\ker N$, $\ker N^2/\ker N$, $D/\ker N^2$ have $N=0$, jumps $h=0,1,2$ at both embeddings, and $\varphi$-eigenvalues $\alpha/9$, $\alpha/3$, $\alpha$; so they are $D_{\mathrm{st}}$ of crystalline characters of Hodge--Tate weights $(h,h)$, that is, of characters $\psi_h\varepsilon_3^{-h}$ with $\psi_h$ unramified (a crystalline character with all Hodge--Tate weights $0$ is unramified).  The eigenvalue of $\varphi$ on $D_{\mathrm{cris}}(\psi_h\varepsilon_3^{-h})$ is $3^h$ times that on $D_{\mathrm{cris}}(\psi_h)$, so the three unramified characters $\psi_h$ have the same eigenvalue $\alpha/9$, and they are equal; call them $\psi$.

Let $\Lambda$ be a stable lattice.  The subspaces $V_1\subset V_2$ are $G_{K_\p}$-stable subspaces of the space of $R$, so $\Lambda\cap V_1\subset\Lambda\cap V_2\subset\Lambda$ are $G_{K_\p}$-stable direct summands, and the graded pieces are lattices in the characters $\psi\varepsilon_3^{-h}\kappa_\lambda$, $h=0,1,2$.  The reductions of these characters are all $\bar\psi$: $\bar\varepsilon_3$ is trivial on $G_{K_\p}$ because $K_\p$ contains the cube roots of unity, and $\bar\kappa_\lambda=1$.  So in a basis of $\Lambda$ adapted to this flag, $\bar\psi^{-1}\Rb_\Lambda|_{G_{K_\p}}$ is upper unitriangular.  Its entries $a$, $b$ next to the diagonal are then homomorphisms, and its corner entry $c$ satisfies $c(gh)=c(g)+c(h)+a(g)b(h)$.
\end{proof}

\begin{proposition}\label{prop:three-irreducible}
The representation $R$ is irreducible.
\end{proposition}

\begin{proof}
$R$ is semisimple, as is every member of a compatible system (\cref{sec:systems}).  If $R=R_1\oplus R_2$ with $R_1,R_2\ne0$, then $\WD(R|_{G_{K_\p}})=\WD(R_1|_{G_{K_\p}})\oplus\WD(R_2|_{G_{K_\p}})$, and the monodromy operator is the sum of nilpotent operators on spaces of dimension at most $2$, so its square is zero.  This contradicts \cref{prop:three-wd}.
\end{proof}

\section{The reductions of the member at 3, and the proof of Theorem~A}\label{sec:three-reductions}

It remains to show that every reduction of the member $R$ at a prime above $3$ has trivial semisimplification (\cref{cor:three-trivial}).  Then, by \cref{cor:three-inertia}, $R$ has the same image as its inertia group at $\p$, which stabilizes the line $V_1$ of \cref{prop:three-ordinary}; so $R$ is reducible, against \cref{prop:three-irreducible}.  This proves \cref{thm:three-main}, which completes the proof of \cref{thm:main-uncond}.  The notation is that of \cref{sec:three-member}.  For a stable lattice $\Lambda$ let $L_\Lambda$ be the field cut out by $\Rb_\Lambda$.  By \cref{prop:three-unram}, $L_\Lambda/K$ is a finite Galois extension unramified at every place other than $\p$, including the infinite places, as $K$ has no real place.  On $G_{K_\p}$, $\Rb_\Lambda$ has the shape of \cref{prop:three-ordinary}.

\subsection{Characters}

\begin{proposition}\label{prop:three-characters}
Every continuous character $\theta\colon G_K\to\Fbar_3^\times$ unramified outside $\p$ is trivial.  In particular every one-dimensional constituent of $\Rb^{\mathrm{ss}}$ is trivial.
\end{proposition}

\begin{proof}
The character $\theta$ has finite order prime to $3$, since $\Fbar_3^\times$ has no element of order $3$.  If $\p^n$ is its conductor, it factors through the ray class group $\Cl_{\p^n}(K)$, which is $(\OO/\p^n)^\times/\mu_6$ because $K$ has class number one and no real place.  The group $(\OO/\p^n)^\times$ has order $2\cdot3^{n-1}$, and $\mu_6$ injects into it for $n\ge2$ (\cref{sec:conventions}); so $\Cl_{\p^n}(K)$ is a $3$-group (of order $1$ for $n\le2$ and $3^{n-2}$ for $n\ge2$), and $\theta=1$.  The constituents of $\Rb^{\mathrm{ss}}$ are unramified outside $\p$ by \cref{prop:three-unram}.
\end{proof}

\subsection{Cubic characters of \texorpdfstring{$K_\p$}{the completion}}\label{sec:three-kummer}
As $\omega\in K_\p$, Kummer theory identifies $\Hom(G_{K_\p},\mu_3)$ with $K_\p^\times/K_\p^{\times3}$.  We identify $\mu_3$ with $\F_3$ by $\omega\mapsto1$, and put
\[
\mathcal H=\Hom(G_{K_\p},\F_3)\isom K_\p^\times/K_\p^{\times3}.
\]
Let $U^{(j)}=1+\p^j$ be the groups of principal units of $K_\p$, $\mathcal U\subset\mathcal H$ the image of $U^{(2)}$, and $e_\pi,e_2,e_1,e_0\in\mathcal H$ the classes of
\[
1-\omega,\qquad \omega,\qquad 4,\qquad 1+(1-\omega)^3 .
\]
We fix an isomorphism $H^2(G_{K_\p},\F_3)\isom\F_3$ (local class field theory).  The cup product $\mathcal H\times\mathcal H\to H^2(G_{K_\p},\F_3)=\F_3$ is alternating.  We call a plane $W\subset\mathcal H$ \emph{isotropic} if the cup product vanishes on $W\times W$.  Under these identifications the cup product of the classes of $x,y\in K_\p^\times$ is, up to a sign, the cubic Hilbert symbol $(x,y)_\p$ \cite[Chapitre~XIV, \S\S1--2]{SerreCL}.

\needspace{4\baselineskip}\begin{lemma}\label{lem:three-kummer}\leavevmode
\begin{enumerate}[(a)]
\item $\mathcal H$ has dimension $4$ over $\F_3$, and $(e_\pi,e_2,e_1,e_0)$ is a basis; $\mathcal U=\F_3e_1\oplus\F_3e_0$.
\item Let $\alpha\in\mathcal H$, $\alpha\ne0$.  The cubic extension of $K_\p$ cut out by $\alpha$ has upper ramification break $3$ if $\alpha\notin\langle e_2,e_1,e_0\rangle$, $2$ if $\alpha\in\langle e_2,e_1,e_0\rangle\smallsetminus\mathcal U$, and $1$ if $\alpha\in\mathcal U\smallsetminus\F_3e_0$, and it is unramified if $\alpha\in\F_3e_0$.  In particular every $\alpha\in\mathcal H$ vanishes on $G^y_{K_\p}$ for $y>3$.
\item In the basis $(e_\pi,e_2,e_1,e_0)$ the cup product has, up to a sign, the matrix
\[
\begin{pmatrix}0&0&2&1\\0&0&1&0\\1&2&0&0\\2&0&0&0\end{pmatrix}.
\]
Exactly $40$ of the $130$ planes of $\mathcal H$ are isotropic, and $13$ of these meet $\mathcal U$ nontrivially.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $\mu_3\subset K_\p$ and $[K_\p:\Q_3]=2$, $K_\p^\times/K_\p^{\times3}$ has order $3^{2+2}$.  Write $\pi=1-\omega$, so that $3=-\omega^2\pi^2$.  For $j\ge2$ and $v_\p(x)=j$ we have $(1+x)^3\equiv1+3x\pmod{\p^{j+3}}$, so cubing induces isomorphisms $U^{(j)}/U^{(j+1)}\to U^{(j+2)}/U^{(j+3)}$, and $U^{(4)}=(U^{(2)})^3$ by completeness.  For a unit $z$, $(1+\pi z)^3=1+\pi^3(z^3-\omega^2z)+3\pi^2z^2\in U^{(4)}$, as $z^3\equiv z$ and $\omega\equiv1$ modulo $\p$.  So the cubes of units are $\pm U^{(4)}$, and $K_\p^\times/K_\p^{\times3}$ is the product of the group generated by the class of $\pi$, of order $3$, and of $\OO_\p^\times/\{\pm1\}U^{(4)}=(\OO/9)^\times/\{\pm1\}$, of order $27$.  The latter group is generated by the classes of $\omega$, $4$ and $1+\pi^3=-2(1+3\omega)$, which lie in $U^{(1)}$, $U^{(2)}$, $U^{(3)}$ with $v_\p(\omega-1)=1$, $v_\p(4-1)=2$, $v_\p(\pi^3)=3$; and $\mathcal U$ is the image of $U^{(2)}/U^{(4)}$, of order $9$, generated by $4$ and $1+\pi^3$.

(b) Let $x$ represent $\alpha$; replacing $\alpha$ by $-\alpha$ does not change the extension.  We use the valuation $v_\p$ of $K_\p$, extended to an algebraic closure.  For a cyclic extension of degree $3$ of $K_\p$, totally ramified with break $t$ (the same in both numberings), the different has $v_\p$-valuation $2(t+1)/3$; and if the ring of integers is generated by a root $\Pi$ of a polynomial $f$, the different is generated by $f'(\Pi)$ \cite[Chapitre~III, \S6, and Chapitre~IV, \S1]{SerreCL}.  If $\alpha\notin\langle e_2,e_1,e_0\rangle$ we may take $x=\pi z$ with $z$ a unit; $X^3-x$ is an Eisenstein polynomial, and $v_\p(3X^2)=2+\frac23$ at a root, so $t=3$.  If $\alpha\in\langle e_2,e_1,e_0\rangle\smallsetminus\mathcal U$ we may take $x=1+y$ with $v_\p(y)=1$; then $T=x^{1/3}-1$ is a root of the Eisenstein polynomial $T^3+3T^2+3T-y$, whose derivative $3(T+1)^2$ has valuation $2$, so $t=2$.  If $\alpha\in\mathcal U\smallsetminus\F_3e_0$ we may take $x=1+y$ with $v_\p(y)=2$; then $\Pi=\pi/T$ is a root of the Eisenstein polynomial $\Pi^3-(3\pi/y)\Pi^2-(3\pi^2/y)\Pi-\pi^3/y$, whose derivative at $\Pi$ has valuation $\min(2+\frac23,\,1+\frac13,\,2)=\frac43$, attained once, so $t=1$.  If $\alpha\in\F_3e_0$ we may take $x=1+\pi^3z$ with $z$ a unit; then $S=T/\pi$ satisfies $S^3+(3/\pi)S^2+(3/\pi^2)S-z=0$, whose reduction $S^3-S-\bar z$ is separable ($3/\pi^2=-\omega^2\equiv-1$), so the extension is unramified.  Finally, an element of $\mathcal H$ vanishes on $G^y_{K_\p}$ for every $y$ larger than the break of the extension it cuts out, because the upper numbering passes to quotients.

(c) Besides $\p$, the only primes that divide the representatives $1-\omega$, $\omega$, $4$ and $1+\pi^3=-2(1+3\omega)$ are $(2)$ and $\lp=(2-\omega)=(1+3\omega)$, with residue fields $\F_4$ and $\F_7$, and $K$ has no real place.  So, by the product formula, $(x,y)_\p$ is the inverse of the product of the tame symbols $\bigl((-1)^{v_\q(x)v_\q(y)}x^{v_\q(y)}y^{-v_\q(x)}\bmod\q\bigr)^{(\Nm\q-1)/3}$ at $\q=(2)$ and $\q=\lp$.  This gives $(\pi,\omega)_\p=(\omega,1+\pi^3)_\p=(4,1+\pi^3)_\p=1$, $(\pi,4)_\p=\omega^2$ and $(\pi,1+\pi^3)_\p=(\omega,4)_\p=\omega$; with $(x,x)_\p=1$ and antisymmetry this is the matrix stated.  Its Pfaffian is $1$, so the form is nondegenerate, and $\mathcal H$ has $(3+1)(3^2+1)=40$ isotropic planes among its $(3^4-1)(3^3-1)/((3^2-1)(3-1))=130$ planes (a symplectic space of dimension $4$ over $\F_q$ has $(q+1)(q^2+1)$ Lagrangian planes).  The plane $\mathcal U$ is isotropic, and the isotropic planes meeting it only in $0$ are the graphs of the $3^3=27$ self-adjoint maps from a fixed isotropic complement of $\mathcal U$ to $\mathcal U$; so $13$ meet $\mathcal U$ nontrivially.
\end{proof}

\subsection{Heisenberg extensions of \texorpdfstring{$K_\p$}{the completion}}\label{sec:three-heis}
The reductions in \cref{prop:three-ordinary}, divided by their unramified character, cut out, on the decomposition group at $\p$, extensions of $K_\p$ whose group is a subgroup of the group of upper unitriangular matrices over the residue field.  The aim of this subsection is to prove \cref{prop:three-allk}, which bounds the upper ramification groups of these extensions; \cref{prop:three-rd} turns the bound into one for root discriminants.  Over $\F_3$ the unitriangular group is the Heisenberg group of order $27$.  A \emph{Heisenberg extension} of $K_\p$ is a finite Galois extension $L/K_\p$ whose group is isomorphic to it, and its \emph{plane} is the plane of $\mathcal H$ formed by the homomorphisms $G_{K_\p}\to\F_3$ that factor through $\Gal(L/K_\p)$.

Throughout, $F$ is a finite extension of $K_\p$ in a fixed algebraic closure, $v_F$ its normalized valuation ($v_F(F^\times)=\Z$), $\OO_F$ its ring of integers, $\varpi_F$ a uniformizer, $e_F=v_F(3)$, and $U_F^{(j)}=1+\varpi_F^j\OO_F$ for $j\ge1$.  As $\omega\in F$ and $(1-\omega)^2=-3\omega$, $e_F$ is even and $v_F(\omega-1)=e_F/2$.  For a continuous homomorphism $\chi$ from $G_F$ to an abelian group and a real number $T$, we say that $\chi$ \emph{has break at most $T$} if $\chi(G_F^y)=0$ for every $y\ge-1$ with $y>T$; these $\chi$ form a group.  For $u\in F^\times$ we say that $u$ has break at most $T$ if the character $g\mapsto g(u^{1/3})/u^{1/3}$ of $G_F$ does; this depends only on the class of $u$ in $F^\times/F^{\times3}$.  Unramified characters have break at most $T$ for every $T\ge-1$.  If $F'/F$ is cyclic of degree $3$ and totally ramified, then $\Gal(F'/F)^y=\Gal(F'/F)$ for $y\le t$ and $\Gal(F'/F)^y=1$ for $y>t$, for one integer $t\ge1$, the \emph{break} of $F'/F$ (the same in both numberings).  When $F(u^{1/3})/F$ is cyclic of degree $3$ and totally ramified, its break is also called the \emph{break} of $u$.  For a generator $s$ of $\Gal(F'/F)$ and every uniformizer $\Pi$ of $F'$ we have $v_{F'}(s(a)-a)\ge t+1$ for all $a\in\OO_{F'}$, with equality for $a=\Pi$ \cite[Chapitre~IV, \S1, Lemme~1]{SerreCL} (as $\OO_{F'}=\OO_F[\Pi]$, \cite[Chapitre~I, \S6, Propositions~17 and~18]{SerreCL}).  Herbrand's functions are
\[
\varphi_{F'/F}(u)=\begin{cases}u,&u\le t,\\ t+\frac{u-t}3,&u\ge t,\end{cases}\qquad
\psi_{F'/F}(y)=\begin{cases}y,&y\le t,\\ t+3(y-t),&y\ge t.\end{cases}
\]
If $F'/F$ is unramified, $\varphi_{F'/F}=\psi_{F'/F}$ is the identity.  We use three facts from \cite[Chapitre~IV]{SerreCL}.
\begin{enumerate}[(R1)]
\item The upper numbering passes to quotients (\S3, Proposition~14).
\item If $N/F$ is finite Galois with group $G$, $F\subset F'\subset N$ with $F'/F$ Galois, and $H=\Gal(N/F')$, then $G^y\cap H=H^{\psi_{F'/F}(y)}$ for $y\ge-1$.  (By \S1, Proposition~2, $H_u=G_u\cap H$; and $\psi_{N/F}=\psi_{N/F'}\circ\psi_{F'/F}$ by \S3.)
\item If a character $\chi$ of $G_F$ has break at most $T$, then $\chi|_{G_{F'}}$ has break at most $\psi_{F'/F}(T)$, for $F'/F$ finite Galois.  (Apply (R2) to the compositum $N$ of $F'$ and the field cut out by $\chi$, and (R1) twice.)
\end{enumerate}

\begin{lemma}\label{lem:kummer-E}
Let $u\in F^\times$ and $e=e_F$.
\begin{enumerate}[(a)]
\item If $3\nmid v_F(u)$, then $F(u^{1/3})/F$ is cyclic of degree $3$, totally ramified, with break $3e/2$.
\item If $u\in U_F^{(r)}$ with $r\ge1$, then $u$ has break at most $3e/2-r$, and at most $3e/2-r-1$ if moreover $3\mid r$ and $r<3e/2$.
\item If $u\in U_F^{(r)}\smallsetminus U_F^{(r+1)}$ with $3\nmid r$ and $1\le r<3e/2$, then $F(u^{1/3})/F$ is cyclic of degree $3$, totally ramified, with break exactly $3e/2-r$.
\end{enumerate}
\end{lemma}

For $F=K_\p$ ($e=2$) this is the computation in the proof of \cref{lem:three-kummer}~(b).  We use it for $F$ cubic and totally ramified over $K_\p$ ($e=6$, breaks $9-r$) and for $F$ the unramified cubic extension of $K_\p$ ($e=2$).

\begin{proof}
(a) Let $\vartheta$ be a cube root of $u$ and $F'=F(\vartheta)$.  As $v_F(\vartheta)=v_F(u)/3\notin\Z$, $F'/F$ is totally ramified of degree $3$.  Choose integers $a,b$ with $a\,v_F(u)+3b=1$; then $\Pi=\vartheta^a\varpi_F^b$ is a uniformizer of $F'$.  A generator $s$ of $\Gal(F'/F)$ maps $\vartheta$ to $\omega^{\pm1}\vartheta$, so $s(\Pi)/\Pi=\omega^{\pm a}$ with $3\nmid a$, and $v_{F'}(s(\Pi)-\Pi)=1+3v_F(\omega^{\pm a}-1)=1+3e/2$.  The break is $3e/2$.

(c) Put $z=u-1$, so $v_F(z)=r$, and let $T$ be a root of $(1+T)^3=u$, that is, $T^3+3T^2+3T=z$.  If $v_F(T)\ge e/2$, all three terms on the left have valuation at least $3e/2>r$; so $\tau=v_F(T)<e/2$, the term $T^3$ has the smallest valuation, and $3\tau=r$.  As $3\nmid r$, $F'=F(T)=F(u^{1/3})$ is totally ramified of degree $3$.  Choose integers $a,b$ with $ar+3b=1$; then $\Pi=T^a\varpi_F^b$ is a uniformizer of $F'$.  For the generator $s$ with $s(1+T)=\omega(1+T)$ we have $s(T)-T=(\omega-1)(1+T)$, so $s(T)/T=1+\eta$ with $\eta=(\omega-1)(1+T)/T$ and $v_F(\eta)=e/2-r/3>0$.  Then $s(\Pi)/\Pi=(1+\eta)^a$, and as $3\nmid a$, $v_F\big((1+\eta)^a-1\big)=v_F(\eta)$.  So $v_{F'}(s(\Pi)-\Pi)=1+3(e/2-r/3)=1+3e/2-r$, and the break is $3e/2-r$.

(b) We argue by descending induction on $r$.  Let $\pi_0=\omega-1$, so $v_F(\pi_0)=e/2$ and $3/\pi_0^2=-\omega^2$.  If $r\ge3e/2$, put $T=\pi_0S$: the equation $(1+T)^3=u$ becomes $S^3+(3/\pi_0)S^2+(3/\pi_0^2)S=(u-1)/\pi_0^3$, with $v_F(3/\pi_0)=e/2>0$ and $(u-1)/\pi_0^3$ integral, so its reduction is $S^3-S-\bar c$ for some $\bar c$ in the residue field, which is separable.  If $r>3e/2$ then $\bar c=0$, the root $S=0$ of the reduction is simple, and by Hensel's lemma $u$ is a cube; if $r=3e/2$, $F(u^{1/3})/F$ is unramified.  In both cases the claim holds.  Let $r<3e/2$.  If $3\mid r$, write $u=1+\varpi_F^r\varepsilon$ with $\varepsilon\in\OO_F$ and choose $a\in\OO_F$ with $a^3\equiv\varepsilon\pmod{\varpi_F}$ (the residue field is perfect); as $v_F(3a\varpi_F^{r/3})\ge e+r/3>r$, $u(1+a\varpi_F^{r/3})^{-3}\in U_F^{(r+1)}$, and $u$ has the class of an element of $U_F^{(r+1)}$, of break at most $3e/2-r-1$ by induction (this is the second assertion).  If $3\nmid r$, either $u\in U_F^{(r+1)}$ and we conclude by induction, or (c) applies.
\end{proof}

\begin{lemma}\label{lem:sigma-quotients}
Let $K_1/K_\p$ be cyclic of degree $3$ and totally ramified, with break $t$, let $\sigma$ generate $\Gal(K_1/K_\p)$, and let $\theta_1$ be a uniformizer of $K_1$.  Write $U^{(j)}=U^{(j)}_{K_1}$.
\begin{enumerate}[(a)]
\item $\sigma(u)/u\in U^{(t+1)}$ for every unit $u$ of $K_1$, and $\sigma(\theta_1)/\theta_1\in U^{(t)}\smallsetminus U^{(t+1)}$.  Hence $\sigma(w)/w\in U^{(t)}$ for every $w\in K_1^\times$.
\item $\sigma(u)/u\in U^{(m+t)}$ for every $u\in U^{(m)}$, $m\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
We have $v_{K_1}(\sigma(a)-a)\ge t+1$ for all $a\in\OO_{K_1}$, with equality for $a=\theta_1$.  (a) follows from $\sigma(u)/u-1=(\sigma(u)-u)/u$ and $\sigma(\theta_1)/\theta_1-1=(\sigma(\theta_1)-\theta_1)/\theta_1$.  (b) Write $u=1+\theta_1^ma$ with $a\in\OO_{K_1}$.  Then $\sigma(u)-u=\theta_1^m\big((\sigma(\theta_1)/\theta_1)^m\sigma(a)-a\big)$, and by (a) $(\sigma(\theta_1)/\theta_1)^m\sigma(a)\equiv\sigma(a)\equiv a\pmod{\theta_1^t}$; so $v_{K_1}(\sigma(u)-u)\ge m+t$, and $\sigma(u)/u-1=(\sigma(u)-u)/u$.
\end{proof}

The next lemma, on the Kummer generators of a Heisenberg extension over a cubic subfield, is in substance due to Massy \cite{Massy87} and Sharifi \cite[Theorem~2.5]{Sharifi99}: every Heisenberg extension with a given plane is obtained by adjoining a cube root of an explicit element of the form below, unique up to multiplication by an element of the base field and a cube in the compositum of the two cubic extensions.  Our short proof is by a different argument.  That this construction does give Heisenberg extensions is also in \cite[\S2.2, Lemma~2.1 and Proposition~2.2]{MinacTan16}.

\begin{lemma}\label{lem:heis-kummer}
Let $L/K_\p$ be a finite Galois extension whose group $G$ is isomorphic to the Heisenberg group of order $27$, let $K_1\subset L$ be an extension of degree $3$ of $K_\p$, cut out by $\alpha\in\Hom(G,\F_3)$, $\alpha\neq0$, and let $\sigma$ generate $\Gal(K_1/K_\p)$.  Then $H=\Gal(L/K_1)$ is elementary abelian of order $9$, and there are $w\in K_1^\times$ and $f\in K_\p^\times$ such that the Kummer group $D\subset K_1^\times/K_1^{\times3}$ of $L/K_1$ is generated by the classes of
\[
z=\Nm_{K_1/K_\p}(w)\in K_\p^\times\qquad\text{and}\qquad f\,\sigma(w)^2\sigma^2(w)=f\,z\,\frac{\sigma(w)}{w}.
\]
Moreover the class of $z$ in $\mathcal H$ lies in $\Hom(G,\F_3)\smallsetminus\F_3\alpha$.  In particular every element of $D$ is the class of $a\cdot(\sigma(w)/w)^k$ with $a\in K_\p^\times$ and $k\in\Z$.
\end{lemma}

\begin{proof}
The center $Z$ of $G$ has order $3$ and equals $[G,G]$ and the Frattini subgroup; $H=\ker\alpha$ is a maximal subgroup, so it contains $Z$, and it is abelian of exponent $3$ (every maximal subgroup of the Heisenberg group is), of order $9$.  As $\mu_3\subset K_1$, Kummer theory gives $D$, of order $9$, with $L=K_1(D^{1/3})$, and the pairing $H\times D\to\mu_3$, $\langle h,\delta\rangle=h(\delta^{1/3})/\delta^{1/3}$, is perfect.  Let $M_0=L^Z$, the maximal abelian subextension; $M_0/K_\p$ has group $(\Z/3)^2$, so $M_0=K_1(z_0^{1/3})$ for some $z_0\in K_\p^\times$ whose class in $\mathcal H$ lies in $\Hom(G,\F_3)$ and not in $\F_3\alpha$ (the kernel of $\mathcal H\to K_1^\times/K_1^{\times3}$ is $\F_3\alpha$), and the class $[z_0]$ of $z_0$ in $K_1^\times/K_1^{\times3}$ is a nonzero element~of~$D$.

\emph{$\sigma$ preserves $D$ and acts on it nontrivially.}  Let $g\in G$ map to $\sigma$.  For $\delta\in K_1^\times$ with $[\delta]\in D$, $g(\delta^{1/3})\in L$ is a cube root of $\sigma(\delta)$, so $\sigma$ preserves $D$, and for $h\in H$, $ghg^{-1}\big(g(\delta^{1/3})\big)=g\big(\langle h,\delta\rangle\delta^{1/3}\big)=\langle h,\delta\rangle\, g(\delta^{1/3})$, that is, $\langle ghg^{-1},\sigma(\delta)\rangle=\langle h,\delta\rangle$.  If $\sigma$ acted trivially on $D$, perfectness would give $ghg^{-1}=h$ for all $h\in H$, and $G=\langle g,H\rangle$ would be abelian.  So $\sigma-1\ne0$ on the plane $D$; as $(\sigma-1)^3=\sigma^3-1=0$ in characteristic $3$, $(\sigma-1)D=\ker(\sigma-1)$ is a line, and it contains $[z_0]\ne0$.  Choose $\gamma\in K_1^\times$ with $D=\langle[z_0],[\gamma]\rangle$.  Then $\sigma(\gamma)/\gamma\in z_0^{\,j}K_1^{\times3}$ with $j\in\{1,2\}$; put $z_1=z_0^{\,j}$ and write $\sigma(\gamma)=\gamma z_1c^3$ with $c\in K_1^\times$.

\emph{Exponent $3$.}  Fix cube roots $\gamma^{1/3},z_1^{1/3}\in L$.  The lifts of $\sigma$ to $M_0=K_1(z_1^{1/3})$ form a coset of $\Gal(M_0/K_1)$, which permutes the three cube roots of $z_1$ simply transitively; so exactly one lift fixes $z_1^{1/3}$.  Let $s\in G$ lift it.  Then $s(\gamma^{1/3})$ is a cube root of $\sigma(\gamma)=\gamma z_1c^3$, so $s(\gamma^{1/3})=\zeta\gamma^{1/3}z_1^{1/3}c$ with $\zeta\in\mu_3$; replacing $s$ by $sh$ with $h\in Z=\Gal(L/M_0)$, which acts on $\gamma^{1/3}$ through a nontrivial character (as $L=M_0(\gamma^{1/3})$), we may take $\zeta=1$.  Using $s(z_1^{1/3})=z_1^{1/3}$ and $s|_{K_1}=\sigma$,
\[
s^3(\gamma^{1/3})=\gamma^{1/3}\cdot z_1^{1/3}c\cdot z_1^{1/3}\sigma(c)\cdot z_1^{1/3}\sigma^2(c)=\gamma^{1/3}\,z_1\Nm_{K_1/K_\p}(c).
\]
Every element of $G$ has order dividing $3$, so $s^3=1$ and $z_1\Nm_{K_1/K_\p}(c)=1$.

\emph{Conclusion.}  Put $w=\sigma^2(c)^{-1}$.  Then $\Nm(w)=\Nm(c)^{-1}=z_1$ and $\sigma(w)=c^{-1}$.  The element $\gamma_0=z_1\sigma(w)/w=\sigma(w)^2\sigma^2(w)$ satisfies $\sigma(\gamma_0)/\gamma_0=\sigma^2(w)\,w/\sigma(w)^2=\Nm(w)/\sigma(w)^3=z_1c^3=\sigma(\gamma)/\gamma$, so $f=\gamma/\gamma_0$ is fixed by $\sigma$, that is, $f\in K_\p^\times$.  Hence $D=\langle[z_1],[f\gamma_0]\rangle$ with $z=z_1=\Nm(w)$, and the class of $z$ in $\mathcal H$ is $j$ times that of $z_0$.
\end{proof}

The exponent $3$ is used once, in $s^3=1$, and the lemma fails without it: the field $K_\p(\zeta_9,(1-\omega)^{1/9})$, whose group over $K_\p$ is non-abelian of order $27$ and exponent $9$, contains $K_1=K_\p((1-\omega)^{1/3})$, and its Kummer group over $K_1$ contains the class of $(1-\omega)^{1/3}$, which has valuation $1$ and break $9$ over $K_1$, whereas every element $a\,(\sigma(w)/w)^k$ with $a\in K_\p^\times$ has $v_{K_1}$-valuation divisible by $3$, as $K_1/K_\p$ is totally ramified.

\begin{proposition}\label{prop:three-type}
Let $L/K_\p$ be a finite Galois extension whose group is isomorphic to the Heisenberg group of order $27$, let $G^y$ \textup{(}$y\ge-1$\textup{)} be the upper ramification groups of $\Gal(L/K_\p)$, and let $W\subset\mathcal H$ be the plane of homomorphisms $G_{K_\p}\to\F_3$ that factor through $\Gal(L/K_\p)$.  Then $W$ is isotropic, and:
\begin{enumerate}[(i)]
\item if $W\cap\mathcal U=0$, then $G^y\ne1$ for $y\le11/3$ and $G^y=1$ for $y>11/3$;
\item if $W\cap\mathcal U$ is a line other than $\F_3e_0$, then $G^y\ne1$ for $y\le10/3$ and $G^y=1$ for $y>10/3$;
\item if $e_0\in W$, then $G^y=1$ for $y>3$.
\end{enumerate}
Every isotropic plane falls under exactly one of \textup{(i)}, \textup{(ii)}, \textup{(iii)}.  In particular every Heisenberg extension of $K_\p$ has largest upper ramification break at most $11/3$.
\end{proposition}

\begin{proof}
Choose an isomorphism of $\Gal(L/K_\p)$ with the unitriangular group, and let $a,b,c$ be its entries in positions $(1,2)$, $(2,3)$, $(1,3)$.  Then $a,b$ is a basis of $W$ and $c(gh)=c(g)+c(h)+a(g)b(h)$, so the cup product $a\cup b$ is the class of the coboundary of $c$, and $W$ is isotropic.

\emph{Exhaustion.}  Let $\mathcal H_0=\langle e_2,e_1,e_0\rangle$, the classes of units, which contains $\mathcal U$.  By \cref{lem:three-kummer}~(c) the cup product on $\mathcal H_0$ has radical $\F_3e_0$, and it is nondegenerate on the plane $\mathcal H_0/\F_3e_0$, whose isotropic subspaces have dimension at most $1$.  So an isotropic plane contained in $\mathcal H_0$ contains $e_0$.  If $W\cap\mathcal U\ne0$ and $W\cap\mathcal U$ is not a line other than $\F_3e_0$, then $W\cap\mathcal U$ is $\F_3e_0$ or $\mathcal U$, and $e_0\in W$.  If $W\cap\mathcal U$ is a line other than $\F_3e_0$, then $e_0\notin W$.  So (i), (ii), (iii) are exhaustive and mutually exclusive.  Moreover, in case (i), $W\not\subset\mathcal H_0$ (otherwise $\dim W\cap\mathcal U\ge2+2-3$), and in case (ii) also $W\not\subset\mathcal H_0$ (as $e_0\notin W$): in cases (i) and (ii), $W$ contains a class of nonzero valuation modulo $3$.

\emph{Reduction to a cubic subfield.}  Let $\alpha\in W$, $\alpha\ne0$, and let $K_1\subset L$ be the cubic extension of $K_\p$ cut out by $\alpha$, $H=\Gal(L/K_1)$, $D$ the Kummer group of $L/K_1$, $\sigma$ a generator of $\Gal(K_1/K_\p)$, and $\psi=\psi_{K_1/K_\p}$, $\varphi=\varphi_{K_1/K_\p}$.  By \cref{lem:three-kummer}~(b), $K_1/K_\p$ is totally ramified with break $t\in\{1,2,3\}$, or unramified (put $t=0$).  For $y>t$, $\alpha$ vanishes on $G^y$ (by (R1); if $t=0$, because $G^y\subset G^0$), so $G^y\subset H$ and, by (R2),
\begin{equation}\label{eq:heis-restrict}
G^y=G^y\cap H=H^{\psi(y)}\qquad(y>t).
\end{equation}
The characters of $H$ are the characters $h\mapsto\langle h,\delta\rangle$, $[\delta]\in D$, and by (R1) the character attached to $\delta$ vanishes on $H^u$ if and only if the character of $G_{K_1}$ cut out by $\delta$ vanishes on $G_{K_1}^u$.  Hence, for $T\ge t$:
\begin{itemize}
\item if every element of $D$ has break at most $T$, then $H^u=1$ for $u>T$, and by \eqref{eq:heis-restrict} $G^y=1$ for $y>\varphi(T)$;
\item if some $\delta$ with $[\delta]\in D$ cuts out a totally ramified extension of $K_1$ with break $T>t$, then $H^T\ne1$, and by \eqref{eq:heis-restrict} $G^y\supset H^{\psi(y)}\supset H^T\ne1$ for $t<y\le\varphi(T)$; so $G^y\ne1$ for all $y\le\varphi(T)$.
\end{itemize}
By \cref{lem:heis-kummer}, every element of $D$ is the class of $a(\sigma(w)/w)^k$ with $a\in K_\p^\times$, where $w\in K_1^\times$ has $z=\Nm(w)$, and $D$ contains the class of $\delta_0=f\,z\,\sigma(w)/w$ for some $f\in K_\p^\times$.  By \cref{lem:three-kummer}~(b) every element of $K_\p^\times$ has break at most $3$ over $K_\p$, so by (R3) its image in $K_1^\times$ has break at most $\psi(3)$, which is $9-2t$ if $t\ge1$.

\emph{Case \textup{(iii)}.}  Take $\alpha=e_0$: $K_1$ is the unramified cubic extension of $K_\p$, with $e_{K_1}=2$, uniformizer $1-\omega$ and residue field $\F_{27}$.  Every $\delta\in K_1^\times$ is $(1-\omega)^n\varepsilon u_1$ with $\varepsilon$ a root of unity of order dividing $26$ (a cube) and $u_1\in U^{(1)}_{K_1}$; by \cref{lem:kummer-E}~(a), (b) it has break at most $3$.  So $G^y=1$ for $y>\varphi(3)=3$.

\emph{Case \textup{(ii)}.}  Take $\alpha\in W\cap\mathcal U$, $\alpha\notin\F_3e_0$, of break $1$, represented by $x\in U^{(2)}$ (\cref{lem:three-kummer}).  So $t=1$, $K_1=K_\p(x^{1/3})$, $e_{K_1}=6$, and \cref{lem:kummer-E} applies over $K_1$ with $3e_{K_1}/2=9$.  By \cref{lem:sigma-quotients}~(a), $\sigma(w)/w\in U^{(1)}_{K_1}$ has break at most $8$; elements of $K_\p^\times$ have break at most $\psi(3)=7$.  So every element of $D$ has break at most $8$, and $G^y=1$ for $y>\varphi(8)=1+\frac73=\frac{10}3$.  For the lower bound: the class of $z$ lies in $W\smallsetminus\F_3\alpha$ (\cref{lem:heis-kummer}), so $W=\F_3\alpha+\F_3[z]$; the valuation modulo $3$ is a linear form on $\mathcal H$ that vanishes at $\alpha$ and not on $W$, so $3\nmid v_\p(z)$.  As $K_1/K_\p$ is totally ramified, $v_{K_1}(w)=v_\p(\Nm(w))=v_\p(z)$, so $3\nmid v_{K_1}(w)$.  Write $w=\theta_1^{\,j}u$ with $\theta_1$ a uniformizer of $K_1$, $j=v_{K_1}(w)$ and $u$ a unit.  By \cref{lem:sigma-quotients}~(a), $\sigma(\theta_1)/\theta_1\in U^{(1)}_{K_1}\smallsetminus U^{(2)}_{K_1}$, hence $(\sigma(\theta_1)/\theta_1)^j\in U^{(1)}_{K_1}\smallsetminus U^{(2)}_{K_1}$ as $3\nmid j$, and $\sigma(u)/u\in U^{(2)}_{K_1}$; so $\sigma(w)/w\in U^{(1)}_{K_1}\smallsetminus U^{(2)}_{K_1}$, which by \cref{lem:kummer-E}~(c) cuts out a totally ramified extension with break exactly $8$.  As $\delta_0$ differs from $\sigma(w)/w$ by an element of $K_\p^\times$, of break at most $7$, $\delta_0$ also has break exactly $8$.  So $G^y\ne1$ for $y\le\varphi(8)=10/3$.

\emph{Case \textup{(i)}.}  $W$ contains a class of nonzero valuation; replacing it by its negative, it has valuation $\equiv1\pmod3$, and it is represented by some $x$ with $v_\p(x)=1$.  Take $\alpha=[x]$: $t=3$, $K_1=K_\p(\theta)$ with $\theta^3=x$, a uniformizer of $K_1$, $\OO_{K_1}=\OO_\p[\theta]$, and $\sigma(\theta)=\omega\theta$ for a suitable generator $\sigma$.  Write $w=\theta^ju$ with $u$ a unit.  Then $\sigma(w)/w=\omega^j\sigma(u)/u$ with $\sigma(u)/u\in U^{(4)}_{K_1}$ (\cref{lem:sigma-quotients}~(a)), of break at most $9-4=5$ (\cref{lem:kummer-E}~(b)), and $\omega^j\in K_\p^\times$ has break at most $\psi(3)=3$.  So every element of $D$ has break at most $5$, and $G^y=1$ for $y>\varphi(5)=3+\frac23=\frac{11}3$.  For the lower bound, write $u=\pm u_1$ with $u_1\in U^{(1)}_{K_1}$.  Then $z=\Nm(w)=x^j\cdot(\pm1)\cdot\Nm(u_1)$, as $\Nm(\theta)=\theta^3=x$.  Suppose that $u_1\in U^{(2)}_{K_1}$.  Then $\Nm(u_1)\in U^{(2)}$: write $u_1=1+\zeta$ with $\zeta\in\theta^2\OO_{K_1}$, that is, $\zeta=a_0+a_1\theta+a_2\theta^2$ with $a_i\in\OO_\p$ and $v_\p(a_0),v_\p(a_1)\ge1$; then $\Nm(1+\zeta)=1+s_1+s_2+s_3$ with $s_1=\operatorname{Tr}(\zeta)=3a_0$, $s_2=\frac12(\operatorname{Tr}(\zeta)^2-\operatorname{Tr}(\zeta^2))$, $s_3=\Nm(\zeta)$, and as $\operatorname{Tr}(\theta)=\operatorname{Tr}(\theta^2)=0$ and the constant coefficient of $\zeta^2$ is $a_0^2+2a_1a_2x$, we get $v_\p(s_1)\ge3$, $v_\p(s_2)\ge4$, $v_\p(s_3)=v_{K_1}(\zeta)\ge2$.  So the class of $\pm z\,x^{-j}$, which is $[z]-j\alpha$, lies in $W\cap\mathcal U=0$, and $[z]\in\F_3\alpha$, against \cref{lem:heis-kummer}.  Hence $u_1\in U^{(1)}_{K_1}\smallsetminus U^{(2)}_{K_1}$, and $u_1=(1+\epsilon\theta)u_2$ with $\epsilon\in\{1,-1\}$ and $u_2\in U^{(2)}_{K_1}$.  Now
\[
\frac{\sigma(w)}w=\omega^j\cdot\frac{1+\epsilon\omega\theta}{1+\epsilon\theta}\cdot\frac{\sigma(u_2)}{u_2},\qquad
\frac{1+\epsilon\omega\theta}{1+\epsilon\theta}=1+\frac{\epsilon(\omega-1)\theta}{1+\epsilon\theta}\in U^{(4)}_{K_1}\smallsetminus U^{(5)}_{K_1},
\]
as $v_{K_1}(\omega-1)=3$; the middle factor cuts out a totally ramified extension of break exactly $9-4=5$ (\cref{lem:kummer-E}~(c)), $\sigma(u_2)/u_2\in U^{(5)}_{K_1}$ (\cref{lem:sigma-quotients}~(b)) has break at most $4$, and $\omega^j$ has break at most $3$.  So $\sigma(w)/w$, and $\delta_0$, which differs from it by an element of $K_\p^\times$, have break exactly $5$, and $G^y\ne1$ for $y\le\varphi(5)=11/3$.
\end{proof}

\begin{corollary}\label{cor:three-type-LW}
Let $W=\langle\alpha,\beta\rangle$ be an isotropic plane, $c\colon G_{K_\p}\to\F_3$ continuous with $c(gh)=c(g)+c(h)+\alpha(g)\beta(h)$, and $L_W$ the field cut out by
\[
g\mapsto\begin{pmatrix}1&\alpha(g)&c(g)\\0&1&\beta(g)\\0&0&1\end{pmatrix}.
\]
Then the largest upper ramification break of $L_W/K_\p$ is $11/3$ if $W\cap\mathcal U=0$, it is $10/3$ if $W\cap\mathcal U$ is a line other than $\F_3e_0$, and it is at most $3$ if $e_0\in W$.  In particular it is at most $10/3$ if $W\cap\mathcal U\neq0$.
\end{corollary}

\begin{proof}
Such a $c$ exists because $W$ is isotropic.  The image of the representation maps onto the unitriangular group modulo its center, because $\alpha,\beta$ are linearly independent, and the center is the Frattini subgroup; so the image is the whole unitriangular group, $\Gal(L_W/K_\p)$ is isomorphic to it, and $W$ is the plane of \cref{prop:three-type}.
\end{proof}

\needspace{4\baselineskip}\begin{remark}\label{rem:three-type-lit}
By \cref{cor:three-type-LW}, each of the two irreducible representations $\rho_W$ of dimension $3$ of $\Gal(L_W/K_\p)$ has Artin conductor $f(\rho_W)=3(1+y_{\max})$, where $y_{\max}$ is the largest upper break.  Indeed $f(\rho)=\int_{-1}^\infty\operatorname{codim}\rho^{G^y}\,dy$, by the definition in \cite[Chapitre~VI, \S2]{SerreCL} and a change of variable by Herbrand's function \cite[Chapitre~IV, \S3]{SerreCL}, and $\rho_W$ has no nonzero vector fixed by $G^y$ for $y\le y_{\max}$, because every nontrivial normal subgroup contains the center, on which $\rho_W$ is a nontrivial scalar.  So $f(\rho_W)=14$ in case~(i) and $13$ in case~(ii).  The bound $11/3$ also follows from a theorem of Abrashkin: for a finite extension $F_0$ of $\Q_\ell$, $\ell>2$, containing a primitive $\ell$-th root of unity, with ramification index $e_{F_0}$, and for $1\le s<\ell$, the maximal $\ell$-extension $F_0[s]$ of $F_0$ whose Galois group has exponent $\ell$ and nilpotency class at most $s$ satisfies $\Gal(F_0[s]/F_0)^y=1$ if and only if $y>e_{F_0}\big(1+\frac s{\ell-1}\big)-\frac{1-\delta_{1s}}\ell$, where $\delta_{1s}$ is $1$ for $s=1$ and $0$ otherwise \cite[Theorem~0.5 and the remark after it]{Abrashkin17}, \cite[Theorem~4.5]{Abrashkin17AIF}.  Abrashkin's upper numbering is that of \cite{SerreCL}, with the valuation of the base field normalized to have value group $\Z$ \cite[\S4.1]{Abrashkin17}; as a check, for $s=1$ his value $e_{F_0}\ell/(\ell-1)$ is $3$ for $F_0=K_\p$, the largest break in \cref{lem:three-kummer}~(b).  For $F_0=K_\p$ ($e_{F_0}=2$, $\ell=3$) and $s=2$ the value is $2\cdot2-\frac13=\frac{11}3$, which \cite[\S6.7]{Abrashkin17} obtains as $\varphi_{K_1/K_\p}(5)$ with $K_1=K_\p\big((1-\omega)^{1/3}\big)$, as in case~(i) of the proof of \cref{prop:three-type}.  Every Heisenberg extension of $K_\p$, and every field cut out by a representation as in \cref{prop:three-allk}, lies in $K_\p[2]$, so its largest upper break is at most $11/3$ by (R1).  \Cref{prop:three-type} shows in addition which planes attain the bound, and gives the values $10/3$ and at most $3$ for the others.  Single planes were treated before: Sharifi's computation of conductors for the plane $\langle[\ell],[1-\ell]\rangle$ over $\Q_\ell(\zeta_\ell)$ \cite[Proposition~4.18]{Sharifi99} gives, for $\ell=3$, the plane $\langle[3],[-2]\rangle=\langle[3],[2]\rangle$ ($W_3$ of \cref{rem:three-heis-examples}), of type~(ii), with largest upper break $10/3$; and for the plane $\langle[\omega],[1-\omega]\rangle=\langle e_2,e_\pi\rangle$, of type~(i), compare the conductor of the top step computed by Davis and Pries \cite[Lemma~4.15]{DavisPries20}.  We have not found in the literature the values of \cref{prop:three-type} for every isotropic plane, the conductors $14$ and $13$, or the bound $|G^y|\le27$ for $3<y\le10/3$ of \cref{prop:three-allk}.
\end{remark}

\begin{remark}[worked examples]\label{rem:three-heis-examples}
We make \cref{prop:three-type} explicit for four of the planes used in the proof of \cref{prop:three-allk}.  Let $x\in K_\p^\times$ with $\alpha=[x]\ne0$, let $\theta$ be a cube root of $x$, $K_1=K_\p(\theta)$ and $\sigma(\theta)=\omega\theta$, and let $w\in K_1^\times$ be such that $z=\Nm_{K_1/K_\p}(w)$ satisfies $[z]\notin\F_3\alpha$.  Put $\gamma=\sigma(w)^2\sigma^2(w)=z\,\sigma(w)/w$ and
\[
L=K_1\big(z^{1/3},\gamma^{1/3}\big)=K_\p\big(x^{1/3},\,z^{1/3},\,(\sigma(w)/w)^{1/3}\big).
\]
This is the converse of \cref{lem:heis-kummer}: $L/K_\p$ is a Heisenberg extension with plane $\langle\alpha,[z]\rangle$.  Indeed, $z$ is not a cube in $K_1$, as the kernel of $\mathcal H\to K_1^\times/K_1^{\times3}$ is $\F_3\alpha$, and $\sigma(\gamma)/\gamma=z/\sigma(w)^3$; so the Kummer group $\langle[z],[\gamma]\rangle$ of $L/K_1$ has order $9$, is stable under $\sigma$ and is not fixed by it, and $L/K_\p$ is Galois of degree $27$ and, as in the proof of \cref{lem:heis-kummer}, not abelian.  As there, some lift $s$ of $\sigma$ fixes $z^{1/3}$ and maps $\gamma^{1/3}$ to $\gamma^{1/3}z^{1/3}\sigma(w)^{-1}$; then $s^3(\gamma^{1/3})=\gamma^{1/3}z\,\Nm_{K_1/K_\p}(\sigma(w))^{-1}=\gamma^{1/3}$, so $s^3=1$; and for $h\in\Gal(L/K_1)$ and $i\in\{1,2\}$, $(s^ih)^3=(s^ihs^{-i})(s^{2i}hs^{-2i})h=1$, because $1+\sigma+\sigma^2=(\sigma-1)^2$ vanishes on the $\F_3$-plane $\Gal(L/K_1)$, on which $\sigma$ acts by conjugation by $s$.  So $\Gal(L/K_\p)$ has exponent $3$; being non-abelian of order $27$, it is the Heisenberg group, and its plane is $\langle\alpha,[z]\rangle$, as $K_\p(x^{1/3},z^{1/3})\subset L$ is abelian of degree $9$.  (See also \cite[\S2.2, Lemma~2.1 and Proposition~2.2]{MinacTan16}.)  Below, $G^y$ are the upper ramification groups of $L/K_\p$, computed from the breaks over $K_1$ by (R1), (R2) and Herbrand's functions as in the proof of \cref{prop:three-type}, and $d=\int_{-1}^\infty(1-|G^y|^{-1})\,dy$ is the valuation of the different of $L/K_\p$, normalized by $v_\p$ (proof of \cref{prop:three-rd}); the discriminant of $L/K_\p$ is $\p^{27d}$.

\emph{Case~\textup{(i)}: $W_1=\langle e_\pi,e_2\rangle$.}  Take $x=1-\omega$ and $w=1-\theta$, so that $z=1-x=\omega$ and
\[
L=K_\p(\zeta_9,\theta,\eta),\qquad \zeta_9^3=\omega,\quad \theta^3=1-\omega,\quad \eta^3=\frac{1-\omega\theta}{1-\theta}=1+\frac{\theta^4}{1-\theta}.
\]
Here $t=3$ and $\theta$ is a uniformizer of $K_1$.  Over $K_1$, $\eta^3\in U^{(4)}_{K_1}\smallsetminus U^{(5)}_{K_1}$ has break $9-4=5$ and $\omega=(1-\theta)^3\big(1+3\theta(1-\theta)^{-2}\big)$ has break $9-7=2$ (\cref{lem:kummer-E}~(c)), so the four lines of the Kummer group of $L/K_1$ have breaks $2,5,5,5$.  Hence $|G^y|$ is $27$ for $-1<y\le2$, $9$ for $2<y\le3$, $3$ for $3<y\le\frac{11}3$, and $1$ for $y>\frac{11}3$.  So $L/K_\p$ is totally ramified, its lower breaks are $2,5,11$, and the top step $L/K_\p(\zeta_9,\theta)$, whose group is the center (contained in every nontrivial $G_u$), has break $11$ and conductor $12$, the value of \cite[Lemma~4.15]{DavisPries20} at the prime $3$; and $d=3\cdot\frac{26}{27}+\frac89+\frac23\cdot\frac23=\frac{38}9$, so $v_L(\mathfrak D_{L/K_\p})=27d=114$ and the discriminant of $L/K_\p$ is $\p^{114}$.  This agrees with the conductor--discriminant formula: the six characters of order $3$ of $\Gal(L/K_\p)$ outside $\F_3e_2$ have conductor $4$, the two in $\F_3e_2$ conductor $3$, and the two irreducible characters of degree $3$ conductor $14$ (\cref{rem:three-type-lit}), and $6\cdot4+2\cdot3+2\cdot3\cdot14=114$.

\emph{Case~\textup{(ii)}: $W_3=\langle e_\pi+e_2,e_1\rangle=\langle[3],[2]\rangle$}, the plane of \cite[Proposition~4.18]{Sharifi99} at the prime $3$.  Take $x=2$, of class $-e_1$, so that $t=1$ and $\theta=2^{1/3}$ is a unit of $K_1$, and $w=1+\theta$; then $z=3$, of class $-(e_\pi+e_2)$, and
\[
L=K_\p\big(2^{1/3},3^{1/3},\eta\big),\qquad \eta^3=\frac{1+\omega\,2^{1/3}}{1+2^{1/3}}=1+\frac{(\omega-1)\,2^{1/3}}{1+2^{1/3}}\in U^{(1)}_{K_1}\smallsetminus U^{(2)}_{K_1},
\]
as $v_{K_1}(1+\theta)=v_\p(3)=2$ and $v_{K_1}(\omega-1)=3$.  Over $K_1$, $\eta^3$ has break $8$, that is, conductor $9=\ell^2-\ell+3$ for $\ell=3$, as in \cite[Proposition~4.18]{Sharifi99}, and $z$ has break $\psi_{K_1/K_\p}(3)=7$ (by (R2) for $K_\p(2^{1/3},3^{1/3})$).  Hence $|G^y|$ is $27$ for $-1<y\le1$, $9$ for $1<y\le3$, $3$ for $3<y\le\frac{10}3$ and $1$ beyond; the largest upper break is $\varphi_{K_1/K_\p}(8)=\frac{10}3$, $d=\frac{106}{27}$, and the discriminant of $L/K_\p$ is $\p^{106}$, in agreement with $6\cdot4+2\cdot2+2\cdot3\cdot13=106$.

\emph{Case~\textup{(iii)}.}  Here the largest upper break of $L/K_\p$ is the largest break of the Kummer group of $L$ over the unramified cubic extension of $K_\p$ (proof of \cref{prop:three-type}), so by \cref{lem:kummer-E} (with $e=2$) it is an integer; by (R1) it is at least the largest break of the characters in $W$, which is $2$ if $W\ne\mathcal U$ and $1$ if $W=\mathcal U$: by \cref{lem:three-kummer}~(c) an isotropic plane containing $e_0$ lies in $\langle e_2,e_1,e_0\rangle$, and \cref{lem:three-kummer}~(b) gives the breaks.  It depends on $c$: for $W_4$ below both values $2$ and $3$ occur, and for $W_5=\mathcal U$ all three values $1$, $2$, $3$.

For $W_4=\langle e_2,e_0\rangle$ take $x=\omega$, so that $\theta=\zeta_9$, $K_1=K_\p(\zeta_9)$ and $t=2$, and $w=1+(1-\omega)\zeta_9$; then $z=7+3\omega$, of class $e_0$, is unramified over $K_1$, and $\sigma(w)/w\in U^{(6)}_{K_1}$ has break at most $2$ (\cref{lem:kummer-E}~(b)).  So the largest upper break is $2$, the inertia group has order $9$, and the discriminant is $\p^{72}$ ($=\p^{6\cdot3+2\cdot3\cdot9}$).  Replacing $\sigma(w)/w$ by $(1-\omega)\sigma(w)/w$, which changes $c$ in \cref{cor:three-type-LW} by an element of $\mathcal H$, gives break $5$ over $K_1$, since $1-\omega=(1-\zeta_9)^3\big(1+3\zeta_9(1-\zeta_9)^{-2}\big)$; the largest upper break becomes $\varphi_{K_1/K_\p}(5)=3$ and the discriminant $\p^{90}$.

For $W_5=\mathcal U$ take $x=2$ ($t=1$) and $w=1-(1-\omega)\theta$, so that $z=7+12\omega$, of class $e_0$, and $\sigma(w)/w\in U^{(6)}_{K_1}$ has break at most $2$.  Over $K_1$, $\omega$ and $1-\omega$ have breaks $\psi_{K_1/K_\p}(2)=4$ and $\psi_{K_1/K_\p}(3)=7$ (by (R2) for $K_\p(2^{1/3},\omega^{1/3})$ and $K_\p(2^{1/3},(1-\omega)^{1/3})$).  So replacing $\sigma(w)/w$ by $f\sigma(w)/w$ with $f=1$, $\omega$, $1-\omega$ gives the largest upper breaks $1$ (an integer at most $\varphi_{K_1/K_\p}(2)=\frac43$), $\varphi_{K_1/K_\p}(4)=2$ and $\varphi_{K_1/K_\p}(7)=3$, and the discriminants $\p^{48}$, $\p^{66}$ and $\p^{84}$.

All the discriminants above were also computed from the number fields of degree $54$ given by the same $x$, $w$ and $f$ over $K$, such as $\Q(\zeta_9,\theta,\eta)$ in case~(i) and $\Q(\omega,2^{1/3},3^{1/3},\eta)$ in case~(ii).  Each has a single prime above $3$, with completion $L$, and the $3$-adic valuations of their discriminants, $27$ more than the exponents above, are $141$, $133$, $99$, $117$, $75$, $93$ and $111$ (Supplement, item~S8).
\end{remark}

\begin{proposition}\label{prop:three-allk}
Let $k$ be a finite field of characteristic $3$, let $a,b\in\Hom(G_{K_\p},k)$, and let $c\colon G_{K_\p}\to k$ be continuous with $c(gh)=c(g)+c(h)+a(g)b(h)$, so that
\[
\Upsilon\colon G_{K_\p}\to\GL_3(k),\qquad g\mapsto\begin{pmatrix}1&a(g)&c(g)\\0&1&b(g)\\0&0&1\end{pmatrix}
\]
is a homomorphism.  Let $G^y$ be the upper ramification groups of the field cut out by $\Upsilon$, identified with $\Upsilon(G^y_{K_\p})$.  Then $G^y=1$ for $y>11/3$, $|G^y|\le3$ for $10/3<y\le11/3$, and $|G^y|\le27$ for $3<y\le10/3$.
\end{proposition}

For $y>3$ the restriction of $c$ to $G^y_{K_\p}$ depends linearly on the Plücker vector of $a\wedge b$, which lies in a space of dimension $5$.  So it is enough to control it for five suitably chosen isotropic planes whose Plücker vectors form a basis.  \Cref{cor:three-type-LW} says, for each isotropic plane, in which range of $y$ it vanishes, according to how the plane meets $\mathcal U$.  The bounds stated come from a basis with one plane meeting $\mathcal U$ only in $0$, two meeting it in a line other than $\F_3e_0$, and two containing $e_0$, as in the proof.

\begin{proof}
Write $\mathcal H_k=\Hom(G_{K_\p},k)=\mathcal H\otimes_{\F_3}k$, and $a=\sum_ia_ie_i$, $b=\sum_ib_ie_i$ with $a_i,b_i\in k$, where $i$ runs over $\{\pi,2,1,0\}$ in this order.  For $y>3$, every element of $\mathcal H_k$ vanishes on $G^y_{K_\p}$ (\cref{lem:three-kummer}~(b)); so $a$ and $b$ vanish there, and $\Upsilon(g)$, for $g\in G^y_{K_\p}$, is determined by $c(g)$.  We show that $c$ vanishes on $G^y_{K_\p}$ for $y>11/3$, and that its values on $G^y_{K_\p}$ lie in an $\F_3$-line of $k$ for $10/3<y\le11/3$, and in an $\F_3$-subspace of dimension at most $3$ for $3<y\le10/3$.

For maps $f,f'$ from $G_{K_\p}$ to $k$ put $(\partial f)(g,h)=f(gh)-f(g)-f(h)$ and $(f\cdot f')(g,h)=f(g)f'(h)$.  For $f,f'\in\mathcal H_k$, the pointwise product $ff'$ satisfies $\partial(ff')=f\cdot f'+f'\cdot f$, and $\partial(f^2)=2f\cdot f$.  Expanding $a\cdot b=\sum_{i,j}a_ib_j\,e_i\cdot e_j$ we get
\[
a\cdot b=\sum_{i<j}\eta_{ij}\,e_i\cdot e_j+\partial Q,\qquad\eta_{ij}=a_ib_j-a_jb_i,\qquad Q=\sum_{i<j}a_jb_i\,e_ie_j+\tfrac12\sum_ia_ib_i\,e_i^2 .
\]
The hypothesis on $c$ is $\partial c=a\cdot b$, so $c'=c-Q$ satisfies $\partial c'=\sum_{i<j}\eta_{ij}e_i\cdot e_j$.  The vector $(\eta_{ij})$ is the Plücker vector $a\wedge b\in\bigwedge^2\mathcal H_k$ in the basis $(e_i\wedge e_j)_{i<j}$.  Let $\mathcal P\subset\bigwedge^2\mathcal H$ be the kernel of the linear form $\bigwedge^2\mathcal H\to\F_3$, $f\wedge f'\mapsto f\cup f'$, induced by the cup product; it has dimension $5$ by \cref{lem:three-kummer}~(c).  For $\xi=\sum\xi_{ij}e_i\wedge e_j\in\mathcal P$ the $2$-cocycle $\sum\xi_{ij}e_i\cdot e_j$ is a coboundary: there is a continuous $c_\xi\colon G_{K_\p}\to\F_3$ with $\partial c_\xi=\sum\xi_{ij}e_i\cdot e_j$.  Choose such $c_\xi$ for $\xi$ in a basis of $\mathcal P$, and extend $\xi\mapsto c_\xi$ linearly to $\mathcal P\otimes k$.  The class of the $2$-cocycle $\sum_{i<j}\eta_{ij}\,e_i\cdot e_j$ in $H^2(G_{K_\p},k)=H^2(G_{K_\p},\F_3)\otimes_{\F_3}k=k$ is $\sum_{i<j}\eta_{ij}\,(e_i\cup e_j)$, the value at $a\wedge b$ of the $k$-linear extension of the form induced by the cup product; as this cocycle is the coboundary $\partial c'$, the value is $0$, that is, $a\wedge b$ lies in $\mathcal P\otimes k$.  So $c'-c_{a\wedge b}$ is a homomorphism $G_{K_\p}\to k$.  For $y>3$, both $c'-c_{a\wedge b}$ and $Q$ vanish on $G^y_{K_\p}$, so
\[
c|_{G^y_{K_\p}}=c_{a\wedge b}|_{G^y_{K_\p}}\qquad(y>3).
\]
For $y>3$ the map $\Phi_y\colon\mathcal P\to\Hom(G^y_{K_\p},\F_3)$, $\xi\mapsto c_\xi|_{G^y_{K_\p}}$, is $\F_3$-linear, and it does not depend on the choice of the $c_\xi$, since two choices differ by an element of $\mathcal H$.  Let $W=\langle\alpha,\beta\rangle$ be an isotropic plane, and $c_W$ as in \cref{cor:three-type-LW}.  Applying the identity just proved to $(\alpha,\beta,c_W)$ in place of $(a,b,c)$, we get $c_W=c_{\alpha\wedge\beta}$ on $G^y_{K_\p}$ for $y>3$.  By \cref{cor:three-type-LW}, $c_W$ vanishes on $G^y_{K_\p}$ for $y>11/3$, for $y>10/3$ if $W\cap\mathcal U$ is a line other than $\F_3e_0$, and for $y>3$ if $e_0\in W$.  So $\Phi_y(\alpha\wedge\beta)=0$ in these ranges.

Let $\mathcal P_0\subset\mathcal P$ be the kernel of the map $\mathcal P\to\bigwedge^2(\mathcal H/\mathcal U)\isom\F_3$; in coordinates, $\xi\mapsto\xi_{\pi2}$.  Consider the planes
\begin{gather*}
W_1=\langle e_\pi,e_2\rangle,\quad W_2=\langle e_\pi,e_1+e_0\rangle,\quad W_3=\langle e_\pi+e_2,e_1\rangle,\\
W_4=\langle e_2,e_0\rangle,\quad W_5=\mathcal U=\langle e_1,e_0\rangle,
\end{gather*}
which are isotropic by \cref{lem:three-kummer}~(c).  (\Cref{rem:three-heis-examples} gives explicit Heisenberg extensions for $W_1$, $W_3$, $W_4$ and $W_5$, and the Supplement, item~S8, one for each of the five planes.)  In the basis $(e_\pi\wedge e_2,e_\pi\wedge e_1,e_\pi\wedge e_0,e_2\wedge e_1,e_2\wedge e_0,e_1\wedge e_0)$ of $\bigwedge^2\mathcal H$ their Plücker vectors are
\begin{gather*}
\xi_1=(1,0,0,0,0,0),\quad \xi_2=(0,1,1,0,0,0),\quad \xi_3=(0,1,0,1,0,0),\\
\xi_4=(0,0,0,0,1,0),\quad \xi_5=(0,0,0,0,0,1).
\end{gather*}
They are linearly independent, so they form a basis of $\mathcal P$, which has dimension $5$; and $\xi_2,\dots,\xi_5$ form a basis of $\mathcal P_0$, which has dimension $4$ since $\xi_1\notin\mathcal P_0$.  Now $W_1\cap\mathcal U=0$; $W_2\cap\mathcal U=\F_3(e_1+e_0)$ and $W_3\cap\mathcal U=\F_3e_1$ are lines other than $\F_3e_0$; and $e_0\in W_4\cap W_5$.  So $\Phi_y(\xi_1)=0$ for $y>11/3$, $\Phi_y(\xi_2)=\Phi_y(\xi_3)=0$ for $y>10/3$, and $\Phi_y(\xi_4)=\Phi_y(\xi_5)=0$ for $y>3$.  Hence $\Phi_y=0$ for $y>11/3$, and $\Phi_y(\mathcal P_0)=0$ for $y>10/3$.  For $y>11/3$ this gives $c=0$ on $G^y_{K_\p}$, so $G^y=1$.  For $10/3<y\le11/3$, $a\wedge b-\eta_{\pi2}\xi_1\in\mathcal P_0\otimes k$, so $c=\eta_{\pi2}\,c_{\xi_1}$ on $G^y_{K_\p}$, with values in the line $\eta_{\pi2}\F_3$, and $|G^y|\le3$.  For $3<y\le10/3$, write $a\wedge b=\sum_{i=1}^5\nu_i\xi_i$ with $\nu_i\in k$.  As $\Phi_y(\xi_4)=\Phi_y(\xi_5)=0$, we get $c=\nu_1c_{\xi_1}+\nu_2c_{\xi_2}+\nu_3c_{\xi_3}$ on $G^y_{K_\p}$, with values in the $\F_3$-span of $\nu_1,\nu_2,\nu_3$, a group of order at most $27$; so $|G^y|\le27$.
\end{proof}

\needspace{5\baselineskip}\subsection{Root discriminants}

\begin{proposition}\label{prop:three-rd}
Let $\Lambda$ be a stable lattice and $L\subset L_\Lambda$ a finite Galois extension of $K$.  Then $\rd(L)<3^{449/162}$.  If moreover the inertia groups of $L/K$ at the primes above $\p$ have order at most $3^s$, $s\ge0$, then
\[
\rd(L)\le T_s\eqdef3^{\frac12+(1-3^{-s})\cdot\frac{13}6+\min(1-3^{-s},\frac23)\cdot\frac16}.
\]
Here $T_1=3^{37/18}<9.5665$, $T_2=3^{137/54}<16.2359$ and $T_3=3^{437/162}<19.3665$.
\end{proposition}

\begin{proof}
The extension $L/K$ is unramified outside $\p$, and its primes above $\p$ are conjugate.  Let $w$ be one of them, $G^y$ the upper ramification groups of $L_w/K_\p$, and $d=v_\p(\mathfrak D_{L_w/K_\p})$ the valuation of the different, normalized by $v_\p(1-\omega)=1$.  As $d_L=\Nm_{K/\Q}(d_{L/K})\,d_K^{[L:K]}$, $|d_K|=3$ and $\Nm\p=3$, we have $\rd(L)=3^{(1+d)/2}$.  By \cite[Chapitre~IV, \S1, Proposition~4]{SerreCL}, $v_{L_w}(\mathfrak D)=\int_{-1}^\infty(|G_x|-1)\,dx$ in the lower numbering; the change of variables $y=\varphi(x)$, $dx=(|G_0|/|G_x|)\,dy$, and $e(L_w/K_\p)=|G_0|$ give
\[
d=\int_{-1}^\infty\Big(1-\frac1{|G^y|}\Big)\,dy .
\]
The field $L_w$ is contained in the field cut out by $\Rb_\Lambda|_{G_{K_\p}}=\bar\psi\cdot\Upsilon$, with $\Upsilon$ and $(a,b,c)$ as in \cref{prop:three-ordinary,prop:three-allk}, hence in the compositum of the unramified extension cut out by $\bar\psi$ and of the field cut out by $\Upsilon$.  So for $y\ge0$ the group $G^y$ is a quotient of the corresponding ramification group of the field cut out by $\Upsilon$ (the upper numbering passes to quotients, and an unramified extension does not change the ramification groups).  As $\Upsilon(I_\p)$ consists of unipotent matrices, it is a $3$-group, and $L_w/K_\p$ has no tame part: $G^y=G^0$ for $-1<y\le0$ and for small $y>0$.  By \cref{prop:three-allk}, applied with $k=\FE$, $G^y=1$ for $y>11/3$, $|G^y|\le3$ for $10/3<y\le11/3$, and $|G^y|\le27$ for $3<y\le10/3$.  The integrand $1-1/|G^y|$ lies in $[0,1)$, as $1\le|G^y|<\infty$, so
\[
d<4+\frac13\Big(1-\frac1{27}\Big)+\frac13\Big(1-\frac13\Big)=\frac{368}{81},\qquad \rd(L)<3^{(1+368/81)/2}=3^{449/162}.
\]
If $|G^0|\le3^s$, the integrand is at most $1-3^{-s}$ on $(-1,10/3]$, at most $\min(1-3^{-s},\frac23)$ on $(10/3,11/3]$, where $|G^y|\le3$, and $0$ beyond, so $d\le(1-3^{-s})\cdot\frac{13}3+\min(1-3^{-s},\frac23)\cdot\frac13$ and $\rd(L)\le T_s$.  The decimal values are those of \cref{app:computations}, item~C5.
\end{proof}

The bounds on $|G^y|$ for $3<y\le11/3$ are what make this work.  With only $G^y=1$ for $y>11/3$, the proof gives $d<14/3$ and $\rd(L)<3^{17/6}$, and $3^{17/6}>22.48$ lies above the supremum $4\pi e^\gamma<22.39$ of the bounds of \cref{sec:odlyzko}; with them, $3^{449/162}<21.01$ lies below it.

\subsection{Lower bounds}

\begin{proposition}\label{prop:three-odlyzko}
Let $L$ be a totally complex number field of degree $n$.  Then
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$n\ge$ & $1378$ & $674$ & $118$ & $80$ & $24$ & $20$\\
$\rd(L)>$ & $21.1515$ & $20.4476$ & $16.9179$ & $15.6281$ & $10.5939$ & $9.7691$\\
\bottomrule
\end{tabular}
\end{center}
and $\rd(L)>3.2422$ if $n\ge4$.  On the other hand $3^{449/162}<21.0084$, $T_3<19.3665$, $T_2<16.2359$, $3^{5/2}<15.5885$, $3^{11/6}<7.4942$, $T_1<9.5665$ and $\sqrt3<1.7321$.
\end{proposition}

\begin{proof}
The right side of \eqref{eq:rdbound}, with $r_1=0$ and the test function $\Phi(x)=\Phi_0(x/b)/\cosh(x/2)$ of \cref{sec:odlyzko}, was evaluated with certified error bounds at $b=\frac{63}2,25,12,10,6,6,2$ for the seven degrees $n=1378,674,118,80,24,20,4$ (\cref{app:computations}, item~C5).  For fixed $b$ the bound increases with $n$.  The smallest margin is $2.54\cdot10^{-3}$ in $\log\rd$, at $n=80$, against $3^{5/2}$ (item~C5).  The comparison at $n=674$ with $T_3$ is used in the case $s=3$ of the proof of \cref{prop:three-noirred}, where $\Delta$ is the projective image of an irreducible reduction $\Rb_\Lambda$ and $3^s$ the $3$-part of $|\Delta|$: with $3^{449/162}$ in place of $T_3$, step~(c) there would give only $|\Delta|\le688$, while for non-solvable $\Delta$ the count of step~(d) gives only $|\Delta|\ge540$.
\end{proof}

\subsection{The reductions}

\begin{proposition}\label{prop:three-noirred}
For every stable lattice $\Lambda$, $\Rb_\Lambda$ is reducible.
\end{proposition}

\begin{proof}
Suppose that $\Rb_\Lambda$ is irreducible.  Let $\Delta\subset\PGL_3(\FE)$ be its projective image, $L\subset L_\Lambda$ the field cut out by the projective representation, which is Galois over $K$ with group $\Delta$ and totally complex of degree $2|\Delta|$, and $P\subset\Delta$ an inertia group at a prime above $\p$.

(a) \emph{$\Delta$ is generated by the conjugates of $P$, which is a $3$-group.}  The subgroup generated by the inertia groups at the primes above $\p$ is normal, and its fixed field is unramified over $K$ at every place.  A nontrivial extension of $K$ unramified at every place would be totally complex of degree at least $4$ with root discriminant $\rd(K)=\sqrt3$, which \cref{prop:three-odlyzko} excludes; so that subgroup is $\Delta$.  And $P$ is a $3$-group, by the proof of \cref{prop:three-rd}.

(b) \emph{$\Delta$ has no nontrivial normal $3$-subgroup.}  Let $Q\subset\Delta$ be one, and $\tilde Q$ its preimage in $\Rb_\Lambda(G_K)$.  The kernel of $\Rb_\Lambda(G_K)\to\Delta$ consists of scalar matrices, whose orders are prime to $3$; so $\tilde Q$ is the direct product of this kernel and of its unique Sylow $3$-subgroup $Q_3$, which is therefore normal in $\Rb_\Lambda(G_K)$.  A $3$-subgroup of $\GL_3(\FE)$ is unipotent, so the vectors fixed by $Q_3$ form a nonzero subspace, stable under $\Rb_\Lambda(G_K)$.  As $\Rb_\Lambda$ is irreducible, $Q_3$ acts trivially, so $Q_3=1$ and $Q=1$.

(c) \emph{Orders.}  $\Delta\ne1$, since otherwise $\Rb_\Lambda(G_K)$ would consist of scalars; by (a), $3$ divides $|\Delta|$.  Let $3^s$ be the $3$-part of $|\Delta|$, so $s\ge1$ and $|P|\le3^s$.  By \cref{prop:three-rd}, $\rd(L)<3^{449/162}$ and $\rd(L)\le T_s$; by \cref{prop:three-odlyzko}, $2|\Delta|<20$, $118$, $674$, $1378$ if $s=1$, $2$, $3$, $s\ge4$ respectively.  So $|\Delta|\le9$, $58$, $336$, $688$ respectively.

(d) \emph{Groups.}  If $s=1$, then $|\Delta|\in\{3,6\}$, and the Sylow $3$-subgroup is normal, against (b).  Let $s\ge2$; then $s\le5$, since $3^6>688$.  Suppose first that $\Delta$ is solvable, and let $\Delta_{\mathrm F}$ be its Fitting subgroup.  By (b), $\Delta_{\mathrm F}$ has order prime to $3$, and it contains its own centralizer in $\Delta$; so a Sylow $3$-subgroup of $\Delta$, of order $3^s$, acts faithfully on $\Delta_{\mathrm F}$ by conjugation, and $3^s$ divides $\lvert\Aut(\Delta_{\mathrm F})\rvert$.  The order of $\Delta_{\mathrm F}$ divides the part $m$ of $|\Delta|$ prime to $3$, and by (c) $m\le6$, $12$, $8$, $2$ for $s=2,3,4,5$.  But for every group $Y$ of order at most $12$ and prime to $3$, the $3$-part of $|\Aut(Y)|$ is at most $3$: these groups are $1$, $C_2$, $C_4$, $C_2^2$, $C_5$, $C_7$, $C_8$, $C_4\times C_2$, $D_4$, $Q_8$, $C_2^3$, $C_{10}$, $D_5$ and $C_{11}$, whose automorphism groups have orders $1$, $1$, $2$, $6$, $4$, $6$, $4$, $8$, $8$, $24$, $168$, $4$, $20$ and $10$.  This contradicts $3^s\ge9$.  If $\Delta$ is not solvable, it has a non-abelian simple composition factor $S$ with $|S|\le688$, so $S$ is one of $A_5$, $\mathrm{PSL}_2(\F_7)$, $A_6$, $\mathrm{PSL}_2(\F_8)$, $\mathrm{PSL}_2(\F_{11})$, of orders $60$, $168$, $360$, $504$, $660$ and with $3$-parts $3$, $3$, $9$, $9$, $3$ \cite{ATLAS}.  The other composition factors contribute the rest of the $3$-part of $|\Delta|$.  So $|\Delta|\ge60>58$ if $s=2$; $|\Delta|\ge\min(9\cdot60,\,3\cdot360)=540>336$ if $s=3$; and $|\Delta|\ge\min(27\cdot60,\,9\cdot360)=1620>688$ if $s\ge4$.  In each case this is a contradiction.
\end{proof}

\begin{proposition}\label{prop:three-nodim2}
$\Rb^{\mathrm{ss}}$ is not of the form $\theta\oplus\Theta$ with $\theta$ a character and $\Theta$ irreducible of dimension $2$.
\end{proposition}

\begin{proof}
Suppose it is.  For a suitable stable lattice $\Lambda$, $\Theta$ is a subquotient of $\Rb_\Lambda$, so by \cref{prop:three-ordinary} its restriction to $G_{K_\p}$ has, in a suitable basis, the form $g\mapsto\bar\psi(g)\bigl(\begin{smallmatrix}1&\eta(g)\\0&1\end{smallmatrix}\bigr)$ with $\eta\in\Hom(G_{K_\p},\FE)$.  Let $\Delta$ be the projective image of $\Theta$ and $L$ the field it cuts out, Galois over $K$ with group $\Delta$, totally complex of degree $2|\Delta|$, unramified outside $\p$.  The completions of $L$ at the primes above $\p$ are cut out by $\eta$: they are abelian of exponent $3$, without tame part, and with upper breaks at most $3$ by \cref{lem:three-kummer}~(b).  As in the proof of \cref{prop:three-rd}, $d<1+3$ and $\rd(L)<3^{5/2}$, so $2|\Delta|<80$ by \cref{prop:three-odlyzko}, and $|\Delta|\le39$.  As in (a) and (b) of the proof of \cref{prop:three-noirred}, $\Delta$ is generated by its elements of order a power of $3$ and has no nontrivial normal $3$-subgroup.  Also $\Delta\ne1$, since $\Theta$ is irreducible, so $3$ divides $|\Delta|$.  By Dickson's classification of the finite subgroups of $\PGL_2(\Fbar_3)$ \cite{Dickson01} (see \cite[Theorem~B and Remark~2.3]{Faber23}), a finite subgroup of $\PGL_2(\Fbar_3)$ of order divisible by $3$ without nontrivial normal $3$-subgroup is isomorphic to $A_4\isom\mathrm{PSL}_2(\F_3)$, $S_4\isom\PGL_2(\F_3)$, $A_5$, $\mathrm{PSL}_2(\F_{3^m})$ or $\PGL_2(\F_{3^m})$ with $m\ge2$.  Of these only $A_4$ and $S_4$ have order at most $39$, and $S_4$ is not generated by its elements of order $3$.  So $\Delta\isom A_4$, whose $3$-subgroups have order at most $3$: the inertia groups have order at most $3$, so $d\le\frac23\cdot4$ and $\rd(L)\le3^{11/6}<7.4942$, while $[L:\Q]=24$ gives $\rd(L)>10.5939$ (\cref{prop:three-odlyzko}).  This is a contradiction.
\end{proof}

\begin{corollary}\label{cor:three-trivial}
For every stable lattice $\Lambda$, $\Rb^{\mathrm{ss}}$ is the sum of three copies of the trivial character.
\end{corollary}

\begin{proof}
After enlarging $E$, every constituent of $\Rb^{\mathrm{ss}}$ is absolutely irreducible, and $\Rb^{\mathrm{ss}}$ is irreducible, or the sum of a character and an irreducible representation of dimension $2$, or a sum of three characters.  The first two cases are excluded by \cref{prop:three-noirred,prop:three-nodim2}, and in the third every character is trivial by \cref{prop:three-characters}.
\end{proof}

\subsection{Local generation}
The following lemma is elementary and well known.  It goes back to Shafarevich and Koch \cite{Shafarevich63,Koch02}, and Greenberg states it in the form ``$\p$ is totally ramified in $M/K$'' \cite[Remark~6.1.4]{Greenberg16}.  Freitas, Kraus and Siksek prove that an $\ell$-extension of a number field unramified away from one prime $\q$ and the infinite places is totally ramified at $\q$ when $\ell$ does not divide the narrow class number \cite[Theorem~9(b)]{FreitasKrausSiksek20}.  We include the proof.

\needspace{4\baselineskip}\begin{lemma}\label{lem:local-generation}
Let $\ell$ be an odd prime and $K'$ a number field with only one prime $\q$ above $\ell$ and with class number prime to $\ell$.  Let $\Omega$ be the maximal pro-$\ell$ extension of $K'$ unramified outside $\q$, and $G=\Gal(\Omega/K')$.  Then the inertia group in $G$ of a prime of $\Omega$ above $\q$ is $G$.
\end{lemma}

\begin{proof}
Let $T\subset G$ be such an inertia group; it is compact, hence closed.  As $G$ is a pro-$\ell$ group, a closed subgroup that maps onto $G/\Phi(G)$, where $\Phi(G)$ is the Frattini subgroup (the closure of $G^\ell[G,G]$), is $G$ itself.  So it suffices to show that every continuous homomorphism $\chi\colon G\to\F_\ell$ with $\chi(T)=0$ is zero.  Such a $\chi$ vanishes on all the inertia groups above $\q$, which are conjugate to $T$; so it cuts out an extension of $K'$ of degree $1$ or $\ell$ that is unramified at every finite place, and also at the infinite places, as $\ell$ is odd.  As $\ell$ does not divide the class number, the extension is trivial and $\chi=0$.
\end{proof}

\begin{corollary}\label{cor:three-inertia}
Let $R'\colon G_K\to\GL_3(\overline\Q_3)$ be a continuous representation, unramified outside $\p$, whose reduction has trivial semisimplification.  Then $R'(G_K)=R'(I_\p)$.
\end{corollary}

\begin{proof}
The image of $R'$ is compact, so $R'$ is defined over the ring of integers $\OO'$ of a finite extension of $\Q_3$, with uniformizer $\varpi$ and residue field $k'$, and stabilizes a lattice.  The reduction of the lattice has trivial semisimplification, so in a suitable basis of the lattice it is upper unitriangular, and $R'(G_K)$ lies in the preimage in $\GL_3(\OO')$ of the group of upper unitriangular matrices of $\GL_3(k')$, a pro-$3$ group (an extension of a finite $3$-group by $1+\varpi M_3(\OO')$).  So $R'$ factors through $\Gal(\Omega/K)$, where $\Omega$ is the maximal pro-$3$ extension of $K$ unramified outside $\p$.  The field $K$ has one prime above $3$ and class number one, so by \cref{lem:local-generation} the image of $I_\p$ in $\Gal(\Omega/K)$ is the whole group.  Hence $R'(G_K)=R'(I_\p)$.
\end{proof}

\subsection{The theorem}

\begin{theorem}\label{thm:three-main}
Let $p\ge17$ be a prime with $p\equiv1\pmod3$.  Then $x^3+y^3=z^p$ has no solution in coprime nonzero integers.
\end{theorem}

\begin{proof}
Suppose that $(a,b,c)$ is a solution.  By \cref{prop:kraus}, $3\mid c$, $p\nmid c$ and $7\nmid abc$, so the Frey representation $\rho$ of the solution is defined and has the properties (F1)--(F6) of \cref{sec:F}.  By \cref{prop:reasonable,lem:realizable,thm:CEG} there is a compatible system $\Rsys$ as in \cref{sec:S}.  Let $\lambda$ be a prime of its coefficient field above $3$ and $R=R_\lambda$.  By \cref{prop:three-unram}, $R$ is unramified outside $\p$; by \cref{prop:three-ordinary}, $R|_{G_{K_\p}}$ stabilizes a line $V_1$; by \cref{cor:three-trivial}, the reduction of $R$ has trivial semisimplification.  By \cref{cor:three-inertia}, $R(G_K)=R(I_\p)\subset R(G_{K_\p})$, so $V_1$ is stable under $G_K$, and $R$ is reducible.  This contradicts \cref{prop:three-irreducible}.
\end{proof}

\begin{corollary}\label{cor:three-all}
For every integer $n\ge3$ the equation $x^3+y^3=z^n$ has no solution in coprime nonzero integers.
\end{corollary}

\begin{proof}
An integer $n\ge3$ has an odd prime factor $q$, or is divisible by $4$; a solution $(a,b,c)$ for the exponent $n$ gives the solution $(a,b,c^{n/q})$ for the exponent $q$, or $(a,b,c^{n/4})$ for the exponent $4$.  For the exponents $m$ with $3\le m\le10^9$, in particular $m=4$ and the primes $q\le13$, there is no solution by \cite[Theorem~2]{ChenSiksek09}; for the primes $q\ge17$ with $q\equiv2\pmod3$ by \cite[Theorem~3]{Freitas16}; and for the primes $q\ge17$ with $q\equiv1\pmod 3$ by \cref{thm:three-main}.
\end{proof}

\begin{remark}\label{rem:three-context}
The two-dimensional analogue of \cref{prop:three-noirred,prop:three-nodim2} is a theorem of \c{S}eng\"un: there is no irreducible continuous representation of $G_K$ in $\GL_2(\Fbar_3)$ unramified outside $\p$ \cite[Theorem~C]{Sengun09}.  The method, a ramification bound played against lower bounds for discriminants, is Tate's \cite{Tate94}; it was refined by Moon and Taguchi \cite{MoonTaguchi03} and extended to representations of higher dimension by Moon \cite{Moon00}, and Ghitza and Yamauchi prove, under the generalized Riemann hypothesis, that $G_\Q$ has no irreducible totally real representation modulo $3$ of dimension $2$, $3$ or $4$ unramified outside $3$ \cite[Theorem~A~(b)]{GhitzaYamauchi25}.  Dieulefait and Golfieri Madriaga \cite[\S2]{DieulefaitGolfieri25} also argue at a prime above $3$, for Fermat's equation over totally real fields when $3\mid xyz$, but differently: the Frey curve has multiplicative reduction there, and level lowering with the Hasse--Weil bound excludes large exponents.
\end{remark}

\begin{proposition}\label{prop:three-scope}
There is no continuous representation $R\colon G_K\to\GL_3(\overline\Q_3)$ that is semisimple, unramified at every prime $\q\ne\p$, and de Rham at $\p$ with Hodge--Tate weights $\{0,1,2\}$ for both embeddings of $K_\p$, and such that the monodromy operator of $\WD(R|_{G_{K_\p}})$ is regular.
\end{proposition}

\begin{proof}
The proofs of \cref{prop:three-ordinary,prop:three-irreducible} and of \cref{prop:three-characters} to \cref{cor:three-inertia}, and the last three sentences of the proof of \cref{thm:three-main}, use only these four properties of $R$, together with a character of $G_{K_\p}$ of $3$-power order through which $I_\p$ acts on $\WD(R|_{G_{K_\p}})$, which replaces $\kappa_\lambda|_{G_{K_\p}}$.  Such a character exists.  The action of $I_\p$ on $\WD(R|_{G_{K_\p}})$ has finite image and commutes with the regular monodromy operator, so it is through a scalar character $\chi$.  The cube of $\chi$ is the restriction to $I_\p$ of $\varepsilon_3^{3}\det R$, a character of $G_K$ that is unramified outside $\p$ and de Rham at $\p$ with Hodge--Tate weights $0$, hence of finite order on $I_\p$, and so of finite order, as $K$ has class number one; it is a character of some ray class group $\Cl_{\p^n}(K)$, which is a $3$-group by the proof of \cref{prop:three-characters}.  So $\chi$ has $3$-power order.  It is invariant under conjugation by the Weil group of $K_\p$, so it factors through the image of $I_\p$ in $G_{K_\p}^{\mathrm{ab}}$, which is $\OO_\p^\times$ by local class field theory, and it extends to a character of $G_{K_\p}$ of the same order.
\end{proof}

\begin{remark}\label{rem:three-scope}
Each of the last three properties of \cref{prop:three-scope} fails for an irreducible representation with the other three.
\begin{enumerate}[(a)]
\item \emph{Ramified outside $\p$}: the restriction to $G_K$ of the symmetric square of $H^1$ of the elliptic curve 15a1, of conductor $15$, is ramified at the inert prime $5\OO$, where the curve has multiplicative reduction.  It is de Rham at $\p$ with Hodge--Tate weights $\{0,1,2\}$, and its monodromy operator at $\p$ is regular, as the curve has multiplicative reduction at $3$.
\item \emph{Other Hodge--Tate weights}: for the newform $f=\eta(z)^6\eta(3z)^6$ of weight $6$ on $\Gamma_0(3)$, the restriction to $G_K$ of the symmetric square of the $3$-adic representation $\rho_f$ of $f$ has Hodge--Tate weights $\{0,5,10\}$.  It is unramified outside $\p$, and its monodromy operator at $\p$ is regular: $f$ is new of level $3$, with $a_3(f)=9=3^{(6-2)/2}$, so $\rho_f$ is semistable at $3$ with nonzero monodromy operator \cite{Saito97}.
\item \emph{Monodromy operator $0$}: the curve $y^2-3xy+\omega y=x^3$ over $K$ has discriminant $27\omega^2$ and $j$-invariant $27(-216-703\omega)$, so it has good reduction outside $\p$ and potentially good reduction at $\p$, and the symmetric square of its $H^1$ has monodromy operator $0$ at $\p$.  It is unramified outside $\p$, and de Rham at $\p$ with Hodge--Tate weights $\{0,1,2\}$.
\end{enumerate}
These representations are irreducible.  In (a) and (c) the curve has no complex multiplication (15a1 has non-integral $j$-invariant, and the $j$-invariant in (c) has no real conjugate, unlike every $j$-invariant with complex multiplication), so the image of $G_K$ acting on $H^1$ is open in $\GL_2(\Z_3)$ \cite[Chapter~IV, \S2.2]{SerreAbelian}, hence Zariski dense in $\GL_2$, and the symmetric square is irreducible.  In (b), $\rho_f$ is irreducible: otherwise its semisimplification would be a sum of two characters unramified outside $3$ with Hodge--Tate weights $0$ and $5$, whose values at $\Frob_2$ have absolute values $1$ and $2^5$, while $a_2(f)=-6$.  So the symmetric square of $\rho_f|_{G_K}$ is semisimple, with regular monodromy operator at $\p$, hence irreducible, as in the proof of \cref{prop:three-irreducible}.  The following kinds of objects over $K$ fail one of the properties: induced and CM ones have $N=0$; endoscopic and CAP ones (for $\mathrm{U}(2,1)$) have reducible Galois representations \cite[\S3.2.3]{BellaicheChenevier04}, hence $N^2=0$; and symmetric squares of elliptic curves over $K$ with $N^2\neq0$, that is, of curves with potentially multiplicative reduction at $\p$, ramify outside $\p$ (by \cite[Theorem~C]{Sengun09} and \cite[Theorem~1]{FreitasKrausSiksek20}, after a quadratic twist).  Moreover, there is no nonzero scalar-valued Picard modular cusp form of weight~$3$ (the weight of holomorphic $2$-forms) for the principal congruence subgroup of level~$\sqrt{-3}$ of $\SU(2,1)(\Z[\omega])$, nor, equivalently, for that of $\mathrm{U}(2,1)(\Z[\omega])$ with a power of $\det$ as character \cite[\S2.1 and Proposition~2.2]{BergstromvdGeer22}.
\end{remark}

\part*{\texorpdfstring{\boldmath}{}Part IV: the equation \texorpdfstring{$x^3+y^3=3z^n$}{x\unichar{"00B3}+y\unichar{"00B3}=3z\unichar{"207F}}}
\section{The equation \texorpdfstring{$x^3+y^3=3z^n$}{x\unichar{"00B3}+y\unichar{"00B3}=3z\unichar{"207F}}}\label{sec:3zp}

The methods of Parts~I, II and~III, together with Frey curves and descents on curves of genus one and two, also apply to the equations
\[
x^3+y^3=3^kz^n\qquad(k\ge1),
\]
and in particular to $x^3+y^3=3z^n$.  A \emph{solution} of $x^3+y^3=3^kz^n$ is a triple $(a,b,c)$ of integers with $\gcd(a,b)=1$, $c\ne0$ and $a^3+b^3=3^kc^n$.  For $k=1$ this is the same as a solution in coprime nonzero integers: $a=0$ would give $\pm1=3c^n$, and a prime dividing $a$ and $b$ divides $c$.  For $k\ge3$ the condition $\gcd(a,b)=1$ is stronger than $\gcd(a,b,c)=1$ (for instance $6^3+3^3=3^5$), and it is the one we use.  From \cref{sec:3zp-elementary} to \cref{sec:3zp-aux}, and from \cref{sec:3zp-frey} on, the exponent is a prime $p$.

\subsection{Results}\label{sec:3zp-results}

\begin{theorem}\label{thm:3zp-family}
For every integer $n\ge3$, the equation $x^3+y^3=3z^n$ has no solution in coprime nonzero integers.  For $n=2$ there are solutions, for example $11^3+(-2)^3=3\cdot21^2$.
\end{theorem}

\Cref{thm:3zp-family} follows from the cases $k=1$ of the next three theorems and the classical case $n=3$.  The theorems also treat $x^3+y^3=3^kz^n$ with $k\ge2$; these cases are used in \cref{cor:3zp-k5} and in \cref{rem:3zp-open,rem:3zp-k}.

\begin{theorem}\label{thm:3zp-unconditional}
Let $p\ge7$ be a prime and $k\ge1$ an integer.
\begin{enumerate}[(a)]
\item If $2k-3$ is not a nonzero square modulo $p$, then $x^3+y^3=3^kz^p$ has no solution.  In particular, for every prime $p\equiv3\pmod 4$ with $p\ge7$, $x^3+y^3=3z^p$ has no solution in coprime nonzero integers.
\item For every prime $p$ with $7\le p<10^8$, $x^3+y^3=3z^p$ has no solution in coprime nonzero integers.
\item For $3\le k\le7$ and every prime $p$ with $7\le p\le10^6$, $x^3+y^3=3^kz^p$ has no solution.
\end{enumerate}
\end{theorem}

Part (a) is Freitas's symplectic argument \cite[\S2]{Freitas16}, applied to the twist by $-3$ of Kraus's Frey curve; parts (b) and (c) come from a criterion of Kraus's type \cite[Th\'eor\`eme~3.1]{Kraus98} with an auxiliary prime $q\equiv1\pmod p$, checked by computer (\cref{prop:3zp-aux} and the Supplement, items~S14--S16).  In part~(c), the pairs $(k,p)=(3,7),(5,7),(7,11),(7,23)$ come from part~(a): for them $2k-3$ is not a nonzero square modulo~$p$, and for $(5,7)$ and $(7,11)$ it is divisible by~$p$.

\begin{theorem}\label{thm:3zp-45}\leavevmode
\begin{enumerate}[(a)]
\item If $x,y,z$ are integers with $\gcd(x,y)=1$ and $x^3+y^3=3z^4$, then $(x,y,z)=\pm(1,-1,0)$.  For every odd $k\ge1$, $x^3+y^3=3^kz^4$ has no solution.
\item If $x,y,z$ are integers with $\gcd(x,y)=1$ and $x^3+y^3=3z^5$, then $(x,y,z)=\pm(1,-1,0)$.  For every $k\ge1$ with $k\equiv1$ or $3\pmod 5$, $x^3+y^3=3^kz^5$ has no solution.
\item The solutions of $x^3+y^3=9z^5$ are $(2,1,1)$, $(1,2,1)$, $(-2,-1,-1)$ and $(-1,-2,-1)$.  For every $k\ge7$ with $k\equiv2\pmod 5$, $x^3+y^3=3^kz^5$ has no solution.
\end{enumerate}
\end{theorem}

The proofs of \cref{thm:3zp-45} (\cref{sec:3zp-45}) are descents in the manner of Bruin's treatment of $x^3+y^3=z^4$ and $x^3+y^3=z^5$ \cite{Bruin00}: to the elliptic curve $v^2=u^3+27u$ for the exponent $4$, and to the curves $y^2=x^5-2^8\cdot3^j$ of genus two, $j=9,3,1$, for the exponent $5$, where for $j=1$ we use Chabauty's method at $7$.

\begin{theorem}\label{thm:3zp-large}
Let $p\ge17$ be a prime and $k\ge1$ an integer.  Then $x^3+y^3=3^kz^p$ has no solution with $3\mid z$, and no solution at all if $k=1$ or $k\ge8$.  In particular, for every prime $p\ge17$, $x^3+y^3=3z^p$ has no solution in coprime nonzero integers.
\end{theorem}

For $p\equiv1\pmod 3$ the proof of \cref{thm:3zp-large} is that of \cref{thm:three-main}; for $p\equiv2\pmod 3$ it uses the extension of that proof to an inert prime (\cref{prop:3zp-inert,prop:3zp-notscalar,sec:3zp-three}).

\begin{proof}[Proof of \cref{thm:3zp-family}]
If $(a,b,c)$ is a solution of $x^3+y^3=3z^n$ in coprime nonzero integers and $m\mid n$, then $(a,b,c^{n/m})$ is one of exponent $m$.  Every $n\ge3$ has a divisor $m\in\{3,4\}$ or a prime divisor $p\ge5$.  For $m=3$ there is no solution: the cubic curve $X^3+Y^3=3Z^3$ has only the rational point $(1:-1:0)$.  This is classical: the curve is isomorphic to the elliptic curve $y^2=x^3-3888$ (Cremona label 243b2), which has rank $0$ and trivial torsion (the Supplement, item~S17).  The exponents $4$ and $5$ are \cref{thm:3zp-45}~(a), (b).  The primes $7\le p<10^8$ are \cref{thm:3zp-unconditional}~(b), the primes $p\equiv3\pmod 4$ are \cref{thm:3zp-unconditional}~(a), and the remaining primes, which are larger than $10^8$ and congruent to $1$ modulo $4$, are \cref{thm:3zp-large}.  Of these, \cref{thm:3zp-large} uses \cref{lem:3zp-lift} only for $p\equiv2\pmod3$, that is, for $p\equiv5\pmod{12}$.  So \cref{lem:3zp-lift} is needed only when $n$ is divisible neither by $3$ nor by $4$ and all its prime factors $p\ge5$ satisfy $p\equiv5\pmod{12}$ and $p>10^8$.
\end{proof}

\begin{remark}[what is not settled]\label{rem:3zp-open}
For the exponent $4$, $x^3+y^3=3^kz^4$ has no solution for $k$ odd (\cref{thm:3zp-45}~(a)), nor for $k\equiv0\pmod 4$, where it reads $x^3+y^3=(3^{k/4}z)^4$ and Bruin's theorem \cite[Theorem~1]{Bruin00} applies.  For $k\equiv2\pmod 4$ it reads $x^3+y^3=9(3^{(k-2)/4}z)^4$, and the equation $x^3+y^3=9z^4$ remains open.  Besides $2^3+1^3=9\cdot1^4$ it has the solution $71^3+(-23)^3=9\cdot14^4$.  \Cref{lem:3zp-descent} leads to the curve $Y^2=4X^4-3$, and the map $(X,Y)\mapsto(X/3,Y)$ takes it isomorphically to the curve $C_{4,-1}\colon Y^2=324X^4-3$ of \cite[\S3]{Bruin00}, of rank one.

For the exponent $5$ every $k$ is settled (\cref{thm:3zp-45}~(b), (c), and \cref{cor:3zp-k5} for $k\equiv0,4\pmod 5$).  For prime exponents $p\ge7$, \cref{rem:3zp-k} describes what remains; in particular, for $k=2$ and every prime $p\ge7$ it is open whether $(2,1,1)$, $(1,2,1)$ and their negatives are the only solutions.
\end{remark}

For $k=1$ the equation is, to our knowledge, not treated in the literature on twisted sums of two cubes, where the twisting prime is at least $5$ \cite{BennettLucaMulholland11,BennettBruniFreitas18}.  The equations $x^r+y^r=3z^n$ with $r\in\{5,7,13\}$ have been solved for all $n\ge2$ by Billerey, Chen, Dieulefait and Freitas, with Demb\'el\'e for $r=13$ \cite{BCDF19,BCDDF23}, \cite[Theorem~1.2]{BCDF-II}; \cref{thm:3zp-family} is the corresponding result for $r=3$.  The obstruction is the one recalled in \cref{sec:intro}, the identity that \cite[Remark~1.7]{BCDF-I} writes as $2^3+1^3=3\cdot3^1=3^2$.  For the exponents $4$ and $5$ the nearest results we know of are Bruin's for the coefficient $1$ \cite{Bruin00} and, for the coefficient $2$, those of Bai and Zhang on $x^3+y^3=2z^{2n}$ with $n\ge2$ \cite{BaiZhang14} and of Wilcox on $2x^3+2y^3=z^4$ \cite[Proposition~A.4]{Wilcox24}.

\subsection{Notation, and elementary facts}\label{sec:3zp-elementary}
Let $(a,b,c)$ be a solution of $x^3+y^3=3^kz^p$ with $p\ge5$.  We write
\[
\nu\eqdef v_3(a^3+b^3)=k+p\,v_3(c),\qquad S\eqdef a+b,\qquad T\eqdef\frac{a^2-ab+b^2}{3}.
\]
Besides Kraus's Frey curve $E_{a,b}$ and the curve $W=E_{2,1}$ of \cref{sec:intro} we use the curves
\[
E'_{a,b}\colon\ Y^2=X^3-(a-b)X^2+TX,\qquad W'=E'_{2,1}\colon\ Y^2=X^3-X^2+X .
\]
The curve $E'_{a,b}$ is the quadratic twist of $E_{a,b}$ by $-3$, and $W'$, of conductor $24$ (Cremona label 24a4), is the twist of $W$ by $-3$; Freitas denotes these curves $E$ and $W$ \cite[\S2]{Freitas16}.  A solution is \emph{normalized} if either $a$ is even, $b$ is odd and $b\equiv1\pmod 4$, or $a$ and $b$ are odd and $a\equiv1\pmod 4$.  Every solution becomes normalized after exchanging $a$ and $b$, replacing $(a,b,c)$ by $(-a,-b,-c)$, or both ($p$ is odd); each of the first two operations replaces $E_{a,b}$ and $E'_{a,b}$ by their quadratic twists by $-1$, and the two together leave these curves unchanged.

\begin{lemma}\label{lem:3zp-elementary}
Let $(a,b,c)$ be a solution of $x^3+y^3=3^kz^p$ with $p\ge5$.
\begin{enumerate}[(i)]
\item $ab\ne0$, $a+b\ne0$, $3\mid a+b$, $3\nmid ab$ and $\gcd(c,ab)=1$.
\item $v_3(a^2-ab+b^2)=1$; $T$ is an integer prime to $3$ and to $a+b$; $v_3(a+b)=\nu-1$ and $\nu\ge2$.  In particular $3\mid c$ if $k=1$.
\item $a+b=3^{k-1}c_1^p$ and $T=c_2^p$ with integers $c_1,c_2$ such that $c=c_1c_2$.
\item In $\OO$, $a+b\omega=(1-\omega)\gamma^p$ for some $\gamma\in\OO$, and $\Nm(\gamma)^p=T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $a=0$ then $b=\pm1$ and $\pm1=3^kc^p$, which is impossible; $a+b\ne0$ because $c\ne0$.  Since $a^3+b^3\equiv a+b\pmod 3$, $3\mid a+b$, and then $3\mid a$ would give $3\mid b$.  A prime dividing $c$ and $a$ divides $b^3$.  (ii) $a^2-ab+b^2=(a+b)^2-3ab$ with $9\mid(a+b)^2$ and $3\nmid ab$.  A prime $\ell\ne3$ dividing $a+b$ and $3T$ divides $3ab$, hence $a$ and $b$.  So $\nu=v_3(a+b)+1\ge2$, and for $k=1$ this gives $p\,v_3(c)\ge1$.  (iii) $\bigl((a+b)/3^{k-1}\bigr)\cdot T=c^p$, the two factors are coprime integers, $v_3\bigl((a+b)/3^{k-1}\bigr)=p\,v_3(c)$, $T>0$, and $p$ is odd.  (iv) Put $\pi=1-\omega$, so $\pi^2=-3\omega$.  In the factorization $a^3+b^3=(a+b)(a+b\omega)(a+b\omega^2)$, the differences $(a+b)-(a+b\omega)=b\pi$ and $\omega(a+b)-(a+b\omega)=-a\pi$, their complex conjugates, and $(a+b\omega)-(a+b\omega^2)=b(\omega-\omega^2)=b\omega\pi$ and $\omega(a+b\omega)-(a+b\omega^2)=a(\omega-1)=-a\pi$ show that a common divisor of two factors divides $\pi\gcd(a,b)=\pi$.  Moreover $v_\pi(a+b)=2(\nu-1)\ge2$ and $a+b\omega=(a+b)-b\pi$, so $v_\pi(a+b\omega)=v_\pi(a+b\omega^2)=1$.  Hence $(a+b)/\pi^{2(\nu-1)}$, $(a+b\omega)/\pi$ and $(a+b\omega^2)/\pi$ are pairwise coprime, and their product is a unit times $\bigl(c/3^{v_3(c)}\bigr)^p$.  As $\OO$ is a principal ideal domain whose unit group $\mu_6$ consists of $p$-th powers ($\gcd(p,6)=1$), $(a+b\omega)/\pi=\gamma^p$ with $\gamma\in\OO$.  Taking norms, $3T=a^2-ab+b^2=3\Nm(\gamma)^p$.
\end{proof}

\begin{lemma}\label{lem:3zp-curve}
Let $(a,b,c)$ be a solution of $x^3+y^3=3^kz^p$ with $p\ge5$, and $E'=E'_{a,b}$.
\begin{enumerate}[(a)]
\item $E'$ is an elliptic curve with the rational point $(0,0)$ of order $2$; $c_4(E')=-2^4ab$, $\Delta(E')=-2^4\cdot3^{2k-3}c^{2p}$, and $j(E')=2^83^3a^3b^3/(a^3+b^3)^2$.
\item At a prime $\ell\ge5$: $E'$ has good reduction if $\ell\nmid c$; if $\ell\mid c$, the model is minimal, the reduction is multiplicative and $v_\ell(\Delta_{\min})=2p\,v_\ell(c)$.
\item At $3$: the model is minimal, the reduction is multiplicative, and $v_3(\Delta_{\min})=2\nu-3=2k-3+2p\,v_3(c)\ge1$.
\item At $2$, if $a$ is even and $b$ odd (so that $c$ is odd): the model is minimal, $v_2(\Delta_{\min})=4$, $v_2(j(E'))=8+3v_2(a)>0$, and the Kodaira type and the exponent of the conductor are $\mathrm{II}$ and $4$ if $b\equiv3\pmod 4$; $\mathrm{III}$ and $3$ if $b\equiv1\pmod4$ and $v_2(a)=1$; $\mathrm{IV}$ and $2$ if $b\equiv1\pmod 4$ and $4\mid a$.
\item At $2$, if $a$ and $b$ are odd and $a\equiv1\pmod 4$ (so that $c$ is even and $M\eqdef v_2(a+b)=p\,v_2(c)\ge5$): the reduction is multiplicative and $v_2(\Delta_{\min})=2M-8$.
\end{enumerate}
In particular, for a normalized solution the conductor of $E'$ is $2^e\cdot3\cdot\prod_{\ell\mid c,\,\ell\ge5}\ell$, with $e=3$ if $v_2(a)=1$, $e=2$ if $4\mid a$, and $e=1$ if $ab$ is odd.
\end{lemma}

\begin{proof}
(a) These are identities in $\Q(a,b)$; the model of $E'$ is that of the twist of $E_{a,b}$ by $-3$ ($c_4$ and $c_6$ multiplied by $1/9$ and $-1/27$), and $(a^3+b^3)^2/27=3^{2k-3}c^{2p}$.  (b), (c) If $\ell\ge5$ divides $\Delta(E')$ then $\ell\mid c$, and then $\ell\nmid c_4(E')$ by \cref{lem:3zp-elementary}~(i); likewise $3\nmid c_4(E')$ and $v_3(\Delta(E'))=2\nu-3\ge1$.  An integral model whose $c_4$ is a unit at $\ell$ is minimal at $\ell$ and has multiplicative reduction there if $\ell$ divides its discriminant.

(d) Here $a_1=a_3=a_6=0$, $a_2=b-a$ and $a_4=T$ are odd, and $v_2(\Delta)=4$.  The reduction $Y^2=X^3+X^2+X$ is singular at $(1,1)$, and the translation $X=x+1$, $Y=y+1$ gives $y^2+2y=x^3+a_2'x^2+a_4'x+a_6'$ with $a_2'=a_2+3$, $a_4'=a_4+2a_2+3$ and $a_6'=a_2+a_4$, all even; as $b_2=4a_2'$ is even, the reduction is additive.  Tate's algorithm \cite[IV.9]{SilvermanAT} stops with type $\mathrm{II}$ (exponent $v_2(\Delta)=4$) if $4\nmid a_6'$; otherwise with type $\mathrm{III}$ (exponent $3$) if $a_4'\equiv2\pmod 4$, as then $b_8=4a_2'a_6'+4a_2'-a_4'^2\equiv-a_4'^2\not\equiv0\pmod 8$; and otherwise with type $\mathrm{IV}$ (exponent $2$), as $b_6=4(1+a_6')$ is not divisible by $8$.  In particular the model is minimal.  As $b^2\equiv1\pmod 8$, $3T\equiv a^2-ab+1\pmod 4$, so $T\equiv1\pmod4$ if $v_2(a)=1$ and $T\equiv3\pmod 4$ if $4\mid a$.  Hence $a_6'\equiv b-1\pmod 4$ in both cases, and $a_4'\equiv T+1\pmod 4$ is $\equiv2$ if $v_2(a)=1$ and $\equiv0$ if $4\mid a$.

(e) Here $b\equiv-a\pmod{32}$, $r\eqdef(a-b)/2\equiv a\equiv1\pmod 4$, $D\eqdef(a+b)^2/12$ is an integer divisible by $2^8$, and $X^2-(a-b)X+T=(X-r)^2+D$.  The substitution $X=4x+r$, $Y=8y+4x$ turns $E'$ into $y^2+xy=x^3+\frac{r-1}4x^2+\frac D{16}x+\frac{rD}{64}$, an integral model with $c_4=-ab$ odd and discriminant $\Delta(E')/2^{12}$, of valuation $2M-8>0$.
\end{proof}

\subsection{The elliptic step}\label{sec:3zp-elliptic}

\begin{lemma}\label{lem:3zp-irreducible}
Let $(a,b,c)$ be a solution of $x^3+y^3=3^kz^p$ with $p\ge7$.  Then $\rhob_{E'_{a,b},p}$ is absolutely irreducible.
\end{lemma}

\begin{proof}
The representation is odd, so if it is not absolutely irreducible it is reducible over $\F_p$, and $E'=E'_{a,b}$ has a rational subgroup of order $p$; with the point $(0,0)$ it has a rational cyclic subgroup of order $2p$.  By the theorems of Mazur \cite{Mazur78} and Kenku \cite{Kenku82}, for a prime $p\ge7$ an elliptic curve over $\Q$ with rational isogenies of degrees $2$ and $p$ exists only for $p=7$, and then $j\in\{-15^3,255^3\}$ (the two noncuspidal rational points of $X_0(14)$).  But $v_3(j(E'))=3-2\nu<0$ by \cref{lem:3zp-curve}~(a) and \cref{lem:3zp-elementary}~(ii), so $j(E')$ is not an integer.
\end{proof}

\begin{theorem}\label{thm:3zp-elliptic}
Let $p\ge7$ be a prime, $k\ge1$, and $(a,b,c)$ a normalized solution of $x^3+y^3=3^kz^p$.  Then:
\begin{enumerate}[(i)]
\item $p\nmid 2k-3$;
\item $c$ is odd, $a$ is even with $v_2(a)=1$, and $b\equiv1\pmod 4$;
\item $\rhob_{E'_{a,b},p}\isom\rhob_{W',p}$, equivalently $\rhob_{E_{a,b},p}\isom\rhob_{W,p}$;
\item $p\nmid c$;
\item if $p\ne7$, then $7\nmid abc$ and $a^3\equiv b^3\pmod 7$.
\end{enumerate}
Statements \textup{(i)}, \textup{(iv)} and \textup{(v)} hold for every solution, since they do not change under the operations that normalize it.
\end{theorem}

\begin{proof}
The curve $E'=E'_{a,b}$ is modular \cite{BCDT01} and $\rhob_{E',p}$ is irreducible (\cref{lem:3zp-irreducible}).  Let $N$ be the conductor of $E'$.  By Ribet's level-lowering theorem \cite{Ribet90}, $\rhob_{E',p}$ is isomorphic to the mod~$p$ representation of a newform of weight $2$ and level dividing $N'=N/\prod\ell$, the product over the primes $\ell$ exactly dividing $N$ with $p\mid v_\ell(\Delta_{\min})$.  We use the theorem in this complete form, valid for $p\ge3$ (see \cite{Ribet94}), as do \cite{Kraus98,Freitas16}.  By \cref{lem:3zp-curve}, every prime $\ell\ge5$ dividing $N$ is removed, $3$ is removed exactly when $p\mid 2k-3$, and $2$ is never removed (in case (e) of that lemma, $v_2(\Delta_{\min})=2p\,v_2(c)-8$ is prime to $p$).  So $N'=2^e3^\delta$ with $e\in\{1,2,3\}$ as in \cref{lem:3zp-curve}, and $\delta=0$ if $p\mid 2k-3$, $\delta=1$ otherwise.  There is no cusp form of weight $2$ on $\Gamma_0(M)$ for any proper divisor $M$ of $24$, and $S_2(\Gamma_0(24))$ is spanned by the newform of $W'$: these spaces have dimension equal to the genus of $X_0(M)$, which is $0$ for the proper divisors $M$ of $24$ and $1$ for $M=24$ \cite[\S3.1 and Theorem~3.5.1]{DiamondShurman}.  Hence $\delta=1$ and $e=3$, which gives (i) and (ii), and $\rhob_{E',p}\isom\rhob_{W',p}$, both being semisimple with the same traces of Frobenius.  Twisting by $-3$ gives the statement for $E_{a,b}$ and $W$.

(iv) Suppose $p\mid c$.  Then $E'$ has multiplicative reduction at $p$, and the semisimplification of $\rhob_{E',p}|_{G_{\Q_p}}$ is $\phi\bar\varepsilon_p\oplus\phi$ with $\phi$ unramified and $\phi^2=1$ (Tate curve).  The curve $W'$ has good reduction at $p$.  If it were supersingular, $\rhob_{W',p}|_{I_p}$ would be the sum of the two fundamental characters of level $2$ \cite[Proposition~12]{Serre72}, not $\bar\varepsilon_p\oplus1$.  So it is ordinary, $\rhob_{W',p}|_{G_{\Q_p}}$ has semisimplification $\lambda^{-1}\bar\varepsilon_p\oplus\lambda$ with $\lambda$ unramified and $\lambda(\Frob_p)\equiv a_p(W')\pmod p$, and comparing the unramified constituents gives $a_p(W')\equiv\pm1\pmod p$.  But $a_p(W')$ is even ($W'$ has a rational point of order $2$), so $a_p(W')\mp1$ is odd, nonzero, and of absolute value at most $2\sqrt p+1<p$.  Hence $p\nmid a_p(W')\mp1$, a contradiction.

(v) If $7\mid c$, then $E'$ has multiplicative reduction at $7$, $\rhob_{E',p}$ is unramified at $7$ ($p$ divides $v_7(\Delta_{\min})$) with trace of $\Frob_7$ equal to $\pm8$, while $a_7(W')=0$; so $p\mid 8$, which is false.  So $7\nmid c$, $E'$ has good reduction at $7$ and $a_7(E')\equiv a_7(W')=0\pmod p$; as $|a_7(E')|\le5<p$, $a_7(E')=0$, and $E'$ is supersingular at $7$, that is $j(E')\equiv1728\equiv6\pmod 7$.  As $2^83^3\equiv3\pmod 7$, this reads $3a^3b^3\equiv6(a^3+b^3)^2\pmod 7$ with $a^3,b^3\in\{0,\pm1\}$, not both $0$ and with $a^3+b^3\not\equiv0$ ($7\nmid c$); the only possibility is $a^3\equiv b^3\equiv\pm1$.
\end{proof}

\begin{remark}\label{rem:3zp-elliptic}
(1) For $k=1$ this is the analogue for the coefficient $3$ of Kraus's \cite[Th\'eor\`eme~6.1, Proposition~6.3]{Kraus98}, with two simplifications: $3\mid c$ is elementary (\cref{lem:3zp-elementary}~(ii)), and the newform of level $36$ with complex multiplication does not occur, because the twisted curve $E'$ is multiplicative at $3$, so that the possible levels are the divisors $2^e3^\delta$ of $24$.
(2) For a solution that is not normalized, $\rhob_{E'_{a,b},p}$ is isomorphic to $\rhob_{W',p}$ or to the representation of the twist of $W'$ by $-1$, and both occur: for $k=2$, $(-1,-2,-1)$ gives $E'=W'$, and $(1,2,1)$ gives the twist of $W'$ by $-1$, of conductor $48$, whose trace of $\Frob_{11}$ is $-4$, while $a_{11}(W')=4$.
\end{remark}

\subsection{The symplectic argument}\label{sec:3zp-symplectic}
Let $E_1,E_2$ be elliptic curves over a field of characteristic prime to $p$.  An isomorphism $\phi\colon E_1[p]\to E_2[p]$ of Galois modules is \emph{symplectic} if it multiplies the Weil pairing by a square of $\F_p^\times$, and \emph{anti-symplectic} if it multiplies it by a non-square \cite[\S3]{Freitas16}.  We use two criteria, in the form in which Freitas and Kraus state them \cite{FreitasKraus22}.

\emph{At $2$} \cite[Theorem~4 and Lemma~1]{Freitas16} (= \cite[Theorem~7]{FreitasKraus22}): let $E_1,E_2$ be elliptic curves over $\Q_2$ with potentially good reduction, with the same inertial field $L$, and with $\Gal(L/\Q_2^{\mathrm{nr}})\isom\SL_2(\F_3)$; let $p\ge3$.  Then $E_1[p]\isom E_2[p]$ as modules over the inertia group $I_2$; if $\bigl(\frac2p\bigr)=1$ they are symplectically isomorphic $I_2$-modules; if $\bigl(\frac2p\bigr)=-1$ they are symplectically isomorphic if and only if $v_2(\Delta_{\min}(E_1))\equiv v_2(\Delta_{\min}(E_2))\pmod 3$; and they are not both symplectically and anti-symplectically isomorphic.

\emph{At a prime $\ell\ne p$ of multiplicative reduction} \cite[Proposition~2]{KrausOesterle92} (= \cite[Theorem~13]{FreitasKraus22}): let $p\ge3$, and let $E_1,E_2$ be elliptic curves over $\Q_\ell$ with multiplicative reduction and $E_1[p]\isom E_2[p]$ as $G_{\Q_\ell}$-modules, with $p\nmid v_\ell(\Delta_{\min}(E_1))$.  Then $p\nmid v_\ell(\Delta_{\min}(E_2))$, and $E_1[p]$, $E_2[p]$ are symplectically isomorphic if and only if $v_\ell(\Delta_{\min}(E_1))/v_\ell(\Delta_{\min}(E_2))$ is a square modulo $p$; they are not both symplectically and anti-symplectically isomorphic.

\begin{proof}[Proof of \cref{thm:3zp-unconditional}~(a)]
Let $(a,b,c)$ be a normalized solution.  By \cref{thm:3zp-elliptic}, $p\nmid 2k-3$, $v_2(a)=1$, $c$ is odd, and there is an isomorphism $\phi\colon E'[p]\to W'[p]$ of $G_\Q$-modules, where $E'=E'_{a,b}$.

\emph{At $2$.}  $E'$ and $W'$ have potentially good reduction at $2$ ($v_2(j(E'))=11$ and $j(W')=2048/3$), and, because of $\phi$, the same inertial field $L=\Q_2^{\mathrm{nr}}(E'[p])=\Q_2^{\mathrm{nr}}(W'[p])$; and $\Gal(L/\Q_2^{\mathrm{nr}})\isom\SL_2(\F_3)$ because $v_2(\Delta_{\min}(W'))=4$ and $v_2(c_4(W'))=5$ \cite[\S2]{Freitas16}.  As $v_2(\Delta_{\min}(E'))=4=v_2(\Delta_{\min}(W'))$ (\cref{lem:3zp-curve}~(d)), the criterion at $2$ shows that $E'[p]$ and $W'[p]$ are symplectically, and not anti-symplectically, isomorphic $I_2$-modules.  So $\phi$, an isomorphism of $I_2$-modules, is symplectic.

\emph{At $3$.}  $E'$ and $W'$ have multiplicative reduction at $3$, with $v_3(\Delta_{\min}(W'))=1$ and $v_3(\Delta_{\min}(E'))=2k-3+2p\,v_3(c)$ (\cref{lem:3zp-curve}~(c)).  By the criterion at $\ell=3$, $\phi$ is symplectic if and only if $2k-3$ is a square modulo $p$.

So $2k-3$ is a nonzero square modulo $p$.  For $k=1$, $2k-3=-1$, which is a square modulo $p$ if and only if $p\equiv1\pmod 4$.
\end{proof}

This is Freitas's proof of \cite[Theorem~3]{Freitas16}, with $v_3(\Delta_{\min})=2k-3+2p\,v_3(c)$ in place of $-3+2p\,v_3(c)$; the value $k=0$ gives his conclusion that a solution forces $\bigl(\frac{-3}p\bigr)=1$.

\subsection{A criterion with an auxiliary prime}\label{sec:3zp-aux}
For a prime $q$ and an elliptic curve $E$ over $\F_q$ write $a_q(E)=q+1-\#E(\F_q)$, and for $n\mid q-1$ let $\mu_n(\F_q)$ be the group of $n$-th roots of unity in $\F_q^\times$.

\begin{proposition}\label{prop:3zp-aux}
Let $p\ge7$ be a prime, $k\ge1$, and $q=np+1$ a prime.  Suppose
\begin{enumerate}[(A)]
\item $a_q(W)^2\not\equiv4\pmod p$, and
\item[(B$_k$)] for every $\zeta$ in the coset $9^{1-k}\mu_n(\F_q)$ such that $d_2\eqdef(12\zeta-1)/3$ is a square in $\F_q$ ($0$ allowed), and one square root $d$ of $d_2$, the curve
\[
E_\zeta\colon\ Y^2=X^3+(1-3\zeta)X+\tfrac{d(2+3\zeta)}3
\]
over $\F_q$ satisfies $a_q(E_\zeta)^2\not\equiv a_q(W)^2\pmod p$.
\end{enumerate}
Then $x^3+y^3=3^kz^p$ has no solution.  If moreover $q\equiv1\pmod 3$ and $r\in\F_q$ is a primitive cube root of unity, it suffices to require \textup{(B$_k$)} for those $\zeta$ for which, in addition,
\[
X_1\eqdef\frac{(1-d)+(1+d)r}{2(1-r)}\in3^{1-k}\mu_n(\F_q);
\]
whether this holds is independent of the choices of $d$ and $r$.  We call these two sufficient conditions the \emph{first form} and the \emph{refined form} of the criterion.
\end{proposition}

\begin{proof}
If $p\mid 2k-3$ there is no solution (\cref{thm:3zp-elliptic}~(i)).  Otherwise let $(a,b,c)$ be a normalized solution, so that $\rhob_{E,p}\isom\rhob_{W,p}$ with $E=E_{a,b}$ (\cref{thm:3zp-elliptic}~(iii)).  Here $n$ is even and $q\nmid6p$.  If $q\mid c$, then $E$ has multiplicative reduction at $q$ with $v_q(\Delta_{\min})=2p\,v_q(c)$, so $\rhob_{E,p}$ is unramified at $q$ and the trace of $\Frob_q$ is $\pm(q+1)\equiv\pm2\pmod p$; it equals $a_q(W)$ modulo $p$, against (A).  So $q\nmid c$, $E$ has good reduction at $q$, and $a_q(E)\equiv a_q(W)\pmod p$.  As $\F_q^\times$ is cyclic of order $np$, $(\F_q^\times)^p=\mu_n(\F_q)$; by \cref{lem:3zp-elementary}~(iii) the reductions $\bar S$ of $S=a+b$ and $\bar T$ of $T$ lie in $3^{k-1}\mu_n(\F_q)$ and in $\mu_n(\F_q)$.  Put $\zeta=\bar T/\bar S^2\in9^{1-k}\mu_n(\F_q)$ and $a'=a/\bar S$, $b'=b/\bar S$ in $\F_q$.  Then $a'+b'=1$, $3a'b'=1-3\zeta$, $(b'-a')^2=(12\zeta-1)/3$ and $b'^3-a'^3=(b'-a')(2+3\zeta)/3$, so the curve $E_{a',b'}$ is $E_\zeta$ with $d=b'-a'$; it is nonsingular, of discriminant $-2^43^3(3\zeta)^2$, and the other square root $-d$ gives $E_{b',a'}$, its twist by $-1$.  The reduction of $E$ modulo $q$ is the twist of $E_{a',b'}$ by $\bar S$, and a quadratic twist changes $a_q$ at most by a sign.  So $a_q(E_\zeta)^2\equiv a_q(W)^2\pmod p$, against (B$_k$).

Now let $q\equiv1\pmod3$, and let $\q$ be the prime of $\OO$ above $q$ at which $\omega\equiv r$.  By \cref{lem:3zp-elementary}~(iv), $a+br=(1-r)g^p$ in $\F_q$, where $g$ is the reduction of $\gamma$ modulo $\q$; and $g\ne0$ because $\Nm(\gamma)^p=T$ is prime to $q$.  So $(a+br)/(1-r)\in\mu_n(\F_q)$ and $X_1=(a'+b'r)/(1-r)=(a+br)/((1-r)\bar S)\in3^{1-k}\mu_n(\F_q)$, where $a'=(1-d)/2$ and $b'=(1+d)/2$.  Put $X_2=(a'+b'r^2)/(1-r^2)$.  Then $X_1X_2=\zeta$ (as $(1-r)(1-r^2)=3$); replacing $d$ by $-d$ exchanges $a'$ and $b'$ and replaces $X_1$ by $-X_2$ (because $b'+a'r=r(a'+b'r^2)$ and $r/(1-r)=-1/(1-r^2)$); and replacing $r$ by $r^2$ exchanges $X_1$ and $X_2$.  As $-1\in\mu_n(\F_q)$ and $\zeta\in9^{1-k}\mu_n(\F_q)$, the condition $X_1\in3^{1-k}\mu_n(\F_q)$ is independent of the choices.
\end{proof}

\begin{proof}[Proof of \cref{thm:3zp-unconditional}~(b) and~(c)]
(b) By the computation of the Supplement, item~S14 (summarized in \cref{app:computations}), for every prime $p$ with $7\le p<10^8$ and $p\ne13$ there is an even $n\le284$ such that $q=np+1$ is prime and (A) and (B$_1$) hold.  For $p=13$ no $n\le600$ has this property, but the refined form holds with $n=6$, $q=79$: $a_{79}(W)=-8$, so $a_{79}(W)^2-4=60\not\equiv0\pmod{13}$; $\mu_6(\F_{79})=\{1,23,24,55,56,78\}$; $d_2=(12\zeta-1)/3$ is a non-square for $\zeta=1,23,24$ and the square of $3$, $31$, $38$ for $\zeta=55,56,78$; with $r=23$ and $d=3,31,38$ one finds $X_1=59,45,2$, whose sixth powers are $46,22,64\ne1$.  So no $\zeta$ has to be tested, and there is no solution for $p=13$ (the Supplement, item~S15).

(c) By the computation of the Supplement, item~S16, for $3\le k\le7$ and every prime $7\le p\le10^6$ the first form of \cref{prop:3zp-aux} holds with some even $n\le2000$, except for $(k,p)=(3,7),(5,7),(7,11),(7,23),(6,7),(6,13)$.  For each $k$ the search covers the primes $7\le p\le10^6$ ($78\,495$ of them), except, for $k=5$ and $k=7$, the prime dividing $2k-3$.  In the first four cases $2k-3$ is $3$, $7$, $11$, $11$, which is not a nonzero square modulo $p$ ($3$ is not a square modulo $7$, $7\mid7$, $11\mid11$, and $11$ is not a square modulo $23$), and \cref{thm:3zp-unconditional}~(a) applies.  In the last two the refined form holds with $n=6$ and $q=43$, respectively $q=79$ (item~S16).
\end{proof}

\needspace{5\baselineskip}\subsection{The exponents 4 and 5}\label{sec:3zp-45}

\begin{lemma}\label{lem:3zp-descent}
Let $n\ge2$ and $k\ge1$ be integers, and let $x,y,z$ be integers with $\gcd(x,y)=1$, $z\ne0$ and $x^3+y^3=3^kz^n$.  Then there are integers $c\ne0$ and $b\ge1$ with $3\nmid b$ and $\gcd(b,c)=1$ such that
\[
x+y=3^{k-1}c^n,\qquad x^2-xy+y^2=3b^n,
\]
and $(X,Y)=(b/c^2,(x-y)/c^n)$ is a rational point of $Y^2=4X^n-3^{2k-3}$.  If $k=1$, then $3\mid c$ and $3\mid z$.
\end{lemma}

\begin{proof}
As in the proof of \cref{lem:3zp-elementary}~(i), (ii), whose arguments do not use that the exponent is prime: $3\mid x+y$, $3\nmid xy$, $v_3(x^2-xy+y^2)=1$, $T=(x^2-xy+y^2)/3$ is a positive integer prime to $3$ and to $x+y$, and $v_3(x+y)=k-1+n\,v_3(z)$.  So $A=(x+y)/3^{k-1}$ and $T$ are coprime integers with $AT=z^n$.  Hence $T=b^n$ with $b\ge1$, and $A=c^n$ with $c\in\Z$: for $n$ even $A=z^n/T>0$, and for $n$ odd the sign goes into $c$; and $c\ne0$ because $z\ne0$.  If $k=1$ then $v_3(c^n)=v_3(x+y)\ge1$, so $3\mid c$, and $3\mid z$ because $n\,v_3(z)=v_3(x+y)\ge1$.  Finally $4(x^2-xy+y^2)=(x+y)^2+3(x-y)^2$ gives $12b^n=3^{2k-2}c^{2n}+3(x-y)^2$, and we divide by $3c^{2n}$.  (For $n=p\ge5$ prime, $c$ and $b$ are the integers $c_1$ and $c_2$ of \cref{lem:3zp-elementary}~(iii); in the rest of this subsection, except in the case $k=0$ of the proof of \cref{cor:3zp-k5}, $b$ and $c$ have the meaning given here.)
\end{proof}

We shall move between the curves $Y^2=4X^n-3^j$ by the following maps, which send rational points to rational points and affine points to affine points: for $m\in\Z$, $(X,Y)\mapsto(X/3^{2m},Y/3^{nm})$ goes from $Y^2=4X^n-3^j$ to $Y^2=4X^n-3^{j-2nm}$; for $n=4$, $(X,Y)\mapsto(X/3^m,Y/3^{2m})$ goes to $Y^2=4X^4-3^{j-4m}$; and $(X,Y)\mapsto(4X,16Y)$ goes from $Y^2=4X^5-3^j$ to the curve
\[
\Gamma_j\colon\ y^2=x^5-2^8\cdot3^j .
\]
So for $n=5$ only $j=(2k-3)\bmod 10\in\{1,3,5,7,9\}$ matters, and for $n=4$ only $(2k-3)\bmod4$.

\subsubsection*{The exponent 4}

\begin{proof}[Proof of \cref{thm:3zp-45}~(a)]
If $z=0$ then $y=-x$ and $|x|=\gcd(x,y)=1$.  Let $z\ne0$ and $k$ odd.  Then $2k-3\equiv3\pmod 4$, and \cref{lem:3zp-descent} with the maps above gives an affine rational point of
\[
H\colon\ Y^2=4X^4-3^7 .
\]
At such a point $Y+2X^2\ne0$ (otherwise $Y^2-4X^4=0$), so we may put $u=(Y+2X^2)/9$ and $v=2X(Y+2X^2)/27$.  From $(Y-2X^2)(Y+2X^2)=-3^7$ we get $Y-2X^2=-3^5/u$, hence $4X^2=9u+3^5/u$, and $v^2=4X^2(Y+2X^2)^2/27^2=u^3+27u$.  So the elliptic curve
\[
E\colon\ v^2=u^3+27u
\]
has a rational point with $u\ne0$.  We show that $E(\Q)=\{O,(0,0)\}$, which is a contradiction.

\emph{Torsion.}  As $27$ is not divisible by a fourth power, is not $4$, and $-27$ is not a square, $E(\Q)_{\mathrm{tors}}=\{O,(0,0)\}$ \cite[Proposition~X.6.1(a)]{SilvermanAEC}.

\emph{Rank.}  We use the descent by the $2$-isogeny $\phi\colon E\to\hat E$, $\hat E\colon y^2=x^3-108x$ \cite[X.4.9]{SilvermanAEC}.  With the maps $\alpha\colon E(\Q)\to\Q^\times/\Q^{\times2}$ and $\alpha'\colon \hat E(\Q)\to\Q^\times/\Q^{\times2}$ defined there, $\operatorname{rank}E(\Q)=\log_2\bigl(|\alpha(E(\Q))|\cdot|\alpha'(\hat E(\Q))|/4\bigr)$ \cite[Chapter~III, \S6]{SilvermanTate}.  The image of $\alpha$ lies in $\{\pm1,\pm3\}$ and contains $1$ and $\alpha(0,0)=27\equiv3$; a class $d$ lies in it only if $N^2=dM^4+(27/d)e^4$ has a rational solution with $(M,e)\ne(0,0)$, and for $d=-1,-3$ the right side is negative.  So $|\alpha(E(\Q))|=2$.  The image of $\alpha'$ lies in $\{\pm1,\pm2,\pm3,\pm6\}$ and contains $1$ and $\alpha'(0,0)=-108\equiv-3$; a class $d$ lies in it only if $N^2=dM^4-(108/d)e^4$ has a solution in every completion of $\Q$ with $(M,e)\ne(0,0)$, and we may take $(M,e)$ primitive.  For $d=-1$ and $d=2$ there is no solution in $\Q_3$: if $3\nmid M$ the right side is $\equiv d\equiv2\pmod 3$; if $3\mid M$ then $3\nmid e$ and the right side has $3$-adic valuation $3$.  For $d=-2$ there is no solution in $\Q_2$: the right side is $2(27e^4-M^4)$; if exactly one of $M,e$ is even it has $2$-adic valuation $1$, and if both are odd, $27e^4-M^4\equiv10\pmod{16}$ and the right side is $4w$ with $w\equiv5\pmod 8$.  As the image is a group containing $-3$, it contains neither $-1$ nor $3$, neither $2$ nor $-6$, and neither $-2$ nor $6$; so $|\alpha'(\hat E(\Q))|=2$, and $\operatorname{rank}E(\Q)=0$.  Item~S18 of the Supplement checks these local conditions by exhaustion.
\end{proof}

The map $(X,Y)\mapsto(X/3,Y/9)$ is an isomorphism from $H$ to the curve $C_{4,1}\colon Y^2=4X^4-27$ of \cite[\S\S2--3]{Bruin00}, one of the three curves of genus one to which Bruin's descent reduces $x^3+y^3=z^4$; Bruin notes that the other two, $C_{4,-1}$ and $C_{4,0}$, have rank one, and treats that equation through curves of higher genus.  The proof above shows that $C_{4,1}$ has no affine rational point.

\subsubsection*{The exponent 5: a 2-descent}
Let $j\in\{1,3,5,7,9\}$, $f(x)=x^5-A$ with $A=2^8\cdot3^j$, $J_j$ the Jacobian of $\Gamma_j$ (which has one point $\infty$ at infinity), $L=\Q[T]/(f(T))$ and $\theta$ the class of $T$.  We use the $2$-descent on Jacobians of curves $y^2=f(x)$ with $f$ of odd degree \cite{Schaefer95,Stoll01} (see also \cite[Chapter~6]{CasselsFlynn96}).  For a field $F\supseteq\Q$, the map that sends the class of $P_1+\dots+P_r-r\infty$ (the $P_i$ affine with $y(P_i)\ne0$) to $\prod_i(x(P_i)-\theta)$ induces an injective homomorphism $J_j(F)/2J_j(F)\to(L\otimes F)^\times/(L\otimes F)^{\times2}$, with image in the kernel of the norm to $F^\times/F^{\times2}$.  For a place $v$ of $\Q$ let $\mathcal I_v$ be the image for $F=\Q_v$.  Then $\dim_{\F_2}\mathcal I_v=\dim J_j(\Q_v)[2]$ for $v$ odd, $\dim \mathcal I_2=\dim J_j(\Q_2)[2]+2$ and $\dim \mathcal I_\infty=\dim J_j(\R)[2]-2$, where $\dim J_j(\Q_v)[2]$ is the number of irreducible factors of $f$ over $\Q_v$ minus one.  At an odd prime of good reduction $\mathcal I_v$ is the unramified subgroup.  The Selmer group
\[
\mathrm{Sel}^2(J_j/\Q)=\{\delta\in L^\times/L^{\times2}:\ \Nm(\delta)\in\Q^{\times2},\ \delta\in \mathcal I_v\text{ in }(L\otimes\Q_v)^\times/(L\otimes\Q_v)^{\times2}\text{ for all }v\}
\]
contains the image of $J_j(\Q)/2J_j(\Q)$.  The torsion subgroup $J_j(\Q)_{\mathrm{tors}}$ injects into $J_j(\F_\ell)$ for every odd prime $\ell$ of good reduction, that is $\ell\nmid30$ \cite[Appendix]{Katz81}.

\begin{proposition}\label{prop:3zp-gamma93}
For $j=9$ and $j=3$, $\mathrm{Sel}^2(J_j/\Q)=0$ and $J_j(\Q)=0$.  Hence $\Gamma_9(\Q)=\Gamma_3(\Q)=\{\infty\}$.
\end{proposition}

\begin{proof}
\emph{$j=9$.}  Here $L=\Q(\eta)$ with $\eta^5=12$ and $\theta=3\eta^4$; its discriminant is $2^4\cdot3^4\cdot5^5$, and $2$, $3$, $5$ are totally ramified in $L$.  The polynomial $f$ is irreducible over $\Q_2$ and $\Q_3$ (its Newton polygons have one slope, $8/5$ and $9/5$) and over $\Q_5$ ($A\equiv23\pmod{25}$ is not a fifth power in $\Q_5$, since the fifth powers of $5$-adic units are $\equiv\pm1,\pm7\pmod{25}$), and it has one real root.  Hence $\mathcal I_3=\mathcal I_5=\mathcal I_\infty=0$ and $\dim \mathcal I_2=2$: an element of the Selmer group is a square at the primes above $3$ and $5$ and positive at the real place of $L$, and it has even valuation at every prime of $L$ not above $2$.  The class group of $L$ is trivial: the Minkowski bound is below $125.3$, and each of the $29$ prime ideals of norm at most $125$ is principal, with an explicit generator.  The units $\varepsilon_1=\frac12\eta^4-\frac52\eta^3+3\eta^2-5\eta-1$ and $\varepsilon_2=-\frac12\eta^4+2\eta^3-4\eta^2+4\eta-1$ have norm $-1$, and no product of a nonempty subset of $\{-1,\varepsilon_1,\varepsilon_2\}$ is a square in $L$; since a subgroup $V\ni-1$ of finite index in $\OO_L^\times$ has odd index if and only if $V\cap\OO_L^{\times2}=V^2$, the elements $-1,\varepsilon_1,\varepsilon_2$ span $\OO_L^\times/\OO_L^{\times2}$.  Finally $2\OO_L=\mathfrak p_2^5$ with $\mathfrak p_2=(\pi_2)$, $\pi_2=\frac12\eta^4+\frac12\eta^3+\eta^2+2\eta+2$.  So the classes with even valuation away from $2$ form the $\F_2$-space with basis $-1,\varepsilon_1,\varepsilon_2,\pi_2$.  Of its sixteen elements, exactly $1$, $-\varepsilon_1$, $-\varepsilon_2$, $\varepsilon_1\varepsilon_2$ have square norm, are positive at the real place and are squares at the primes above $3$ and $5$.  The group $\mathcal I_2$ is spanned by the images of the points of $\Gamma_9(\Q_2)$ with $x=-199$ and $x=-196$, and it contains none of $-\varepsilon_1,-\varepsilon_2,\varepsilon_1\varepsilon_2$.  So $\mathrm{Sel}^2(J_9/\Q)=0$ and $J_9(\Q)$ is finite of odd order.  As $\#J_9(\F_7)=50$ and $\#J_9(\F_{41})=2131$ are coprime, $J_9(\Q)=0$.

\emph{$j=3$.}  Here $L=\Q(\xi)$ with $\xi^5=6$ and $\theta=2\xi^3$, again of discriminant $2^4\cdot3^4\cdot5^5$; $f$ is irreducible over $\Q_2$, $\Q_3$ (slopes $8/5$, $3/5$) and $\Q_5$ ($A\equiv12\pmod{25}$), with one real root.  The same computation applies: the class group is trivial (each of the $34$ prime ideals of norm at most $125$ is principal, with an explicit generator), $-1$ and two units of norm $1$ span $\OO_L^\times/\OO_L^{\times2}$, $2\OO_L=(\pi_2)^5$ with $\pi_2=-2+\xi-\xi^2$, four of the sixteen classes pass the conditions at the norm, the real place, $3$ and $5$, and only the trivial one lies in $\mathcal I_2$, which is spanned by the images of the points of $\Gamma_3(\Q_2)$ with $x=-199$ and $x=-196$.  So $\mathrm{Sel}^2(J_3/\Q)=0$; and $\#J_3(\F_7)=50$, $\#J_3(\F_{11})=41$ give $J_3(\Q)=0$.

In both cases $P\mapsto[P-\infty]$ embeds $\Gamma_j(\Q)$ in $J_j(\Q)=0$.  The computations in the fields $L$ and in the groups $J_j(\F_\ell)$ are items~S19 and~S20 of the Supplement.
\end{proof}

\begin{proof}[Proof of \cref{thm:3zp-45}~(b)]
If $z=0$ then $(x,y,z)=\pm(1,-1,0)$.  Let $z\ne0$ and $k\equiv1$ or $3\pmod5$.  Then $(2k-3)\bmod10$ is $9$ or $3$, and \cref{lem:3zp-descent} with the maps above gives an affine rational point of $\Gamma_9$ or $\Gamma_3$, which \cref{prop:3zp-gamma93} excludes.
\end{proof}

The curves $\Gamma_7$, $\Gamma_5$ and $\Gamma_3$ are the curves $C_1$, $C_2$ and $C_3$ of \cite[\S4]{Bruin00}, which arise there from $x^3+y^3=z^5$.  Bruin shows that $C_3$ has only its point at infinity, and the proof above for $\Gamma_3$ is independent of his.  The curves $\Gamma_9$ and $\Gamma_1$ do not occur in \cite{Bruin00}.

\subsubsection*{The exponent 5 with the coefficient 9}
For $k\equiv2\pmod 5$ the curve is $\Gamma_1\colon y^2=x^5-768$, which has the rational points $(4,\pm16)$, coming from $2^3+1^3=9\cdot1^5$.  Write $J=J_1$, $D=[(4,16)-\infty]\in J(\Q)$, and let $\iota$ be the hyperelliptic involution.

\begin{proposition}\label{prop:3zp-gamma1}
$\Gamma_1(\Q)=\{\infty,(4,16),(4,-16)\}$.
\end{proposition}

\begin{proof}
\emph{Step 1: $J(\Q)$ is infinite cyclic.}  Here $L=\Q(768^{1/5})=\Q(18^{1/5})$, of discriminant $2^4\cdot3^4\cdot5^3$ and signature $(1,2)$; its class group is trivial (Minkowski bound below $25.1$; every prime ideal of norm at most $25$ has an explicit generator).  Over $\Q_2$ and $\Q_3$, $f=x^5-768$ is irreducible.  Over $\Q_5$ it has a root ($768\equiv3^5\pmod{25}$) and an irreducible factor of degree $4$, and it has one real root.  So $\mathcal I_3=\mathcal I_\infty=0$, $\dim \mathcal I_2=2$ and $\dim \mathcal I_5=1$, and the Selmer group lies in the group of classes with even valuation at every prime not above $2$, $3$ or $5$, of dimension $7$ over $\F_2$ (generated by $-1$, two units and generators of the primes above $2$, $3$ and of the two primes above $5$).  The group $\mathcal I_2$ is spanned by the images of the points of $\Gamma_1(\Q_2)$ with $x=-300/7$ and $x=-299/5$, and $\mathcal I_5$ by the image of the point of $\Gamma_1(\Q_5)$ with $x=-299/2$.  These local conditions leave a Selmer group of dimension $1$, whose nonzero element is the image of the point $D'$ of Step~2.  As $f$ is irreducible over $\Q$, $J(\Q)[2]=0$, so $J(\Q)$ has rank at most $1$.  The orders $\#J(\F_\ell)$, $7\le\ell\le71$, have greatest common divisor $1$, so $J(\Q)_{\mathrm{tors}}=0$; as $D\ne0$, $J(\Q)=\Z G$ for a generator $G$.

\emph{Step 2: a half of $D$.}  Let $Q_{1,2}=(\pm4i,16\pm32i)$ and $D'=[Q_1+Q_2-2\infty]\in J(\Q)$, the class of the Mumford pair $(x^2+16,\,8x+16)$; it is rational because $f-(8x+16)^2=(x^2+16)(x^3-16x-64)$.  With $q=-2x^2+8x-16$ one has $f-q^2=(x-4)(x^2+16)^2$, and $q(\pm4i)=16\pm32i\ne0$, so the function $y-q(x)$ has divisor $2Q_1+2Q_2+(4,-16)-5\infty$.  Hence $2D'=-[(4,-16)-\infty]=D$.  Write $D'=mG$.  The image of $D'$ under the descent map is the class of $\theta^2+16$, which is not a square in $L$: at the prime of degree one above $17$ at which $\theta\equiv12$, it reduces to $7$, a non-square modulo $17$.  So $D'\notin2J(\Q)$ and $m$ is odd.  Further $\#J(\F_7)=50$, and the reduction $\bar D'$ has order $25$, so the $5$-primary part of $J(\F_7)$ is cyclic, generated by $\bar D'$, and $\bar D'\notin5J(\F_7)$; hence $5\nmid m$.

\emph{Step 3: sieving.}  The image of $J(\Q)$ in $J(\F_7)$ is $\langle\bar G\rangle=\langle\bar D'\rangle$, of order $25$, as $\gcd(m,50)=1$.  The points of $\Gamma_1(\F_7)$ are $\infty$, $(0,\pm3)$, $(3,0)$, $(4,\pm2)$, $(6,\pm1)$.  The classes $[\bar R-\infty]$ for $\bar R=(3,0),(6,\pm1)$ are not in $\langle\bar D'\rangle$, so no rational point reduces to these.  For the others $[\bar R-\infty]=t\bar D'$ with $t\equiv0$ ($\infty$), $2$ ($(4,2)$), $23$ ($(4,-2)$), $15$ ($(0,3)$), $10$ ($(0,-3)$) modulo $25$.  For $R\in\Gamma_1(\Q)$ write $[R-\infty]=nG$ and $\tau=n/m\in\Z_5$.  For every prime $\ell\nmid30$, the projection $\pi_\ell$ of $J(\F_\ell)$ onto its $5$-primary part satisfies $\pi_\ell([\bar R-\infty])=\tau\,\pi_\ell(\bar D')$, and at $\ell=7$, $\tau\equiv t\pmod{25}$.  At $\ell=149$, $\#J(\F_{149})=22\,500=2^2\cdot3^2\cdot5^4$, $\pi_{149}(\bar D')$ has order $25$, and the values of $\tau$ modulo $25$ realized by the points of $\Gamma_1(\F_{149})$ are $0,2,5,9,16,20,23$.  So $t\not\equiv10,15$, and every rational point reduces modulo $7$ to $\infty$ or $(4,\pm2)$.  The computations of Steps~1--3 are item~S21 of the Supplement.

\emph{Step 4: Chabauty's method at $7$.}  Let $\omega_i=x^i\,dx/(2y)$ ($i=0,1$), a basis of the regular differentials, and $\log\colon J(\Q_7)\to\Q_7^2$ the logarithm with respect to it, a homomorphism with $\log([P-\infty])=\bigl(\int_\infty^P\omega_0,\int_\infty^P\omega_1\bigr)$ (Coleman integrals); on a residue disc the integrals are given by termwise integration of power series \cite{Coleman85,McCallumPoonen12}.  Put $(L_0,L_1)=\log(D)$.  We computed it, without general Coleman integration, as $\log(25D)/25$: the multiple $25D$, computed over $\Q$ by Cantor's algorithm, is $[P_1+P_2-2\infty]$ with $x(P_1),x(P_2)\in\Z_7$, both $\equiv6\pmod 7$, and $P_2$ in the residue disc of $\iota P_1$; as $\iota^*\omega_i=-\omega_i$ and $\iota(\infty)=\infty$, $\log(25D)=\int_{\iota P_2}^{P_1}(\omega_0,\omega_1)$ is an integral inside one residue disc, where $x^i/(2y)$ is a power series in $x-x(P_2)$ with coefficients in $\Z_7$.  Working modulo $7^{40}$ with $80$ terms (the terms left out have valuation at least $79$), this gives
\[
L_0=2\cdot7+7^2+6\cdot7^3+O(7^4),\qquad L_1=5\cdot7+5\cdot7^2+5\cdot7^3+O(7^4)
\]
(the Supplement, item~S22; \cref{app:computations} lists the checks).  Since $J(\Q)=\Z G$ and $D=2mG\ne0$, the differential $\eta=L_1\omega_0-L_0\omega_1$ satisfies $\int_\infty^R\eta=0$ for every $R\in\Gamma_1(\Q)$.  Divided by $7$, $\eta/7=\alpha\omega_0+\beta\omega_1$ with $\alpha,\beta\in\Z_7$ and $\alpha\equiv\beta\equiv5\pmod 7$.

On the disc of $\infty$ take the parameter $t=x^2/y$; then $1/x=t^2(1+t^{10}g(t))$ with $g\in\Z[[t]]$, and $\omega_0=-t^2(1+O(t^{10}))\,dt$, $\omega_1=-(1+O(t^{10}))\,dt$ with coefficients in $\Z[\frac12]$.  So $F(t)=\int_\infty^{P(t)}\eta/7=\sum_{i\ge1}\lambda_it^i$ with $\lambda_1=-\beta\not\equiv0\pmod7$ and $i\lambda_i\in\Z_7$.  On the discs of $(4,\pm16)$ take $s=x-4$: then $y=\pm16\bigl(1+(f(4+s)-256)/256\bigr)^{1/2}$ has coefficients in $\Z_7$, and $F(s)=\int_{(4,\pm16)}^{P(s)}\eta/7=\sum_{i\ge1}\lambda_is^i$ with $\lambda_1=(\alpha+4\beta)/(\pm32)\not\equiv0\pmod 7$ and $i\lambda_i\in\Z_7$ (note that $\int_\infty^{(4,\pm16)}\eta=0$).  On each disc write the parameter as $7r$ with $r\in\Z_7$: the coefficient of $r$ is $7\lambda_1$, of valuation $1$, and that of $r^i$ has valuation at least $i-v_7(i)\ge2$ for $i\ge2$.  By Strassmann's theorem $F$ has at most one zero on each disc, and the known point is one.  With Step~3, $\Gamma_1(\Q)=\{\infty,(4,\pm16)\}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:3zp-45}~(c)]
Let $(x,y,z)$ be a solution of $x^3+y^3=3^kz^5$ with $k\equiv2\pmod5$.  If $k=2$, \cref{lem:3zp-descent} gives the point $(X,Y)=(b/c^2,(x-y)/c^5)$ of $Y^2=4X^5-3$, and $(4X,16Y)\in\Gamma_1(\Q)$ is affine, so $X=1$ by \cref{prop:3zp-gamma1}.  Then $b=c^2$, and $\gcd(b,c)=1$ gives $c=\pm1$, $b=1$: $x+y=\pm3$ and $x^2-xy+y^2=3$, so $(x-y)^2=1$, and $(x,y,z)$ is one of the four solutions listed ($z=c$).  If $k=5m+2$ with $m\ge1$, the point $(X/3^{2m},Y/3^{5m})$ of $Y^2=4X^5-3$ gives in the same way $X=3^{2m}$, that is $b=3^{2m}c^2$, against $3\nmid b$.
\end{proof}

\subsubsection*{The exponent 5 with \texorpdfstring{$k\equiv0$ or $4\pmod 5$}{k = 0 or 4 mod 5}}
For $k\equiv4\pmod 5$ the curve is $\Gamma_5\colon y^2=x^5-62\,208$, and for $k\equiv0\pmod 5$, $k\ge5$, it is $\Gamma_7\colon y^2=x^5-559\,872$.  The curve $\Gamma_5$ has the rational points $(12,\pm432)$, since $12^5-62\,208=186\,624=432^2$.\footnote{In the version of \cite{Bruin00} posted by its author, the $X$-coordinate $12$ found in Lemma~10 is set aside in the sentence that follows, and Lemma~8 states $C_2(\Q)=\{\infty\}$; Theorem~2 there is not affected, since these two points give only solutions with $xy=0$, as in the proof of \cref{cor:3zp-k5} below.}  We use the notation of the $2$-descent above, with $j=5$ and $j=7$; in both cases $f$ is irreducible over $\Q$, so $J_j(\Q)[2]=0$.

\begin{proposition}\label{prop:3zp-gamma5}
$\Gamma_5(\Q)=\{\infty,(12,432),(12,-432)\}$.
\end{proposition}

\begin{proof}
Write $J=J_5$ and $D=[(12,432)-\infty]\in J(\Q)$.

\emph{Step 1: $J(\Q)$ is infinite cyclic.}  Here $L=\Q(2^{1/5})$, with $\theta=6\cdot2^{3/5}$, of discriminant $2^4\cdot5^5$ and signature $(1,2)$; its class group is trivial (Minkowski bound below $14$; each of the five prime ideals of norm at most $13$ has an explicit generator), and $-1$ and two units of norm $1$ span $\OO_L^\times/\OO_L^{\times2}$.  The polynomial $f=x^5-62\,208$ is irreducible over $\Q_2$ (its Newton polygon has the one slope $8/5$) and over $\Q_5$ ($62\,208\equiv8\pmod{25}$ is not a fifth power in $\Q_5$); over $\Q_3$ it is the product of a linear factor and an irreducible quartic factor, as $62\,208=2^8\cdot3^5$ is a fifth power in $\Q_3$; and it has one real root.  So $\mathcal I_5=\mathcal I_\infty=0$, $\dim \mathcal I_3=1$ and $\dim \mathcal I_2=2$; $\mathcal I_3$ is spanned by the image of the point of $\Gamma_5(\Q_3)$ with $x=-300/11$, and $\mathcal I_2$ by the images of the points of $\Gamma_5(\Q_2)$ with $x=-300/7$ and $x=-299/5$.  The local conditions leave a Selmer group of dimension $1$, so $J(\Q)$ has rank at most $1$.  As $\#J(\F_7)=50$ and $\#J(\F_{11})=101$ are coprime, $J(\Q)_{\mathrm{tors}}=0$; as $D\ne0$, $J(\Q)=\Z G$ for a generator $G$.  Write $D=mG$.  The reduction $\bar D$ has order $50=\#J(\F_7)$, so it generates $J(\F_7)$, and therefore $\gcd(m,50)=1$.

\emph{Step 2: sieving.}  For $R\in\Gamma_5(\Q)$ write $[R-\infty]=nG$ and $\tau=n/m$, an element of $\Z_2$ and of $\Z_5$.  For every prime $\ell\nmid30$, the projection $\pi_\ell$ of $J(\F_\ell)$ onto its $\{2,5\}$-primary part satisfies $\pi_\ell([\bar R-\infty])=\tau\,\pi_\ell(\bar D)$, because $m[R-\infty]=nD$ and $m$ is invertible on that part.  So $\tau$ modulo the order of $\pi_\ell(\bar D)$ is among the residues realized by the points of $\Gamma_5(\F_\ell)$.  Combining these conditions for the primes $7\le\ell\le199$ modulo $2000=2^4\cdot5^3$, a common multiple of the orders of $\pi_\ell(\bar D)$ for these primes, leaves only $\tau\equiv0,\pm1\pmod{50}$ (the primes $7$, $19$, $59$, $79$ and $199$ suffice; with $\ell\le149$ only, $\tau\equiv\pm10$ would also remain).  At these five primes the order of $\pi_\ell(\bar D)$ and the residues of $\tau$ modulo it that the points of $\Gamma_5(\F_\ell)$ realize are:
\begin{center}\small
\begin{tabular}{@{}rrl@{}}
\toprule
$\ell$ & order of $\pi_\ell(\bar D)$ & residues of $\tau$ realized by $\Gamma_5(\F_\ell)$\\
\midrule
$7$ & $50$ & $0, 1, 10, 22, 25, 28, 40, 49$\\
$19$ & $20$ & $0, 1, 10, 19$\\
$59$ & $4$ & $0, 1, 3$\\
$79$ & $80$ & $0, 1, 79$\\
$199$ & $100$ & $0, 1, 99$\\
\bottomrule
\end{tabular}
\end{center}
  At $\ell=7$, where $\bar D$ generates $J(\F_7)$, this gives $[\bar R-\infty]\in\{0,\pm\bar D\}$, so $\bar R$ is $\infty$ or $(5,\pm5)$, the reductions of $(12,\pm432)$.  The computations of Steps~1 and~2 are item~S23 of the Supplement.

\emph{Step 3: Chabauty's method at $7$.}  With $\omega_0,\omega_1$ and $\log$ as in Step~4 of the proof of \cref{prop:3zp-gamma1}, put $(L_0,L_1)=\log(D)$.  We computed it as $\log(50D)/50$.  The multiple $50D$, computed over $\Q$ by Cantor's algorithm, is $[P_1+P_2-2\infty]$ with $x(P_1),x(P_2)$ the roots of a polynomial $u$ with $7$-integral coefficients and $u\equiv(x-4)^2\pmod 7$.  As $f(4)\equiv3$ is not a square modulo $7$, $P_1$ and $P_2$ are conjugate over the unramified quadratic extension of $\Q_7$, and $P_1$ and $\iota P_2$ lie in one residue disc; so $\log(50D)=\int_{\iota P_2}^{P_1}(\omega_0,\omega_1)$ is an integral inside one residue disc, computed as in Step~4 of the proof of \cref{prop:3zp-gamma1} (modulo $7^{40}$, with $120$ terms).  This gives
\[
L_0=3\cdot7+5\cdot7^2+2\cdot7^3+O(7^4),\qquad L_1=5\cdot7+6\cdot7^2+3\cdot7^3+O(7^4)
\]
(the Supplement, item~S24).  So $\eta=L_1\omega_0-L_0\omega_1$ satisfies $\int_\infty^R\eta=0$ for every $R\in\Gamma_5(\Q)$, and $\eta/7=\alpha\omega_0+\beta\omega_1$ with $\alpha,\beta\in\Z_7$, $\alpha\equiv5$ and $\beta\equiv4\pmod 7$.  On the disc of $\infty$, with the parameter $t=x^2/y$ as in the proof of \cref{prop:3zp-gamma1}, the linear coefficient of $\int_\infty\eta/7$ is $-\beta\not\equiv0\pmod 7$.  On the discs of $(12,\pm432)$ take $s=x-12$: then $y=\pm432\bigl(1+(f(12+s)-432^2)/432^2\bigr)^{1/2}$ has coefficients in $\Z_7$, and the linear coefficient of $\int_{(12,\pm432)}\eta/7$ is $(\alpha+12\beta)/(\pm864)\equiv\pm6\not\equiv0\pmod 7$.  The Strassmann argument of Step~4 of the proof of \cref{prop:3zp-gamma1} shows that each of these three discs contains at most one rational point, and with Step~2, $\Gamma_5(\Q)=\{\infty,(12,\pm432)\}$.
\end{proof}

\begin{proposition}\label{prop:3zp-gamma7}
$\Gamma_7(\Q)=\{\infty\}$.
\end{proposition}

\begin{proof}
Write $J=J_7$.  The Mumford pair $(x^2+432,\,72x+1296)$ defines a point $G_1\in J(\Q)$ \cite[\S4]{Bruin00}, since $f-(72x+1296)^2=(x^2+432)(x^3-432x-5184)$.

\emph{Step 1.}  Here $L=\Q(72^{1/5})$, with $\theta=6\cdot72^{1/5}$, of discriminant $2^4\cdot3^4\cdot5^5$ and signature $(1,2)$; its class group is trivial (each of the $34$ prime ideals of norm at most $125$ has an explicit generator), and $-1$ and two units span $\OO_L^\times/\OO_L^{\times2}$.  The polynomial $f=x^5-559\,872$ is irreducible over $\Q_2$, $\Q_3$ (slopes $8/5$, $7/5$) and $\Q_5$ ($559\,872\equiv22\pmod{25}$), with one real root, so $\mathcal I_3=\mathcal I_5=\mathcal I_\infty=0$ and $\dim \mathcal I_2=2$, spanned by the images of the points of $\Gamma_7(\Q_2)$ with $x=-199$ and $x=-196$.  Of the four classes with even valuation away from $2$ that have square norm, are positive at the real place and are squares at the primes above $3$ and $5$, two lie in $\mathcal I_2$: the Selmer group has dimension $1$.  As $\#J(\F_7)=50$ and $\#J(\F_{11})=131$ are coprime, $J(\Q)_{\mathrm{tors}}=0$; as $G_1\ne0$, $J(\Q)=\Z G$ and $G_1=mG$.  The reduction $\bar G_1$ has order $50=\#J(\F_7)$, so $\gcd(m,50)=1$.

\emph{Step 2.}  The sieve of Step~2 of the proof of \cref{prop:3zp-gamma5}, with $G_1$ in place of $D$ and the primes $7\le\ell\le149$ (of which $7$, $19$, $43$ and $149$ suffice), leaves only $\tau\equiv0\pmod{50}$.  At these four primes the order of $\pi_\ell(\bar G_1)$ and the residues of $\tau$ that the points of $\Gamma_7(\F_\ell)$ realize are:
\begin{center}\small
\begin{tabular}{@{}rrl@{}}
\toprule
$\ell$ & order of $\pi_\ell(\bar G_1)$ & residues of $\tau$ realized by $\Gamma_7(\F_\ell)$\\
\midrule
$7$ & $50$ & $0, 17, 20, 24, 25, 26, 30, 33$\\
$19$ & $20$ & $0, 4, 16$\\
$43$ & $10$ & $0, 1, 2, 3, 5, 7, 8, 9$\\
$149$ & $50$ & $0, 17, 33$\\
\bottomrule
\end{tabular}
\end{center}
As $\bar G_1$ generates $J(\F_7)$, every $R\in\Gamma_7(\Q)$ reduces modulo $7$ to $\infty$.  The computations of Steps~1 and~2 are also in item~S23 of the Supplement.

\emph{Step 3.}  Put $(L_0,L_1)=\log(G_1)=\log(50G_1)/50$.  Here $50G_1=[P_1+P_2-2\infty]$ with $u\equiv(x-3)^2\pmod 7$, and $f(3)\equiv0\pmod 7$, so $P_1$ and $P_2$ lie in the residue disc of the point $(e,0)$ with $e\in\Z_7$, $e\equiv3\pmod 7$, a Weierstrass point.  On that disc $y$ is a parameter and $x$ a power series in $y^2$, and $\int_\infty^{(e,0)}\omega_i=0$ because $[(e,0)-\infty]$ has order $2$; so $\log(50G_1)=\int_{(e,0)}^{P_1}(\omega_0,\omega_1)+\int_{(e,0)}^{P_2}(\omega_0,\omega_1)$ is computed by termwise integration in $y$.  This gives
\[
L_0=4\cdot7+3\cdot7^2+O(7^4),\qquad L_1=5\cdot7+5\cdot7^2+5\cdot7^3+O(7^4)
\]
(the Supplement, item~S24).  Then $\eta/7=\alpha\omega_0+\beta\omega_1$ with $\beta=-L_0/7\equiv3\not\equiv0\pmod 7$, so, as in Step~3 of the proof of \cref{prop:3zp-gamma5}, the disc of $\infty$ contains no rational point other than $\infty$.
\end{proof}

\begin{corollary}\label{cor:3zp-k5}
Let $k\ge0$ be an integer with $k\not\equiv2\pmod 5$, and let $x,y,z$ be integers with $\gcd(x,y)=1$, $z\ne0$ and $x^3+y^3=3^kz^5$.  Then $k=0$ and $xy=0$.
\end{corollary}

\begin{proof}
For $k\equiv1,3\pmod 5$ this is \cref{thm:3zp-45}~(b).  Let $k=5m+4$ with $m\ge0$.  Then $2k-3=10m+5$, and \cref{lem:3zp-descent} with the maps above gives the affine point $\bigl(4b/(3^{2m}c^2),\,16(x-y)/(3^{5m}c^5)\bigr)$ of $\Gamma_5$.  By \cref{prop:3zp-gamma5}, $4b/(3^{2m}c^2)=12$, that is $b=3^{2m+1}c^2$, against $3\nmid b$.  Let $k=5m$ with $m\ge1$.  Then $2k-3=10(m-1)+7$, and \cref{lem:3zp-descent} gives an affine rational point of $\Gamma_7$, which \cref{prop:3zp-gamma7} excludes.

Let $k=0$.  As $x^3+y^3\equiv x+y\pmod 3$, $3\mid z$ if and only if $3\mid x+y$.  If $3\mid z$, then $(x,y,z/3)$ is a solution for $k=5$, which we have excluded.  If $3\nmid z$, then $x+y$ and $x^2-xy+y^2$ are coprime (a common prime factor divides $3xy$, hence is $3$, but $3\nmid x+y$), so $x+y=c^5$ and $x^2-xy+y^2=b^5$ with $c\ne0$, $b\ge1$ and $\gcd(b,c)=1$.  From $4b^5=c^{10}+3(x-y)^2$ we get the affine point $\bigl(12b/c^2,\,432(x-y)/c^5\bigr)$ of $\Gamma_5$, so $b=c^2$ by \cref{prop:3zp-gamma5}, and $\gcd(b,c)=1$ gives $c=\pm1$, $b=1$.  Then $x+y=\pm1$ and $(x+y)^2-3xy=x^2-xy+y^2=1$, so $xy=0$.
\end{proof}

With \cref{thm:3zp-45}~(c), \cref{cor:3zp-k5} determines all the solutions of $x^3+y^3=3^kz^5$ with $\gcd(x,y)=1$ for every $k\ge0$: those with $z=0$, those with $xy=0$ (for $k=0$ only), and the four solutions of \cref{thm:3zp-45}~(c) (for $k=2$ only).  For $k=0$ the corollary is Bruin's theorem \cite[Theorem~2]{Bruin00}.

\subsection{The Frey representation for \texorpdfstring{$3^kc^p$}{3^k c^p}, and \texorpdfstring{$p$}{p} split or inert}\label{sec:3zp-frey}
If $p\equiv2\pmod 3$ we write $v=p\OO$ for the prime of $K$ above $p$; then $K_v=\Q_{p^2}$ is the unramified quadratic extension of $\Q_p$, and it has two embeddings in $\overline\Q_p$, which restrict to the two embeddings of $K$.  We need \cref{prop:crys} at this prime.

\begin{lemma}\label{lem:3zp-crys}
\Cref{prop:crys} holds for every prime $p\ge5$ and every prime $v$ of $K$ above $p$, split or inert, with ``Hodge--Tate weights $\{0,1,2\}$'' at each of the embeddings of $K_v$ in $\overline\Q_p$.
\end{lemma}

\begin{proof}
The proof of \cref{prop:crys}, with \cref{lem:dst-descent,lem:ss-model,lem:hk-model}, is written for every prime $p\ge5$ and every prime $v$ of $K$ above $p$: the only properties of $p$ it uses are that $p\ne3$ (\cref{prop:compactification} is over $\OO[1/3]$, and the Fermat surface of degree $9$ is smooth in residue characteristic $p$) and that $K_v$ and $K_v(\zeta_9)$ are unramified over $\Q_p$.  All of this holds for $v$ inert.  For the weights, let $\tau$ be an embedding of $F=K_v(\zeta_9)$ in $\overline\Q_p$.  By the comparison theorem, compatible with the action of $H$, the $\tau$-part of $D_{\mathrm{dR}}$ of the $\chi^m$-part of $H^2$ is the $\chi'$-part of $H^2_{\mathrm{dR}}(\tilde X_{s_0}/F)\otimes_{F,\tau}\overline\Q_p$, where $\chi'=\tau^{-1}\circ\chi^m$ is one of the characters $\chi^{m'}$, $m'\in(\Z/9)^\times$ (it is fixed by $G_K$ and has order $9$ on each factor, \cref{lem:characters}).  By \cref{lem:hodge}, which holds for every $m'\in(\Z/9)^\times$ and every complex embedding, each of these parts has Hodge numbers $(1,1,1)$.  So the Hodge--Tate weights are $\{0,1,2\}$ at every embedding of $K_v$.
\end{proof}

Let $p\ge17$ be a prime, $k\ge1$, and $(a,b,c)$ a solution of $x^3+y^3=3^kz^p$ with
\[
\nu=k+p\,v_3(c)\ge8,\quad\text{that is, } 3\mid c\ \text{ or }\ k\ge8.
\]
(For $k=1$ this holds, since $3\mid c$ by \cref{lem:3zp-elementary}~(ii).)  As $\gcd(a,b)=1$, $p$ divides at most one of $a,b$.  Choose $(u,w)\in\{(a,b),(b,a)\}$ with $p\nmid u$, and put
\[
s_0=\frac{3^kc^p}{u^3}=1+\Big(\frac wu\Big)^3\in\Q\smallsetminus\{0,1\},\qquad \rho=\VV_{s_0}\otimes\kappa_u^{-\ninf}\colon G_K\to\GL_3(\overline\Q_p),
\]
with $\ell=p$ in \cref{def:V}, and let $\rhob$ be the reduction of $\rho$ (\cref{sec:conventions}).  This is \cref{def:frey} with $c^p$ replaced by $3^kc^p$.

\begin{proposition}\label{prop:3zp-frey}
The representation $\rho$ has the following properties.
\begin{enumerate}[(a)]
\item $\rho$ is unramified at every prime $\q\nmid 3pabc$, and the characteristic polynomial of $\rho(\Frob_\q)$ has coefficients in $\OO$.
\item $\rhob$ is unramified at every prime $\q\nmid3p$.
\item $\rho^\cc\isom\rho^\vee\otimes\varepsilon_p^{-2}$.
\item $I_\p$ acts on $\rho$ through $\kappa_u^{-\ninf}|_{I_\p}$ times a unipotent representation.
\item $\rho$ is unramified at $\lp$ and $\lpb$, and the characteristic polynomial of $\rho(\Frob_\q)$, $\q\in\{\lp,\lpb\}$, is $P_\q(\xi_\q^{-1}T)$ with $\xi_\q=\kappa_u(\Frob_\q)^{-\ninf}\in\mu_3$ and $P_\q$ as in \cref{prop:frob7}.
\item For each prime $v\mid p$ of $K$, $\rho|_{G_{K_v}}$ is crystalline, with Hodge--Tate weights $\{0,1,2\}$ at each embedding of $K_v$ in $\overline\Q_p$.
\end{enumerate}
\end{proposition}

\begin{proof}
We follow the proof of \cref{prop:local}.  By \cref{thm:3zp-elliptic}~(iv), (v), which hold for every solution, $p\nmid c$, $7\nmid abc$ and $a^3\equiv b^3\pmod 7$; and $3\nmid u$ (\cref{lem:3zp-elementary}~(i)), so $v_3(s_0)=\nu$.

(a) If $\q\nmid3pabc$, then $s_0$ and $s_0-1$ are $\q$-units and \cref{lem:tame}~(a) applies; $\kappa_u$ is unramified outside $3u$; the coefficients lie in $\OO$ by \cref{lem:traces-in-K}.

(b) Let $\q\nmid3p$ lie above the rational prime $r$.  By \cref{lem:3zp-elementary}~(i), $r$ divides at most one of $u,w,c$.  If $r\nmid uwc$ use (a).  If $r\mid c$, then $v_\q(s_0)=p\,v_r(c)$, and by \cref{lem:tame}~(b) $I_\q$ acts on a stable lattice through powers of $\gamma_0^{p\,v_r(c)}$, which is $\equiv1\pmod p$ as in the proof of \cref{prop:local}~(b); $\kappa_u$ is unramified at $\q$.  If $r\mid u$, then $s_0=z_0/u^3$ with $z_0=3^kc^p$ prime to $\q$, and by \cref{lem:tame}~(d) $I_\q$ acts on $\VV_{s_0}$ by $\kappa_u^{\ninf}$, which the twist cancels.  If $r\mid w$, then $v_\q(s_0-1)=3v_r(w)$ and \cref{lem:tame}~(c) applies; $\kappa_u$ is unramified at $\q$.

(c) \Cref{lem:duality} ($s_0\in\Q$) and $\kappa_u^\cc=\kappa_u^{-1}$.

(d) $v_3(s_0)=\nu\ge8>15/2$, so $I_\p$ acts unipotently on $\VV_{s_0}$ by \cref{thm:inertia3}.

(e) $7\nmid u$ and $(w/u)^3\equiv1\pmod 7$, so $s_0\equiv2\pmod 7$, and we conclude as in the proof of \cref{prop:local}~(e).

(f) $p\nmid u$ and $p\nmid c$, so $v_p(s_0)=0$.  If $p\nmid w$ then $s_0-1=(w/u)^3$ is a $p$-adic unit, and if $p\mid w$ then $s_0-1=t_1^3$ with $t_1=w/u\in p\Z_{(p)}$.  So \cref{lem:3zp-crys} applies, and $\kappa_u$ is unramified at $v$ and of finite order.
\end{proof}

So $\rho$ has the properties (F1)--(F5) of \cref{sec:F}, where, for $p$ inert, $\{\p,v,\bar v\}$ in (F1) is to be read as $\{\p,v\}$ and (F2) as: $\rho|_{G_{K_v}}$ is crystalline with Hodge--Tate weights $\{0,1,2\}$ at both embeddings of $K_v$.  In (F3) the character is $\kappa=\kappa_u^{-\ninf}$, and \cref{lem:cubic-local} applies to it, as $u$ is an integer prime to $3$.  Moreover $\rho$ is unramified at all but finitely many primes, by (a).

\begin{proposition}\label{prop:3zp-irreducible}
Let $p\ge17$ be a prime, split or inert in $K$, and let $\rho\colon G_K\to\GL_3(\overline\Q_p)$ be a continuous representation with the properties \textup{(F1)}, \textup{(F2)}, \textup{(F3)} and \textup{(F5)} (read as above if $p$ is inert).  Then $\rhob$ is absolutely irreducible.  In particular the representation $\rho$ of \cref{prop:3zp-frey} has the properties \textup{(F1)}--\textup{(F6)}.
\end{proposition}

\begin{proof}
For $p$ split this is the proof of \cref{thm:irreducible}, which uses only these properties of $\rho$.  Let $p$ be inert, $v=p\OO$, and suppose that $\rhob$ has a one-dimensional constituent $\theta$.  Let $\tau_0$ be the embedding of $K_v$ in $\overline\Q_p$ that extends the embedding of $K$ given by $\iota_p$, and $\tau_0\cc$ the other one.

\emph{Steps 1 and 2.}  By (F2) and Fontaine--Laffaille theory in the normalization of \cite[\S1.4]{BLGGT14} (the weights lie in $[0,p-2]$), the argument of \cref{lem:constituents}~(i), (ii), with $\Q_{p^2}$ and $p$ in place of $\Qtf$ and $5$, shows: $\theta|_{G_{K_v}}$ is the reduction of a crystalline character of $G_{K_v}$ with Hodge--Tate weights $(h,h')\in\{0,1,2\}^2$ at $(\tau_0,\tau_0\cc)$; on the image of $\OO_v^\times=\Z_{p^2}^\times$ in the inertia group it is $x\mapsto\bar x^{\pm(h+ph')}$; by (F1) and (F3), $\theta$ is unramified outside $\{\p,v\}$ and $\theta|_{I_\p}=\bar\kappa|_{I_\p}$ has order dividing $3$.  The idele class character of $\theta$ is trivial on $\mu_6\subset K^\times$ and on the units at the places where $\theta$ is unramified.  The unit $-1$ acts at $v$ by $(-1)^{h+ph'}=(-1)^{h+h'}$, and at $\p$ by an element of order dividing $2$ and $3$, that is, trivially.  So $(-1)^{h+h'}=1$ and $(h,h')\in\mathcal T$.

\emph{Step 3.}  Among the five Hecke characters $\psi$ of Step~3 of the proof of \cref{thm:irreducible}, the one of infinity type $(h,h')$ or $(h',h)$, chosen so that its $p$-adic realization has the same Hodge--Tate weights at $(\tau_0,\tau_0\cc)$ as $\theta|_{G_{K_v}}$, has a reduction $\bar\psi$ with $\theta\bar\psi^{-1}$ unramified at $v$ (two crystalline characters with the same weights agree on inertia).  So $\theta\bar\psi^{-1}$ is a character of $\Cl_{\p^2}(K)$, which is trivial, and $\theta=\bar\psi$.

\emph{Steps 4 and 5.}  As in the proof of \cref{thm:irreducible}, (F5) gives $(k,k')\in\mathcal T$ and $\zeta_1,\zeta_2\in\mu_3$ with \eqref{eq:test7}, where now $\mathfrak P=p\OO$.  By \cref{app:computations}, item~C2, all the prime factors of the ideal generated by the two elements of \eqref{eq:test7} lie above $2$, $3$, $7$ or $13$, so none is $p\OO$.
\end{proof}

\subsection{Part~II at an inert prime}\label{sec:3zp-inert}
Parts~II and~III assume $p\equiv1\pmod 3$, but they use only the properties (F1)--(F6) of the Frey representation (\cref{sec:F}) and, in the proof of \cref{lem:members-polarized}, the fact that $\rho$ is unramified at all but finitely many primes.  For $p\equiv2\pmod3$ two steps have to be redone: the construction of the compatible system (\cref{thm:CEG,lem:realizable}), and the proof of \cref{prop:notscalar}, which constructs a second system (\cref{sec:3zp-three}).

We give a construction through a lifting lemma, \cref{lem:3zp-lift}, whose proof is that of the lifting theorem of Bellovin and Gee \cite[Theorem~5.2.1]{BellovinGee19}, written out for the group $\Gthree$ over $\Q$.  We do not cite that theorem itself: its statement asks that the components at the places above $p$ be potentially diagonalizable, a notion defined in \cite[\S1.4]{BLGGT14} only for $\GL_n$-valued representations, and at an inert prime the place $p$ of $\Q$ does not split in $K$.  The proof below uses potential diagonalizability only over a field in which the places above $p$ split.

In this subsection and the next, $p\ge17$ is a prime with $p\equiv2\pmod 3$, $v=p\OO$, $\mu=\varepsilon_p^{-2}\dK$, and $\rho\colon G_K\to\GL_3(\overline\Z_p)$ is a continuous representation, unramified at all but finitely many primes, with the properties \textup{(F1)}--\textup{(F6)} read as in \cref{sec:3zp-frey}.

\emph{Polarization.}  \Cref{lem:polarized} and its proof are unchanged (they use (F4) and (F6)); let $\rho_{\mathcal G}\colon G_\Q\to\Gthree(\overline\Z_p)$ and $\rhob_{\mathcal G}$ be the prolongations defined by $\Psi_\rho$ and its reduction, with multiplier $\varepsilon_p^{-2}\dK$.

\emph{$\rhob$ is reasonable.}  It is polarized, $p>8$ and $\zeta_p\notin K$.  The extension $K(\zeta_p)/K$ is cyclic of degree $p-1$, which is prime to $3$.  If $\rhob|_{G_{K(\zeta_p)}}$ were reducible, then by Clifford's theorem it would be either isotypic with a constituent of dimension $1$, so that $\rhob(G_{K(\zeta_p)})$ would consist of scalars and $\rhob(G_K)$, generated by it and one more element, would be abelian, contradicting (F6); or a sum of three distinct characters permuted transitively by $G_K$, with a stabilizer of index $3$ in $G_K$ containing $G_{K(\zeta_p)}$, which does not exist.  (This argument replaces the Fontaine--Laffaille analysis in the proof of \cref{prop:reasonable}.)

\emph{The component at $p$.}  The restriction $\rho_{\mathcal G}|_{G_{\Q_p}}$ is crystalline, in the sense of \cite[\S2.8]{BellovinGee19} (all its compositions with representations of $\Gthree$ are crystalline), because its restriction to the subgroup $G_{K_v}$ of index $2$ is crystalline by (F2) and $K_v/\Q_p$ is unramified.  Its Hodge type is regular (weights $\{0,1,2\}$ at both embeddings of $K_v$).  In the generic fiber of the ring of framed liftings of $\rhob_{\mathcal G}|_{G_{\Q_p}}$ to $\Gthree$ with multiplier $\varepsilon_p^{-2}\dK$, trivial inertial type and this Hodge type, the locus where the monodromy operator vanishes is a union of irreducible components, and it is regular \cite[Theorems~3.3.2 and~3.3.7]{BellovinGee19} (these are stated for possibly disconnected reductive groups and any finite extension of $\Q_p$).  Let $\Cp$ be its component through $\rho_{\mathcal G}|_{G_{\Q_p}}$.  Every point of $\Cp$ is crystalline, with Hodge--Tate weights $\{0,1,2\}$ at both embeddings of $K_v$, and its restriction to $G_{K_v}$ is potentially diagonalizable by \cite[Lemma~1.4.3~(2)]{BLGGT14} ($K_v/\Q_p$ is unramified and the weights lie in $[0,p-2]$).

\subsection{A lifting lemma, and the compatible system}\label{sec:3zp-lift}

\begin{lemma}\label{lem:3zp-lift}
Let $\Cthree$ be a polarized component at $3$ \textup{(}\cref{sec:systems}\textup{)}, and let $\Cp$ be the component at $p$ defined above.  There is a continuous homomorphism $\tilde\rho\colon G_\Q\to\Gthree(\overline\Z_p)$ lifting $\rhob_{\mathcal G}$, unramified outside $\{3,p\}$, with $\mult\circ\tilde\rho=\mu$, whose restrictions to $G_{\Q_3}$ and to $G_{\Q_p}$ are points of $\Cthree$ and of $\Cp$.
\end{lemma}

We do not deduce the lemma from \cite[Theorem~4.2.11]{CEG22}; \cref{rem:3zp-CEG} says why.  Step~1 of the proof checks the hypotheses of \cite[Corollary~5.1.1]{BellovinGee19} over $K$, Step~2 those of \cite[Corollary~4.5.3]{BLGGT14} over a field $F_1$ in which the places above $3$ and $p$ split, and Step~5 those of \cite[Theorem~A.4.1]{BLGG13} and \cite[Theorem~2.3.2]{BLGGT14} over an extension $F'$ of $F_1$.

\begin{proof}
All framed lifting rings below are taken over the ring of integers $\OO_E$ of a sufficiently large finite extension $E$ of $\Q_p$.  Their generic fibers are their spectra with $p$ inverted, in which closed points are dense and have residue fields finite over $E$ \cite[\S1.2]{BLGGT14}.  Lifting rings commute with finite extensions of scalars \cite[Lemma~1.2.1]{BLGGT14} (stated there for $\GL_n$; the same proof applies to the $\Gthree$-valued rings with fixed multiplier).  So, enlarging $E$ (the fields $F_1$ and $F'$ of Step~2 do not depend on it) and replacing $\Cthree$ by an irreducible component of its extension of scalars and $\Cp$ by the one through $\rho_{\mathcal G}|_{G_{\Q_p}}$, which only strengthens the conclusion, we may assume that every irreducible component of the finitely many generic fibers considered below stays irreducible after any finite extension of scalars; these are then the components over $\overline\Q_p$ used in \cite{BLGGT14} and \cite{BLGG13}.  For an irreducible component $C$ of a generic fiber we write $R_C$ for the quotient of the lifting ring that is reduced, without $p$-torsion, and whose generic fiber is $C$ \cite[\S\S1.3, 1.4]{BLGGT14}, \cite[\S4.2]{BellovinGee19}.

\emph{Step 1: a deformation ring of dimension at least one.}  Let $\mathcal A$ be the universal ring for deformations of $\rhob_{\mathcal G}$ with multiplier $\mu$ that are unramified outside $\{3,p\}$ and whose restrictions to $G_{\Q_3}$ and $G_{\Q_p}$ lie on $\Cthree$ and $\Cp$, that is, the corresponding maps from the framed lifting rings factor through $R_{\Cthree}$ and $R_{\Cp}$.  This condition is invariant under conjugation by \cite[Lemma~3.4.1]{BellovinGee19}, which is stated for conjugation by residually trivial elements of $\Gthree(\OO_{E'})$ for finite extensions $E'$ of $E$.  The case of elements with values in an arbitrary coefficient ring follows from it by the density argument in the proof of \cite[Lemma~1.2.2]{BLGGT14}, applied to the reduced, $p$-torsion-free ring $R_C[[X_1,\dots,X_{10}]]$ that carries the universal residually trivial element of $\Gthree$, which is how \cite[\S4.2]{BellovinGee19} use it.

By \cite[Corollary~5.1.1]{BellovinGee19}, $\mathcal A$ has Krull dimension at least~$1$.  We check its hypotheses, for $F^+=\Q$, $F=K$, $n=3$, $l=p$ and the set of places $\{3,p,\infty\}$, which is not required to consist of places that split in $K$.  The prime $p$ is odd, $\zeta_p\notin K$, and $\rhob|_{G_{K(\zeta_p)}}$ is absolutely irreducible (paragraph ``$\rhob$ is reasonable'').  The representation $\rhob_{\mathcal G}$ is discrete series and odd in the sense of \cite[Definition~4.2.1]{BellovinGee19}: for $\Gthree$ this means that the multiplier takes the value $-1$ on complex conjugation \cite[\S5.1]{BellovinGee19}, and $\mu(\tilde\cc)=\varepsilon_p(\tilde\cc)^{-2}\dK(\tilde\cc)=-1$.  The character $\mu$ is a de Rham lift of $\bar\mu$, and $\rhob$ and $\mu$ are unramified outside $\{3,p\}$ by (F1) and the definition of $\mu$.  The Hodge type at $p$ is regular \cite[Definition~4.2.3]{BellovinGee19}, since the weights $0,1,2$ are distinct.  Finally $\Cthree$ is an irreducible component of the generic fiber of the lifting ring of its inertial type, by definition, and $\Cp$ is one of the generic fiber of the lifting ring of trivial inertial type and this Hodge type, because the locus where the monodromy operator vanishes is a union of such components \cite[Theorem~3.3.7 and the paragraph before it]{BellovinGee19}.

\emph{Step 2: auxiliary fields.}  Let $d\ne p$ be a prime with $d\equiv2\pmod3$ and $\bigl(\frac dp\bigr)=-\bigl(\frac3p\bigr)$ (Dirichlet's theorem), and put $F_1=K(\sqrt{3d})$, a CM field with maximal totally real subfield $F_1^+=\Q(\sqrt{3d})$.  As $-d\equiv1\pmod 3$ is a square in $\Z_3$, $\Q_3(\sqrt{3d})=\Q_3(\sqrt{-3})$, so the place of $F_1^+$ above $3$ splits in $F_1$.  As $\bigl(\frac{3d}p\bigr)=-1$, $p$ is inert in $F_1^+$, with completion $\Q_{p^2}\ni\sqrt{-3}$, so the place of $F_1^+$ above $p$ splits in $F_1$.  The field $F_1$ is unramified at $p$, so $\zeta_p\notin F_1$; and $\rhob|_{G_{F_1(\zeta_p)}}$ is irreducible, because $G_{F_1(\zeta_p)}$ has index at most $2$ in $G_{K(\zeta_p)}$ (by Clifford's theorem a reducible restriction would be scalar, and then $\rhob(G_{K(\zeta_p)})$ would be abelian).

Apply \cite[Corollary~4.5.3]{BLGGT14} with $F=F_0=F_1$, the polarized representation $(\rhob|_{G_{F_1}},\bar\mu|_{G_{F_1^+}})$, the lift $\mu|_{G_{F_1^+}}$ of its multiplier, the set $S_1$ of primes of $F_1$ above $3$ and $p$ (it contains the primes above $p$ and those at which $\rhob|_{G_{F_1}}$ ramifies, by (F1)), the local lifts $\rho|_{G_{F_{1,y}}}$ at $y\in S_1$ (polarized by (F4); at $y\mid p$ crystalline with Hodge--Tate weights $\{0,1,2\}$ at every embedding, $F_{1,y}=K_v$ being unramified over $\Q_p$, hence potentially diagonalizable \cite[Lemma~1.4.3~(2)]{BLGGT14}), and $F^{(\mathrm{avoid})}=F_1\Kbar^{\ker\rhob}(\zeta_p)$.  Its condition $p\ge2(d'+1)$, where $d'\le3$ is the largest dimension of an irreducible constituent of $\rhob$ restricted to the subgroup generated by the Sylow pro-$p$-subgroups, holds as $p\ge17$.  It gives a finite CM extension $F'/F_1$, linearly disjoint from $F^{(\mathrm{avoid})}$ over $F_1$, and a regular algebraic cuspidal polarized automorphic representation $(\pi',\chi')$ of $\GL_3(\A_{F'})$, of level potentially prime to $p$, unramified at the primes of $F'$ not above $S_1$, whose $p$-adic Galois representation $r(\pi')$ lifts $\rhob|_{G_{F'}}$ with multiplier $\mu|_{G_{(F')^+}}$ and satisfies $r(\pi')|_{G_{F'_u}}\sim\rho|_{G_{F'_u}}$ at every place $u\mid p$, where $\sim$ is the relation ``connects'' of \cite[\S\S1.3, 1.4]{BLGGT14}.  As $\rho|_{G_{F'_u}}$ is potentially diagonalizable \cite[\S1.4]{BLGGT14}, so is $r(\pi')|_{G_{F'_u}}$ (connecting is an equivalence relation, preserved by restriction, loc.\ cit.).  The field $F'$ has the following properties, which are used below.
\begin{enumerate}[(a)]
\item The places of $(F')^+$ above $3$ and $p$ split in $F'$, because those of $F_1^+$ split in $F_1$ and $F'=(F')^+F_1$.
\item The field $F'$ does not contain $\zeta_p$, and $\rhob(G_{F'(\zeta_p)})=\rhob(G_{F_1(\zeta_p)})$, because $F'$ is linearly disjoint over $F_1$ from the Galois extension $F^{(\mathrm{avoid})}$, which contains $\zeta_p$ and through which $\rhob|_{G_{F_1}}$ factors.
\item By~(b), $\rhob(G_{F'(\zeta_p)})$ acts irreducibly, as $\rhob|_{G_{F_1(\zeta_p)}}$ does, and it is adequate by \cite[Proposition~2.1.2]{BLGGT14}, as $p\ge2(3+1)$.
\end{enumerate}

\emph{Step 3: components over $F'$, and a second deformation ring.}  Let $S'$ be the set of places of $(F')^+$ above $3$ and $p$, and for $w\in S'$ fix a place $\tilde w$ of $F'$ above $w$.  As $w$ splits in $F'$ (Step~2~(a)), $F'_{\tilde w}=(F')^+_w$, and this field contains $K_\p$ or $K_v$.  So $G_{(F')^+_w}=G_{F'_{\tilde w}}$ is contained in $G_{K_\p}$ or $G_{K_v}$.  Here a decomposition group at $\tilde w$ is $G_\Q$-conjugate to a subgroup of the decomposition group at $3$ or $p$ used to define $\Cthree$ and $\Cp$, and we transport these components by the conjugation; by \cite[Lemma~3.4.1]{BellovinGee19}, the result does not depend on the choices.  The restriction to $G_{(F')^+_w}$ of a lifting of $\rhob_{\mathcal G}|_{G_{\Q_3}}$ or $\rhob_{\mathcal G}|_{G_{\Q_p}}$ with multiplier $\mu$ has values in $\Gthree^0=\GL_3\times\GL_1$: it is $\sigma\mapsto(r(\sigma),\mu(\sigma))$, with $r$ a lifting of $\rhob|_{G_{F'_{\tilde w}}}$.  If $w\mid3$, let $D_w$ be an irreducible component of the generic fiber of the framed lifting ring of $\rhob|_{G_{F'_{\tilde w}}}$ that contains the image of $\Cthree$ under this restriction; one exists, the image being irreducible.  If $w\mid p$, let $D_w$ be the irreducible component through $\rho|_{G_{F'_{\tilde w}}}$ of the generic fiber of the ring of crystalline liftings of $\rhob|_{G_{F'_{\tilde w}}}$ with Hodge--Tate weights $\{0,1,2\}$ at every embedding.  That generic fiber is formally smooth \cite[\S1.4]{BLGGT14}, so its irreducible components are disjoint; the image of $\Cp$ lies in it (the points of $\Cp$ are crystalline with weights $\{0,1,2\}$ at both embeddings of $K_v$), is irreducible and contains $\rho|_{G_{F'_{\tilde w}}}$, so it lies in $D_w$.  Let $\mathcal A'$ be the universal deformation ring of the deformation problem
\[
\mathcal S'=\bigl(F'/(F')^+,\,S',\,\{\tilde w\}_{w\in S'},\,\OO_E,\,\rhob_{\mathcal G}|_{G_{(F')^+}},\,\mu|_{G_{(F')^+}},\,\{\mathcal D_w\}_{w\in S'}\bigr)
\]
in the sense of \cite[\S2.3]{CHT08} and \cite[\S1.5]{BLGGT14}, where $\mathcal D_w$ consists of the liftings that factor through $R_{D_w}$ \cite[\S\S1.3, 1.4]{BLGGT14}.  The restriction to $G_{(F')^+}$ of the universal deformation over $\mathcal A$ is of type $\mathcal S'$: it is unramified outside $S'$; and at $w\in S'$ the map from the framed lifting ring of $\rhob|_{G_{F'_{\tilde w}}}$ to $\mathcal A$ factors through $R_{\Cthree}$ or $R_{\Cp}$, which are reduced and without $p$-torsion, with dense sets of closed points in their generic fibers, all of which restrict to points of $D_w$, so it kills the kernel of the map to $R_{D_w}$.  This gives a homomorphism $\mathcal A'\to\mathcal A$.

\emph{Step 4: $\mathcal A$ is finite over $\mathcal A'$.}  Let $L_0$ be the field cut out by $\rhob_{\mathcal G}$, and $\Omega_{3p}$ the maximal pro-$p$ extension of $L_0$ unramified outside the places above $3p$.  Every deformation counted by $\mathcal A$ factors through $\Gamma=\Gal(\Omega_{3p}/\Q)$ (the kernel of $\Gthree(A)\to\Gthree(\Fbar_p)$ is pro-$p$), and $\Gamma$ is topologically finitely generated: $\Gal(\Omega_{3p}/L_0)$ is a pro-$p$ group with finite Frattini quotient, as there are finitely many cyclic extensions of degree $p$ of $L_0$ unramified outside $3p$ (Hermite's theorem).  Let $\Delta=\Gal(\Omega_{3p}/K)$, and let $\Sigma\subset\Gamma$ be the image of $G_{(F')^+}$, a subgroup of finite index.  It is not contained in $\Delta$, as $(F')^+$ is totally real, and $\Sigma\cap\Delta$ contains the image of $G_{F'}$, on which $\rhob$ is absolutely irreducible.  By \cite[Lemma~1.2.3~(1)]{BLGGT14}, the universal deformation ring of $\rhob_{\mathcal G}|_\Gamma$ is finite over that of $\rhob_{\mathcal G}|_\Sigma$.  The ring $\mathcal A$ is a quotient of the former.  Every deformation of $\rhob_{\mathcal G}|_\Sigma$ is, by inflation, a deformation of $\rhob_{\mathcal G}|_{G_{(F')^+}}$ unramified outside $S'$, and the resulting map from the universal deformation ring of $\rhob_{\mathcal G}|_{G_{(F')^+}}$ unramified outside $S'$ to that of $\rhob_{\mathcal G}|_\Sigma$ is surjective, because inflation from $\Sigma$ to $G_{(F')^+}$ is injective on tangent spaces.  So the image in $\mathcal A$ of the universal deformation ring of $\rhob_{\mathcal G}|_\Sigma$ is the image of the universal deformation ring of $\rhob_{\mathcal G}|_{G_{(F')^+}}$ unramified outside $S'$, which by Step~3 is the image of $\mathcal A'$.  Hence $\mathcal A$ is a finite $\mathcal A'$-algebra.

\emph{Step 5: $\mathcal A'$ is finite over $\OO_E$.}  For $w\in S'$ choose a lift $\rho_w$ of $\rhob|_{G_{F'_{\tilde w}}}$: if $w\mid p$, $\rho_w=\rho|_{G_{F'_{\tilde w}}}$, which is potentially diagonalizable with weights $\{0,1,2\}$ at every embedding (Step~2); if $w\mid 3$, a closed point of $D_w$ that lies on no other irreducible component (the complement in $D_w$ of the other components is a nonempty open subset).  We apply \cite[Theorem~A.4.1]{BLGG13} with its fields $F$ and $F'$ both equal to our $F'$, its set $S$ equal to $S'$, the places $\tilde w$, the character $\mu|_{G_{(F')^+}}$, the representation $\rhob_{\mathcal G}|_{G_{(F')^+}}$, the lifts $\rho_w$, and $(\pi',\chi')$.  Its hypotheses hold by Step~2~(a)--(c), together with the following: $F'$ is CM; $S'$ contains the places above $p$; $\mu|_{G_{(F')^+}}$ is continuous, totally odd and de Rham, and unramified outside $S'$ (the extension $F'=(F')^+K$ of $(F')^+$ is unramified outside the places above $3$); $\rhob_{\mathcal G}|_{G_{(F')^+}}$ is unramified outside $S'$, has multiplier $\bar\mu$ and maps exactly $G_{F'}$ into $\Gthree^0$; for $w\mid p$, $\rho_w$ is potentially diagonalizable with three distinct Hodge--Tate numbers at each embedding; and $(\pi',\chi')$ is unramified outside the places above $S'$, lifts $\rhob|_{G_{F'}}$ with multiplier $\bar\mu$, and is potentially diagonalizable at the places above $p$ (Step~2).\footnote{The hypothesis of \cite[Theorem~A.4.1]{BLGG13} on $(\pi',\chi')$ is printed as $(\bar r_{l,\imath}(\pi'),\bar r_{l,\imath}(\chi'))\isom(\bar r|_{G_{F'}},\bar\mu|_{G_{F'}})$; the proof there uses $r_{l,\imath}(\chi')\varepsilon_l^{1-n}$ as the multiplier, and we use the hypothesis in this sense, as \cite{BellovinGee19} do.}  That $\chi'$ is unramified outside the places above $S'$ follows from \cite[Corollary~4.5.3~(4)]{BLGGT14}: $r(\chi')=\mu\varepsilon_p^{2}|_{G_{(F')^+}}$ is the character of $F'/(F')^+$, which is unramified at every finite place, as shown below for $\chi''$.  So \cite[Theorem~A.4.1]{BLGG13} applies.  It gives a lift $r''\colon G_{(F')^+}\to\Gthree(\overline\Z_p)$ of $\rhob_{\mathcal G}|_{G_{(F')^+}}$ with multiplier $\mu$, unramified outside $S'$.  Let $s''$ be the $\GL_3$-component of $r''|_{G_{F'}}$.  By the theorem, $s''|_{G_{F'_{\tilde w}}}\sim\rho_w$ for $w\in S'$, and $s''\isom r(\pi'')$ for a regular algebraic cuspidal polarized automorphic representation $(\pi'',\chi'')$ of $\GL_3(\A_{F'})$ of level potentially prime to $p$.  By \cite[Theorem~2.1.1~(2)]{BLGGT14}, $\pi''$ is unramified at the places not above $S'$, since $r''$ is.

We show that $s''|_{G_{F'_{\tilde w}}}$ lies on $D_w$ for every $w\in S'$.  If $w\mid3$, ``$\sim$'' means that $s''|_{G_{F'_{\tilde w}}}$ and $\rho_w$ lie on a common irreducible component \cite[\S1.3]{BLGGT14}, and $\rho_w$ lies only on $D_w$.  If $w\mid p$, ``$\sim$'' means that $s''|_{G_{F'_{\tilde w}}}$ and $\rho_w$ are points of the same irreducible component of the generic fiber of the ring of potentially crystalline liftings with weights $\{0,1,2\}$, crystalline over $K'$, for all sufficiently large finite $K'/F'_{\tilde w}$ \cite[\S1.4]{BLGGT14}; that generic fiber is formally smooth and contains the crystalline one as a union of irreducible components (loc.\ cit.), so this component is $D_w$, and $s''|_{G_{F'_{\tilde w}}}$ is crystalline and lies on $D_w$.  Moreover, if $w\mid3$ the point $s''|_{G_{F'_{\tilde w}}}$ lies on no other component: the local components of the cuspidal representation $\pi''$ are generic, so the point is smooth by \cite[Lemma~1.3.2~(1)]{BLGGT14} and \cite[Theorem~2.1.1~(2)]{BLGGT14}, and the generic fiber is regular, hence locally irreducible, at a smooth point \cite[\S1.3]{BLGGT14}.  So $r''$ defines a point of $\mathcal A'$, and the components $D_w$ are those that \cite[Theorem~2.3.2]{BLGGT14} attaches to $\pi''$ and $S'$.  The remaining hypotheses of that theorem hold by Step~2~(a)--(c), together with the following: $F'$ is imaginary CM; $S'$ contains the places above $p$; and $\pi''$ is unramified outside $S'$ and has level potentially prime to $p$.

We may take for $\chi''$ the quadratic Hecke character $\delta_{F'/(F')^+}$ of $\A_{(F')^+}^\times/((F')^+)^\times$.  Indeed, $s''$ is polarized with multiplier $\mu$, and $\mu|_{G_{F'}}=\varepsilon_p^{-2}$ as $K\subset F'$, so $(s'')^\cc\isom(s'')^\vee\otimes\varepsilon_p^{-2}$.  In the normalization of \cite[Theorem~2.1.1~(2)]{BLGGT14}, applied also to $\pi''^{\cc}$ and $\pi''^\vee$, which are again regular algebraic, cuspidal and polarized, $r(\pi''^{\cc})\isom r(\pi'')^\cc$ and $r(\pi''^\vee)\isom r(\pi'')^\vee\otimes\varepsilon_p^{-2}$; so $r(\pi''^{\cc})\isom r(\pi''^\vee)$, hence $\pi''^{\cc}_w\isom\pi''^\vee_w$ at every finite place $w\nmid p$ of $F'$, and $\pi''^{\cc}\isom\pi''^\vee$ by strong multiplicity one \cite[Theorem~4.4]{JacquetShalika81}.  As $\delta_{F'/(F')^+}\circ\Nm_{F'/(F')^+}=1$ and $\delta_{F'/(F')^+,x}(-1)=-1=(-1)^3$ at every infinite place $x$ of $(F')^+$, the pair $(\pi'',\delta_{F'/(F')^+})$ is polarized in the sense of \cite[\S2.1]{BLGGT14}; the character $\delta_{F'/(F')^+}$ is unramified at every finite place, because only the places above $3$ can ramify in $F'=(F')^+K$, and they split; and $r(\delta_{F'/(F')^+})=\dK|_{G_{(F')^+}}$, both being the character of $G_{(F')^+}$ with kernel $G_{F'}$.  So the multiplier $r(\chi'')\varepsilon_p^{-2}$ of the deformation problem of \cite[Theorem~2.3.2]{BLGGT14} is $\mu|_{G_{(F')^+}}$, and that problem is $\mathcal S'$: two prolongations of $\rhob|_{G_{F'}}$ with multiplier $\bar\mu$ are conjugate, as the pairing is unique up to a scalar by Schur's lemma (\cref{sec:polar}).  The theorem is stated over the ring of integers $\OO_{L}$ of a finite extension $L$ of $E$ containing the images of the embeddings of $F'$ and the coefficients of $r(\pi'')$ and $r(\chi'')$ (the components $D_w$ are defined over $E$ by the choice of $E$); as deformation rings commute with finite extensions of scalars, $\mathcal A'$ is a finite $\OO_E$-module.

\emph{Step 6: the lift.}  By Steps 4 and 5, $\mathcal A$ is a finite $\OO_E$-algebra, and by Step~1 its Krull dimension is at least~$1$.  So $\mathcal A$ has a minimal prime $\mathfrak q$ with $\dim\mathcal A/\mathfrak q\ge1$; then $\mathfrak q\cap\OO_E=0$, and $\mathcal A/\mathfrak q$ is a domain, finite and torsion free over $\OO_E$, which embeds in the ring of integers of a finite extension of $E$.  The resulting homomorphism $\mathcal A\to\overline\Z_p$ is the lift $\tilde\rho$.
\end{proof}

\needspace{5\baselineskip}\begin{proposition}\label{prop:3zp-inert}
Let $p\ge17$ be a prime with $p\equiv2\pmod 3$, let $v=p\OO$, and let $\rho\colon G_K\to\GL_3(\overline\Q_p)$ be a continuous representation, unramified at all but finitely many primes, with the properties \textup{(F1)}--\textup{(F6)} read as in \cref{sec:3zp-frey}.  Then there is a regular, polarized and odd, weakly irreducible compatible system $\Rsys=\{R_\lambda\}$ of three-dimensional representations of $G_K$, with multiplier $\varepsilon_\ell^{-2}\dK$, whose $p$-adic member $R_p$ has the properties:
\begin{enumerate}[(P1)]
\item $R_p$ is a lift of $\rhob$ and is unramified outside $\{\p,v\}$;
\item $R_p$ is crystalline at $v$ with Hodge--Tate weights $\{0,1,2\}$ at both embeddings of $K_v$; hence $H_\tau=\{0,1,2\}$ for both embeddings $\tau$ of $K$;
\item $R_p|_{I_\p}\isom\kappa\otimes\exp(t_pN)$ for a nilpotent matrix $N$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Cthree$ be, as in \cref{sec:components}, an irreducible component through $\rho_{\mathcal G}|_{G_{\Q_3}}$ of the generic fiber of the lifting ring of its inertial type, and let $\tilde\rho$ be the lift given by \cref{lem:3zp-lift} for $\Cthree$ and $\Cp$.

\emph{The compatible system.}  Let $R_p$ be the representation of $G_K$ defined by $\tilde\rho$.  It is unramified outside $\{\p,v\}$, crystalline at $v$ with Hodge--Tate weights $\{0,1,2\}$ at both embeddings (it lies on $\Cp$), hence potentially diagonalizable at $v$.  It is polarized and odd with multiplier $\varepsilon_p^{-2}\dK$, and its reduction $\rhob$ is irreducible on $G_{K(\zeta_p)}$.  The proof of \cref{lem:members-polarized} applies to $R_p$ in place of $\rho$, with the polarization of $R_p$ (defined by $\tilde\rho$) in place of (F4) and of the pairing of \cref{lem:polarized}, the paragraph ``$\rhob$ is reasonable'' in place of \cref{prop:reasonable}, and the single place $v$, with $K_v=\Q_{p^2}$ unramified over $\Q_p$, in place of $v$ and $\bar v$ (so \cite[Lemma~1.4.3~(2)]{BLGGT14} still applies).  So $R_p$ is the $p$-adic member of a regular, weakly irreducible compatible system $\Rsys$, polarized and odd with multiplier $\varepsilon_\ell^{-2}\dK$.  This is how \cite[Lemma~4.2.3]{CEG22} obtains a compatible system from such a lift, when the places above $p$ split.

Then (P1) and (P2) hold by construction, and (P3) follows from \cref{lem:lifts-at-3} applied to $R_p|_{G_{K_\p}}$, whose reduction restricted to $I_\p$ is $\bar\kappa|_{I_\p}$ times a unipotent representation by (F3) (as in \eqref{eq:F3bar}).
\end{proof}

\begin{remark}\label{rem:3zp-CEG}
The theorem of Calegari, Emerton and Gee used in Part~II, \cite[Theorem~4.2.11]{CEG22}, is stated with no condition on how the places above $p$ decompose in the CM field \cite[\S1.5.19, \S1.5.25]{CEG22}, and its hypotheses hold for $p\equiv2\pmod 3$ as well, with $F=K$, $S=\{3,p\}$, the component $\Cp$ and any polarized component at $3$.  They are checked as in the proof of \cref{thm:CEG}, with the paragraph ``$\rhob$ is reasonable'' in place of \cref{prop:reasonable}, except for the global realizability of $\Cp$ \cite[Definition~2.1.9]{CEG22}.  That holds with the field $K$ and the place $p$ of $\Q$, as in the proof of \cref{lem:realizable}: the proof of \cref{lem:members-polarized}, read with the same substitution and with the single place $v$ in place of $v$ and $\bar v$, puts $\rho$ in a regular, polarized and odd, weakly irreducible compatible system, and $\rho_{\mathcal G}|_{G_{\Q_p}}$ lies on $\Cp$ by the definition of $\Cp$.  We do not use that theorem for $p\equiv2\pmod 3$: a more direct argument suffices.  Its proof reaches a globally realizable component at $p$ by swapping components between compatible systems \cite[\S4.2]{CEG22}.  Here the points of $\Cp$ are potentially diagonalizable on $G_{K_v}$, so the lifting argument of Bellovin and Gee \cite[Theorem~5.2.1]{BellovinGee19}, run over a field in which the places above $p$ split, gives the lift without that step (\cref{lem:3zp-lift}).  \Cref{prop:3zp-inert,prop:3zp-notscalar} rest on this lemma (see the beginning of \cref{sec:3zp-inert}).

The same argument proves \cref{thm:CEG} for $p\equiv1\pmod3$, for the component $\Cp$ of \cref{sec:components} and every polarized component $\Cthree$ at $3$, without \cite[Theorem~4.2.11]{CEG22}.  Indeed, \cref{lem:3zp-lift} and its proof hold for $p\equiv1\pmod 3$, with the following changes.  The representation $\rho$ is that of \cref{sec:F}, and \cref{prop:reasonable} replaces the paragraph ``$\rhob$ is reasonable''.  The component $\Cp$ is that of \cref{sec:components}; by \cite[Lemma~1.5.20]{CEG22}, as $p$ splits in $K$, it is the component defined in \cref{sec:3zp-inert}.  In Step~2 the condition on $\bigl(\frac dp\bigr)$ is not needed, because, $-3$ being a square in $\Q_p$, the places above $p$ split in every CM field containing $K$; and, as $F_1$ is unramified at $p$, the completions $F_{1,y}$, $y\mid p$, are $\Q_p$ or $\Q_{p^2}$, unramified over $\Q_p$ and containing $K_v$ or $K_{\bar v}$, as \cite[Lemma~1.4.3~(2)]{BLGGT14} requires.  In Step~3, $K_v$ becomes $K_v$ or $K_{\bar v}$, both equal to $\Q_p$.  The representation of $G_K$ defined by the lift is crystalline at $v$ with Hodge--Tate weights $\{0,1,2\}$, as its restriction to $G_{K_v}$ lies on $\Cp$, and hence at $\bar v$, by its polarization, as in (P2) of \cref{sec:S}.  The proof of \cref{lem:members-polarized}, applied to it, with the polarization given by the lift in place of (F4) and these properties in place of (F2), gives a compatible system with the properties stated in \cref{thm:CEG}.  With the component $\Cthree'$ of the proof of \cref{prop:notscalar} in place of $\Cthree$, this proves step~(5) of that proof as well.
\end{remark}

With \cref{prop:3zp-inert} in place of \cref{thm:CEG,lem:realizable}, the rest of Part~II holds for $p\equiv2\pmod 3$, with $v=p\OO$ and $\bar v$ omitted.  The proof of \cref{prop:members}, which gives (M1)--(M3), uses \cref{lem:lgc-members}, which applies to $\Rsys$ because it is regular, polarized and odd, and weakly irreducible.  In the proof of that lemma a place $y$ of $F'$ above $v$ still has $F'_y=K_v$, although $y$ is now inert over $(F')^+$, and \cite[Theorem~2.1.1~(2)]{BLGGT14} and \cite[Theorem~1.1]{BLGGTlgc2} are stated for all places, split or not.  The same situation already occurs in the proof of (M2) at the inert prime $5$.  The proof of \cref{prop:member-irreducible} uses (F5) at the prime $\mathfrak P=p\OO$ and item~C2, whose ideals have no prime factor above $p$.  \Cref{sec:bounds,sec:reductions}, in particular \cref{thm:cases}, concern the members above $5$ and use only (M1)--(M3), (F3), \cref{prop:member-irreducible} and the polarization of these members, so $p$ enters them only through $5\notin\{3,7,p\}$.  That leaves \cref{prop:notscalar}, whose proof applies \cref{thm:CEG} again with another component at $3$.  It is proved for inert $p$ in \cref{sec:3zp-three} (\cref{prop:3zp-notscalar}).
\subsection{Part~III at an inert prime}\label{sec:3zp-three}
In this subsection $p\ge17$ is a prime with $p\equiv2\pmod 3$, $v=p\OO$, and $\rho$ is as in \cref{prop:3zp-inert}.  We first prove \cref{prop:notscalar} for $\rho$.

\begin{proposition}\label{prop:3zp-notscalar}
The group $\rhob(I_\p)$ is not contained in the group of scalar matrices.
\end{proposition}

\begin{proof}
Suppose that it is.  We construct a compatible system with the properties stated in \cref{prop:3zp-inert} whose matrix $N$ in (P3) is zero.  This contradicts \cref{thm:cases}~(2), which holds for such systems by the paragraph after \cref{rem:3zp-CEG}.

Steps (1)--(4) of the proof of \cref{prop:notscalar} use only the properties (F3), (F4), (F6) of $\rho$ and the prolongation $\rhob_{\mathcal G}$ (\cref{lem:polarized}), and apply unchanged for inert $p$; the residue field $\F'$ there can be taken to contain $\F_{p^2}$, and the element $t\equiv1$ of step (2) exists because $p$ is odd.  They give a lift $\rho'_{\mathcal G}$ of $\rhob_{\mathcal G}|_{G_{\Q_3}}$ with multiplier $\varepsilon_p^{-2}\dK$, trivial on an open subgroup of the inertia group, and an irreducible component $\Cthree'$ through it of the generic fiber of the lifting ring of its inertial type, at all of whose points the monodromy operator vanishes (\cite[Theorem~3.3.7 and the paragraph before it]{BellovinGee19}, as in step~(4) of the proof of \cref{prop:notscalar}).

Instead of step (5), apply \cref{lem:3zp-lift} with $\Cthree'$ in place of $\Cthree$; the lemma allows any polarized component at $3$.  It gives a lift $\tilde\rho'\colon G_\Q\to\Gthree(\overline\Z_p)$ of $\rhob_{\mathcal G}$, unramified outside $\{3,p\}$, with multiplier $\varepsilon_p^{-2}\dK$, whose restrictions to $G_{\Q_3}$ and $G_{\Q_p}$ lie on $\Cthree'$ and $\Cp$.  As in the proof of \cref{prop:3zp-inert} (the proof of \cref{lem:members-polarized}, with the substitutions made there, applied to the representation of $G_K$ defined by $\tilde\rho'$), the representation of $G_K$ defined by $\tilde\rho'$ is the $p$-adic member of a compatible system $\Rsys'$ with the properties stated in \cref{prop:3zp-inert}.  The restriction of $\tilde\rho'$ to $G_{\Q_3}$ lies on $\Cthree'$, so the monodromy of the $p$-adic member of $\Rsys'$ at $\p$ is zero: $N=0$ in (P3).
\end{proof}

With \cref{prop:3zp-notscalar} in place of \cref{prop:notscalar}, Part~III holds for $p\equiv2\pmod 3$, with $v=p\OO$ and $\bar v$ omitted.  The proof of \cref{cor:regular} uses (F3), (F4), (F6), (P1), (P3) and \cref{prop:notscalar}, and applies \cref{prop:regular} with $\ell=p\ge17$ over a finite field of characteristic $p$, which can be taken to contain $\F_{p^2}$.  \Cref{prop:three-unram,prop:three-wd} rest on \cref{lem:lgc-members}, which applies to the system of \cref{prop:3zp-inert} because it is regular, weakly irreducible, and polarized and odd (all its members are polarized, by the proof of \cref{prop:3zp-inert}).  In the proof of that lemma, as $F'=(F')^+K$, a place $y$ of $F'$ above $\p$ has $F'_y=K_\p$, and a place $y$ above $v$ has $F'_y=\Q_p\otimes_\Q K=K_v=\Q_{p^2}$.  \Cref{prop:three-ordinary,prop:three-irreducible} and \cref{sec:three-reductions} concern $K_\p$ and the member at $3$ only, and do not involve $p$.  Consequently:

\begin{proposition}\label{prop:3zp-noF}
Let $p\ge17$ be a prime, split or inert in $K$.  There is no continuous representation $\rho\colon G_K\to\GL_3(\overline\Q_p)$, unramified at all but finitely many primes, with the properties \textup{(F1)}--\textup{(F6)} (read as in \cref{sec:3zp-frey} if $p$ is inert).  Here \textup{(F3)} means that $\rho|_{I_\p}$ is $\kappa|_{I_\p}$ times a unipotent representation for some character $\kappa\colon G_K\to\mu_3$ with $\kappa^\cc=\kappa^{-1}$ whose restriction to $G_{K_\p}$ is trivial or has conductor $\p^2$, and in \textup{(F5)} the $\xi_\q$ are any elements of $\mu_3$.
\end{proposition}

\begin{proof}
For $p\equiv1\pmod3$ this is what the proof of \cref{thm:three-main} shows, since it uses nothing else about $\rho$.  For $p\equiv2\pmod 3$, take the system of \cref{prop:3zp-inert} and argue in the same way, with \cref{prop:3zp-notscalar} and the transfer of Parts~II and~III described above.
\end{proof}

\subsection{The proof for \texorpdfstring{$p\ge17$}{p at least 17}, and the equations with \texorpdfstring{$k\ge2$}{k at least 2}}\label{sec:3zp-proof}

\begin{proof}[Proof of \cref{thm:3zp-large}]
Let $p\ge17$ and $k\ge1$, and let $(a,b,c)$ be a solution with $3\mid c$, or with $k\ge8$; for $k=1$, $3\mid c$ holds automatically (\cref{lem:3zp-elementary}~(ii)).  Then $\nu=k+p\,v_3(c)\ge8$.  The representation $\rho$ of \cref{sec:3zp-frey} is unramified at all but finitely many primes and has the properties (F1)--(F6) (\cref{prop:3zp-frey,prop:3zp-irreducible}).  This contradicts \cref{prop:3zp-noF}.
\end{proof}

\begin{remark}[the equations with $k\ge2$]\label{rem:3zp-k}
Let $k\ge2$.  If $k\ge p$, then $3^kz^p=3^{k-p}(3z)^p$, so a solution for $k$ is a solution for $k-p$ with $3\mid z$; statements (1) and (2) below depend on $k$ only through $2k-3$ modulo $p$ and through the condition ``$3\mid z$ or $k\ge8$'', and are compatible with this reduction.
\begin{enumerate}[(1)]
\item \emph{For $p\ge7$}: there is no solution unless $2k-3$ is a nonzero square modulo $p$ (\cref{thm:3zp-unconditional}~(a)).  When it is, every solution has $z$ odd, exactly one of $x,y$ even and $\equiv2\pmod 4$, and $p\nmid z$; if $p\ne7$, also $7\nmid xyz$ and $x^3\equiv y^3\pmod 7$; and, for a normalized solution, $\rhob_{E'_{x,y},p}\isom\rhob_{W',p}$ (\cref{thm:3zp-elliptic}, \cref{rem:3zp-elliptic}~(2)).  For $k\ge8$ and $p\in\{7,11,13\}$ we know only what \cref{thm:3zp-unconditional} gives, directly or after the reduction of $k$ modulo $p$ above.
\item \emph{For $p\ge17$}: there is no solution with $3\mid z$, and none at all if $k\ge8$ (\cref{thm:3zp-large}).  So the solutions that are not excluded have $3\nmid z$ and $2\le k\le7$, with $2k-3\in\{1,3,5,7,9,11\}$ a square modulo $p$.
\item \emph{$k=2$.}  The solution $2^3+1^3=9\cdot1^p$ has $3\nmid z$, as it must: its parameter has $v_3(s_0)=2$, outside the disc of \cref{thm:inertia3} (\cref{sec:remarks}).
\item \emph{$3\le k\le7$ and $3\nmid z$.}  Here $v_3(s_0)=k\le7$, and \cref{thm:inertia3} gives no information on $\VV_{s_0}$ at $\p$.  For $7\le p\le10^6$ there is no solution (\cref{thm:3zp-unconditional}~(c)).  There is no solution with $z=\pm1$ for any $k\ge3$: if $x^3+y^3=\pm3^j$ with $\gcd(x,y)=1$ and $j\ge1$, then $x+y$ and $x^2-xy+y^2$ are, up to sign, powers of $3$, and $v_3(x^2-xy+y^2)=1$ (\cref{lem:3zp-elementary}~(ii)), so $x^2-xy+y^2=3$, whose solutions give $x^3+y^3\in\{0,\pm9\}$.
\end{enumerate}
\end{remark}

\part*{Complements}
\section{Remarks}\label{sec:remarks}
We explain why the Catalan solution $1^3+2^3=3^2$ plays no part in the proofs, how the arguments of Parts~I--III carry over to the exponents $p\equiv2\pmod3$, and which questions remain open.

\subsection{The obstructing point}
The Catalan solution $1^3+2^3=3^2$, of exponent $2$, gives, with $(u,w)=(1,2)$, the parameter $s_0=9$, and with $(u,w)=(2,1)$ the parameter $s_0=9/8$; in both cases $v_3(s_0)=2$, outside the disc of \cref{thm:inertia3}.  So nothing in the proofs concerns these points, as must be the case, since $x^3+y^3=z^2$ has this solution.  The exponent enters through $v_3(s_0)=p\,v_3(c)$, and also through the conditions $p\ge17$ in Kraus's results, $p\notin\{2,3,7,13\}$ in \cref{thm:irreducible}, $p\notin\{2,3,13\}$ in \cref{lem:lifts-at-3}, and $p>8$ in the theorem of Calegari, Emerton and Gee.

\subsection{Exponents \texorpdfstring{$p\equiv2\pmod 3$}{p = 2 mod 3}}
For $p\equiv2\pmod 3$ the prime $p$ is inert in $K$.  For $x^3+y^3=z^p$ these exponents are settled by Freitas's theorem \cite[Theorem~3]{Freitas16}.  Part~IV carries out the arguments of Parts~I--III at an inert prime, for $x^3+y^3=3z^p$ (\crefrange{sec:3zp-frey}{sec:3zp-three}).  None of the arguments at $\p$, $\lp$ and $\lpb$, nor those at $5$ in Part~II, depends on whether $p$ splits in $K$.  This transfer also proves \cref{thm:main-uncond} for the prime exponents $p\ge17$ with $p\equiv2\pmod 3$, without Freitas's theorem: \cref{prop:kraus,lem:s0} hold for every $p\ge17$, and for such $p$ the proof of \cref{prop:local}, with \cref{lem:3zp-crys} in place of \cref{prop:crys}, together with \cref{lem:cubic-local,prop:3zp-irreducible}, shows that the Frey representation, defined as in \cref{def:frey}, has all the properties that \cref{prop:3zp-noF} excludes.  That proof rests on \cref{lem:3zp-lift}; \cref{cor:three-all} uses Freitas's theorem instead, so that \cref{thm:main-uncond} does not depend on Part~IV.

\subsection{Open questions}
Three questions remain open.  The first is to find all solutions of $x^3+y^3=9z^4$ (\cref{rem:3zp-open}).  The second concerns the equations $x^3+y^3=3^kz^p$ with $k\ge2$ that \cref{rem:3zp-k} leaves open, among them those with $3\le k\le7$, $3\nmid z$ and $p>10^6$, on whose parameters \cref{thm:inertia3} gives no information.  The third is whether the radius $15/2$ of \cref{thm:inertia3} is optimal (\cref{rem:radius}).  Beyond these questions, the method relies on features of this case: the divisibility $3\mid c$ (\cref{prop:kraus}, \cref{lem:3zp-elementary}), which puts the parameter of a solution in the disc of \cref{thm:inertia3}; a reasonable residual representation, so that a compatible system exists (\cref{thm:CEG,lem:3zp-lift}); the Hodge--Tate weights $\{0,1,2\}$, which lie in the Fontaine--Laffaille range at $5$ and make the member at $3$ ordinary once its monodromy operator is regular (\cref{prop:three-ordinary}); and two features of $K$: its single prime above $3$ and its class number one imply that an inertia group at $\p$ is the whole Galois group of the maximal pro-$3$ extension of $K$ unramified outside $\p$ (\cref{lem:local-generation}), and the ramification at $\p$ bounds the root discriminants of the fields cut out by the reductions of the member by $3^{449/162}<21.01$ (\cref{prop:three-rd}), below Odlyzko's bounds for fields of large degree.  \Cref{thm:inertia3} and \cref{prop:three-scope}, by contrast, are statements about $\VV$ and about representations of $G_K$, not about the equation.  For another equation the same route would need a family that separates the solutions from the obstructing ones at some prime, as \cref{thm:inertia3} does here at $\p$, and then analogues of the other features above.

\appendix
\crefalias{section}{appendix}\crefalias{subsection}{appendix}
\section{Computations}\label{app:computations}

This appendix lists the computations on which the proofs of Parts~I--III depend, with what each computes and its output: items C1--C3 concern Part~I, item C4 Part~II, which also uses C2, and item C5 Part~III.  They are finite exact computations in $\Z$, $\Z[\omega]$, $\Z[\zeta_9]$, number fields, finite fields and the rings $\Z/7^N$, except items C4 and C5, which are evaluations of integrals with certified error bounds, in interval and ball arithmetic \cite{Johansson17}.  The programs are written in PARI/GP \cite{PARI} (version 2.17.3), Python 3.12 (with python-flint 0.8.0 on FLINT 3.3.0 for ball arithmetic, mpmath 1.4.1 and SymPy 1.14.0), GAP \cite{GAP} 4.15.1 and SageMath 10.9 (used only for cross-checks), with one program in C.  For each of the items C1--C5 the record \cite{Companion} also contains a second, separately written program (for C1, at $\lp$ and for one $m'$ in each class), which gives the same results.  On a laptop each program for items C1--C5 runs in a minute or less, most in a few seconds, except the program of item C1 that checks \cref{lem:trace7} for $k=1$ and $s=2$ by counting the fixed points of $F\circ g$ directly, which takes about three minutes.  The computations for Part~IV are items~S12--S24 of the Supplement; the subsection after item~C5 summarizes the search of items~S14--S16 and the $7$-adic logarithms of items~S22 and~S24.  We write $\omega$ for the image of $\omega\in K$ in the coefficients, and identify $\OO/\lp$ and $\OO/\lpb$ with $\F_7$ by $\omega\mapsto2$ and $\omega\mapsto4$.

\subsection*{C1.\ Traces of \texorpdfstring{$\VV$}{V} at the primes above 7}
This is the input of \cref{prop:frob7}.
For $\q\in\{\lp,\lpb\}$, each $m'\in(\Z/9)^\times$, $k\in\{1,2,3\}$ and every $s\in\F_{7^k}\smallsetminus\{0,1\}$, the sums of \cref{lem:trace7} were evaluated exactly, as integer combinations of powers of a primitive ninth root of unity.  The character $\vartheta$ is the power map $z\mapsto z^{38}$ into $\mu_9(\F_{343})$, identified with the ninth roots of unity of the coefficients so that the cube roots of unity correspond to the reductions of $1,\omega,\omega^2$.  Every value lies in $\Z[\omega]$.  The results depend only on the class of $m'$ modulo $3$:

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
 & class I & class II \\
\midrule
traces at $s=2$ ($k=1,2,3$) & $6-3\omega,\ -99-87\omega,\ -267-486\omega$ & $9+3\omega,\ -12+87\omega,\ 219+486\omega$\\
$P(T)$ at $s=2$ & $P^+(T)$ & $P^-(T)$\\
power sums on $H^1_c$ & $1+2\omega,\ 95+94\omega,\ -285$ & $-1-2\omega,\ 1-94\omega,\ -285$\\
$\Omega(T)$ & $(T-1)(T^2-2\omega T+49\omega^2)$ & $(T-1)(T^2-2\omega^2T+49\omega)$\\
\bottomrule
\end{tabular}
\end{center}
At $\lp$, class I is $m'\equiv2\pmod 3$; at $\lpb$, it is $m'\equiv1\pmod 3$.

\subsection*{C2.\ The irreducibility test}
This is Step~5 of the proof of \cref{thm:irreducible}; it is used again in the proof of \cref{prop:member-irreducible}.
With $\varpi=2-\omega$, for each assignment $(P_\lp,P_\lpb)\in\{(P^+,P^-),(P^-,P^+)\}$, each type $(k,k')\in\mathcal T$ and each $(\zeta_1,\zeta_2)\in\mu_3^2$, the elements $P_\lp(\zeta_1\varpi^k\bar\varpi^{k'})$ and $P_\lpb(\zeta_2\bar\varpi^k\varpi^{k'})$ of $\OO$ are nonzero, and the ideal they generate was factored.  The rational primes below its prime factors, taken together over all $(\zeta_1,\zeta_2)$, are:

\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
type & $(0,0)$ & $(1,1)$ & $(2,2)$ & $(0,2)$ & $(2,0)$\\
\midrule
$(P^+,P^-)$ & $2,3$ & $2,3,7$ & $2,3,7$ & $2,3,13$ & $2,3,7$\\
$(P^-,P^+)$ & $2,3$ & $2,3,7$ & $2,3,7$ & $2,3,7$ & $2,3,13$\\
\bottomrule
\end{tabular}
\end{center}
No prime $p\ge17$ occurs.

\subsection*{C3.\ Ray class groups}
This is used in the proof of \cref{prop:limit-trivial}.
The ray class groups $\Cl_{\p^k}(K)$ for $k=1,\dots,8$ have orders $1,1,3,9,27,81,243,729$; $\Cl_{\p^4}(K)\isom(\Z/3)^2$.  The classes of $\lp=(2-\omega)$ and $\lpb=(3+\omega)$ generate $\Cl_{\p^4}(K)$.  Equivalently, the images of $2-\omega$ and $3+\omega$ generate $(\OO/\p^4)^\times/\mu_6$, a group of order $9$.

\subsection*{C4.\ Lower bounds for root discriminants}
This is the input of \cref{prop:odlyzko}.  The right side of \eqref{eq:rdbound}, with $r_1=0$ and the test function $\Phi_0(x/b)/\cosh(x/2)$ of \cref{sec:odlyzko}, was evaluated with certified error bounds in the following cases.  The third column gives the exponential of the value found, truncated, and the last the constant with which it is compared in the text.

\begin{center}\small
\begin{tabular}{@{}rlll@{}}
\toprule
$n$ & $b$ & bound for $\rd(L)$ & constant\\
\midrule
$18$ & $23/4$ & $9.27091\ldots$ & $3^{1/2}\cdot5=8.66025\ldots$\\
$120$ & $13$ & $16.98861\ldots$ & $3^{1/2}\cdot5^{7/5}=16.48612\ldots$\\
$2002$ & $36$ & $21.41368\ldots$ & $3^{1/2}\cdot5^{3/2}=19.36491\ldots$\\
\bottomrule
\end{tabular}
\end{center}
The values of $b$ are, to within $\frac14$, those that maximize the bounds.

\subsection*{C5.\ Root discriminants}
This is the input of \cref{prop:three-odlyzko}, with the constants of \cref{prop:three-rd}.  The right side of \eqref{eq:rdbound}, with $r_1=0$ and the test function $\Phi_0(x/b)/\cosh(x/2)$, was evaluated in two ways, each with certified error bounds.  The first uses ball arithmetic with Arb \cite{Johansson17}, at $160$ bits.  With $\delta=10^{-8}$, the integral over $[\delta,b]$ is computed by Arb's rigorous numerical integration, and the integral over $[0,\delta]$ is bounded by $0\le\int_0^\delta\big(1-\Phi_0(x/b)/\cosh(x/2)\big)\,\frac{dx}{2\sinh(x/2)}\le\big(\frac{\pi+\pi^2}{2b^2}+\frac18\big)\frac{\delta^2}2$, an elementary consequence of $\Phi_0(0)=1$, $\Phi_0'(0)=0$, $0\le\Phi_0\le1$ and $|\Phi_0''|\le\pi+\pi^2$; the integral over $[b,\infty)$ is $-\log\tanh(b/4)$ in closed form, and $I_2=4b/\pi^2$.  The second uses interval arithmetic with Taylor models of degree $12$ on a dyadic subdivision, at $200$ bits.  The results, truncated:
\begin{center}\small
\begin{tabular}{@{}rllll@{}}
\toprule
$n$ & $b$ & bound for $\rd(L)$ & constant & margin in $\log\rd$\\
\midrule
$1378$ & $63/2$ & $21.1515190\ldots$ & $3^{449/162}=21.0083345\ldots$ & $6.79\cdot10^{-3}$\\
$674$ & $25$ & $20.4476673\ldots$ & $T_3=3^{437/162}=19.3664184\ldots$ & $5.43\cdot10^{-2}$\\
$118$ & $12$ & $16.9179477\ldots$ & $T_2=3^{137/54}=16.2358224\ldots$ & $4.11\cdot10^{-2}$\\
$80$ & $10$ & $15.6281490\ldots$ & $3^{5/2}=15.5884572\ldots$ & $2.54\cdot10^{-3}$\\
$24$ & $6$ & $10.5939560\ldots$ & $3^{11/6}=7.4941485\ldots$ & $0.346$\\
$20$ & $6$ & $9.7691231\ldots$ & $T_1=3^{37/18}=9.5664156\ldots$ & $2.09\cdot10^{-2}$\\
$4$ & $2$ & $3.2422670\ldots$ & $3^{1/2}=1.7320508\ldots$ & $0.626$\\
\bottomrule
\end{tabular}
\end{center}
The last column is a lower bound for the logarithm of the bound minus that of the constant.  The smallest margin, $2.54\cdot10^{-3}$ at $n=80$, is more than $10^5$ times the width of the enclosures: both evaluations enclose each bound in an interval of width below $4\cdot10^{-9}$ in $\log\rd$.

\subsection*{Part IV: the search and the \texorpdfstring{$7$}{7}-adic logarithms}
\emph{Items S14--S16.}  For \cref{thm:3zp-unconditional}~(b) and~(c) the program takes each prime $p$ in a range and runs through $n=2,4,6,\dots$ up to a bound, keeping the $n$ for which $q=np+1$ is prime.  For such a $q$ it computes $a_q(W)$ and tests~(A) of \cref{prop:3zp-aux}; if (A) holds, it runs through the $n$ elements $\zeta$ of $9^{1-k}\mu_n(\F_q)$, tests whether $d_2=(12\zeta-1)/3$ is a square in $\F_q$, and if it is, computes $a_q(E_\zeta)$ for one square root $d$ and compares $a_q(E_\zeta)^2$ with $a_q(W)^2$ modulo $p$.  It records the least $n$ for which (A) and (B$_k$) hold.  The traces $a_q$ are computed by PARI's \texttt{ellap}, and $\mu_n(\F_q)$ is generated by $g^p$ for a primitive root $g$ modulo $q$.  For $k=1$ the $5\,761\,453$ primes $5\le p<10^8$ were treated with $n$ up to $600$, $2000$ and $4000$ for $p\le10^5$, $10^5<p<10^7$ and $10^7<p<10^8$: such an $n$ exists except for $p=5$ and $p=13$, the largest $n$ needed in the three ranges is $112$, $234$ and $284$, and the running times printed by the program add up to about an hour on a laptop ($3\,787$ seconds).  A second program, written separately, uses the curves $E'_{a',b'}$ and $W'$ in place of $E_\zeta$ and $W$, and generates $\mu_n(\F_q)$ by $x^p$ for the least $x\ge2$ for which $x^p$ has order $n$; on each range it gives the same exceptions, the same largest $n$, and the same number of primes for each least $n$.  For $3\le k\le7$, $7\le p\le10^6$ and $n$ up to $2000$, both programs find such an $n$ for every prime except those listed in the proof of \cref{thm:3zp-unconditional}~(c), with largest $n$ equal to $220$; each run takes less than thirty seconds.

\emph{Items S22 and S24.}  In the Chabauty steps of \cref{prop:3zp-gamma1,prop:3zp-gamma5,prop:3zp-gamma7}, $(L_0,L_1)$ is computed as $\log(ND)/N$ (with $G_1$ in place of $D$ for $\Gamma_7$), where $N=25$ for $\Gamma_1$ and $N=50$ for $\Gamma_5$ and $\Gamma_7$.  The multiple $ND=[P_1+P_2-2\infty]$ is computed exactly over $\Q$ by Cantor's algorithm, and $\log(ND)$ is computed inside one residue disc by termwise integration of power series with coefficients in $\Z_7$, with $7$-adic numbers to precision $7^{40}$ and $80$ terms (for $\Gamma_1$) or $120$ terms.  This gives $L_0$ and $L_1$ modulo $7^{30}$ at least; the proofs use them only modulo $7^2$.  As checks, the same computation for other multiples of $D$ (and of $D'$, where $2D'=D$, for $\Gamma_1$) gives the same values of $\log(D)$ to that precision, and SageMath's implementation of Coleman integration, a different algorithm, gives the same digits of $L_0$ and $L_1$ (modulo $7^{20}$ for $\Gamma_1$, and $7^6$ for $\Gamma_5$ and $\Gamma_7$).  These programs run in less than half a minute.

\subsection*{Data availability}
The programs, their outputs and the commands that run them are in \cite{Companion}.

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Research methodology}
The author designed and operated the multi-agent research system used in this work, built on Anthropic Claude Opus~5.5.  The system carried out literature analysis, mathematical development and computation, with checks assigned to agents separate from those developing the arguments.

\subsection*{Funding}
This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\subsection*{Declaration of competing interests}
The author declares no competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\subsection*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
Anthropic Claude Opus~5.5 was used to draft and revise the manuscript.  The author reviewed the material and takes full responsibility for the article.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}